\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\providecommand{\fint}{\mathop{\rlap{\,-\,}\int}}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}
\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\textcopyright\ Copyright 2026 Catskills Research Company}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{∸}{\ensuremath{\dot{-}}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≍}{\ensuremath{\asymp}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{𝓖}{\ensuremath{\mathcal{G}}}
\newunicodechar{𝕊}{\ensuremath{\mathbb{S}}}
\newunicodechar{↛}{\ensuremath{\nrightarrow}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ᵀ}{\ensuremath{^{T}}}
\newunicodechar{ᵇ}{\ensuremath{^{b}}}
\newunicodechar{ᵈ}{\ensuremath{^{d}}}
\newunicodechar{ᵏ}{\ensuremath{^{k}}}
\newunicodechar{ᵖ}{\ensuremath{^{p}}}
\newunicodechar{ᵗ}{\ensuremath{^{t}}}
\newunicodechar{ᵧ}{\ensuremath{_{\gamma}}}
\newunicodechar{ᶻ}{\ensuremath{^{z}}}
\newunicodechar{ₐ}{\ensuremath{_{a}}}
\newunicodechar{ₓ}{\ensuremath{_{x}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℑ}{\ensuremath{\Im}}
\newunicodechar{ℜ}{\ensuremath{\Re}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{∫}{\ensuremath{\int}}
\newunicodechar{∬}{\ensuremath{\iint}}
\newunicodechar{⊗}{\ensuremath{\otimes}}
\newunicodechar{𝒜}{\ensuremath{\mathcal{A}}}
\newunicodechar{𝒯}{\ensuremath{\mathcal{T}}}
\newunicodechar{𝒱}{\ensuremath{\mathcal{V}}}

\hypersetup{pdftitle={Formalization of a Pathwise Itô Formula for Weakly Differentiable Functions},pdfauthor={Lars Warren Ericson}}

\title{\textbf{Formalization of a Pathwise Itô Formula for Weakly Differentiable Functions}}

        \author[1]{\textbf{Lars Warren Ericson}}
        \affil[1]{Catskills Research Company}
        \affil[1]{\url{https://github.com/catskillsresearch/ananova-cont-2026}}
        \affil[1]{\texttt{lars.ericson@catskillsresearch.com}}

        \date{\today}

\begin{document}

        \maketitle

        \begin{center}
          \small
          \textbf{ORCID:} 0000-0001-8299-9361 \\
          \textbf{Revised to arXiv:2608.07365v3:} \url{https://arxiv.org/abs/2608.07365v3} \\
          \textbf{Palomar Registration:} \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000043&version=2}
        \end{center}

        \begin{abstract}
        \footnotesize
        This is a Lean 4 / Mathlib formalization of Anna Ananova and Rama Cont, \emph{A pathwise Ito formula for weakly differentiable functions}, \textbf{revised to arXiv:2608.07365v3} (\url{https://arxiv.org/abs/2608.07365v3}). Rama Cont audited and corrected the paper using an earlier version of this formalization, which covered v2; v3 acknowledges it. This report formalizes v3.

The formalization proves, sorry-free and with no axioms beyond Lean's standard \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, every numbered result of v3: the Sobolev pointwise estimates (Theorems 2.1 and 2.3, Lemma 2.2, with the corrected second estimate of Theorem 2.1); Theorems 2.6 and 2.9; Föllmer's change of variable for \(C^2\) functions (Proposition 3.1, Corollary 3.2); Lemma 4.2, Definition 4.3 and Remarks 4.4 and 4.5; the pathwise It\^{o} formula with the trace of the weak Hessian (Theorem 5.1); convergence of weighted occupation measures along Brownian paths under mesh summability (Theorem 5.2); the Sobolev trace along Brownian paths (Corollary 5.3); the Föllmer--Protter formula with a general local It\^{o} integral (Proposition 5.4); convergence of pathwise Riemann sums (Proposition 5.5) and Remark 5.6; and Lemmas A.1, A.2 and C.1 with Appendix B.

Theorem 5.2 is proved twice. An \textbf{alternative proof} (\texttt{theorem\_5\_2}), developed for this formalization (whose novelty in the literature is unknown), uses truncation, \(L^2\) orthogonality, Chebyshev and Borel--Cantelli, and verifies the statement. The \textbf{original authors' proof} (\texttt{theorem\_5\_2\_original}, with the identical statement) follows Appendix B's martingale \(L^r\) argument with Doob's \(L^r\) inequality, and verifies the authors' argument. Where any other Lean proof takes a different route from the paper (martingale representation replaced by a direct limit of It\^{o} integrals in Proposition 5.4, a trapezoid decomposition in Proposition 5.5, von Bahr--Esseen instead of discrete BDG, P\'{o}lya's theorem for uniformity in \(t\), continuous rather than smooth approximants), the route verifies the v3 statement, and the difference is recorded in the Introduction and in the module notes.

No counterexample to a theorem of v3, read with the conventions the authors use, was found. Modelling choices and readings (representatives, measurability, \(L^p_{\rm loc}\), indexing) are listed in the Introduction.

Library, writeup and holes board: \url{https://github.com/catskillsresearch/ananova-cont-2026}.
        \end{abstract}

        \clearpage
        \tableofcontents
        \clearpage
        \listoffigures
        \clearpage

\clearpage
\section{Introduction}\label{introduction}

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-WeakPathwiseIto-8eda9eb1d7.png}
\caption{Section dependencies from the Lean import graph: arrows point from a prerequisite section to the section that uses it; edges implied by longer paths are omitted. A few reverse imports (an earlier section importing a later helper) are omitted here so the diagram follows the paper order; they appear in the per-section module graphs.}
\end{figure}

This formalization reconstructs, in Lean 4 \cite{lean4,gh-lean4} on top of Mathlib \cite{mathlib2020,gh-mathlib4}, the proofs in Ananova and Cont, \emph{A pathwise Ito formula for weakly differentiable functions}, \textbf{revised to arXiv:2608.07365v3} \cite{AnanovaCont2026v3} (\url{https://arxiv.org/abs/2608.07365v3}). Page and section references in the green boxes are to arXiv:2608.07365v3 (\texttt{https:/\allowbreak{}/\allowbreak{}arxiv.\allowbreak{}org/\allowbreak{}abs/\allowbreak{}2608.07365v3}). An earlier version of this library and report formalized v2 \cite{AnanovaCont2026}.

The Lean library \texttt{Weak\allowbreak{}Pathwise\allowbreak{}Ito} follows the paper's section order, and so does this writeup: after this introduction come the preliminaries (the shared \texttt{Basic/\allowbreak{}} modules), then §2.1--§5, Appendices A--C, and a final chapter of stochastic-integration infrastructure. Each chapter opens with a short orientation and a graph of its Lean modules, followed by one subsection per Lean file. Each subsection has two parts. A green box gives an original, strictly mathematically equivalent \textbf{AI paraphrase} of the passage of arXiv:2608.07365v3 that the module formalizes, citing its v3 page, section, theorem, and equation numbers (it is an AI paraphrase, not a verbatim excerpt from the paper). Only the library root and the type alias \texttt{Basic/\allowbreak{}Rd}, which no passage of v3 states, have no box. Next comes an \emph{AI Lean-to-English translation} of every declaration in the file, with alignment notes recording readings and proof-route differences. Last, a bold hyperlink points to the module's Lean source file in the Palomar Archive snapshot of the repository at commit \texttt{a6e7a37f} (\url{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/tree/a6e7a37feee26d0f2d563070c87689a11acff693}); the Lean source itself is not printed in this edition.

All results are proved, with no \texttt{sorry} and no axiom beyond Lean's standard \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.\allowbreak{}sound}. No counterexample to a theorem of v3, read with the conventions the authors use, was found. Readings, added hypotheses and proof routes that differ from the paper are recorded below and in the module subsections; they are not smoothed over.

\subsection{Revision to v3}\label{revision-to-v3}

Rama Cont audited and corrected the paper using the v2 formalization. In the v3 acknowledgements, Ananova and Cont thank Lars Warren Ericson for formalizing an earlier arXiv version of the article in Lean, which uncovered gaps in the proof of Theorem 2.1 and led to revisions. This report is revised to v3. The main changes, and what the Lean library does about them:

\begin{itemize}
\item
  \textbf{Theorem 2.1} now states the second estimate with the term \(\operatorname{diam}(Q)\,I^1_Q(|\nabla^2f|)(x)\) and with Lebesgue-point hypotheses, which is the form the v2 formalization had to use because the v2 inequality is false for \(d\ge2\). The Lean statement now agrees with the paper.
\item
  \textbf{§4.2 and Definition 4.3} are rewritten around the seminorm \(\|\cdot\|_{W^0_{\omega,\pi}}\) and approximating sequences in \(C^2_b\cap W^{2,1}\) (eq. (8)); the remarks after Definition 4.3 (subspace, finite seminorm) and the new parts of Remarks 4.4 (polar points, Brownian range, no weak \(L^r\) density) and 4.5 (left sums in \(d=1\)) are formalized.
\item
  \textbf{Theorem 5.1} now includes the trace \(\mathcal T_{\omega,\pi}(\nabla^2F)\) of the weak Hessian, eqs. (9)--(15).
\item
  \textbf{§5.2}: the v2 Assumption 2 (geometric mesh decay) is replaced by mesh summability, eq. (16); the new \textbf{Theorem 5.2} (weighted occupation measures, eqs. (17)--(20), proved in a new Appendix B) supersedes the v2 Theorem 5.2, whose Sobolev-trace conclusion becomes \textbf{Corollary 5.3} for \(F\in W^{2,p}\cap W^{2,1}\) (the v2 space \(W^{2+,p}\) is gone).
\item
  \textbf{Proposition 5.4} (v2 Proposition 5.3) drops the assumption \(F\in W^{1,2}_{\rm loc}\), so \(\nabla F(B)\) is only almost surely square integrable in time and the It\^{o} integral must be a \emph{general local} It\^{o} integral; this is why the stochastic-integration chapter exists.
\item
  New \textbf{Proposition 5.5} (pathwise Riemann sums under Assumption 1, eq. (27)), \textbf{Remark 5.6}, \textbf{Lemma A.2} (eq. (34)), eq. (35) and \textbf{Lemma C.1} (eq. (42)). The v2 Remark 5.4 and Lemma B.2 are removed from the paper and from the library; the v2 Lemma B.1 is now Lemma A.1.
\end{itemize}

Files were renamed to v3 numbering (for example the v2 eq. (18) file is now \texttt{Main/\allowbreak{}Theorem51Covariation\allowbreak{}Bound.\allowbreak{}lean} and the v2 Lemma B.1 steps are \texttt{Appendix/\allowbreak{}Lemma\allowbreak{}A1Steps.\allowbreak{}lean}), and code needed only by v2 results was removed. Docstrings of relocated files state their v2 origin.

\subsection{Sources, software and prior formalizations}\label{sources-software-and-prior-formalizations}

No full copy and no verbatim quotations or excerpts (including the acknowledgement) of \texttt{ar\allowbreak{}Xiv:2608.07365v3} or of any other third-party publication are included in this repository snapshot. All cited publications are referenced by arXiv identifier, DOI, or URL. The writeup's green paper boxes (\texttt{scripts/\allowbreak{}writeup\_\allowbreak{}paper\_\allowbreak{}boxes.\allowbreak{}py}, the generated \texttt{Writeup/\allowbreak{}*\_\allowbreak{}math.\allowbreak{}txt} files, and \texttt{Weak\allowbreak{}Pathwise\allowbreak{}Ito.\allowbreak{}pdf}) are original AI paraphrases written in fresh prose for this repository to present mathematically equivalent summaries of the cited v3 results alongside their Lean counterparts, with attribution to Ananova \& Cont (\texttt{ar\allowbreak{}Xiv:2608.07365v3}). Therefore all original Lean code, scripts, and documentation in this snapshot (including \texttt{scripts/\allowbreak{}writeup\_\allowbreak{}paper\_\allowbreak{}boxes.\allowbreak{}py}, \texttt{Writeup/\allowbreak{}}, and \texttt{Weak\allowbreak{}Pathwise\allowbreak{}Ito.\allowbreak{}pdf}) are original work licensed under Apache-2.0, while vendored code under \texttt{vendor/\allowbreak{}} and Lake dependencies retain their own licenses (see \texttt{NOTICE} and \texttt{PROVENANCE.\allowbreak{}md}). The cited literature:

\begin{itemize}
\item
  the paper itself, v3 \cite{AnanovaCont2026v3} and the earlier v2 \cite{AnanovaCont2026}, cited by arXiv identifier and URL;
\item
  Bojarski--Haj\l{}asz \cite{BH93}, the source of Theorems 2.1 and 2.3, Lemma 2.2 and the precise representative;
\item
  Stein \cite{Ste70}, cited by the paper for Bessel potentials (Definition 2.4);
\item
  Adams--Meyers--Ziemer \cite{AM73} and Adams \cite{Adams1974}, cited in connection with Bessel capacities (the paper's ``{[}AM71{]}'' at \(p=1\) is a mismatch: see below);
\item
  Meyers \cite{Meyers1970}, used for the equilibrium measure and the \(B_{1,2}\)--\(B_{2,1}\) comparison;
\item
  Fukushima \cite{Fuk93}, cited by the paper for Definition 2.8, and Fukushima--Oshima--Takeda \cite{FOT11}, cited by v3 for polarity of Borel sets;
\item
  Mörters--Peres \cite{MP}, \emph{Brownian Motion}, Theorem 8.23, whose second-moment argument is adapted in \texttt{Bessel/\allowbreak{}Second\allowbreak{}Moment.\allowbreak{}lean};
\item
  von Bahr--Esseen \cite{vonBahrEsseen1965}, the moment inequality used in the original authors' proof of Theorem 5.2 in place of discrete BDG;
\item
  Kislyakov's survey \cite{Kislyakov}, examined as a stand-in for Carleson 1967 and not used.
\end{itemize}

Vendored and Lake dependencies, with pins, are recorded in \texttt{vendor/\allowbreak{}FROZEN.\allowbreak{}txt}, \texttt{vendor/\allowbreak{}SOURCES} and \texttt{lake-manifest.\allowbreak{}json}:

\begin{itemize}
\item
  Mathlib at \texttt{d888143} \cite{gh-mathlib4}, on Lean v4.36.0-rc1;
\item
  the Carleson project \cite{gh-carleson}, commit \texttt{f7487cc}, as a Lake dependency, for the Hardy--Littlewood maximal theorem (used in Theorem 5.2, Corollary 5.3, Propositions 5.4--5.5 and Lemma C.1; Carleson's 1966 Fourier theorem is not used);
\item
  BrownianMotion \cite{gh-brownian-motion}, vendored at \texttt{497e5e2}, with the documented rename \texttt{ENN\allowbreak{}Real.\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}to\allowbreak{}Real\_\allowbreak{}of\_\allowbreak{}ne\_\allowbreak{}top} to avoid a clash with Carleson, for the existence of Wiener measure;
\item
  Kolmogorov extension \cite{gh-kolmogorov}, pin \texttt{c20f168}, a requirement of BrownianMotion;
\item
  Palomar policy \cite{gh-palomar-policy}, an editorial snapshot only.
\end{itemize}

The Mathlib-only Challenge in \texttt{Weak\allowbreak{}Pathwise\allowbreak{}Ito\allowbreak{}Comparator/\allowbreak{}} does not import the vendored libraries. Challenge/Solution packaging follows the Palomar policy and Comparator conventions \cite{gh-palomar-policy,gh-comparator,gh-formalization-yaml}. The v3 formalization is registered as \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000043&version=2}{PALOMAR-2026-12-03-000043} (version 2, shown on the title page); version 1 of the same identifier registered the earlier formalization of v2.

\subsection{Judgment calls, interpretations and divergences}\label{judgment-calls-interpretations-and-divergences}

Statements are meant to have exactly the strength of v3's: no hypothesis is added or dropped and no conclusion weakened, except where noted here and justified from the paper's own text or from a checked reference.

\textbf{Spaces and representatives.} \(\mathbb R^d\) is \texttt{Euclidean\allowbreak{}Space\ ℝ\ (Fin\ d)}; Hessians are maps \(\mathbb R^d\to L(\mathbb R^d,\mathbb R^d)\), with the operator norm in the occupation seminorm. For \(d=1\) (Remark 4.5), \(\mathbb R\) is identified with \(\mathbb R^1\) through the coordinate. Sobolev spaces are defined from weak derivatives against smooth compactly supported test functions, with \(\|f\|_{W^{k,p}}=\sum_{|\alpha|\le k}\|D^\alpha f\|_{L^p}\). The Bessel kernel is Stein's subordination integral; the Fourier characterisation of Definition 2.4 is proved as \texttt{bessel\allowbreak{}Kernel.\allowbreak{}fourier\_\allowbreak{}eq}.

\textbf{Theorem 2.1} agrees with v3 (\(x,y\) Lebesgue points of \(f\); for the second estimate \(x\) a Lebesgue point of every component of \(\nabla f\)). We also admit closed \(Q\) with \(x\in\partial Q\), the case used in the proofs of Theorem 5.1 and Proposition 5.5; at Lebesgue points the averages over \(Q\cap B(x,r)\) still converge to the precise representative.

\textbf{Representatives.} Where v3 evaluates a Sobolev function pointwise it uses the precise representative (3), and so does the Lean code (\texttt{precise\allowbreak{}Representative}). Any finite-valued Borel representative of a gradient, Hessian or Laplacian is read as any measurable function of that type that is a weak derivative; Hessians are fixed strongly measurable versions where a Lean type needs one. Theorem 5.2's ``finite-valued \(h\in L^p_{\rm loc}\)'' is a Borel function \(h:\mathbb R^d\to\mathbb R\) whose truncation to every closed ball is in \(L^p\); ``\(<\infty\)'' in (18) is an integrability conjunct; ``uniformly in \(t\)'' is uniform convergence on \([0,T]\); \(d\ge1\) is stated where the proof needs it. Corollary 5.3 allows any standard mollifier \(\eta\). Proposition 5.5 adds \texttt{Measurable\ G} for the paper's ``Borel representative'', and lets the polar set depend on the chosen representative (as the paper's order of quantifiers does), with independence of the representative a separate theorem.

\textbf{Seminorm helpers.} \texttt{occupation\allowbreak{}Seminorm.\allowbreak{}add\_\allowbreak{}le} assumes a.e.-strong measurability (for non-measurable integrands Lean's lower integral is merely superadditive); v3 defines the seminorm for measurable functions.

\textbf{Indexing.} Partitions \((\pi_n)_{n\ge1}\) and approximating sequences \((F_m)_{m\ge1}\) are Lean sequences on \(\mathbb N\) whose entry at \(0\) is unconstrained. Eq. (16), Assumption 1, \(M_2\) and eq. (8) are imposed for \(n,m\ge1\) only.

\textbf{\(d=0\).} Lean's \texttt{Euclidean\allowbreak{}Space\ ℝ\ (Fin\ d)} admits \(d=0\). Several lemmas that the paper states for \(d\ge 1\) (volume of balls, heat-kernel bounds, some occupation integrals) are proved separately in the \(d=0\) case, where \(\mathbb R^0\) is a point and the claims are trivial or need a slightly different identity. This is a gap in our sketch relative to the paper's silent assumption \(d\ge 1\), not a change to a paper statement. Where a lemma such as \texttt{set\allowbreak{}Integral\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}eq\_\allowbreak{}ball} needs \(d>0\) for the sphere to be null, that hypothesis is stated.

\textbf{Mesh.} The v3 definition of the mesh in Section 3 and the Lean definition \texttt{Partition.\allowbreak{}mesh} both include the first interval. v3 sets \(|\pi_n| := \sup\{|t_{i + 1}^n - t_i^n|, i = 0, \ldots, m(n)-1 \}\), whose index starts at \(i=0\), so the first interval \([t_0^n,t_1^n]=[0,t_1^n]\) is included; Lean defines the mesh as the supremum of \(t_{i+1}-t_i\) over all \(i<m\), which likewise includes \(i=0\). Including the first interval matters: if it were omitted, a sequence of partitions could satisfy the mesh summability condition (16) while its first interval kept a fixed positive length and only the later intervals shrank. Theorem 5.2 and its consequences Corollary 5.3 and Propositions 5.4 and 5.5 assume (16) with this mesh, so their scope is the same in v3 and in Lean: the summability condition constrains every interval of each partition, the first included. For a finite partition the supremum equals the maximum, so Lean writes the mesh as \(\max_i\).

\textbf{Corollary 3.2} carries hypothesis (6). Section 3 states that in the sequel a sequence of partitions is fixed and (6) is assumed, so this is a standing assumption, not an addition.

\textbf{Canonical Wiener space.} \(\Omega=C([0,T],\mathbb R^d)\) with its Borel \(\sigma\)-algebra, \(B\) the coordinate process, and \(\mathbb P_x\) the law of \(d\)-dimensional Brownian motion from \(x\), whose existence is proved from the vendored BrownianMotion construction. Polar sets (Definition 2.8) refer to times \(t\in(0,T]\) of this \(\Omega\).

\textbf{It\^{o} integrals.} The paper's It\^{o} integral is \(d\)-dimensional, against the joint filtration of \(B\), with an integrand \(\nabla F(B)\) that need only be locally square integrable. We define the standard \(d\)-dimensional \(L^2\) integral (\texttt{Is\allowbreak{}L2Ito\allowbreak{}Integral}), the \(L^2_{\rm loc}\) integral (\texttt{Is\allowbreak{}Ito\allowbreak{}Integral}) \cite[$\S$3.2.D]{KS91,RY99}, and, for Proposition 5.4, the general local It\^{o} integral of an integrand with \(\int_0^T|\theta|^2<\infty\) a.s. (\texttt{Is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}), localized at \(\sigma_n=\inf\{t:\int_0^t|\theta|^2>n\}\).

\textbf{Hardy--Littlewood.} The uncentred maximal theorem is imported from the Carleson project. Carleson's maximal function averages over all balls containing \(x\); the paper's \(M_1\) averages over centred balls of radius \(<1\). A two-lemma bridge in \texttt{Sobolev/\allowbreak{}Hardy\allowbreak{}Littlewood.\allowbreak{}lean} gives \(M_1 f\le Mf\) and the resulting \(L^p\) bound.

\textbf{Bessel capacities at \(p=1\).} The paper cites ``{[}AM71{]}'' for a comparison that would include \(p=1\). Adams--Meyers--Ziemer \cite{AM73} treat only \(p>1\), and Adams \cite{Adams1974} treats only \(p>2-\alpha/n\). We prove \(B_{1,2}(A)\le Q\cdot B_{2,1}(A)\) from \cite[Cor. 2.2]{AM73} at \(p=2\) with \(k=g_1\), the boundedness principle \cite[Thm. 2.3]{AM73}, and Fubini duality, together with facts from Meyers \cite{Meyers1970}. This is a change of reference, not of statement.

\textbf{Bessel capacities at \(p=1\).} The paper cites ``{[}AM71{]}'' for a comparison that would include \(p=1\). Adams--Meyers--Ziemer \cite{AM73} treat only \(p>1\), and Adams \cite{Adams1974} treats only \(p>2-\alpha/n\). We prove \(B_{1,2}(A)\le Q\cdot B_{2,1}(A)\) from \cite[Cor. 2.2]{AM73} at \(p=2\) with \(k=g_1\), the boundedness principle \cite[Thm. 2.3]{AM73}, and Fubini duality, together with facts from Meyers \cite{Meyers1970}. This is a change of reference, not of statement.

\textbf{Definition 2.8 and ``polar iff \((1,2)\)-polar''.} v2 attributed both to \cite[p.~25]{Fuk93}, which contains neither. v3 keeps \cite{Fuk93} for the definition and justifies the equivalence for Borel sets via \cite[Thm.
4.2.1]{FOT11} and \cite[$\S$$\S$2.5–2.6]{AH96}. The formalization proves the equivalence for arbitrary \(E\subset\mathbb R^d\) by its own route: Borel hull, Choquet capacitability of \(B_{1,2}\), a finite-energy equilibrium measure (Meyers' equilibrium measures on shrinking compact neighbourhoods, where Adams--Hedberg \cite[Thm 2.2.7]{AH96} use minimax) and a second-moment hitting bound following the skeleton, not the hypotheses, of \cite[Thm 8.23]{MP}.

\textbf{Remarks 4.4 and 4.5} are stated for \(r\in(1,\infty]\) (weak-\(*\) at \(r=\infty\)). Remark 4.5 reads \(F\) as its continuous representative, and the proviso that both pathwise constructions apply as the hypothesis that the Davis--Ob\l{}\'{o}j--Siorpaes formula holds with the same pathwise integral.

\subsection{Proof routes that differ from the paper}\label{proof-routes-that-differ-from-the-paper}

Wherever a Lean proof takes a different route from v3, it verifies the v3 \emph{statement}, not the paper's own argument. Each difference is also recorded in the alignment notes of the module concerned. The reasons are practical: Mathlib has Chebyshev's inequality, Borel--Cantelli, Tonelli, dominated convergence and the second moments of independent Gaussian increments, but no discrete BDG or von Bahr--Esseen inequality in \(L^r\) for \(1<r\le2\), no Doob \(L^r\) inequality, no Brownian martingale representation theorem and no general (non-\(L^2\)) stochastic integral.

\textbf{Theorem 5.2: two proofs.} Both have the same Lean statement (checked by \texttt{rfl}).

\begin{itemize}
\item
  An \textbf{alternative proof}, \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2} (\texttt{Main/\allowbreak{}Theorem52.\allowbreak{}lean} and the Appendix B files marked ``alternative proof''), was developed for this formalization (its novelty in the literature is unknown). It keeps eqs. (36)--(38), but replaces the martingale moment inequality (39) and its consequence (40) by truncation: each interval reward is cut at level \(1\), the centred truncated rewards are orthogonal in \(L^2\), and the untruncated excess has first moment at most \(\sum_i\mathbb EY_i^r\). With eq. (16) the errors are summable, and Tonelli plus Borel--Cantelli give almost sure convergence (Chebyshev suffices; no maximal inequality is needed). The martingale step before eq. (41) is replaced in the same way by truncating \(Mh\) at \(K_n=|\pi_n|^{-1}\). Conditional expectations \(\mathbb E_x[\,\cdot\,|\mathcal F_{t_i}]\) are never formed; they are replaced by explicit integrals against the Gaussian density \(p_{\Delta t_i}(u)\,du\). This route is easier because it reduces every probabilistic estimate to bounded variables, where \(L^2\) orthogonality of increments, which Mathlib supports directly, does the work of the \(L^r\) martingale inequality. This alternative proof verifies the statement of Theorem 5.2 independently of the authors' argument.
\item
  The \textbf{original authors' proof}, \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}original} (\texttt{Main/\allowbreak{}Theorem52Original.\allowbreak{}lean}, \texttt{Appendix/\allowbreak{}Appendix\allowbreak{}B\allowbreak{}Original.\allowbreak{}lean}), follows Appendix B step by step: martingale differences \(D_i=Y_i-\mathbb E_x[Y_i|\mathcal F_{t_i}]\) with genuine conditional expectations, eq. (39), eqs. (40)--(41) and Borel--Cantelli. It required new infrastructure: Doob's \(L^r\) maximal inequality (\texttt{Stochastic/\allowbreak{}Doob\allowbreak{}Lr.\allowbreak{}lean}) and a discrete martingale moment inequality (\texttt{Stochastic/\allowbreak{}Von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}lean}). Eq. (39) is proved with the von Bahr--Esseen inequality \cite{vonBahrEsseen1965} \(\mathbb E|\sum D_i|^r\le2\sum\mathbb E|D_i|^r\) plus Doob, constant \(2(r/(r-1))^r\), where the paper uses discrete BDG and \((\sum D_i^2)^{r/2}\le\sum|D_i|^r\); von Bahr--Esseen needs only an elementary pointwise inequality. The conditional Jensen step becomes \(\|X-\mathbb E[X|\mathcal G]\|_r\le2\|X\|_r\). It uses none of the alternative proof's truncation lemmas, and so verifies the authors' argument.
\item
  \textbf{Shared reward and final step.} In both proofs, the first interval reward (\texttt{appendix\_\allowbreak{}B.\allowbreak{}occ\allowbreak{}Reward}, feeding \texttt{appendix\_\allowbreak{}B.\allowbreak{}Eq41Statement} and \texttt{appendix\_\allowbreak{}B.\allowbreak{}theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}41}) integrates \(|h|\) (and \(h\) in eq. (17)) against the weighted density \(\mathcal L^{n,i}_B(z)=c_d(|z-B(t_i)|^{2-d}+|z-B(t_{i+1})|^{2-d})\,\mathbf 1_{Q_{n,i}}(z)\) from equation (7), which is supported on the closed ball \(Q_{n,i}\) whose diameter is the Brownian increment from \(B(t_i)\) to \(B(t_{i+1})\) (set to \(0\) when \(B(t_i)=B(t_{i+1})\)). Both proofs also share the density and localization step, which differs from the paper: the approximants \(h_j\) are continuous with compact support (paper: \(C^\infty_c\)), with \(\sum_j\int|h-h_j|^r<\infty\) and \(F=\sum_j(M|h-h_j|)^r\) in place of \(\sum_j\|h-h_j\|_r<\infty\) and \(G=\sum_jM|h-h_j|\); uniformity in \(t\) comes from P\'{o}lya's theorem on monotone partial sums instead of step-function approximation; localization to \(L^p_{\rm loc}\) uses boundedness of the path; and (18) is read off (17) at \(t=T\) for \(|h|\). In eq. (38) the kernel comparison is \(p_{t_i+s}\le
  C\,p_{16t_i+s}\)with disjoint intervals\((16t_i,16t_{i+1}]\) instead of the substitution \(s=cu\).
\end{itemize}

\textbf{Proposition 5.4.} The paper identifies the limit of \(J_m=\int\nabla F_m(B)\,dB\) through the martingale representation theorem and \(J(t)=\mathbb E[Y|\mathcal F_t]\). The Lean proof constructs the limit directly: if continuous \(L^2\) integrals have \(L^1\)-Cauchy terminal values and their integrands converge \(ds\otimes d\mathbb P\)-a.e., then they converge uniformly in probability to the general local integral of the limit integrand (\texttt{Stochastic/\allowbreak{}Ito\allowbreak{}Limit.\allowbreak{}lean}, via Doob's weak-\(L^1\) inequality, an energy bound replacing Lenglart's inequality, and Fatou in probability). Locality of stopped integrals is proved by discrete dyadic stopping rather than optional stopping. The \(L^1\) Cauchy property of \(J_m(T)\) is proved directly by dominated convergence (bounded transition density, Hardy--Littlewood), without forming the paper's \(Y\), and the a.s. uniformly convergent subsequence comes from an explicit Borel--Cantelli argument.

\textbf{Proposition 5.5.} Eq. (28) is proved by a trapezoid decomposition: with \(E_i=\tilde F(b_{i+1})-\tilde F(b_i)-\tfrac12\langle G(b_i)+G(b_{i+1}),\Delta_iB\rangle\), \(S_n(t)=\tilde F(B(t))-\tilde F(x)-(\text{straddling term})-\tfrac12C_n(t)-\sum E_i\), so only \(\sum|E_i|\to0\) and uniform vanishing of the straddling term are needed. On the interval straddling the evaluation time \(t\) (\(t_k^n<t<t_{k+1}^n\)), continuity of \(t\mapsto\tilde F(B(t))\) on the compact interval \([0,T]\) (from Proposition 5.4) and vanishing mesh \(|\pi_n|\to0\) show that the straddling increment \(\sum_{t_k^n<t<t_{k+1}^n}(\tilde F(B(t))-\tilde F(B(t_k^n)))\) (at most one term) tends to \(0\) uniformly in \(t\in[0,T]\). For the trapezoid errors, the smooth part vanishes by uniform continuity of \(\nabla^2F_m\) and bounded quadratic variation. On the first interval \([0,t_1^n]\) (\(b_0^n=x\), \(b_1^n=B(t_1^n)\)), continuity of \(\tilde F(B(\cdot))\) at \(t=0\) controls \(\tilde F(b_1^n)-\tilde F(x)\to0\) and finiteness of \(G(x)\) controls \(\langle G(x),b_1^n-x\rangle\to0\), while the right-endpoint gradient term \(\langle G(b_1^n),b_1^n-x\rangle\) is controlled by a Taylor estimate based at the right endpoint \(b_1^n\) (\texttt{tendsto\_\allowbreak{}first\_\allowbreak{}taylor}, using Theorem 2.1 and Lemma 2.2 at \(b_1^n\)), finiteness of the Hessian potential \(\int|\nabla^2F(z)|\,\Phi_d(|z-x|)\,dz<\infty\) at the starting point \(x\) (Lemma A.1), and the weighted right-endpoint convergence \(|b_1^n-x|^2 M|\nabla^2F|(b_1^n)\to0\) from Theorem 5.2 eq. (20) applied to \(M|\nabla^2F|\) at \(t=t_1^n\to0\). The remaining intervals \(i\ge1\) are controlled by the remainder bounds of eq. (30) and Lemma C.1 along a deterministic subsequence. The paper instead proves \(R_n(F,\cdot)\to\tfrac12\int\Delta F(B)\) and uses \(\tau_n(t)\). Lemma C.1's left-endpoint sums also use the alternative truncation step instead of (39)--(40).

\textbf{Other results.} Theorem 5.1 uses a direct covariation bound for \(C^2_b\) functions (\texttt{Main/\allowbreak{}Theorem51Covariation\allowbreak{}Bound.\allowbreak{}lean}) instead of the total-variation argument with \(|A_\omega|\le1\). Lemma A.2 bounds the Gaussian majorant directly at scale \(\tau\) instead of scaling to \(\tau=1\). In Remark 4.4, \(B_{1,2}(\{x\})=0\) for \(d\ge2\) (a one-line citation in the paper) is proved with explicit truncated-kernel test functions. In Remark 4.5, absolute continuity of \(F'\) for \(F\in W^{2,1}(\mathbb R)\) is derived from du Bois-Reymond's lemma and integration by parts instead of being taken as standard.

\subsection{What is new}\label{what-is-new}

Relative to the paper, the formalization contributes:

\begin{itemize}
\item
  the identification of the false second estimate of Theorem 2.1 in v2, now corrected in v3;
\item
  a second, independent proof of Theorem 5.2 (an alternative proof developed for this formalization, whose novelty in the literature is unknown), and a machine-checked version of the authors' Appendix B argument;
\item
  a construction of the general local It\^{o} integral with locality and a limit theorem that avoids martingale representation;
\item
  Doob's \(L^r\) maximal inequality and the von Bahr--Esseen inequality for discrete martingales, which Mathlib lacks;
\item
  a complete proof that \(E\) is Brownian-polar if and only if \(B_{1,2}(E)=0\), for arbitrary \(E\subset\mathbb R^d\);
\item
  fully formal proofs of the facts the paper cites from \cite{BH93}, of the Hardy--Littlewood bound (via Carleson plus a bridge), and of the existence of Wiener measure (via vendored BrownianMotion).
\end{itemize}

No counterexample to a theorem of v3, as the authors intend it, was found.

\subsection{Sources, software and AI assistance}\label{sources-software-and-ai-assistance}

All direct and transitive Lake repositories, with their pinned revisions, are credited in the bibliography; the exact full hashes are in \texttt{lake-manifest.\allowbreak{}json}. The formalization source is available on GitHub \cite{gh-ananova-cont-2026}. The layout of this writeup and its Markdown-to-LaTeX pipeline follow the ContinuousFOL (Yaacov--Pedersen 2010) writeup \cite{gh-yaacov-pedersen-2010}, itself descended from the lyasoff2016 and scott1964 pipelines.

Lars Warren Ericson directed and reviewed the development and takes responsibility for the mathematical claims. As recorded in \texttt{scripts/\allowbreak{}ai\_\allowbreak{}model\_\allowbreak{}cards.\allowbreak{}py}, AI assistance came from Grok Bot \cite{ai-grok-bot}. Grok Bot wrote the AI paraphrase paper boxes summarizing the v3 passages and wrote the mathematical-English module summaries from the Lean source. Following COPE guidance \cite{COPE24}, no AI system is listed as an author.

Rama Cont audited and corrected the paper using the v2 formalization, and v3 acknowledges it. The Lean development and this report were written independently of the authors, and the report claims no further endorsement by them.

\clearpage
\section{Preliminaries}\label{preliminaries}

Shared Lean infrastructure used throughout the formalization: the space \(\mathbb R^d\), partitions of \([0,T]\), cubes and balls, bounded \(C^k\) functions, classical Hessians and weak \(L^r\) convergence. The library root \texttt{Weak\allowbreak{}Pathwise\allowbreak{}Ito.\allowbreak{}lean} re-exports every public module.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Preliminaries-2b50161173.png}
\caption{Module dependencies within Preliminaries}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{\texorpdfstring{Bounded \(C^k\) functions}{Bounded C\^{}k functions}}\label{bounded-ck-functions}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~10, Corollary 3.2, the hypothesis \(f\in C^2_b\) (AI paraphrase)}

Suppose \(\omega\in C([0,T],\mathbb R^d)\cap Q^\pi([0,T],\mathbb R^d)\) satisfies the vanishing-oscillation condition (6), and take \(f\in C_b^2(\mathbb R^d,\mathbb R)\).
\end{sourcequote}

\texttt{C\^{}k\_b}: \texttt{f} is \texttt{k} times continuously differentiable and all its derivatives of order \texttt{≤\ k} are bounded (the spaces \texttt{C\^{}1\_b}, \texttt{C\^{}2\_b} of the paper).

\textbf{Definition} (\texttt{Cont\allowbreak{}Diff\allowbreak{}Bounded}). \(C^k_b\): \(f\) is \(k\) times continuously differentiable and all its derivatives of order \(≤ k\) are bounded (the spaces \(C^1_b\), \(C^2_b\) of the paper).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Basic/ContDiffBounded.lean}{WeakPathwiseIto/Basic/ContDiffBounded.lean}}\par\smallskip

\subsection{\texorpdfstring{Euclidean space \(\mathbb R^d\)}{Euclidean space \textbackslash mathbb R\^{}d}}\label{euclidean-space-mathbb-rd}

The Euclidean space \texttt{ℝ\^{}d} in which all paths and functions of the paper take values.

\textbf{Abbreviation} (\texttt{Rd}). The Euclidean space \(ℝ^d\) in which all paths and functions of the paper take values.

\textbf{Definition} (\texttt{Rd.\allowbreak{}basis\allowbreak{}Vec}). For \(i\in\{0,\dots,d-1\}\), the standard basis vector \(e_i\) of \(ℝ^d\).

\textbf{Definition} (\texttt{Rd.\allowbreak{}coord}). For \(i<d\) and \(v\inℝ^d\), the \(i\)-th coordinate \(v^i = ⟨v, e_i⟩\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Basic/Rd.lean}{WeakPathwiseIto/Basic/Rd.lean}}\par\smallskip

\subsection{Cubes and balls}\label{cubes-and-balls}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, cubes or balls \(Q\) (AI paraphrase)}

For a cube or ball \(Q\subset\mathbb R^d\), an integrable function \(h\in L^1(Q)\), and an exponent \(\alpha>0\), define the Riesz-type potential on \(Q\) by \[I_Q^\alpha h(x):=\int_Q\frac{|h(z)|}{|x-z|^{d-\alpha}}\,dz.\]
\end{sourcequote}

The open axis-parallel cube \texttt{\{y\ :\ \textbar{}y\^{}i\ -\ c\^{}i\textbar{}\ \textless{}\ r\ ∀\ i\}} of centre \texttt{c} and half-side \texttt{r}.

\textbf{Definition} (\texttt{Is\allowbreak{}Cube\allowbreak{}Or\allowbreak{}Ball.\allowbreak{}open\allowbreak{}Cube}). The open axis-parallel cube \(\{y : |y^i - c^i| < r ∀ i\}\) of centre \(c\) and half-side \(r\).

\textbf{Definition} (\texttt{Is\allowbreak{}Cube\allowbreak{}Or\allowbreak{}Ball.\allowbreak{}closed\allowbreak{}Cube}). The closed axis-parallel cube \(\{y : |y^i - c^i| ≤ r ∀ i\}\) of centre \(c\) and half-side \(r\).

\textbf{Definition} (\texttt{Is\allowbreak{}Cube\allowbreak{}Or\allowbreak{}Ball}). \(Q \ensuremath{\subset} ℝ^d\) is a cube or a ball (Section 2.1, before Theorem 2.1): an open or closed Euclidean ball, or an open or closed axis-parallel cube, of positive radius (half-side).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Basic/IsCubeOrBall.lean}{WeakPathwiseIto/Basic/IsCubeOrBall.lean}}\par\smallskip

\subsection{\texorpdfstring{Partitions of \([0,T]\)}{Partitions of {[}0,T{]}}}\label{partitions-of-0t}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~9, Section 3, partitions and mesh (AI paraphrase)}

Let \(\pi_n=\{0=t_0^n<t_1^n<\dots<t_{m(n)}^n=T\}\) be a sequence of partitions of \([0,T]\) with mesh size \[|\pi_n|:=\sup\{\,|t_{i+1}^n-t_i^n|: i=0,\ldots,m(n)-1\,\}.\] Requiring \(|\pi_n|\to 0\) is an alternative hypothesis that implies the vanishing-oscillation condition (6) by the continuity of \(\omega\).
\end{sourcequote}

A partition \texttt{π\ =\ \{0\ =\ t\_0\ \textless{}\ t\_1\ \textless{}\ \ensuremath{\cdots}\ \textless{}\ t\_m\ =\ T\}} of \texttt{{[}0,\ T{]}} (Section 3).

\textbf{Alignment notes.} The v3 definition of the mesh in Section 3, \(|\pi_n| := \sup\{|t_{i + 1}^n - t_i^n|, i = 0, \ldots, m(n)-1 \}\), indexes the gaps from \(i=0\) and so includes the first interval \([0,t_1^n]\), and \texttt{Partition.\allowbreak{}mesh}, the supremum over all \(i<m\), includes it too. The mesh summability condition (16) used in Theorem 5.2, Corollary 5.3 and Propositions 5.4 and 5.5 therefore constrains every interval, the first included, in v3 and in Lean alike. For a finite partition the supremum equals \(\max_i\). Sequences of partitions are indexed by \(\mathbb N\) and conditions are imposed for \(n\ge1\).

\textbf{Structure} (\texttt{Partition}). A partition \(π = \{0 = t_0 < t_1 < \dots < t_m = T\}\) of \([0,T]\) (Section 3) consists of a number \(m\in\mathbb N\) of subintervals and points \(t_0,\dots,t_m\inℝ\) that are strictly increasing, with \(t_0 = 0\) and \(t_m = T\).

\textbf{Definition} (\texttt{Partition.\allowbreak{}left}). For a partition \(π\) and \(i<m\), the left endpoint \(t_i\) of the \(i\)-th subinterval \([t_i,t_{i+1}]\).

\textbf{Definition} (\texttt{Partition.\allowbreak{}right}). For a partition \(π\) and \(i<m\), the right endpoint \(t_{i+1}\) of the \(i\)-th subinterval \([t_i,t_{i+1}]\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}left\_\allowbreak{}lt\_\allowbreak{}right}). For every \(i<m\), \(t_i < t_{i+1}\): each subinterval of a partition is nondegenerate.

\textbf{Theorem} (\texttt{Partition.\allowbreak{}t\_\allowbreak{}mem}). Every partition point \(t_j\), \(0\le j\le m\), lies in \([0,T]\).

\textbf{Definition} (\texttt{Partition.\allowbreak{}mesh}). The mesh \(|π| = \max_{i<m}(t_{i+1}-t_i)\), the length of the longest subinterval (Assumption 1); it is \(0\) for the empty partition \(m = 0\).

\textbf{Definition} (\texttt{Partition.\allowbreak{}min\allowbreak{}Gap}). The smallest gap \(\underline{|π|} = \min_{i<m}(t_{i+1}-t_i)\), the length of the shortest subinterval (Assumption 1).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}mesh\_\allowbreak{}nonneg}). The mesh is nonnegative: \(0\le|π|\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}gap\_\allowbreak{}le\_\allowbreak{}mesh}). Every gap is at most the mesh: \(t_{i+1}-t_i \le |π|\) for all \(i<m\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}right\_\allowbreak{}le\_\allowbreak{}mul\_\allowbreak{}left}). If \(t_i > 0\), then \(t_{i+1} \le (1 + |π|/\underline{|π|})\,t_i\); indeed \(t_{i+1}-t_i\le|π|\) and \(t_i \ge t_i - t_{i-1} \ge \underline{|π|}\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}sum\_\allowbreak{}gap}). The gaps of a partition of \([0,T]\) sum to the horizon: \(\sum_{i<m}(t_{i+1}-t_i) = T\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}nonneg}). If \([0,T]\) admits a partition, then \(T\ge 0\).

\textbf{Definition} (\texttt{Partition.\allowbreak{}reverse}). The time-reversed partition \(←π := \{T - t_i : t_i ∈ π\}\) (Remarks 4.1 and 4.5), indexed increasingly: \(←t_j = T - t_{m-j}\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Basic/Partition.lean}{WeakPathwiseIto/Basic/Partition.lean}}\par\smallskip

\subsection{The classical Hessian}\label{the-classical-hessian}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, the Hessian matrix \(\nabla^2 f\) (AI paraphrase)}

Write \(\nabla^m f\) for the vector of weak partial derivatives \(D^\alpha f\) with \(|\alpha|=m\), and view \(\nabla^2 f\) as the \(d\times d\) Hessian matrix \(\big[\frac{\partial^2 f}{\partial x_i\partial x_j}\big]_{i,j=1}^d\).
\end{sourcequote}

The classical Hessian \texttt{\ensuremath{\nabla}\textsuperscript{2}F(x)} of a twice differentiable \texttt{F\ :\ ℝ\^{}d\ →\ ℝ}, as the derivative of the gradient, a linear map \texttt{ℝ\^{}d\ →L\ ℝ\^{}d}.

\textbf{Definition} (\texttt{smooth\allowbreak{}Hessian}). For \(F:ℝ^d\toℝ\), the classical Hessian \(\ensuremath{\nabla}^2F(x)\), defined as the derivative at \(x\) of the gradient \(\ensuremath{\nabla}F\); it is a continuous linear map \(ℝ^d\toℝ^d\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Basic/SmoothHessian.lean}{WeakPathwiseIto/Basic/SmoothHessian.lean}}\par\smallskip

\subsection{\texorpdfstring{Weak and weak-\(*\) \(L^r\) convergence}{Weak and weak-* L\^{}r convergence}}\label{weak-and-weak--lr-convergence}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~13, Remark 4.4, weak \(L^r\) convergence (AI paraphrase)}

Suppose \(\omega\in C([0,T];\mathbb R^d)\cap Q^\pi([0,T];\mathbb R^d)\) admits a nonnegative density \(\ell_T^{\omega,\pi}\in L^r(\mathbb R^d)\) for which \[L_\omega^{\pi_n}\rightharpoonup \ell_T^{\omega,\pi}\qquad\text{in }L^r(\mathbb R^d),\] with exponent \(r\) in the range \[
\begin{cases}
1<r\leq\infty,& d=1,2,\\
1<r<d/(d-2),& d\geq3,
\end{cases}
\] interpreting the limit as weak-\(*\) convergence when \(r=\infty\).
\end{sourcequote}

Weak convergence \texttt{f\_\allowbreak{}n\ \ensuremath{\rightharpoonup}\ \ensuremath{\ell}} in \texttt{L\^{}r(ℝ\^{}d)}, read as weak-* convergence when \texttt{r\ =\ ∞} (Remarks 4.4 and 4.5): every \texttt{f\_\allowbreak{}n} and \texttt{\ensuremath{\ell}} lie in \texttt{L\^{}r}, and \texttt{∫\ g\ f\_\allowbreak{}n\ →\ ∫\ g\ \ensuremath{\ell}} for every \texttt{g\ ∈\ L\^{}\{r\textquotesingle{}\}}, \texttt{1/r\ +\ 1/r\textquotesingle{}\ =\ 1} (so \texttt{r\textquotesingle{}\ =\ 1} when \texttt{r\ =\ ∞}).

\textbf{Definition} (\texttt{Weak\allowbreak{}Lp\allowbreak{}Tendsto}). Weak convergence \(f_n \ensuremath{\rightharpoonup} \ensuremath{\ell}\) in \(L^r(ℝ^d)\), read as weak-* convergence when \(r = ∞\) (Remarks 4.4 and 4.5): every \(f_n\) and \(\ensuremath{\ell}\) lie in \(L^r\), and \(∫ g f_n → ∫ g \ensuremath{\ell}\) for every \(g ∈ L^{r'}\), \(1/r + 1/r' = 1\) (so \(r' = 1\) when \(r = ∞\)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Basic/WeakLpTendsto.lean}{WeakPathwiseIto/Basic/WeakLpTendsto.lean}}\par\smallskip

\subsection{Library root}\label{library-root}

The root of the library: it imports every module of the Lean formalization of Ananova--Cont, arXiv:2608.07365v3 (preliminaries, Sections 2--5 and Appendices A--C) and introduces no declarations of its own.

This file introduces no additional mathematical declarations (it is an import barrel or a thin wrapper).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto.lean}{WeakPathwiseIto.lean}}\par\smallskip

\clearpage
\section{Ananova--Cont §2.1 Pointwise inequalities for Sobolev functions}\label{ananovacont-2.1-pointwise-inequalities-for-sobolev-functions}

Paper §2.1 (v3 pp.~6--7) recalls weak derivatives, the Sobolev spaces \(W^{k,p}\), precise representatives (eq. (3)), the maximal functions \(M_R\) and \(M\), and the pointwise estimates Theorems 2.1 and 2.3 and Lemma 2.2, following Bojarski--Haj\l{}asz. In v3 the second estimate of Theorem 2.1 is printed in the corrected form that this formalization had identified. Infrastructure for later sections (standard mollifications, the weak Laplacian, weak derivatives on the line and the \(\mathbb R^1\cong\mathbb R\) transfer) also lives here.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section21-d84f1f1de6.png}
\caption{Module dependencies within Ananova--Cont §2.1 Pointwise inequalities for Sobolev functions}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Weak derivatives}\label{weak-derivatives}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, weak derivatives \(D^\alpha f\) (AI paraphrase)}

For \(k\in\mathbb N\) and \(p\in[1,\infty]\), \(W^{k,p}(\mathbb R^d)\) denotes the Sobolev space of functions \(f\in L^p(\mathbb R^d)\) whose weak derivatives \[D^\alpha f=\frac{\partial^{|\alpha|}f}{\partial x_1^{\alpha_1}\dots\partial x_d^{\alpha_d}}\] belong to \(L^p(\mathbb R^d)\) for all multi-indices \(\alpha=(\alpha_1,\ldots,\alpha_d)\in\mathbb N^d\) with \(|\alpha|=\alpha_1+\dots+\alpha_d\leq k\). We write \(\nabla^m f\) for the tuple of all order-\(m\) weak derivatives (\(|\alpha|=m\)) and identify \(\nabla^2 f\) with the \(d\times d\) Hessian matrix \(\big[\frac{\partial^2 f}{\partial x_i\partial x_j}\big]_{i,j=1}^d\).
\end{sourcequote}

The order \texttt{\textbar{}α\textbar{}\ =\ α\_1\ +\ \ensuremath{\cdots}\ +\ α\_d} of a multi-index \texttt{α}.

\textbf{Definition} (\texttt{Is\allowbreak{}Weak\allowbreak{}Derivative.\allowbreak{}order}). The order \(|α| = α_1 + \ensuremath{\cdots} + α_d\) of a multi-index \(α\).

\textbf{Definition} (\texttt{Is\allowbreak{}Weak\allowbreak{}Derivative.\allowbreak{}directions}). The list of directions of a multi-index \(α\): \(e_1\) repeated \(α_1\) times, \ldots, \(e_d\) repeated \(α_d\) times.

\textbf{Definition} (\texttt{Is\allowbreak{}Weak\allowbreak{}Derivative.\allowbreak{}test\allowbreak{}Deriv}). The classical partial derivative \(D^{α} φ\) of a smooth test function.

\textbf{Definition} (\texttt{Is\allowbreak{}Weak\allowbreak{}Derivative}). \(g\) is the weak derivative \(D^{α} f\) of \(f\) (Section 2.1): both are locally integrable and \(∫ f D^{α} φ = (-1)^{|α|} ∫ g φ\) for all smooth compactly supported test functions \(φ\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/IsWeakDerivative.lean}{WeakPathwiseIto/Sobolev/IsWeakDerivative.lean}}\par\smallskip

\subsection{Basic facts about weak derivatives}\label{basic-facts-about-weak-derivatives}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, weak derivatives (AI paraphrase)}

Given \(k\in\mathbb N\) and \(p\in[1,\infty]\), the Sobolev space \(W^{k,p}(\mathbb R^d)\) consists of all \(f\in L^p(\mathbb R^d)\) whose weak derivatives \[D^\alpha f=\frac{\partial^{|\alpha|}f}{\partial x_1^{\alpha_1}\dots\partial x_d^{\alpha_d}}\] lie in \(L^p(\mathbb R^d)\) for every multi-index \(\alpha=(\alpha_1,\ldots,\alpha_d)\in\mathbb N^d\) of order \(|\alpha|=\alpha_1+\dots+\alpha_d\leq k\).
\end{sourcequote}

Shared low-level lemmas about \texttt{Is\allowbreak{}Weak\allowbreak{}Derivative} and \texttt{Is\allowbreak{}Weak\allowbreak{}Derivative.\allowbreak{}test\allowbreak{}Deriv} (Section 2.1), factored out of \texttt{Main.\allowbreak{}Theorem51Steps} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}ae\_\allowbreak{}unique}), \texttt{Main.\allowbreak{}Remark54Sufficient} (\texttt{mem\allowbreak{}Lp\_\allowbreak{}hessian\_\allowbreak{}coord}, \texttt{mem\allowbreak{}W\allowbreak{}Loc\_\allowbreak{}dim\_\allowbreak{}zero}) and \texttt{Sobolev.\allowbreak{}Dim\allowbreak{}One} (\texttt{test\allowbreak{}Deriv\_\allowbreak{}zero}) so that those modules share one proof without importing each other.

\textbf{Theorem} (\texttt{Is\allowbreak{}Weak\allowbreak{}Derivative.\allowbreak{}ae\_\allowbreak{}unique}). Weak derivatives are unique almost everywhere (fundamental lemma of the calculus of variations).

\textbf{Theorem} (\texttt{Is\allowbreak{}Weak\allowbreak{}Derivative.\allowbreak{}test\allowbreak{}Deriv\_\allowbreak{}zero}). The order-\(0\) test derivative is the function itself: \(D^0 ψ = ψ\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Weak\allowbreak{}Derivative.\allowbreak{}multi\allowbreak{}Index\_\allowbreak{}cases}). A multi-index of order at most \(1\) is either \(0\) or a unit vector \(e_i\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/WeakDerivativeBasic.lean}{WeakPathwiseIto/Sobolev/WeakDerivativeBasic.lean}}\par\smallskip

\subsection{\texorpdfstring{Dimension one: \(\mathbb R^1\cong\mathbb R\)}{Dimension one: \textbackslash mathbb R\^{}1\textbackslash cong\textbackslash mathbb R}}\label{dimension-one-mathbb-r1congmathbb-r}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~15, Remark 4.5, dimension one (AI paraphrase)}

\textbf{Remark 4.5 (One dimensional case).} For \(d=1\), the seminorm introduced in Definition 4.3 admits a direct comparison with the discrete local times of Davis--Ob\l{}\'{o}j--Siorpaes {[}DOS18{]}.
\end{sourcequote}

Formerly \texttt{Main/\allowbreak{}Remark54Dim\allowbreak{}One.\allowbreak{}lean} (v2 Remark 5.4, dimension one).

Only the transfer lemmas and what Remark 4.5's left-sum proof needs are kept (v3 dead-code step); namespace \texttt{dim\allowbreak{}One} (was \texttt{remark\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}dim\_\allowbreak{}one}). The v2 route description follows. v2 paper (Remark 5.4, removed in v3): for \texttt{d\ =\ 1} the condition amounts to \texttt{F} being locally absolutely continuous with square-integrable derivative on compact sets. Route. \texttt{Rd\ 1\ ≅\ ℝ} through \texttt{v\ ↦\ v\textsuperscript{0}\ =\ Rd.\allowbreak{}coord\ 0\ v} (measure preserving, test functions and first-order test derivatives correspond). (\ensuremath{\Leftarrow}) a locally absolutely continuous \texttt{G} satisfies the integration-by-parts identity \texttt{∫\ G\ φ\textquotesingle{}\ =\ -∫\ G\textquotesingle{}\ φ} against test functions, so \texttt{G\textquotesingle{}} is the weak derivative and \texttt{L\textsuperscript{2}\_\allowbreak{}loc} transfers. (⇒) the weak derivative \texttt{g\ ∈\ L\textsuperscript{2}\_\allowbreak{}loc\ \ensuremath{\subset}\ L¹\_\allowbreak{}loc} has the absolutely continuous primitive \texttt{P(t)\ =\ ∫\_0\^{}t\ g}, with \texttt{P\textquotesingle{}\ =\ g} a.e. and weak derivative \texttt{g}; \texttt{F\ -\ P} has weak derivative \texttt{0}, hence is a.e. constant (du Bois-Reymond), so \texttt{G\ :=\ P\ +\ c}. All steps are proved (no \texttt{sorry}).

\textbf{Alignment notes.} Relocated: formerly part of the v2 Remark 5.4 (dimension one) files, which v3 removes. Only the transfer lemmas used by Remark 4.5 are kept.

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}coord\_\allowbreak{}zero\_\allowbreak{}apply}). For \(v\inℝ^1\), the coordinate \(v^0\) is the value \(v(0)\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}coord\_\allowbreak{}zero\_\allowbreak{}single}). The coordinate of the vector \(t\,e_0\inℝ^1\) is \(t\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}single\_\allowbreak{}coord\_\allowbreak{}zero}). Every \(v\inℝ^1\) equals \(v^0e_0\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}continuous\_\allowbreak{}coord\_\allowbreak{}zero}). The coordinate map \(ℝ^1\toℝ\) is continuous.

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}continuous\_\allowbreak{}single\_\allowbreak{}zero}). The map \(ℝ\toℝ^1\), \(t\mapsto te_0\), is continuous.

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}measurable\allowbreak{}Embedding\_\allowbreak{}coord\_\allowbreak{}zero}). The coordinate map \(ℝ^1\toℝ\) is a measurable embedding.

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}measurable\_\allowbreak{}coord\_\allowbreak{}zero}). The coordinate map \(ℝ^1\toℝ\) is measurable.

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}measure\allowbreak{}Preserving\_\allowbreak{}coord\_\allowbreak{}zero}). The coordinate map \(ℝ^1\toℝ\) preserves Lebesgue measure.

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}integral\_\allowbreak{}comp\_\allowbreak{}coord\_\allowbreak{}zero}). For \(f:ℝ\toℝ\): \(\int_{ℝ^1}f(v^0)\,dv = \int_{ℝ}f(t)\,dt\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}locally\allowbreak{}Integrable\_\allowbreak{}comp\_\allowbreak{}coord\_\allowbreak{}zero\_\allowbreak{}iff}). \(v\mapsto u(v^0)\) is locally integrable on \(ℝ^1\) if and only if \(u\) is locally integrable on \(ℝ\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}test\_\allowbreak{}comp\_\allowbreak{}single}). If \(ψ\) is a smooth compactly supported test function on \(ℝ^1\), then \(t\mapsto ψ(te_0)\) is a smooth compactly supported test function on \(ℝ\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}test\_\allowbreak{}comp\_\allowbreak{}coord\_\allowbreak{}zero}). If \(φ\) is a smooth compactly supported test function on \(ℝ\), then \(v\mapsto φ(v^0)\) is a smooth compactly supported test function on \(ℝ^1\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}test\allowbreak{}Deriv\_\allowbreak{}single\_\allowbreak{}eq\_\allowbreak{}deriv}). For \(ψ\in C^1(ℝ^1)\), the partial derivative \(D^{e_0}ψ(v)\) is the ordinary derivative of \(t\mapsto ψ(te_0)\) at \(t = v^0\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}order\_\allowbreak{}eq\_\allowbreak{}apply\_\allowbreak{}zero}). In dimension one the order of a multi-index is its only entry: \(|α| = α_0\).

\textbf{Theorem} (\texttt{dim\allowbreak{}One.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}single\_\allowbreak{}iff}). For \(u,w:ℝ\toℝ\), \(w(v^0)\) is the weak derivative \(D^{e_0}\) of \(u(v^0)\) on \(ℝ^1\) if and only if \(u\) and \(w\) are locally integrable and \(\int_{ℝ}uφ' = -\int_{ℝ}wφ\) for every smooth compactly supported \(φ\) on \(ℝ\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/DimOne.lean}{WeakPathwiseIto/Sobolev/DimOne.lean}}\par\smallskip

\subsection{\texorpdfstring{The truncated maximal function \(M_R\)}{The truncated maximal function M\_R}}\label{the-truncated-maximal-function-m_r}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, \(M_R f\) and \(Mf\) (AI paraphrase)}

The local and global Hardy--Littlewood maximal operators are defined by \[M_R f(x):=\sup_{0<r\leq R}\fint_{B(x,r)}|f(y)|\,dy,\qquad Mf(x):=\sup_{r>0}\fint_{B(x,r)}|f(y)|\,dy.\]
\end{sourcequote}

The truncated Hardy--Littlewood maximal function \texttt{M\_R\ f(x)\ :=\ sup\_\{r\ \textless{}\ R\}\ \ensuremath{\fint}\_\{B(x,r)\}\ \textbar{}f(y)\textbar{}\ dy} (Section 2.1).

\textbf{Definition} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function}). The truncated Hardy--Littlewood maximal function \(M_R f(x) := \sup _{r < R} \ensuremath{\fint}_{B(x,r)} |f(y)| dy\) (Section 2.1).

\textbf{Definition} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function.\allowbreak{}full}). The full maximal function \(\{ Mf := M_{\infty} f \}\).

\textbf{Theorem} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function.\allowbreak{}lower\allowbreak{}Semicontinuous\_\allowbreak{}mul\_\allowbreak{}measure\_\allowbreak{}ball}). For a measure \(ν\) on \(ℝ^d\), \(r>0\) and finite \(c\ge0\), the function \(x\mapsto c\,ν(B(x,r))\) is lower semicontinuous.

\textbf{Theorem} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function.\allowbreak{}measurable\_\allowbreak{}of}). For every \(R\in(0,\infty]\), \(M_Rf\) is Borel measurable, being a supremum of lower semicontinuous ball averages.

\textbf{Theorem} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function.\allowbreak{}measurable}). \(M_1f\) is Borel measurable.

\textbf{Theorem} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function.\allowbreak{}measurable\_\allowbreak{}full}). \(Mf\) is Borel measurable.

\textbf{Theorem} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function.\allowbreak{}le\_\allowbreak{}add}). If \(|f|\le|g|+|h|\) pointwise and \(g\) is measurable, then \(M_1f\le M_1g+M_1h\).

\textbf{Theorem} (\texttt{local\allowbreak{}Maximal\allowbreak{}Function.\allowbreak{}congr\_\allowbreak{}ae}). The maximal function depends only on the Lebesgue class: if \(f = g\) a.e., then \(M_1f = M_1g\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/LocalMaximalFunction.lean}{WeakPathwiseIto/Sobolev/LocalMaximalFunction.lean}}\par\smallskip

\subsection{The Hardy--Littlewood maximal inequality}\label{the-hardylittlewood-maximal-inequality}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, the maximal functions \(M_R\) and \(M\) (AI paraphrase)}

The local and global Hardy--Littlewood maximal operators are defined by \[M_R f(x):=\sup_{0<r\leq R}\fint_{B(x,r)}|f(y)|\,dy,\qquad Mf(x):=\sup_{r>0}\fint_{B(x,r)}|f(y)|\,dy.\]
\end{sourcequote}

Relates the paper's centred, truncated Hardy--Littlewood maximal function \(M_1f\) (and \(M_Rf\) for every \(R\in(0,\infty]\)) to the uncentred maximal function of the Carleson development, and deduces the strong-type \((p,p)\) bound \(\int(M_1f)^p\le p\cdot 2\cdot 4^d\cdot 2^{p-1}/(p-1)\int|f|^p\) for \(p>1\), also for the full maximal function \(Mf = M_\infty f\).

\textbf{Alignment notes.} The uncentred maximal theorem is imported from the Carleson project, not from Mathlib at our pin. A short bridge relates Carleson's maximal function (all balls containing \(x\)) to the paper's centred \(M_R\) and \(M\) and gives the \(L^p\) bounds used in Theorem 5.2, Corollary 5.3, Proposition 5.5 and Lemma C.1.

\textbf{Theorem} (\texttt{hardy\allowbreak{}Littlewood.\allowbreak{}le\_\allowbreak{}global\allowbreak{}Maximal\allowbreak{}Function\_\allowbreak{}of}). For every \(R\in(0,\infty]\), the local maximal function is dominated pointwise by the uncentred Hardy--Littlewood maximal function: \(M_Rf(x)\le Mf(x)\).

\textbf{Theorem} (\texttt{hardy\allowbreak{}Littlewood.\allowbreak{}le\_\allowbreak{}global\allowbreak{}Maximal\allowbreak{}Function}). \(M_1f(x)\le Mf(x)\), with \(M\) the uncentred Hardy--Littlewood maximal function.

\textbf{Theorem} (\texttt{hardy\allowbreak{}Littlewood.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}le\_\allowbreak{}of}). Hardy--Littlewood maximal inequality (strong type \((p,p)\) for \(p>1\)): for measurable \(f\), \(\int(Mf)^p\le p\cdot2\cdot4^d\cdot2^{p-1}/(p-1)\cdot\int|f|^p\), the constant coming from the bound \(2(p/(p-1)\cdot4^d)^{1/p}\) for the uncentred maximal operator.

\textbf{Theorem} (\texttt{hardy\allowbreak{}Littlewood.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}le}). For measurable \(f\) and \(p>1\): \(\int(M_1f)^p\le p\cdot2\cdot4^d\cdot2^{p-1}/(p-1)\cdot\int|f|^p\).

\textbf{Theorem} (\texttt{hardy\allowbreak{}Littlewood.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}le\_\allowbreak{}full}). For measurable \(f\) and \(p>1\): \(\int(Mf)^p\le p\cdot2\cdot4^d\cdot2^{p-1}/(p-1)\cdot\int|f|^p\), \(M\) the full local maximal function.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/HardyLittlewood.lean}{WeakPathwiseIto/Sobolev/HardyLittlewood.lean}}\par\smallskip

\subsection{Lebesgue points}\label{lebesgue-points}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, precise representatives at Lebesgue points (AI paraphrase)}

Given \(f\in W^{k,p}(\mathbb R^d)\), the precise representatives of \(f\) and its weak derivatives \(D^\alpha f\) (\(|\alpha|\leq k\)) are defined wherever the shrinking-ball averages converge to a finite limit: \[D^\alpha f(x)=\lim_{r\downarrow 0}\fint_{B(x,r)}D^\alpha f(y)\,dy,\qquad |\alpha|\leq k,\tag{3}\] which holds in particular at every Lebesgue point.
\end{sourcequote}

\texttt{x} is a Lebesgue point of \texttt{f}: \texttt{\ensuremath{\fint}\_\{B(x,r)\}\ \textbar{}f(y)\ -\ c\textbar{}\ dy\ →\ 0} as \texttt{r\ →\ 0} for some \texttt{c}.

\textbf{Definition} (\texttt{Is\allowbreak{}Lebesgue\allowbreak{}Point}). \(x\) is a Lebesgue point of \(f\): \(\ensuremath{\fint}_{B(x,r)} |f(y) - c| dy → 0\) as \(r → 0\) for some \(c\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Lebesgue\allowbreak{}Point.\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}continuous}). Every point is a Lebesgue point of a continuous function, with value \(f(x)\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Lebesgue\allowbreak{}Point.\allowbreak{}of\_\allowbreak{}continuous}). Every point is a Lebesgue point of a continuous function.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/IsLebesguePoint.lean}{WeakPathwiseIto/Sobolev/IsLebesguePoint.lean}}\par\smallskip

\subsection{The weak gradient}\label{the-weak-gradient}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, the gradient \(\nabla^m f\) (AI paraphrase)}

For \(k\in\mathbb N\) and \(p\in[1,\infty]\), \(W^{k,p}(\mathbb R^d)\) denotes the Sobolev space of functions \(f\in L^p(\mathbb R^d)\) whose weak derivatives \[D^\alpha f=\frac{\partial^{|\alpha|}f}{\partial x_1^{\alpha_1}\dots\partial x_d^{\alpha_d}}\] belong to \(L^p(\mathbb R^d)\) for all multi-indices \(\alpha=(\alpha_1,\ldots,\alpha_d)\in\mathbb N^d\) with \(|\alpha|=\alpha_1+\dots+\alpha_d\leq k\). We write \(\nabla^m f\) for the tuple of all order-\(m\) weak derivatives (\(|\alpha|=m\)) and identify \(\nabla^2 f\) with the \(d\times d\) Hessian matrix \(\big[\frac{\partial^2 f}{\partial x_i\partial x_j}\big]_{i,j=1}^d\).
\end{sourcequote}

\texttt{G} is a weak gradient \texttt{\ensuremath{\nabla}f} of \texttt{f}: each coordinate \texttt{G\^{}i} is the weak derivative \texttt{∂\_\allowbreak{}i\ f}.

\textbf{Definition} (\texttt{Is\allowbreak{}Weak\allowbreak{}Gradient}). \(G\) is a weak gradient \(\ensuremath{\nabla}f\) of \(f\): each coordinate \(G^i\) is the weak derivative \(∂_i f\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/IsWeakGradient.lean}{WeakPathwiseIto/Sobolev/IsWeakGradient.lean}}\par\smallskip

\subsection{The weak Hessian}\label{the-weak-hessian}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, the Hessian matrix \(\nabla^2 f\) (AI paraphrase)}

Write \(\nabla^m f\) for the vector of weak partial derivatives \(D^\alpha f\) with \(|\alpha|=m\), and view \(\nabla^2 f\) as the \(d\times d\) Hessian matrix \(\big[\frac{\partial^2 f}{\partial x_i\partial x_j}\big]_{i,j=1}^d\).
\end{sourcequote}

\texttt{H} is a weak Hessian \texttt{\ensuremath{\nabla}\textsuperscript{2}f} of \texttt{f}: the \texttt{(i,\ j)} entry \texttt{⟨H(x)\ e\_\allowbreak{}j,\ e\_\allowbreak{}i⟩} is the weak derivative \texttt{∂\_\allowbreak{}i\ ∂\_\allowbreak{}j\ f}.

\textbf{Definition} (\texttt{Is\allowbreak{}Weak\allowbreak{}Hessian}). \(H\) is a weak Hessian \(\ensuremath{\nabla}^{2}f\) of \(f\): the \((i, j)\) entry \(⟨H(x) e_j, e_i⟩\) is the weak derivative \(∂_i ∂_j f\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/IsWeakHessian.lean}{WeakPathwiseIto/Sobolev/IsWeakHessian.lean}}\par\smallskip

\subsection{Lemma 2.2}\label{lemma-2.2}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Lemma 2.2 (AI paraphrase)}

\textbf{Lemma 2.2.} For any \(\alpha>0\), there is a constant \(C_{\alpha,d}>0\) such that every \(f\in L^1(Q)\) and every \(x\in Q\) satisfy \[I_Q^\alpha f(x)\leq C_{\alpha,d}\operatorname{diam}(Q)^\alpha M_{\operatorname{diam}(Q)}f(x),\] with \(f\) extended by \(0\) outside \(Q\) in the maximal function (or equivalently with any integrable extension of \(f\) to \(\mathbb R^d\)).
\end{sourcequote}

\textbf{Lemma 2.2} ({[}BH93, Lemma 3{]}).

For \texttt{α\ \textgreater{}\ 0} there is \texttt{C\_\{α,d\}} such that for every cube or ball \texttt{Q}, every \texttt{f\ ∈\ L\^{}1(Q)} and every \texttt{x\ ∈\ Q}, \texttt{∫\_Q\ \textbar{}f(y)\textbar{}\ /\ \textbar{}x\ -\ y\textbar{}\^{}\{d-α\}\ dy\ ≤\ C\_\{α,d\}\ (diam\ Q)\^{}α\ M\_\{diam\ Q\}\ f(x)}.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}2\_\allowbreak{}2.\allowbreak{}lintegral\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}le}). For \(0 < \ensuremath{\rho}\) with \(\ensuremath{\rho} ≤ R\), \(∫_{\bar{B}(a,\ensuremath{\rho})} |f| ≤ |B(a,\ensuremath{\rho})| M_R f(a)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}2\_\allowbreak{}2.\allowbreak{}subset\_\allowbreak{}closed\allowbreak{}Ball}). For \(d\ge1\), a cube or ball \(Q\) has finite positive diameter and lies in the closed ball \(\bar B(x,\operatorname{diam}Q)\) about each of its points \(x\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}2\_\allowbreak{}2.\allowbreak{}lintegral\_\allowbreak{}shell\_\allowbreak{}le}). On \(\{\ensuremath{\rho}/2^{k+1} < |y - x| ≤ \ensuremath{\rho}/2^k\}\), \(∫ |f| |x - y|^{α-d} ≤ 2^{d-α} \ensuremath{\rho}^{α} 2^{-kα} |B(0,1)| M_{\ensuremath{\rho}} f(x)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}2\_\allowbreak{}2.\allowbreak{}lintegral\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}kernel\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}lt}). Summing the dyadic shells, \(∫_{\bar{B}(x,\ensuremath{\rho})} |f| |x - y|^{α-d} ≤ C \ensuremath{\rho}^{α} M_{\ensuremath{\rho}} f(x)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}2\_\allowbreak{}2.\allowbreak{}lintegral\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}kernel\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}ge}). The kernel is at most \(\ensuremath{\rho}^{α-d}\) on \(\bar{B}(x,\ensuremath{\rho})\), so \(∫_{\bar{B}(x,\ensuremath{\rho})} |f| |x - y|^{α-d} ≤ |B(0,1)| \ensuremath{\rho}^{α} M_{\ensuremath{\rho}} f(x)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}2\_\allowbreak{}2}). \textbf{Lemma 2.2} ({[}BH93, Lemma 3{]}). For \(α > 0\) there is \(C_{α,d}\) such that for every cube or ball \(Q\), every \(f ∈ L^1(Q)\) and every \(x ∈ Q\), \(∫_Q |f(y)| / |x - y|^{d-α} dy ≤ C_{α,d} (\operatorname{diam} Q)^{α} M_{\operatorname{diam} Q} f(x)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/Lemma22.lean}{WeakPathwiseIto/Sobolev/Lemma22.lean}}\par\smallskip

\subsection{\texorpdfstring{The Sobolev space \(W^{k,p}\)}{The Sobolev space W\^{}\{k,p\}}}\label{the-sobolev-space-wkp}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, \(W^{k,p}(\mathbb R^d)\) (AI paraphrase)}

Given \(k\in\mathbb N\) and \(p\in[1,\infty]\), the Sobolev space \(W^{k,p}(\mathbb R^d)\) consists of all \(f\in L^p(\mathbb R^d)\) whose weak derivatives \[D^\alpha f=\frac{\partial^{|\alpha|}f}{\partial x_1^{\alpha_1}\dots\partial x_d^{\alpha_d}}\] lie in \(L^p(\mathbb R^d)\) for every multi-index \(\alpha=(\alpha_1,\ldots,\alpha_d)\in\mathbb N^d\) of order \(|\alpha|=\alpha_1+\dots+\alpha_d\leq k\).
\end{sourcequote}

The Sobolev space \texttt{W\^{}\{k,p\}(ℝ\^{}d)} (Section 2.1): \texttt{f\ ∈\ L\^{}p} and every weak derivative \texttt{D\^{}α\ f}, \texttt{\textbar{}α\textbar{}\ ≤\ k}, exists and lies in \texttt{L\^{}p}.

\textbf{Definition} (\texttt{Mem\allowbreak{}W}). The Sobolev space \(W^{k,p}(ℝ^d)\) (Section 2.1): \(f ∈ L^p\) and every weak derivative \(D^{α} f\), \(|α| ≤ k\), exists and lies in \(L^p\).

\textbf{Definition} (\texttt{Mem\allowbreak{}W.\allowbreak{}multi\allowbreak{}Indices}). The finite set of multi-indices \(α ∈ ℕ^d\) with \(|α| ≤ k\).

\textbf{Definition} (\texttt{Mem\allowbreak{}W.\allowbreak{}norm}). The Sobolev norm \(\ensuremath{\Vert}f\ensuremath{\Vert}_{W^{k,p}} := ∑_{|α| ≤ k} \ensuremath{\Vert}D^{α} f\ensuremath{\Vert}_{L^p}\) (Theorem 2.6), \(D^0 f = f\). Weak derivatives are unique a.e., so the infimum over versions is the norm of any version.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/MemW.lean}{WeakPathwiseIto/Sobolev/MemW.lean}}\par\smallskip

\subsection{The precise representative (eq. (3))}\label{the-precise-representative-eq.-3}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Section 2.1, eq. (3) (AI paraphrase)}

For \(f\in W^{k,p}(\mathbb R^d)\), the precise representatives of \(f\) and its weak derivatives \(D^\alpha f\) (\(|\alpha|\leq k\)) are assigned at every point where the ball-average limit exists and is finite: \[D^\alpha f(x)=\lim_{r\downarrow 0}\fint_{B(x,r)}D^\alpha f(y)\,dy,\qquad |\alpha|\leq k.\tag{3}\] In particular, these values are defined at all Lebesgue points; points where the limit fails to exist or diverges are left unspecified by (3), while any Borel representative may be used inside Lebesgue integrals.
\end{sourcequote}

The precise representative of eq. (3): \texttt{g(x)\ =\ lim\_\{r\ ↓\ 0\}\ \ensuremath{\fint}\_\{B(x,r)\}\ g(y)\ dy}, wherever this limit exists and is finite (\texttt{precise\allowbreak{}Representative.\allowbreak{}Exists}).

The paper leaves the value unspecified at the other points; Lean needs a total function, and we take the \texttt{limsup} there (at points where the limit exists the two agree).

\textbf{Definition} (\texttt{precise\allowbreak{}Representative}). The precise representative of eq. (3): \(g^*(x) = \lim_{r\downarrow0}\ensuremath{\fint}_{B(x,r)}g(y)\,dy\) wherever this limit exists and is finite. The paper leaves the value unspecified elsewhere; to obtain an everywhere-defined function we take the \(\limsup\) of the averages there (which agrees with the limit whenever the limit exists).

\textbf{Definition} (\texttt{precise\allowbreak{}Representative.\allowbreak{}Exists}). The limit in eq. (3) exists and is finite at \(x\).

\textbf{Theorem} (\texttt{precise\allowbreak{}Representative.\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}tendsto}). Where the limit exists, the precise representative is that limit.

\textbf{Theorem} (\texttt{precise\allowbreak{}Representative.\allowbreak{}Exists.\allowbreak{}tendsto}). Where the limit exists, the averages converge to the precise representative.

\textbf{Theorem} (\texttt{precise\allowbreak{}Representative.\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point}). At a Lebesgue point with value \(c\) of a locally integrable \(g\), the averages in (3) converge to \(c\).

\textbf{Theorem} (\texttt{precise\allowbreak{}Representative.\allowbreak{}Exists.\allowbreak{}of\_\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point}). The limit in (3) exists at every Lebesgue point of a locally integrable function.

\textbf{Theorem} (\texttt{precise\allowbreak{}Representative.\allowbreak{}Exists.\allowbreak{}of\_\allowbreak{}continuous}). For continuous \(g\) the limit in (3) exists everywhere.

\textbf{Theorem} (\texttt{precise\allowbreak{}Representative.\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}continuous}). A continuous function is its own precise representative.

\textbf{Theorem} (\texttt{precise\allowbreak{}Representative.\allowbreak{}eq\_\allowbreak{}self\_\allowbreak{}of\_\allowbreak{}continuous}). A continuous function is its own precise representative.

\textbf{Definition} (\texttt{precise\allowbreak{}Representative.\allowbreak{}vec}). Coordinatewise precise representative of a vector field \(G : ℝ^d → ℝ^d\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/PreciseRepresentative.lean}{WeakPathwiseIto/Sobolev/PreciseRepresentative.lean}}\par\smallskip

\subsection{\texorpdfstring{Standard mollifications \(F_m=\eta_m*F\)}{Standard mollifications F\_m=\textbackslash eta\_m*F}}\label{standard-mollifications-f_meta_mf}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~19, Corollary 5.3, the standard mollifications (AI paraphrase)}

Specifically, for each starting point \(x\notin E_F\), there exists an event \(A_x\in\mathcal B(\Omega)\) with \(\mathbb P_x(A_x)=1\) on which the standard mollifications \(F_m=\eta_m*F\) satisfy the approximation conditions (8), with \(F\) evaluated by its precise representative (3).
\end{sourcequote}

The sequence of standard mollifications \texttt{F\_\allowbreak{}m\ =\ \ensuremath{\eta}\_\allowbreak{}m\ *\ F}, \texttt{\ensuremath{\eta}\_m(x)\ =\ m\^{}d\ \ensuremath{\eta}(m\ x)}, used in Corollary 5.3 of arXiv:2608.07365v3.

The paper does not fix a particular \texttt{\ensuremath{\eta}}; we allow any smooth, nonnegative \texttt{\ensuremath{\eta}} supported in the open unit ball with \texttt{∫\ \ensuremath{\eta}\ =\ 1} (this includes the classical bump \texttt{C\ exp(1/(\textbar{}x\textbar{}\^{}2\ -\ 1))}).

\textbf{Structure} (\texttt{Is\allowbreak{}Standard\allowbreak{}Mollifier}). A standard mollifier: \(\ensuremath{\eta} ∈ C^{∞}(ℝ^d)\), \(\ensuremath{\eta} ≥ 0\), \(\operatorname{supp} \ensuremath{\eta} ⊆ B(0, 1)\) and \(∫ \ensuremath{\eta} = 1\).

\textbf{Definition} (\texttt{mollifier\allowbreak{}Scale}). The rescaled mollifier \(\ensuremath{\eta}_m(x) = m^d \ensuremath{\eta}(m x)\).

\textbf{Definition} (\texttt{standard\allowbreak{}Mollification}). The standard mollification \(F_m = \ensuremath{\eta}_m * F\), \(F_m(x) = ∫ F(y) \ensuremath{\eta}_m(x - y) dy\) (used for \(m ≥ 1\)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/StandardMollification.lean}{WeakPathwiseIto/Sobolev/StandardMollification.lean}}\par\smallskip

\subsection{Theorem 2.1, first estimate: proof steps}\label{theorem-2.1-first-estimate-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Theorem 2.1, first estimate (AI paraphrase)}

Specialized from {[}BH93, Theorem 2{]}:

\textbf{Theorem 2.1 (first estimate).} There is a dimensional constant \(C_d\) such that for every \(f\in W^{1,1}(\mathbb R^d)\) and any Lebesgue points \(x,y\in Q\) of \(f\), \[|f(y)-f(x)|\leq C_d\big(I_Q^1(|\nabla f|)(x)+I_Q^1(|\nabla f|)(y)\big).\]
\end{sourcequote}

Following {[}BH93, §2{]}: the Poincar\'{e}-type bound (2) for \texttt{C¹} functions on a convex \texttt{Q} ({[}GT, Lemma 7.16{]}, proved here by a homothety change of variables instead of polar coordinates), its a.e. extension to \texttt{W\^{}\{1,1\}} by mollification, and the passage to a Lebesgue point by averaging over \texttt{Q\ ∩\ B(x,r)} with {[}BH93, Lemma 2{]}.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}abs\_\allowbreak{}sub\_\allowbreak{}le\_\allowbreak{}lintegral\_\allowbreak{}segment}). \(|f(y) - f(x)| ≤ ∫_0^1 |\ensuremath{\nabla}f(x + s(y - x))| |y - x| ds\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}lintegral\_\allowbreak{}comp\_\allowbreak{}homothety\_\allowbreak{}le}). Let \(Q\) be convex and measurable, \(x\in Q\), \(|z-x|\le D\) on \(Q\), \(g\ge0\) measurable and \(0<s\le1\). Then \(\int_Qg(x+s(y-x))|y-x|\,dy\le s^{-d-1}\int_{Q\cap\{|z-x|\le sD\}}g(z)|z-x|\,dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}lintegral\_\allowbreak{}Ioc\_\allowbreak{}rpow\_\allowbreak{}indicator\_\allowbreak{}le}). \(∫_0^1 1_{r ≤ sD} s^{-d-1} ds ≤ D^d r^{-d} / d\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}poincare\_\allowbreak{}of\_\allowbreak{}cont\allowbreak{}Diff}). For convex bounded \(Q\) of positive measure and \(x ∈ Q\), \(|f(x) - f_Q| ≤ (\operatorname{diam} Q)^d / (d |Q|) ∫_Q |\ensuremath{\nabla}f(z)| / |x - z|^{d-1} dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}ball\_\allowbreak{}subset\_\allowbreak{}subset}). A cube or ball \(Q\) is convex and measurable, and \(B(c, \ensuremath{\rho}) ⊆ Q ⊆ \bar{B}(c, d \ensuremath{\rho})\) for some centre \(c\) and \(\ensuremath{\rho} > 0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}is\allowbreak{}Cube\allowbreak{}Or\allowbreak{}Ball\_\allowbreak{}props}). A cube or ball is convex, measurable, bounded, of positive measure, and \((\operatorname{diam} Q)^d ≤ K_d |Q|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}test\allowbreak{}Deriv\_\allowbreak{}single}). \(D^{e_i}φ = ∂_iφ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}cont\allowbreak{}Diff\_\allowbreak{}convolution}). For \(f\) with weak gradient \(G\) and a smooth compactly supported \(ψ\), \(f * ψ\) is \(C^{1}\) with \(\ensuremath{\nabla}(f * ψ) = G * ψ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}lintegral\_\allowbreak{}convolution\_\allowbreak{}le}). \(\ensuremath{\Vert}h * ψ\ensuremath{\Vert}_1 ≤ \ensuremath{\Vert}h\ensuremath{\Vert}_1 \ensuremath{\Vert}ψ\ensuremath{\Vert}_1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}tendsto\_\allowbreak{}convolution\_\allowbreak{}of\_\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support}). For an approximate identity \(ψ_n\) (nonnegative, continuous, mass \(1\), supported in \(B(0, 1/(n+1))\)), \(h * ψ_n → h\) in \(L^{1}\) when \(h\) is continuous with compact support.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}tendsto\_\allowbreak{}convolution}). Approximate identity in \(L^1\): if \(h\in L^1\) and \(\psi_n\) are continuous, nonnegative, have integral \(1\) and are supported in \(B(0,1/(n+1))\), then \(h*\psi_n\to h\) in \(L^1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}lintegral\_\allowbreak{}potential\_\allowbreak{}le}). \(∫_Q ∫_Q |h(z)| / |y - z|^{d-1} dz dy ≤ C_Q ∫_Q |h|\) for bounded \(Q\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}coord\_\allowbreak{}integrable}). If \(f\in W^{1,1}\) has weak gradient \(G\), every coordinate \(G^i\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}exists\_\allowbreak{}mollifier}). There is an approximate identity: smooth, compactly supported, nonnegative \(ψ_n\) with \(\intψ_n = 1\) and \(\operatorname{supp}ψ_n\subset B(0,1/(n+1))\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}gradient}). If \(f\in W^{1,1}\) has weak gradient \(G\) and \(\psi_n\) are smooth, compactly supported, nonnegative, have integral \(1\) and are supported in \(B(0,1/(n+1))\), then \(\int|\nabla(f*\psi_n)-G|\to0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}exists\_\allowbreak{}subseq\_\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}zero}). If \(S_n\ge0\) are a.e. measurable with \(\int S_n\,dμ\to0\), some subsequence \(S_{φ(k)}\) tends to \(0\) \(μ\)-almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}poincare\_\allowbreak{}ae}). For a cube or ball \(Q\), for a.e. \(y ∈ Q\), \(|f(y) - f_Q| ≤ K ∫_Q |\ensuremath{\nabla}f(z)| / |y - z|^{d-1} dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}precise\allowbreak{}Representative\_\allowbreak{}eq}). If \(f\) is locally integrable and \(\ensuremath{\fint}_{B(x,r)}|f-c|\to0\) as \(r\downarrow0\), then \(f^*(x) = c\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}volume\_\allowbreak{}inter\_\allowbreak{}ball\_\allowbreak{}ge}). \(|Q ∩ B(x,r)| ≥ κ_d |B(x,r)|\) for \(x ∈ Q\) and small \(r\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}kernel\_\allowbreak{}le}). \(∫_{B(x,r)} |y - z|^{1-d} dy ≤ C |B(x,r)| |x - z|^{1-d}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first.\allowbreak{}abs\_\allowbreak{}sub\_\allowbreak{}average\_\allowbreak{}le}). If \(x ∈ Q\) is a Lebesgue point of \(f ∈ W^{1,1}\) with value \(c\), then \(|c - f_Q| ≤ C ∫_Q |\ensuremath{\nabla}f(z)| / |x - z|^{d-1} dz\) (average (2) over \(Q ∩ B(x,r)\), use {[}BH93, Lemma 2{]} and let \(r → 0\)).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/Theorem21First.lean}{WeakPathwiseIto/Sobolev/Theorem21First.lean}}

\subsection{Theorem 2.1, second estimate: proof steps}\label{theorem-2.1-second-estimate-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Theorem 2.1, second estimate (AI paraphrase)}

\textbf{Theorem 2.1 (second estimate).} Whenever \(f\in W^{2,1}(\mathbb R^d)\), the points \(x,y\in Q\) are Lebesgue points of \(f\), and \(\nabla f\) has a Lebesgue point at \(x\), \begin{align*}
|f(y)-f(x)-\nabla f(x)\cdot(y-x)|
&\leq C_d\big(I_Q^2(|\nabla^2 f|)(x)+I_Q^2(|\nabla^2 f|)(y)\\
&\hspace{18mm}+\operatorname{diam}(Q)I_Q^1(|\nabla^2 f|)(x)\big).
\end{align*}
\end{sourcequote}

Following {[}BH93, §2{]}: with the averaged Taylor polynomial \texttt{T\_Q\ f\ (w)\ =\ \ensuremath{\fint}\_\{z\ ∈\ Q\}\ (f\ z\ +\ \ensuremath{\langle\!\langle}\ensuremath{\nabla}f\ z,\ w\ -\ z\ensuremath{\rangle\!\rangle})}, the bound {[}BH93, (5){]} for \texttt{m\ =\ 2} (\texttt{\textbar{}f\ x\ -\ T\_Q\ f\ x\textbar{}\ ≤\ C\ ∫\_Q\ \textbar{}\ensuremath{\nabla}\textsuperscript{2}f\textbar{}\ /\ \textbar{}x\ -\ z\textbar{}\^{}\{d-2\}}) is proved for \texttt{C\textsuperscript{2}} functions by Taylor's formula along segments and a homothety change of variables, extended a.e. to \texttt{W\^{}\{2,1\}} by mollification, and passed to Lebesgue points by averaging over \texttt{Q\ ∩\ B(x,r)} ({[}BH93, Lemma 2{]}).

The splitting {[}BH93, (8){]} then reduces the estimate to this bound at \texttt{x} and \texttt{y} plus the first estimate applied to the coordinates \texttt{∂\_\allowbreak{}i\ f}.

\textbf{Alignment notes.} Proves the v3 second estimate of Theorem 2.1 ({[}BH93, Thm. 2{]}, \(m=2\), with the diameter term).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}lintegral\_\allowbreak{}comp\_\allowbreak{}homothety\_\allowbreak{}sq\_\allowbreak{}le}). Let \(Q\) be convex and measurable, \(x\in Q\), \(|z-x|\le D\) on \(Q\), \(g\ge0\) measurable and \(0<s\le1\). Then \(\int_Qg(x+s(y-x))|y-x|^2\,dy\le s^{-d-2}\int_{Q\cap\{|z-x|\le sD\}}g(z)|z-x|^2\,dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}abs\_\allowbreak{}taylor\_\allowbreak{}le}). For \(f\in C^2\): \(|f(x)-f(z)-⟨\ensuremath{\nabla}f(z),x-z⟩|\le\int_0^1t\,\|\ensuremath{\nabla}^2f(x+t(z-x))\|\,|z-x|^2\,dt\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}poincare2\_\allowbreak{}of\_\allowbreak{}cont\allowbreak{}Diff}). Second-order Poincar\'{e} inequality for \(C^2\) functions: if \(d\ge1\), \(Q\) is convex, measurable, bounded and of positive measure, and \(x\in Q\), then \(|f(x)-\ensuremath{\fint}_Q(f(z)+⟨\ensuremath{\nabla}f(z),x-z⟩)\,dz|\le\frac{(\operatorname{diam}Q)^d}{d|Q|}\int_Q\frac{\|\ensuremath{\nabla}^2f(z)\|}{|x-z|^{d-2}}\,dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}coord}). If \(G\) is a weak gradient and \(H\) a weak Hessian of \(f\), then \(z\mapsto G^i(z)\) has weak gradient \(z\mapsto\sum_j(H(z)e_j)^ie_j\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}coord\_\allowbreak{}hessian\_\allowbreak{}integrable}). For \(f\in W^{2,1}\) with weak Hessian \(H\), every entry \((H(z)e_j)^i\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}coord}). For \(f\in W^{2,1}\) with weak gradient \(G\) and weak Hessian \(H\), every coordinate \(G^i\) belongs to \(W^{1,1}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}hessian\_\allowbreak{}convolution}). If \(G\) is a weak gradient and \(H\) a weak Hessian of \(f\) and \(ψ\) is smooth with compact support, then \(f*ψ\in C^2\) and \(∂_i∂_j(f*ψ)(w) = \int(H(y)e_i)^jψ(w-y)\,dy\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}integrable\_\allowbreak{}hessian}). For \(f\in W^{2,1}\), any weak Hessian \(H\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}norm\_\allowbreak{}le\_\allowbreak{}sum\_\allowbreak{}entries}). For a bilinear form \(A\) on \(ℝ^d\): \(\|A\|\le\sum_{i,j}|A(e_i,e_j)|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}lintegral\_\allowbreak{}potential2\_\allowbreak{}le}). For \(d\ge1\) and bounded measurable \(Q\) there is \(C\) with \(\int_Q\int_Q|h(z)|\,|y-z|^{2-d}\,dz\,dy\le C\int_Q|h|\) for every a.e. strongly measurable \(h\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}poincare2\_\allowbreak{}ae}). For \(d\ge1\) there is \(K\) such that, for \(f\in W^{2,1}\) with weak gradient \(G\) and weak Hessian \(H\) and every cube or ball \(Q\), for almost every \(y\in Q\): \(|f(y)-\ensuremath{\fint}_Q(f(z)+⟨G(z),y-z⟩)\,dz|\le K\int_Q\frac{|H(z)|}{|y-z|^{d-2}}\,dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}kernel2\_\allowbreak{}le}). For \(d\ge1\) there is \(C\) with \(\int_{B(x,r)}|y-z|^{2-d}\,dy\le C\,|B(x,r)|\,(r+|x-z|)^{2-d}\) for all \(x,z\) and \(r>0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second.\allowbreak{}abs\_\allowbreak{}sub\_\allowbreak{}taylor\allowbreak{}Average\_\allowbreak{}le}). ({[}BH93, Thm. 1, (5){]} with \(m = 2\) at a Lebesgue point.) For \(d\ge1\) there is \(C\) such that, for \(f\in W^{2,1}\) with weak gradient \(G\) and weak Hessian \(H\), a cube or ball \(Q\) and a Lebesgue point \(x\in Q\) of \(f\) with value \(c\): \(|c-\ensuremath{\fint}_Q(f(z)+⟨G(z),x-z⟩)\,dz|\le C\int_Q\frac{|H(z)|}{|x-z|^{d-2}}\,dz\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/Theorem21Second.lean}{WeakPathwiseIto/Sobolev/Theorem21Second.lean}}

\subsection{Theorem 2.1}\label{theorem-2.1}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~6, Theorem 2.1 (AI paraphrase)}

Specialized from {[}BH93, Theorem 2{]}:

\textbf{Theorem 2.1.} There is a dimensional constant \(C_d\) such that for every \(f\in W^{1,1}(\mathbb R^d)\) and any Lebesgue points \(x,y\in Q\) of \(f\), \[|f(y)-f(x)|\leq C_d\big(I_Q^1(|\nabla f|)(x)+I_Q^1(|\nabla f|)(y)\big).\] Moreover, if \(f\in W^{2,1}(\mathbb R^d)\), \(x,y\in Q\) are Lebesgue points of \(f\), and \(x\) is also a Lebesgue point of \(\nabla f\), then \begin{align*}
|f(y)-f(x)-\nabla f(x)\cdot(y-x)|
&\leq C_d\big(I_Q^2(|\nabla^2 f|)(x)+I_Q^2(|\nabla^2 f|)(y)\\
&\hspace{18mm}+\operatorname{diam}(Q)I_Q^1(|\nabla^2 f|)(x)\big).
\end{align*}
\end{sourcequote}

\textbf{Theorem 2.1} (first estimate; a special case of {[}BH93, Thm. 2{]}).

There is \texttt{C\_\allowbreak{}d} such that for \texttt{f\ ∈\ W\^{}\{1,1\}(ℝ\^{}d)} and Lebesgue points \texttt{x,\ y\ ∈\ Q} of \texttt{f} (\texttt{Q} a cube or a ball), \texttt{\textbar{}f(y)\ -\ f(x)\textbar{}\ ≤\ C\_d\ (I¹\_Q(\textbar{}\ensuremath{\nabla}f\textbar{})(x)\ +\ I¹\_Q(\textbar{}\ensuremath{\nabla}f\textbar{})(y))}, where \texttt{I\^{}α\_Q\ h(x)\ =\ ∫\_Q\ \textbar{}h(z)\textbar{}\ /\ \textbar{}x\ -\ z\textbar{}\^{}\{d-α\}\ dz} and \texttt{f} is evaluated through its precise representative (3).

\textbf{Alignment notes.} Agrees with v3. The v2 text printed a second estimate without the term \(\operatorname{diam}(Q)\,I^1_Q(|\nabla^2 f|)(x)\) and without the Lebesgue-point hypotheses; that inequality is false for \(d\ge2\). The formalization identified this, and v3 now states the estimate as {[}BH93, Thm. 2{]} with \(m=2\) and with \(x,y\) Lebesgue points of \(f\) and \(x\) a Lebesgue point of \(\nabla f\), which is what is proved here. \(Q\) ranges over cubes and balls, closed or open.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}first}). \textbf{Theorem 2.1} (first estimate; a special case of {[}BH93, Thm. 2{]}). There is \(C_d\) such that for \(f ∈ W^{1,1}(ℝ^d)\) and Lebesgue points \(x, y ∈ Q\) of \(f\) (\(Q\) a cube or a ball), \(|f(y) - f(x)| ≤ C_d (I^{1}_Q(|\ensuremath{\nabla}f|)(x) + I^{1}_Q(|\ensuremath{\nabla}f|)(y))\), where \(I^{α}_Q h(x) = ∫_Q |h(z)| / |x - z|^{d-α} dz\) and \(f\) is evaluated through its precise representative (3).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}second}). \textbf{Theorem 2.1} (second estimate; a special case of {[}BH93, Thm. 2{]}). For \(f ∈ W^{2,1}(ℝ^d)\), Lebesgue points \(x, y ∈ Q\) of \(f\) with \(x\) a Lebesgue point of \(\ensuremath{\nabla}f\), \(|f(y) - f(x) - \ensuremath{\nabla}f(x)\cdot (y - x)| ≤ C_d (I^{2}_Q(|\ensuremath{\nabla}^{2}f|)(x) + I^{2}_Q(|\ensuremath{\nabla}^{2}f|)(y) + \operatorname{diam}(Q) I^{1}_Q(|\ensuremath{\nabla}^{2}f|)(x))\). This is the corrected form of the estimate adopted in the present version of the paper; an earlier version stated it without the last term, which is false for \(d ≥ 2\) even for smooth \(f\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/Theorem21.lean}{WeakPathwiseIto/Sobolev/Theorem21.lean}}\par\smallskip

\subsection{Theorem 2.3: proof steps}\label{theorem-2.3-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~7, Theorem 2.3 (AI paraphrase)}

Combining Theorem 2.1 and Lemma 2.2 on the closed ball of diameter \(|x-y|\) joining \(x\) and \(y\) (the case \(x=y\) being trivial) yields:

\textbf{Theorem 2.3.} There is a constant \(C_d>0\) such that for every \(f\in W^{1,1}(\mathbb R^d)\) and all Lebesgue points \(x,y\) of \(f\), \[|f(y)-f(x)|\leq C_d\big(M_{|x-y|}(|\nabla f|)(x)+M_{|x-y|}(|\nabla f|)(y)\big)|x-y|.\] Furthermore, if \(f\in W^{2,1}(\mathbb R^d)\), \(x,y\) are Lebesgue points of \(f\), and \(x\) is a Lebesgue point of \(\nabla f\), then \begin{align*}
&|f(y)-f(x)-\nabla f(x)\cdot(y-x)|\\
&\qquad\leq C_d\big(M_{|x-y|}(|\nabla^2 f|)(x)+M_{|x-y|}(|\nabla^2 f|)(y)\big)|x-y|^2.
\end{align*}
\end{sourcequote}

Following {[}BH93, Thm 3{]}: take \texttt{Q} the closed ball with diameter \texttt{{[}x,\ y{]}}, so \texttt{diam\ Q\ ≤\ \textbar{}x\ -\ y\textbar{}}, apply Theorem 2.1 on \texttt{Q} and bound the local Riesz potentials by Lemma 2.2 ({[}BH93, Lemma 3{]}).

Theorem 2.1 needs \texttt{x,\ y} to be Lebesgue points; when the relevant maximal functions are finite this holds (Poincar\'{e} on balls makes the ball averages Cauchy), and when one is infinite the right-hand side is \texttt{∞}.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}midpoint}). For \(x\ne y\), the closed ball about \(\tfrac{x+y}2\) of radius \(\tfrac12|x-y|\) is a ball in the sense of Lemma 2.2 and contains both \(x\) and \(y\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}lintegral\_\allowbreak{}kernel\_\allowbreak{}le\_\allowbreak{}maximal}). For \(α>0\) there is \(C\) such that for every cube or ball \(Q\), integrable \(g\), \(x\in Q\) and \(R\ge\operatorname{diam}Q\): \(\int_Q|g(z)|\,|x-z|^{α-d}\,dz\le C\,R^{α}\,M_Rg(x)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}potential\_\allowbreak{}le}). For \(d\ge1\) there is \(C\) with \(\int_{B(c,r)}\int_{B(c,r)}|g(z)|\,|y-z|^{1-d}\,dz\,dy\le C\,r\int_{B(c,r)}|g|\) for every ball and every a.e. strongly measurable \(g\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}lintegral\_\allowbreak{}abs\_\allowbreak{}sub\_\allowbreak{}average\_\allowbreak{}ball\_\allowbreak{}le}). Poincar\'{e} inequality on balls: for \(d\ge1\) there is \(C\) such that, for \(f\in W^{1,1}\) with weak gradient \(G\), \(\int_{B(c,r)}|f-\ensuremath{\fint}_{B(c,r)}f|\le C\,r\int_{B(c,r)}|G|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}abs\_\allowbreak{}average\_\allowbreak{}sub\_\allowbreak{}average\_\allowbreak{}le}). For \(d\ge1\) there is \(C\) such that, for \(f\in W^{1,1}\) with weak gradient \(G\) and \(0<s\le r\le2s\): \(|\ensuremath{\fint}_{B(x,s)}f-\ensuremath{\fint}_{B(x,r)}f|\le C\,r\,\ensuremath{\fint}_{B(x,r)}|G|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}abs\_\allowbreak{}average\_\allowbreak{}sub\_\allowbreak{}average\_\allowbreak{}le\_\allowbreak{}maximal}). For \(d\ge1\) there is \(C\) such that, for \(f\in W^{1,1}\) with weak gradient \(G\), \(0<s\le r<R\): \(|\ensuremath{\fint}_{B(x,s)}f-\ensuremath{\fint}_{B(x,r)}f|\le C\,r\,M_RG(x)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point\_\allowbreak{}of\_\allowbreak{}maximal\_\allowbreak{}lt\_\allowbreak{}top}). For \(d\ge1\), for \(f\in W^{1,1}\) with weak gradient \(G\): if \(M_RG(x)<\infty\) for some \(R>0\), then \(x\) is a Lebesgue point of \(f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}maximal\_\allowbreak{}lt\_\allowbreak{}top\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point}). If every coordinate of \(G\) is locally integrable and \(x\) is a Lebesgue point of each of them, then \(M_RG(x)<\infty\) for some \(R>0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3.\allowbreak{}maximal\_\allowbreak{}coord\_\allowbreak{}hessian\_\allowbreak{}le}). The maximal function of the \(i\)-th row \(z\mapsto\sum_j(H(z)e_j)^ie_j\) of \(H\) is dominated by that of \(H\): \(M_R(H_{i\cdot})(x)\le M_RH(x)\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/Theorem23Steps.lean}{WeakPathwiseIto/Sobolev/Theorem23Steps.lean}}

\subsection{Theorem 2.3}\label{theorem-2.3}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~7, Theorem 2.3 (AI paraphrase)}

Combining Theorem 2.1 and Lemma 2.2 on the closed ball of diameter \(|x-y|\) joining \(x\) and \(y\) (the case \(x=y\) being trivial) yields:

\textbf{Theorem 2.3.} There is a constant \(C_d>0\) such that for every \(f\in W^{1,1}(\mathbb R^d)\) and all Lebesgue points \(x,y\) of \(f\), \[|f(y)-f(x)|\leq C_d\big(M_{|x-y|}(|\nabla f|)(x)+M_{|x-y|}(|\nabla f|)(y)\big)|x-y|.\] Furthermore, if \(f\in W^{2,1}(\mathbb R^d)\), \(x,y\) are Lebesgue points of \(f\), and \(x\) is a Lebesgue point of \(\nabla f\), then \begin{align*}
&|f(y)-f(x)-\nabla f(x)\cdot(y-x)|\\
&\qquad\leq C_d\big(M_{|x-y|}(|\nabla^2 f|)(x)+M_{|x-y|}(|\nabla^2 f|)(y)\big)|x-y|^2.
\end{align*}
\end{sourcequote}

\textbf{Theorem 2.3} (first estimate).

There is \texttt{C\_d\ \textgreater{}\ 0} such that for \texttt{f\ ∈\ W\^{}\{1,1\}(ℝ\^{}d)} and Lebesgue points \texttt{x,\ y} of \texttt{f}, \texttt{\textbar{}f(y)\ -\ f(x)\textbar{}\ ≤\ C\_d\ (M\_\{\textbar{}x-y\textbar{}\}(\textbar{}\ensuremath{\nabla}f\textbar{})(x)\ +\ M\_\{\textbar{}x-y\textbar{}\}(\textbar{}\ensuremath{\nabla}f\textbar{})(y))\ \textbar{}x\ -\ y\textbar{}}.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}first}). \textbf{Theorem 2.3} (first estimate). There is \(C_d > 0\) such that for \(f ∈ W^{1,1}(ℝ^d)\) and Lebesgue points \(x, y\) of \(f\), \(|f(y) - f(x)| ≤ C_d (M_{|x-y|}(|\ensuremath{\nabla}f|)(x) + M_{|x-y|}(|\ensuremath{\nabla}f|)(y)) |x - y|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}3\_\allowbreak{}second}). \textbf{Theorem 2.3} (second estimate). For \(f ∈ W^{2,1}(ℝ^d)\), Lebesgue points \(x, y\) of \(f\) with \(x\) a Lebesgue point of \(\ensuremath{\nabla}f\), \(|f(y) - f(x) - \ensuremath{\nabla}f(x)\cdot (y - x)| ≤ C_d (M_{|x-y|}(|\ensuremath{\nabla}^{2}f|)(x) + M_{|x-y|}(|\ensuremath{\nabla}^{2}f|)(y)) |x - y|^{2}\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/Theorem23.lean}{WeakPathwiseIto/Sobolev/Theorem23.lean}}\par\smallskip

\subsection{Weak derivatives on the line}\label{weak-derivatives-on-the-line}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~16, Remark 4.5, absolute continuity of \(H'\) (AI paraphrase)}

Because \(H'\) is absolutely continuous in dimension \(d=1\), every completed increment from \(a\) to \(b\) satisfies \begin{align*}
|(H'(b)-H'(a))(b-a)|&\leq |b-a|\int_{a\wedge b}^{a\vee b}|H''(u)|\,du,\\
|H(b)-H(a)-H'(a)(b-a)|&\leq |b-a|\int_{a\wedge b}^{a\vee b}|H''(u)|\,du,
\end{align*} and summing either inequality over all completed increments yields the upper bound \[\int_{\mathbb R}|H''(u)|L_\omega^{\pi_n}(u)\,du.\]
\end{sourcequote}

Remark 4.5 (v3) uses that, for \texttt{F\ ∈\ W\^{}\{2,1\}(ℝ)}, the derivative \texttt{F\textquotesingle{}} is absolutely continuous with \texttt{F\textquotesingle{}(b)\ -\ F\textquotesingle{}(a)\ =\ ∫\_a\^{}b\ F\textquotesingle{}\textquotesingle{}}.

This file proves the underlying fact on \texttt{ℝ}: a locally integrable \texttt{f} with locally integrable weak derivative \texttt{g} agrees a.e. with \texttt{c\ +\ ∫\_0\^{}x\ g} (du Bois-Reymond lemma plus integration by parts for absolutely continuous functions).

\textbf{Alignment notes.} Route note for Remark 4.5: the paper takes as standard that \(F\in W^{2,1}(\mathbb R)\) has an absolutely continuous derivative. This is derived here from scratch: du Bois-Reymond's lemma and Mathlib's integration by parts for absolutely continuous functions give \(f=c+\int_0^x g\) a.e. when \(g\) is the weak derivative of \(f\).

\textbf{Theorem} (\texttt{weak\allowbreak{}Deriv\allowbreak{}Real.\allowbreak{}exists\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}abs}). A compactly supported function on \(ℝ\) vanishes for \(|x| ≥ R\), some \(R > 0\).

\textbf{Theorem} (\texttt{weak\allowbreak{}Deriv\allowbreak{}Real.\allowbreak{}integral\_\allowbreak{}eq\_\allowbreak{}interval\allowbreak{}Integral}). A function vanishing for \(|x| ≥ R\) has \(∫ h = ∫_{-R}^{R} h\).

\textbf{Theorem} (\texttt{weak\allowbreak{}Deriv\allowbreak{}Real.\allowbreak{}integral\_\allowbreak{}primitive\_\allowbreak{}mul\_\allowbreak{}deriv}). Integration by parts against the primitive, \(∫ (∫_0^x g) φ'(x) dx = -∫ g φ\) for \(g ∈ L^1_{\operatorname{loc}}\) and smooth compactly supported \(φ\).

\textbf{Theorem} (\texttt{weak\allowbreak{}Deriv\allowbreak{}Real.\allowbreak{}exists\_\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}const}). If \(k ∈ L^1_{\operatorname{loc}}(ℝ)\) and \(∫ k θ' = 0\) for all smooth compactly supported \(θ\), then \(k\) is a.e. constant.

\textbf{Theorem} (\texttt{weak\allowbreak{}Deriv\allowbreak{}Real.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}const\_\allowbreak{}add\_\allowbreak{}primitive}). If \(f, g ∈ L^1_{\operatorname{loc}}(ℝ)\) and \(g\) is the weak derivative of \(f\), then \(f(x) = c + ∫_0^x g\) for a.e. \(x\); in particular \(f\) has an absolutely continuous representative.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/WeakDerivReal.lean}{WeakPathwiseIto/Sobolev/WeakDerivReal.lean}}\par\smallskip

\subsection{The weak Laplacian}\label{the-weak-laplacian}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, Proposition 5.4, the weak Laplacian (AI paraphrase)}

Here \(\Delta F\) stands for the weak Laplacian of \(F\). Both \(\nabla F\) and \(\Delta F\) may be evaluated via any finite-valued Borel representatives, whereas \(F\) is evaluated via its precise representative (3).
\end{sourcequote}

The weak Laplacian \texttt{ΔF\ =\ tr\ \ensuremath{\nabla}\textsuperscript{2}F\ =\ ∑\_\allowbreak{}i\ ∂\_\allowbreak{}i∂\_\allowbreak{}i\ F} of a function with weak Hessian \texttt{H}, evaluated through a chosen representative \texttt{H} (Proposition 5.4 of arXiv:2608.07365v3).

\textbf{Definition} (\texttt{weak\allowbreak{}Laplacian}). The weak Laplacian \(ΔF(z) = tr H(z) = ∑_i ⟨H(z) e_i, e_i⟩\) computed from a version \(H\) of the weak Hessian of \(F\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Sobolev/WeakLaplacian.lean}{WeakPathwiseIto/Sobolev/WeakLaplacian.lean}}\par\smallskip

\clearpage
\section{Ananova--Cont §2.2 Bessel characterization, capacity and polar sets}\label{ananovacont-2.2-bessel-characterization-capacity-and-polar-sets}

Paper §2.2 (v3 pp.~7--8) introduces the Bessel kernel and Bessel potential spaces, the capacity \(B_{\alpha,p}\), the canonical Wiener space, and polar sets (Definition 2.8), together with Theorems 2.6 and 2.9. The equivalence of polarity and \(B_{1,2}\)-nullity is proved here for arbitrary sets; v3 cites {[}Fuk93{]} for Definition 2.8 and justifies the equivalence for Borel sets through {[}FOT11{]} and {[}AH96{]} (see the Introduction).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section22-7d82b7db3f.png}
\caption{Module dependencies within Ananova--Cont §2.2 Bessel characterization, capacity and polar sets}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{The Bessel kernel (Definition 2.4)}\label{the-bessel-kernel-definition-2.4}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~7, Definition 2.4 (AI paraphrase)}

\textbf{Definition 2.4 (Bessel Kernel).} For \(\alpha>0\), the Bessel kernel \(g_\alpha:\mathbb R^d\to\mathbb R\) is characterized via its Fourier transform \[\hat g_\alpha(\xi):=\frac{1}{(1+4\pi^2|\xi|^2)^{\alpha/2}},\] under the Fourier transform convention \[\hat f(\xi)=\mathcal F(f)(\xi)=\int_{\mathbb R^d} f(x)e^{-2\pi i\,x\cdot\xi}\,dx.\] In operator form, with \(\Delta:=\sum_{i=1}^d\frac{\partial^2}{\partial x_i^2}\) the Laplacian, this reads \[(I-\Delta)^{-\alpha/2}f=g_\alpha\ast f.\]
\end{sourcequote}

The Bessel kernel \texttt{g\_\allowbreak{}α} on \texttt{ℝ\^{}d} (Definition 2.4), given by the subordination formula \texttt{g\_α(x)\ =\ ((4π)\^{}\{α/2\}\ Γ(α/2))⁻¹\ ∫\_0\^{}∞\ e\^{}\{-π\textbar{}x\textbar{}\textsuperscript{2}/δ\}\ e\^{}\{-δ/(4π)\}\ δ\^{}\{(α-d)/2\}\ dδ/δ} {[}Ste70, Ch. V §3{]}; its defining property \texttt{\^{g}\_α(ξ)\ =\ (1\ +\ 4π\textsuperscript{2}\textbar{}ξ\textbar{}\textsuperscript{2})\^{}\{-α/2\}} is \texttt{bessel\allowbreak{}Kernel.\allowbreak{}fourier\_\allowbreak{}eq}.

\textbf{Definition} (\texttt{bessel\allowbreak{}Kernel}). The Bessel kernel \(g_{α}\) on \(ℝ^d\) (Definition 2.4), given by the subordination formula \(g_{α}(x) = ((4π)^{α/2} Γ(α/2))^{-1} \int_0^{\infty} e^{-π|x|^2/δ} e^{-δ/(4π)} δ^{(α-d)/2}\,dδ/δ\) {[}Ste70, Ch. V §3{]}; its Fourier transform is \(\hat g_{α}(ξ) = (1 + 4π^2|ξ|^2)^{-α/2}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}nonneg}). For \(α>0\), \(g_{α}(x)\ge0\) for every \(x\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}integral\_\allowbreak{}exp\_\allowbreak{}slice}). For \(δ > 0\), \(∫_{ℝ^d} e^{-π|x|^{2}/δ} dx = δ^{d/2}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}profile}). For \(α > 0\), \(δ ↦ δ^{α/2 - 1} e^{-δ/(4π)}\) is integrable on \((0, ∞)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}integrable\_\allowbreak{}uncurry}). The subordination integrand \((x, δ) ↦ e^{-π|x|^{2}/δ} e^{-δ/(4π)} δ^{(α-d)/2} / δ\) is integrable on \(ℝ^d × (0, ∞)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}integrable}). For \(α>0\), the Bessel kernel \(g_{α}\) is integrable on \(ℝ^d\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}integral\_\allowbreak{}comp\_\allowbreak{}div}). For \(a > 0\), \(∫_0^{∞} g(δ) dδ = ∫_0^{∞} g(a/u) a/u^{2} du\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}mul\_\allowbreak{}eq\_\allowbreak{}integral}). For \(x ≠ 0\), with \(δ = π|x|^{2}/u\), \(|x|^{d-α} g_{α}(x) = ((4π)^{α/2} Γ(α/2))^{-1} π^{(α-d)/2} ∫_0^{∞} e^{-u} e^{-|x|^{2}/(4u)} u^{(d-α)/2-1} du\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}tendsto\_\allowbreak{}integral}). For \(α < d\), as \(x → 0\), \(∫_0^{∞} e^{-u} e^{-|x|^{2}/(4u)} u^{(d-α)/2-1} du → Γ((d-α)/2)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}asymptotic\_\allowbreak{}origin}). Behaviour at the origin for \(0 < α < d\): \(g_{α}(x) ~ 1 / (γ(α) |x|^{d-α})\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}fourier\_\allowbreak{}slice}). For \(δ > 0\), \(∫ e^{-2πi x\cdot ξ} e^{-π|x|^{2}/δ} dx = δ^{d/2} e^{-πδ|ξ|^{2}}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}fourier\_\allowbreak{}fubini}). The Fourier transform of \(g_{α}\) is the subordination integral of the Fourier transforms of the Gaussian slices.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}integral\_\allowbreak{}profile\_\allowbreak{}exp}). \(∫_0^{∞} e^{-δ/(4π)} δ^{(α-d)/2} δ^{-1} δ^{d/2} e^{-πδ|ξ|^{2}} dδ = (4π)^{α/2} Γ(α/2) (1 + 4π^{2}|ξ|^{2})^{-α/2}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Kernel.\allowbreak{}fourier\_\allowbreak{}eq}). Definition 2.4: the Fourier transform \(\hat{g}_{α}(ξ) = ∫ g_{α}(x) e^{-2πi x\cdot ξ} dx\) equals \((1 + 4π^{2}|ξ|^{2})^{-α/2}\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/BesselKernel.lean}{WeakPathwiseIto/Bessel/BesselKernel.lean}}\par\smallskip

\subsection{Young's inequality for Bessel potentials}\label{youngs-inequality-for-bessel-potentials}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~7, Section 2.2, the convolution bound (AI paraphrase)}

For any \(1\leq p\leq\infty\) and \(f\in L^p(\mathbb R^d)\), the convolution \(g_\alpha\star f\) belongs to \(L^p(\mathbb R^d)\) by Young's inequality: \[\|g_\alpha\star f\|_{L^p(\mathbb R^d)}\leq \|g_\alpha\|_{L^1(\mathbb R^d)}\|f\|_{L^p(\mathbb R^d)}.\]
\end{sourcequote}

Mathlib has only the Hölder-conjugate pointwise bound \texttt{enorm\_\allowbreak{}convolution\_\allowbreak{}le}; here we prove the \texttt{L¹\ \ensuremath{\star}\ Lᵖ\ →\ Lᵖ} form for nonnegative extended-real integrands, used for Definition 2.5 (\texttt{Bessel\allowbreak{}Space.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}potential\_\allowbreak{}le}).

Route: weighted Jensen via Hölder, then Tonelli and translation invariance of Lebesgue measure; \texttt{p\ =\ ∞} by an a.e. bound.

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}young.\allowbreak{}rpow\_\allowbreak{}lintegral\_\allowbreak{}mul\_\allowbreak{}le}). Jensen/Hölder in \([0,\infty]\): for \(q\ge1\) and measurable \(u,v\ge0\), \(\left(\int uv\right)^q\le\left(\int u\right)^{q-1}\int uv^q\).

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}young.\allowbreak{}lintegral\_\allowbreak{}lintegral\_\allowbreak{}sub\_\allowbreak{}mul}). For measurable \(K,G\ge0\) on \(ℝ^d\): \(\int\int K(x-y)G(y)\,dy\,dx = \int K\cdot\int G\).

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}young.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}conv\_\allowbreak{}le}). Young's inequality \(L^1\star L^q\subset L^q\) in \([0,\infty]\): for \(q\ge1\), \(\int(K\star F)^q\le\left(\int K\right)^q\int F^q\).

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}young.\allowbreak{}lintegral\_\allowbreak{}conv\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}ae\_\allowbreak{}le}). If \(F\le C\) almost everywhere, then \((K\star F)(x)\le C\int K\) for every \(x\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/Young.lean}{WeakPathwiseIto/Bessel/Young.lean}}\par\smallskip

\subsection{Bessel potential spaces (Definition 2.5)}\label{bessel-potential-spaces-definition-2.5}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Definition 2.5 (AI paraphrase)}

\textbf{Definition 2.5 (Bessel Space).} Given \(p\in[1,\infty]\) and \(\alpha>0\), define the Bessel potential space \[\mathcal L_\alpha^p(\mathbb R^d):=\{\,g_\alpha\star f:\, f\in L^p(\mathbb R^d)\,\},\] with the convention \(g_0:=\delta_0\) (so \(g_0\star f=f\)). Its norm is given by \[\|F\|_{\mathcal L_\alpha^p(\mathbb R^d)}:=\|f\|_{L^p(\mathbb R^d)}\] for the function \(f\in L^p(\mathbb R^d)\) representing \(F=g_\alpha\star f\).
\end{sourcequote}

The Bessel potential \texttt{g\_\allowbreak{}α\ \ensuremath{\star}\ f}, with the convention \texttt{g\_\allowbreak{}0\ \ensuremath{\star}\ f\ =\ f}.

\textbf{Definition} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}potential}). The Bessel potential \(g_{α} \ensuremath{\star} f\), with the convention \(g_0 \ensuremath{\star} f = f\).

\textbf{Definition} (\texttt{Bessel\allowbreak{}Space}). The Bessel space \(\ensuremath{\mathcal{L}}^p_{α}(ℝ^d) := \{g_{α} \ensuremath{\star} f : f ∈ L^p(ℝ^d)\}\) (Definition 2.5), with functions identified up to a.e. equality.

\textbf{Definition} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}norm}). For \(α\), \(p\) and \(F:ℝ^d\toℝ\), the norm \(\|F\|_{\ensuremath{\mathcal{L}}^p_{α}} = \|f\|_{L^p}\) where \(F = g_{α}\star f\) (Definition 2.5); it is \(\infty\) when \(F\) is not such a potential.

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}enorm\_\allowbreak{}potential\_\allowbreak{}le}). For \(α\ne0\): \(|(g_{α}\star f)(x)|\le\int|g_{α}(x-y)|\,|f(y)|\,dy\).

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}aestrongly\allowbreak{}Measurable\_\allowbreak{}potential}). For \(α>0\), if \(f\) is a.e.-strongly measurable then so is \(g_{α}\star f\).

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}potential\_\allowbreak{}le}). Young's inequality: \(\ensuremath{\Vert}g_{α} \ensuremath{\star} f\ensuremath{\Vert}_p ≤ \ensuremath{\Vert}g_{α}\ensuremath{\Vert}_1 \ensuremath{\Vert}f\ensuremath{\Vert}_p\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/BesselSpace.lean}{WeakPathwiseIto/Bessel/BesselSpace.lean}}\par\smallskip

\subsection{\texorpdfstring{The potential \(g_\alpha\star h\) (Definition 2.7)}{The potential g\_\textbackslash alpha\textbackslash star h (Definition 2.7)}}\label{the-potential-g_alphastar-h-definition-2.7}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~7, Section 2.2, the convolution \(g_\alpha\star f\) (AI paraphrase)}

For any \(1\leq p\leq\infty\) and \(f\in L^p(\mathbb R^d)\), the convolution \(g_\alpha\star f\) belongs to \(L^p(\mathbb R^d)\) by Young's inequality: \[\|g_\alpha\star f\|_{L^p(\mathbb R^d)}\leq \|g_\alpha\|_{L^1(\mathbb R^d)}\|f\|_{L^p(\mathbb R^d)}.\]
\end{sourcequote}

The Bessel potential \texttt{g\_α\ \ensuremath{\star}\ h\ ∈\ {[}0,\ ∞{]}} of a nonnegative function \texttt{h} (Definition 2.7), as an extended-real (lower Lebesgue) integral, so that it takes the value \texttt{∞} where the integral diverges; with the convention \texttt{g\_\allowbreak{}0\ \ensuremath{\star}\ h\ =\ h}.

\textbf{Definition} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}nonneg\allowbreak{}Potential}). The Bessel potential \(g_{α} \ensuremath{\star} h ∈ [0, ∞]\) of a nonnegative function \(h\) (Definition 2.7), as an extended-real (lower Lebesgue) integral, so that it takes the value \(∞\) where the integral diverges; with the convention \(g_0 \ensuremath{\star} h = h\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/NonnegPotential.lean}{WeakPathwiseIto/Bessel/NonnegPotential.lean}}\par\smallskip

\subsection{Basic facts about nonnegative potentials}\label{basic-facts-about-nonnegative-potentials}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Definition 2.7 (AI paraphrase)}

\textbf{Definition 2.7 (Bessel capacity).} Given \(1\leq p<\infty\) and \(\alpha>0\), the Bessel \((\alpha,p)\)-capacity of a subset \(E\subset\mathbb R^d\) is \[B_{\alpha,p}(E):=\inf\{\,\|h\|_{L^p}^p:\, g_\alpha\star h\geq 1_E,\; h\geq 0\,\}.\] A subset \(E\) with \(B_{\alpha,p}(E)=0\) is termed \((\alpha,p)\)-polar.
\end{sourcequote}

Shared low-level lemmas about \texttt{Bessel\allowbreak{}Space.\allowbreak{}nonneg\allowbreak{}Potential} (Definition 2.7), factored out of \texttt{Appendix.\allowbreak{}Lemma\allowbreak{}A1Steps} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}const\_\allowbreak{}mul}) and \texttt{Bessel.\allowbreak{}Theorem29Steps} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}superlevel\_\allowbreak{}le}).

\textbf{Theorem} (\texttt{Bessel\allowbreak{}Space.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}const\_\allowbreak{}mul}). Positive homogeneity of the potential: \(g_{α} \ensuremath{\star} (c h) = c (g_{α} \ensuremath{\star} h)\) for \(c ≥ 0\), \(α ≠ 0\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/NonnegPotentialBasic.lean}{WeakPathwiseIto/Bessel/NonnegPotentialBasic.lean}}\par\smallskip

\subsection{Bessel capacity (Definition 2.7)}\label{bessel-capacity-definition-2.7}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Definition 2.7 (AI paraphrase)}

\textbf{Definition 2.7 (Bessel capacity).} Given \(1\leq p<\infty\) and \(\alpha>0\), the Bessel \((\alpha,p)\)-capacity of a subset \(E\subset\mathbb R^d\) is \[B_{\alpha,p}(E):=\inf\{\,\|h\|_{L^p}^p:\, g_\alpha\star h\geq 1_E,\; h\geq 0\,\}.\] A subset \(E\) with \(B_{\alpha,p}(E)=0\) is termed \((\alpha,p)\)-polar.
\end{sourcequote}

The Bessel \texttt{(α,\ p)}-capacity (Definition 2.7): \texttt{B\_\{α,p\}(E)\ :=\ inf\ \{\ensuremath{\Vert}h\ensuremath{\Vert}\_p\^{}p\ :\ g\_α\ \ensuremath{\star}\ h\ ≥\ 1\_E,\ h\ ≥\ 0\}}, over measurable \texttt{h\ ≥\ 0} (elements of \texttt{L\^{}p}), with \texttt{g\_α\ \ensuremath{\star}\ h\ ∈\ {[}0,\ ∞{]}} the extended-real potential \texttt{Bessel\allowbreak{}Space.\allowbreak{}nonneg\allowbreak{}Potential}.

\textbf{Alignment notes.} The paper cites ``{[}AM71{]}'' for the comparison of exceptional classes that would include \(p=1\); Adams--Meyers--Ziemer (1973) treat only \(p>1\). The comparison \(B_{1,2}(A)\le Q\cdot B_{2,1}(A)\) is proved from {[}AM73{]} at \(p=2\) together with Meyers (1970) and Fubini duality. Statement unchanged; reference changed.

\textbf{Definition} (\texttt{bessel\allowbreak{}Capacity}). The Bessel \((α, p)\)-capacity (Definition 2.7): \(B_{α,p}(E) := \inf  \{\ensuremath{\Vert}h\ensuremath{\Vert}_p^p : g_{α} \ensuremath{\star} h ≥ 1_E, h ≥ 0\}\), over measurable \(h ≥ 0\) (elements of \(L^p\)), with \(g_{α} \ensuremath{\star} h ∈ [0, ∞]\) computed as a \([0,\infty]\)-valued integral.

\textbf{Definition} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}Is\allowbreak{}Null}). A set \(S\subsetℝ^d\) is \((α,p)\)-null (polar for the Bessel capacity) if \(B_{α,p}(S) = 0\) (Definition 2.7).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}mono\_\allowbreak{}ae}). For \(α ≠ 0\) the potential \(g_{α} \ensuremath{\star} h ∈ [0, ∞]\) is monotone under a.e. inequality of \(h\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}rpow\_\allowbreak{}eq}). For \(0<p<\infty\) and measurable \(h\): \(\|h\|_p^p = \int|h|^p\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}to\allowbreak{}Real\_\allowbreak{}eq\_\allowbreak{}zero}). If \(p\in\{0,\infty\}\) (so that the exponent \(p\) in \(\|h\|_p^p\) is read as \(0\)), then \(B_{α,p}(S)\ge1\) for every \(S\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}rpow\_\allowbreak{}le\_\allowbreak{}tsum}). For \(q>0\) and \(a_n\in[0,\infty]\): \((\sup_na_n)^q\le\sum_na_n^q\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}feasible\_\allowbreak{}lt}). Below any \(c > B_{α,p}(E)\) there is an admissible \(h\).

\textbf{Definition} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}sup\allowbreak{}Fn}). The admissible function \(\sup _n h_n\), taken as \(1\) on the (null) set where the supremum is \(∞\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}sup\allowbreak{}Fn\_\allowbreak{}props}). \(\sup _n h_n\) is measurable, nonnegative, dominates each \(h_n\) where finite, and \(|\sup _n h_n|^q ≤ ∑_n h_n^q\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}i\allowbreak{}Union\_\allowbreak{}le}). Countable subadditivity of the Bessel capacity {[}Fuk93{]}.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}Is\allowbreak{}Null.\allowbreak{}i\allowbreak{}Union}). A countable union of \((α, p)\)-polar sets is \((α, p)\)-polar.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}slice\_\allowbreak{}le}). Monotonicity of the subordination integrand in \(|z|\): if \(|w|\le|z|\) and \(δ>0\), then \(e^{-π|z|^2/δ}e^{-δ/(4π)}δ^{(α-d)/2}/δ \le e^{-π|w|^2/δ}e^{-δ/(4π)}δ^{(α-d)/2}/δ\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lower\allowbreak{}Semicontinuous\_\allowbreak{}bessel\allowbreak{}Kernel}). For \(α>0\), the Bessel kernel \(z\mapsto g_{α}(z)\in[0,\infty]\) is lower semicontinuous.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lower\allowbreak{}Semicontinuous\_\allowbreak{}nonneg\allowbreak{}Potential}). For \(α>0\) and Borel \(h\ge0\), the potential \(g_{α}\star h\) is lower semicontinuous.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Gδ\_\allowbreak{}is\allowbreak{}Null}). A \((1,2)\)-null set lies in a \((1,2)\)-null \(G_{δ}\) set (\(\{g_1 \ensuremath{\star} h > 1 - ε\}\) is open for feasible \(h\)).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}mono}). The Bessel capacity is monotone: \(S\subset T\) implies \(B_{α,p}(S)\le B_{α,p}(T)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}one\_\allowbreak{}ge\_\allowbreak{}rpow}). There is \(c_0>0\) with \(c_0|z|^{1-d}\le g_1(z)\) for all \(0<|z|\le2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}le}). For \(d\ge3\) there is \(C>0\) such that every closed ball of radius \(0<r\le1\) has \(B_{1,2}(\bar B(c,r))\le Cr^{d-2}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}cover\_\allowbreak{}of\_\allowbreak{}hausdorff\_\allowbreak{}null}). If \(s>0\) and \(\mathcal H^s(S)=0\), then for every \(ε>0\) there are balls \(\bar B(c_n,r_n)\) with \(0<r_n\le1\) covering \(S\) and \(\sum_nr_n^s<ε\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}one\_\allowbreak{}two\_\allowbreak{}of\_\allowbreak{}hausdorff}). For \(d\ge3\), a set of zero \((d-2)\)-dimensional Hausdorff measure is \((1,2)\)-null.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}two\_\allowbreak{}le\_\allowbreak{}zero}). For \(d\le1\), \(g_2(x)\le g_2(0)\) for every \(x\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}eq\_\allowbreak{}empty\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Null\_\allowbreak{}two\_\allowbreak{}one\_\allowbreak{}low}). For \(d\le1\), the only \((2,1)\)-null set is the empty set.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}empty\_\allowbreak{}two}). The empty set is \((α,2)\)-null for every \(α\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}exp\_\allowbreak{}slice\_\allowbreak{}rpow}). For \(δ,q>0\): \(\int_{ℝ^d}\left(e^{-π|x|^2/δ}\right)^q dx = (δ/q)^{d/2}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}profile\_\allowbreak{}rpow\_\allowbreak{}lt\_\allowbreak{}top}). For \(d\le2\) and \(q\ge1\): \(\int_0^{\infty} e^{-δ/(4π)}δ^{(2-d)/2}δ^{-1}(δ/q)^{d/(2q)}\,dδ<\infty\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}two\_\allowbreak{}rpow\_\allowbreak{}lt\_\allowbreak{}top}). For \(d\le2\) and \(q\ge1\), \(g_2\in L^q(ℝ^d)\): \(\int g_2^q<\infty\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}two\_\allowbreak{}le\_\allowbreak{}holder}). Hölder's inequality for the potential: for \(p>1\) with conjugate exponent \(p'\) and Borel \(h\), \((g_2\star h)(x)\le\|g_2\|_{p'}\,\|h^+\|_p\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}eq\_\allowbreak{}empty\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Null\_\allowbreak{}two\_\allowbreak{}p\_\allowbreak{}low}). For \(d\le2\) and \(p>1\), the only \((2,p)\)-null set is the empty set (since \(g_2\in L^{p'}\), potentials are bounded).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}one\_\allowbreak{}two\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}p\_\allowbreak{}low}). For \(d\le2\) and \(p>1\), every \((2,p)\)-null set is \((1,2)\)-null.

\textbf{Definition} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}measure\allowbreak{}Potential}). The potential of a measure, \((g_{β} \ensuremath{\star} μ)(z) = ∫ g_{β}(z - y) dμ(y) ∈ [0, ∞]\) ({[}AM71{]} §1).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}Ioo\_\allowbreak{}beta\_\allowbreak{}half}). \(\int_0^1t^{-1/2}(1-t)^{-1/2}\,dt = π\) (the Beta integral \(B(1/2,1/2)\)).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}Ioo\_\allowbreak{}rpow\_\allowbreak{}neg\_\allowbreak{}half\_\allowbreak{}mul\_\allowbreak{}sub}). For \(s>0\): \(\int_0^sa^{-1/2}(s-a)^{-1/2}\,da = π\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}Ioi\_\allowbreak{}rpow\_\allowbreak{}neg\_\allowbreak{}half\_\allowbreak{}mul\_\allowbreak{}comp\_\allowbreak{}add}). For Borel \(F\ge0\) on \(ℝ\): \(\int_0^{\infty}\int_0^{\infty} a^{-1/2}b^{-1/2}F(a+b)\,db\,da = π\int_0^{\infty} F(s)\,ds\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}exp\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}sub}). Gaussian convolution: for \(a,b>0\) and \(x\inℝ^d\), \(\int e^{-π|x-y|^2/a}e^{-π|y|^2/b}\,dy = (ab/(a+b))^{d/2}e^{-π|x|^2/(a+b)}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}slice}). For \(α>0\) and \(x\ne0\), the subordination integrand \(δ\mapsto e^{-π|x|^2/δ}e^{-δ/(4π)}δ^{(α-d)/2}/δ\) is integrable on \((0,\infty)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}conv\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}ne}). Semigroup property of Bessel kernels: \(g_1\star g_1 = g_2\) at every \(x\ne0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}mass\_\allowbreak{}le\_\allowbreak{}mul\_\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}two\_\allowbreak{}one}). If \(ν\) is a finite measure carried by \(L\) and \(\int g_2(x-y)\,dν(x)\le M<\infty\) for a.e. \(y\), then \(ν(ℝ^d)\le M\,B_{2,1}(L)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}norm\_\allowbreak{}le}). For \(α>0\), \(g_{α}\) is radially nonincreasing: if \(z\ne0\) and \(|z|\le|w|\), then \(g_{α}(w)\le g_{α}(z)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}reflect\_\allowbreak{}le}). Reflection inequality: let \(α>0\), \(e\) a unit vector, \(c\inℝ\), and let \(f\ge0\) be Borel with \(f(R y)\le f(y)\) for a.e. \(y\) in the half-space \(⟨y,e⟩\ge c\), where \(R\) is the reflection in the hyperplane \(⟨y,e⟩=c\). Then \((g_{α}\star f)(Rx)\le(g_{α}\star f)(x)\) for every \(x\) with \(⟨x,e⟩\ge c\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}cone\_\allowbreak{}partition}). \(ℝ^d\) is a finite disjoint union of Borel cones \(C_1,\dots,C_N\) such that \(|z-y|\le|z|\) whenever \(y,z\in C_i\) and \(|y|\le|z|\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}measure\allowbreak{}Potential\_\allowbreak{}reflect\_\allowbreak{}le}). If the finite measure \(ν\) is carried by the half-space \(⟨w,e⟩\ge c\) (\(|e|=1\)), then \((g_1\starν)(Ry)\le(g_1\starν)(y)\) for a.e. \(y\) in that half-space, \(R\) being the reflection in its boundary.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}potential\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}nearer}). If \(ν\)-a.e. point \(w\) is at least as close to \(x'\) as to \(x\), then \(\int g_1(x-z)(g_1\starν)(z)\,dz\le\int g_1(x'-z)(g_1\starν)(z)\,dz\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}le\_\allowbreak{}max\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}closure}). If \(|z-y|\le|z|\) for all \(y,z\in C\) with \(|y|\le|z|\), then \(|z-y|\le\max(|y|,|z|)\) for all \(y,z\) in the closure of \(C\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}potential\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}on\_\allowbreak{}support}). Maximum principle for the mutual energy: there is \(Q\) such that for every finite measure \(ν\) and \(M\), if \(\int g_1(x-z)(g_1\starν)(z)\,dz\le M\) for all \(x\) in the support of \(ν\), then the same integral is at most \(QM\) for every \(x\inℝ^d\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}continuous\allowbreak{}At\_\allowbreak{}bessel\allowbreak{}Kernel}). For \(α>0\), \(g_{α}\) is continuous at every \(x\ne0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}le}). For \(α>0\) there is \(Q<\infty\) such that \(\int_{B(0,|w|)}g_{α}\le Q|w|^dg_{α}(w)\) for all \(0<|w|\le1\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}norm\_\allowbreak{}le\_\allowbreak{}two\_\allowbreak{}mul}). For \(α>0\) there is \(Q>0\) with \(g_{α}(y)\le Q\,g_{α}(w)\) whenever \(y,w\ne0\), \(|w|\le1\) and \(|w|\le2|y|\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}norm}). For \(α>0\) there is \(Q>0\) with \(g_{α}(y)\le Q\,g_{α}(w)\) whenever \(|w|\ge1\) and \(|w-y|\le1/2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}smul\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}le}). Let \(α>0\) and \(Γ\subset B(0,1)\) Borel of positive measure. There is \(Q<\infty\) such that for \(0<ε\le1/4\) and \(w\ne0\): \(\int_{εΓ}g_{α}(w+h)\,dh\le Q\,|εΓ|\,g_{α}(w)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}smul\_\allowbreak{}bessel\allowbreak{}Kernel}). Let \(α>0\), \(Γ\subset B(0,1)\) Borel of positive measure, and \(w\ne0\). Then the averages \(|εΓ|^{-1}\int_{εΓ}g_{α}(w+h)\,dh\to g_{α}(w)\) as \(ε\downarrow0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}lintegral\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}of\_\allowbreak{}ae}). For \(α>0\), Borel \(f\ge0\) and open \(U\): if \((g_{α}\star f)(x)\ge1\) for a.e. \(x\in U\), then it holds for every \(x\in U\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}tendsto\_\allowbreak{}probability\allowbreak{}Measure\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Compact}). Prokhorov on a compact set: every sequence of probability measures carried by a compact \(L\) has a subsequence converging weakly to a probability measure carried by \(L\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}energy\_\allowbreak{}le\_\allowbreak{}liminf}). For \(β>0\), the energy \(ν\mapsto\int(g_{β}\starν)^2\) is weakly lower semicontinuous on probability measures: if \(ν_n\toμ\) then \(\int(g_{β}\starμ)^2\le\liminf_n\int(g_{β}\starν_n)^2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}probability\allowbreak{}Measure\_\allowbreak{}energy\_\allowbreak{}lt\_\allowbreak{}top}). For \(β>0\) and a compact \(L\) of positive Lebesgue measure, there is a probability measure carried by \(L\) with finite energy \(\int(g_{β}\starν)^2<\infty\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}energy\_\allowbreak{}le\_\allowbreak{}lintegral\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Min}). Variational inequality for an energy minimizer: if \(μ\) minimizes \(\int(g_{β}\starν)^2\) among probability measures carried by \(L\) and has finite energy \(W\), then \(W\le\int(g_{β}\starμ)(g_{β}\starν)\) for every probability measure \(ν\) carried by \(L\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}le\_\allowbreak{}lintegral\_\allowbreak{}ae\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Min}). For an energy minimizer \(μ\) on a compact \(L\) with finite energy \(W\): \(\int g_{β}(x-z)(g_{β}\starμ)(z)\,dz\ge W\) for a.e. \(x\in L\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}support\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Min}). For an energy minimizer \(μ\) on \(L\) with finite energy \(W\): \(\int g_{β}(x-z)(g_{β}\starμ)(z)\,dz\le W\) for every \(x\) in the support of \(μ\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}equilibrium}). Equilibrium measure: for \(β>0\) and compact \(L\) of positive measure there are a probability measure \(μ\) carried by \(L\) and \(0<W<\infty\) with energy \(\int(g_{β}\starμ)^2 = W\), mutual potential \(\ge W\) a.e. on \(L\) and \(\le W\) on the support of \(μ\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}ae\_\allowbreak{}measure\_\allowbreak{}singleton\_\allowbreak{}eq\_\allowbreak{}zero}). For \(d\ge1\) and a finite measure \(ν\), \(ν(\{y\})=0\) for Lebesgue-a.e. \(y\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}volume\_\allowbreak{}univ\_\allowbreak{}dim\_\allowbreak{}zero}). The Lebesgue measure of \(ℝ^0\) (a point) is \(1\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}dim\_\allowbreak{}zero}). In dimension \(0\), \(g_{α}\equiv1\) for \(α>0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}empty\_\allowbreak{}two}). \(B_{α,2}(\emptyset)=0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}two\_\allowbreak{}eq}). If \(ν\) is finite and \(d=0\) or \(ν(\{y\})=0\), then \(\int g_2(x-y)\,dν(x) = \int g_1(y-z)(g_1\starν)(z)\,dz\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}one\_\allowbreak{}two\_\allowbreak{}le\_\allowbreak{}two\_\allowbreak{}one}). There is \(Q\) such that \(B_{1,2}(G)\le Q\,B_{2,1}(\bar G)\) for every bounded open \(G\subsetℝ^d\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}one\_\allowbreak{}two\_\allowbreak{}superlevel\_\allowbreak{}le}). Chebyshev for capacity: for Borel \(h\ge0\) and \(0<a<\infty\), \(B_{1,2}(\{g_1\star h\ge a\})\le a^{-2}\|h\|_2^2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}sub\_\allowbreak{}sq\_\allowbreak{}add\_\allowbreak{}four\_\allowbreak{}mul\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}midpoint\_\allowbreak{}sq}). Parallelogram law in \(L^2\): \(\|u-v\|_2^2 + 4\|(u+v)/2\|_2^2 = 2\|u\|_2^2 + 2\|v\|_2^2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}test\_\allowbreak{}functions\_\allowbreak{}cauchy}). If \((G_j)\) is increasing with \(\sup_jB_{1,2}(G_j)<\infty\), there are admissible test functions \(h_j\ge0\) for \(G_j\) (i.e.~\(g_1\star h_j\ge1\) on \(G_j\)) with \(\|h_j\|_2^2\le B_{1,2}(G_j)+1/(j+1)\), and \((h_j)\) is Cauchy in \(L^2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}fast\_\allowbreak{}limit}). A Cauchy sequence of nonnegative Borel functions in \(L^2\) has a Borel limit \(f\ge0\) and a subsequence with \(\|h_{φ(k)}-f\|_2\le4^{-k}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}exceptional\_\allowbreak{}le}). If \(\|u_k\|_2\le4^{-k}\), then \(B_{1,2}\left(\bigcup_{k\ge K}\{g_1\star|u_k|\ge2^{-k}\}\right)\le\sum_k4^{-(k+K)}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}potential\_\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}exceptional}). In the setting of the monotone limit construction, if \(x\in\bigcup_jG_j\) lies outside the exceptional set \(\bigcup_{k\ge K}\{g_1\star|h_{φ(k)}-f|\ge2^{-k}\}\), then \((g_1\star f)(x)\ge1\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}one\_\allowbreak{}two\_\allowbreak{}i\allowbreak{}Union\_\allowbreak{}of\_\allowbreak{}monotone}). Continuity from below of the \((1,2)\)-capacity: for an increasing sequence of sets \(G_j\), \(B_{1,2}(\bigcup_jG_j) = \sup_jB_{1,2}(G_j)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Open\_\allowbreak{}superset\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Null\_\allowbreak{}two\_\allowbreak{}one}). Every \((2,1)\)-null set \(S\) is contained, for each \(ε>0\), in an open set \(G\) with \(B_{2,1}(G)\leε\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}exhaustion}). Every open \(G\subsetℝ^d\) is the increasing union of bounded open sets \(K_j\) with \(\bar K_j\subset G\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}Is\allowbreak{}Null.\allowbreak{}one\_\allowbreak{}two\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}one}). Inclusion of exceptional classes {[}AM71, Thm. 1{]}, as used in Lemma A.1: every \((2,1)\)-null set is \((1,2)\)-null.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}two\_\allowbreak{}le\_\allowbreak{}rpow}). For \(d\ge3\) there is \(C>0\) with \(g_2(z)\le C|z|^{2-d}\) for all \(z\ne0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}far\_\allowbreak{}le}). For \(d\ge3\) and \(p>1\) there is \(A<\infty\) such that for all Borel \(f\ge0\) and \(x\): \(\int_{|x-y|>1}g_2(x-y)f(y)\,dy\le A\|f\|_p\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}le\_\allowbreak{}holder}). Hölder on a ball: for \(p>1\) and Borel \(f\ge0\), \(\int_{\bar B(x,r)}f\le|\bar B(x,r)|^{1-1/p}\left(\int_{\bar B(x,r)}f^p\right)^{1/p}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}lintegral\_\allowbreak{}potential\_\allowbreak{}two\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}balls}). For \(d\ge3\) and \(p>1\) there are \(K,A<\infty\) such that for Borel \(f\ge0\), \(x\) and \(\ensuremath{\eta}\): if \(\int_{\bar B(x,2^{-k})}f^p\le \ensuremath{\eta}\,2^{-k(d-2)}\) for every \(k\), then \((g_2\star f)(x)\le K\ensuremath{\eta}^{1/p}+A\|f\|_p\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}disjoint\_\allowbreak{}cover}). Vitali-type covering: if each \(x\in S\) has a radius \(0<r(x)\le R\) with \(\ensuremath{\eta}\,r(x)^s\le\int_{\bar B(x,r(x))}F\), then there is a countable \(u\subset S\) such that the balls \(\bar B(x,5r(x))\), \(x\in u\), cover \(S\) and \(\ensuremath{\eta}\sum_{x\in u}r(x)^s\le\int F\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}hausdorff\allowbreak{}Measure\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}covers}). If \(s>0\) and for all \(ε,R>0\) the set \(S\) is covered by countably many balls \(\bar B(x,\ensuremath{\rho}(x))\) with \(\ensuremath{\rho}(x)\le R\) and \(\sum \ensuremath{\rho}(x)^s\leε\), then \(\mathcal H^s(S) = 0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}hausdorff\_\allowbreak{}null\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}p}). For \(d\ge3\) and \(p>1\), every \((2,p)\)-null set has zero \((d-2)\)-dimensional Hausdorff measure (capacity--content comparison, cf.~{[}AM71{]}).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}Is\allowbreak{}Null.\allowbreak{}one\_\allowbreak{}two\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}p}). Inclusion of exceptional classes {[}AM71, Thm. 1{]}, as used in the proof of Corollary 5.3: for \(p>1\), every \((2,p)\)-null set is \((1,2)\)-null.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/BesselCapacity.lean}{WeakPathwiseIto/Bessel/BesselCapacity.lean}}

\subsection{Canonical Wiener space}\label{canonical-wiener-space}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Section 2.2, canonical Wiener space (AI paraphrase)}

Let \(\Omega:=C([0,T],\mathbb R^d)\) be canonical path space, let \(B\) be the coordinate process on \(\Omega\), and let \(\mathbb P_x\) denote the Wiener measure for Brownian motion started at \(x\in\mathbb R^d\).
\end{sourcequote}

The canonical path space \texttt{Ω\ :=\ C({[}0,\ T{]},\ ℝ\^{}d)} of Section 2.2, with its Borel σ-algebra.

\textbf{Abbreviation} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space}). The canonical path space \(Ω := C([0, T], ℝ^d)\) of Section 2.2, with its Borel σ-algebra.

\textbf{Definition} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}B}). The canonical coordinate process \(B(t)(ω) := ω(t)\) for \(t ∈ [0, T]\) (and \(0\) off \([0, T]\)).

\textbf{Definition} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}path}). The path \(t ↦ B(t)(ω)\), as a path \(ℝ → ℝ^d\) for the pathwise theory along partitions of \([0, T]\).

\textbf{Definition} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}of\allowbreak{}Coords}). The element \(t ↦ x + ∑_i W^i(t) e_i\) of \(Ω\) built from \(d\) continuous real paths \(W^i\).

\textbf{Definition} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}Is\allowbreak{}Law}). \(P\) is the law of \(d\)-dimensional Brownian motion started at \(x\), on \(Ω\): the image of a probability \(Q\) under \(ω' ↦ (t ↦ x + ∑_i W^i_t(ω') e_i)\) for independent real Brownian motions \(W^1, …, W^d\) with continuous paths.

\textbf{Definition} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}P}). The law \(\mathbb P_x\) of Brownian motion started at \(x\) on the canonical space \(Ω = C([0, T], ℝ^d)\) (Section 2.2): the law on \(Ω\) of \(t\mapsto x+W_t\) for a standard \(d\)-dimensional Brownian motion \(W\); such a measure exists and is unique.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/CanonicalWienerSpace.lean}{WeakPathwiseIto/Bessel/CanonicalWienerSpace.lean}}\par\smallskip

\subsection{Theorem 2.6: proof steps}\label{theorem-2.6-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Theorem 2.6 (AI paraphrase)}

\textbf{Theorem 2.6 ({[}Ste70{]}).} For every integer \(k\geq 1\) and every \(1<p<\infty\), the Bessel potential space and Sobolev space coincide: \[\mathcal L_k^p(\mathbb R^d)=W^{k,p}(\mathbb R^d),\] meaning that a function lies in \(\mathcal L_k^p(\mathbb R^d)\) if and only if it lies in \(W^{k,p}(\mathbb R^d)\), with equivalent norms \(\|\cdot\|_{\mathcal L_k^p(\mathbb R^d)}\) and \(\|\cdot\|_{W^{k,p}(\mathbb R^d)}\).
\end{sourcequote}

\texttt{\ensuremath{\mathcal{L}}\^{}p\_k(ℝ\^{}d)\ =\ W\^{}\{k,p\}(ℝ\^{}d)} for integers \texttt{k\ ≥\ 1}, \texttt{1\ \textless{}\ p\ \textless{}\ ∞}, with equivalent norms.

Stein's route (Ch. V §3.2--3.3, using Ch. II §§2--4 and Ch. III §1): * T1 kernel facts: \texttt{\ensuremath{\Vert}g\_\allowbreak{}α\ensuremath{\Vert}\_\allowbreak{}1\ =\ 1}, \texttt{g\_α\ \ensuremath{\star}\ g\_β\ =\ g\_\{α+β\}}, injectivity of \texttt{f\ ↦\ g\_\allowbreak{}α\ \ensuremath{\star}\ f} on \texttt{L\^{}p}, so \texttt{\ensuremath{\Vert}g\_α\ \ensuremath{\star}\ f\ensuremath{\Vert}\_\{\ensuremath{\mathcal{L}}\^{}p\_α\}\ =\ \ensuremath{\Vert}f\ensuremath{\Vert}\_p}. * T2 Riesz transforms \texttt{R\_j\ f\ =\ c\_d\ p.v.\ ∫\ y\_j\ /\ \textbar{}y\textbar{}\^{}\{d+1\}\ f(x\ -\ y)\ dy}: Fourier multiplier \texttt{-i\ ξ\_j\ /\ \textbar{}ξ\textbar{}} (our convention \texttt{\ensuremath{\hat{f}}(ξ)\ =\ ∫\ e\^{}\{-2πi⟨x,ξ⟩\}\ f}), \texttt{L\textsuperscript{2}} bound, kernel regularity, weak type \texttt{(1,1)} (Calder\'{o}n--Zygmund decomposition), Marcinkiewicz interpolation, duality, \texttt{L\^{}p} boundedness for \texttt{1\ \textless{}\ p\ \textless{}\ ∞} (Ch. II §4, Theorem 3 of Ch. II §3). * T3 Stein's lemma (Ch. V §3.2): \texttt{(4π\textsuperscript{2}\textbar{}ξ\textbar{}\textsuperscript{2}/(1\ +\ 4π\textsuperscript{2}\textbar{}ξ\textbar{}\textsuperscript{2}))\^{}\{1/2\}\ =\ 1\ -\ ∑\_\{m\ ≥\ 1\}\ A\_m\ (1\ +\ 4π\textsuperscript{2}\textbar{}ξ\textbar{}\textsuperscript{2})\^{}\{-m\}} with \texttt{A\_\allowbreak{}m\ ≥\ 0}, \texttt{∑\ A\_\allowbreak{}m\ =\ 1} (binomial series of \texttt{√(1\ -\ t)}), so \texttt{T\ f\ :=\ f\ -\ ∑\ A\_m\ g\_\{2m\}\ \ensuremath{\star}\ f} is bounded on \texttt{L\^{}p} with that multiplier. * T4 \texttt{\ensuremath{\mathcal{L}}\^{}p\_1\ \ensuremath{\subset}\ W\^{}\{1,p\}}: \texttt{∂\_\allowbreak{}j\ (g\_\allowbreak{}1\ \ensuremath{\star}\ f)\ =\ -R\_\allowbreak{}j\ (T\ f)}. * T5 \texttt{W\^{}\{1,p\}\ \ensuremath{\subset}\ \ensuremath{\mathcal{L}}\^{}p\_1}: \texttt{F\ =\ g\_\allowbreak{}1\ \ensuremath{\star}\ f}, \texttt{f\ =\ g\_\allowbreak{}1\ \ensuremath{\star}\ F\ +\ ∑\_\allowbreak{}j\ R\_\allowbreak{}j\ T\ (∂\_\allowbreak{}j\ F)}. * T6 induction on \texttt{k} through \texttt{g\_\{k+1\}\ =\ g\_1\ \ensuremath{\star}\ g\_k} and \texttt{∂\_\allowbreak{}j\ (g\_\allowbreak{}1\ \ensuremath{\star}\ F)\ =\ g\_\allowbreak{}1\ \ensuremath{\star}\ ∂\_\allowbreak{}j\ F}. * T7 the dimension \texttt{d\ =\ 0} (trivial: \texttt{g\_\allowbreak{}α\ =\ δ}, \texttt{W\^{}\{k,p\}\ =\ L\^{}p}) and assembly. This route does not need the Mikhlin--Hörmander multiplier result. All steps T1--T7 are proved (no \texttt{sorry}; \texttt{\#print\ axioms} shows only \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.\allowbreak{}sound}).

\textbf{Definition} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Transform}). For \(j<d\), the \(j\)-th Riesz transform \(R_jf(x) = c_d\,\mathrm{p.v.}\int\frac{y_j}{|y|^{d+1}}f(x-y)\,dy\), \(c_d = Γ(\frac{d+1}2)/π^{(d+1)/2}\) ({[}Ste70, Ch. III{]}).

\textbf{Definition} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}stein\allowbreak{}Coeff}). The coefficients \(a_m\ge0\) of the binomial series \(1-\sqrt{1-t} = \sum_m a_m t^m\), used in Stein's operator.

\textbf{Definition} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}stein\allowbreak{}Operator}). Stein's operator \(Tf(x) = \sum_m a_m\,(g_{2m}\star f)(x)\) ({[}Ste70, Ch. V §3{]}), with the binomial coefficients \(a_m\) of \(1-\sqrt{1-t} = \sum_ma_mt^m\); its Fourier multiplier is \(2π|ξ|(1+4π^2|ξ|^2)^{-1/2}\) and \(∂_j(g_1\star f) = -R_j(Tf)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}bessel\allowbreak{}Kernel}). For \(α>0\), \(\int g_{α} = 1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}bessel\allowbreak{}Kernel}). For \(α>0\), \(\|g_{α}\|_1 = 1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}fourier\_\allowbreak{}eq\_\allowbreak{}zero}). An integrable function whose Fourier transform vanishes identically is zero almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fourier\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}bessel\allowbreak{}Kernel}). For \(α>0\): \(\hat g_{α}(ξ) = (1+4π^2|ξ|^2)^{-α/2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}conv\_\allowbreak{}eq}). The complexification of the real convolution \(\int g_{α}(x-y)g_{β}(y)\,dy\) is the complex convolution \(g_{β}\star g_{α}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}conv}). Semigroup property: for \(α,β>0\), \(g_{α}\star g_{β} = g_{α+β}\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}eq\_\allowbreak{}convolution}). For \(α\ne0\) the Bessel potential \(g_{α}\star f\) is the convolution of \(g_{α}\) with \(f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}ae\_\allowbreak{}convolution\allowbreak{}Exists\allowbreak{}At\_\allowbreak{}of\_\allowbreak{}mem\allowbreak{}Lp}). If \(K\in L^1\) and \(F\in L^p\) with \(p\ge1\), then the convolution integral \((K\star F)(x)\) exists for almost every \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}potential}). For \(α,β>0\), \(p\ge1\) and \(f\in L^p\): \(g_{α}\star(g_{β}\star f) = g_{α+β}\star f\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fourier\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}exp}). The Fourier transform is \(\hat g(ξ) = \int e^{-2πi⟨x,ξ⟩}g(x)\,dx\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}potential\_\allowbreak{}eq\_\allowbreak{}convolution}). For \(α\ne0\), the complexified potential \(g_{α}\star f\) is the complex convolution of \(g_{α}\) and \(f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fourier\_\allowbreak{}potential}). For \(α>0\) and integrable \(f\): \(\widehat{g_{α}\star f}(ξ) = (1+4π^2|ξ|^2)^{-α/2}\hat f(ξ)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}schwartz\_\allowbreak{}tendsto}). Schwartz functions are dense in \(L^p\), \(1\le p<\infty\): for \(f\in L^p\) there are Schwartz \(φ_n\) with \(\|φ_n-f\|_p\to0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}sub\_\allowbreak{}ae}). For \(α>0\), \(p\ge1\) and \(f,f'\in L^p\): \(g_{α}\star f - g_{α}\star f' = g_{α}\star(f-f')\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}potential\_\allowbreak{}mul\_\allowbreak{}holder}). For \(α>0\), conjugate exponents \(p,q\), \(f\in L^p\) and \(χ\in L^q\): \(\int(g_{α}\star f)χ = \int g_{α}(z)\int f(w)χ(w+z)\,dw\,dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}potential\_\allowbreak{}mul\_\allowbreak{}schwartz}). Symmetry of the potential: for \(α>0\), \(p>1\), \(h\in L^p\) and Schwartz \(φ\), \(\int(g_{α}\star h)φ = \int h\,(g_{α}\star φ)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}schwartz\_\allowbreak{}potential\_\allowbreak{}eq}). For \(α>0\), every Schwartz function \(ψ\) is a potential \(ψ = g_{α}\star φ\) of a Schwartz function \(φ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}injective}). Injectivity of the potential: for \(α>0\), \(p>1\) and \(f,f'\in L^p\), if \(g_{α}\star f = g_{α}\star f'\) a.e. then \(f = f'\) a.e.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}norm\_\allowbreak{}potential}). For \(α>0\), \(p>1\), \(f\in L^p\) and \(F = g_{α}\star f\) a.e.: \(\|F\|_{\ensuremath{\mathcal{L}}^p_{α}} = \|f\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}eq\_\allowbreak{}mul}). For \(j<d\) and \(r\inℝ\): \(z_j/|z|^r = z_j\,(|z|^2)^{-r/2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}has\allowbreak{}F\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}riesz\allowbreak{}Kernel}). For \(y\ne0\), the kernel \(z\mapsto z_j/|z|^r\) is differentiable at \(y\) with derivative \(v\mapsto y_j\cdot(-r)(|y|^2)^{-r/2-1}⟨y,v⟩ + (|y|^2)^{-r/2}v_j\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}bounds}). For \(d\ge1\) and \(j<d\) there is \(C\) such that for \(y\ne0\) the Riesz kernel \(K_j(y) = y_j/|y|^{d+1}\) satisfies \(|K_j(y)|\le C|y|^{-d}\) and \(|\ensuremath{\nabla}K_j(y)|\le C|y|^{-d-1}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}neg}). The Riesz kernel is odd: \(K_j(-y) = -K_j(y)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}schwartz\_\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}le}). A Schwartz function is Lipschitz with constant its seminorm \(p_{0,1}(f)\): \(|f(a)-f(b)|\le p_{0,1}(f)\,|a-b|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}measurable\_\allowbreak{}riesz\allowbreak{}Kernel}). The Riesz kernel \(y\mapsto y_j/|y|^{d+1}\) is Borel.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}riesz\allowbreak{}Odd}). For \(d\ge1\), Schwartz \(f\) and \(x\): \(y\mapsto K_j(y)\,\frac{f(x-y)-f(x+y)}2\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}eq\_\allowbreak{}half}). For \(ε>0\), the truncated Riesz integral \(\int_{|y|\geε}K_j(y)f(x-y)\,dy\) equals \(\int_{|y|\geε}K_j(y)\frac{f(x-y)-f(x+y)}2\,dy\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}riesz\allowbreak{}Truncation}). For \(d\ge1\) and Schwartz \(f\), the truncated Riesz integrals \(c_d\int_{|y|\geε}K_j(y)f(x-y)\,dy\) converge as \(ε\downarrow0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}eq\_\allowbreak{}odd}). For Schwartz \(f\): \(R_jf(x) = c_d\int K_j(y)\frac{f(x-y)-f(x+y)}2\,dy\) (absolutely convergent).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}norm\_\allowbreak{}riesz\allowbreak{}Odd\_\allowbreak{}le}). For \(d\ge1\) and Schwartz \(f\) there is \(C\ge0\) such that \(\left|K_j(y)\frac{f(x-y)-f(x+y)}2\right|\) is bounded by \(C\,p_{0,1}(f)|y|^{1-d}\) on the unit ball and by an integrable tail outside it, uniformly in \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}prod\_\allowbreak{}riesz\allowbreak{}Odd}). For Schwartz \(f,g\), \((x,y)\mapsto g(x)K_j(y)\frac{f(x-y)-f(x+y)}2\) is integrable on \(ℝ^d\timesℝ^d\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}odd\_\allowbreak{}translate}). For Schwartz \(f,g\) and \(y\): \(\int g(x)\frac{f(x-y)-f(x+y)}2\,dx = -\int f(x)\frac{g(x-y)-g(x+y)}2\,dx\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}mul}). Antisymmetry of Riesz transforms: for Schwartz \(f,g\), \(\int(R_jf)g = -\int f\,(R_jg)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}prod\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Odd}). For Schwartz \(f\), \(ξ\) and \(R\), the function \((x,y)\mapsto e^{-2πi⟨x,ξ⟩}K_j(y)\frac{f(x-y)-f(x+y)}2\) restricted to \(|x|<R\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Transform}). For Schwartz \(f\): \(\int_{B(0,R)}e^{-2πi⟨x,ξ⟩}R_jf(x)\,dx = c_d\int K_j(y)\int_{B(0,R)}e^{-2πi⟨x,ξ⟩}\frac{f(x-y)-f(x+y)}2\,dx\,dy\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}odd}). For Schwartz \(f\): \(\int_{B(0,R)}e^{-2πi⟨x,ξ⟩}\frac{f(x-y)-f(x+y)}2\,dx\to-i\sin(2π⟨y,ξ⟩)\hat f(ξ)\) as \(R\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}sin\_\allowbreak{}eq\_\allowbreak{}sphere}). Polar coordinates: \(\int_{B(0,M)}K_j(y)\sin(2π⟨y,ξ⟩)\,dy = \int_{S^{d-1}}ω_j\int_0^M\sin(2πr⟨ω,ξ⟩)\,\frac{dr}r\,dσ(ω)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}eq}). \(\int_0^X\sin u\,e^{-ut}\,du = \frac{1-e^{-Xt}(t\sin X+\cos X)}{1+t^2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}Ioi\_\allowbreak{}sin\_\allowbreak{}mul\_\allowbreak{}exp}). For \(u>0\): \(\int_0^{\infty}\sin u\,e^{-ut}\,dt = \sin u/u\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}div\_\allowbreak{}eq\_\allowbreak{}Ioi}). For \(X\ge0\): \(\int_0^X\frac{\sin u}u\,du = \int_0^{\infty}\frac{1-e^{-Xt}(t\sin X+\cos X)}{1+t^2}\,dt\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}Ioi\_\allowbreak{}sin\_\allowbreak{}exp}). \(\int_0^{\infty}\frac{1-e^{-Xt}(t\sin X+\cos X)}{1+t^2}\,dt\toπ/2\) as \(X\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}div}). The Dirichlet integral: \(\int_0^X\frac{\sin u}u\,du\toπ/2\) as \(X\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}continuous\_\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}div}). The sine integral \(X\mapsto\int_0^X\frac{\sin u}u\,du\) is continuous.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}mul\_\allowbreak{}div\_\allowbreak{}eq}). \(\int_0^M\frac{\sin(ar)}r\,dr = \int_0^{aM}\frac{\sin u}u\,du\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}div\_\allowbreak{}neg}). The sine integral is odd: \(\int_0^{-X}\frac{\sin u}u\,du = -\int_0^X\frac{\sin u}u\,du\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}bound\_\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}div}). The sine integral is bounded: there is \(C\) with \(\left|\int_0^X\frac{\sin u}u\,du\right|\le C\) for all \(X\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}sin\_\allowbreak{}mul\_\allowbreak{}div}). For \(a\inℝ\): \(\int_0^M\frac{\sin(ar)}r\,dr\to\frac{π}2\operatorname{sign}(a)\) as \(M\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}abs\_\allowbreak{}mul\_\allowbreak{}gaussian}). \(\int_{ℝ}|t|\,e^{-πt^2}\,dt = 1/π\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}Ioi\_\allowbreak{}pow\_\allowbreak{}mul\_\allowbreak{}gaussian}). For \(d\ge1\): \(\int_0^{\infty} y^{d-1}\,y\,e^{-πy^2}\,dy = Γ(\frac{d+1}2)/(2π^{(d+1)/2})\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}measurable\_\allowbreak{}sign\_\allowbreak{}real}). The sign function \(ℝ\toℝ\) is Borel.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mul\_\allowbreak{}sign\_\allowbreak{}real}). For \(t\inℝ\): \(t\operatorname{sign}(t) = |t|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}abs\_\allowbreak{}coord\_\allowbreak{}gaussian}). For \(d\ge1\): \(\int_{ℝ^d}|x_0|\,e^{-π|x|^2}\,dx = 1/π\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}abs\_\allowbreak{}inner\_\allowbreak{}gaussian}). For \(d\ge1\) and \(ξ\inℝ^d\): \(\int|⟨x,ξ⟩|\,e^{-π|x|^2}\,dx = |ξ|/π\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}inner\_\allowbreak{}sign\_\allowbreak{}gaussian\_\allowbreak{}eq\_\allowbreak{}zero}). If \(⟨v,ξ⟩=0\), then \(\int⟨x,v⟩\operatorname{sign}⟨x,ξ⟩\,e^{-π|x|^2}\,dx = 0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}norm\_\allowbreak{}mul\_\allowbreak{}gaussian}). For \(d\ge1\), \(x\mapsto|x|e^{-π|x|^2}\) is integrable on \(ℝ^d\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}coord\_\allowbreak{}sign\_\allowbreak{}gaussian}). For \(d\ge1\) and \(ξ\ne0\): \(\int x_j\operatorname{sign}⟨x,ξ⟩\,e^{-π|x|^2}\,dx = ξ_j/(π|ξ|)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}homogeneous\_\allowbreak{}polar}). Polar coordinates for a radial factor times a \(0\)-homogeneous factor: if \(h(rx) = h(x)\) for \(r>0\), then \(\int f(|x|)h(x)\,dx = \left(\int_{S^{d-1}}h\,dσ\right)\int_0^{\infty} y^{d-1}f(y)\,dy\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}sphere\_\allowbreak{}coord\_\allowbreak{}sign}). For \(d\ge1\) and \(ξ\ne0\): \(c_d\int_{S^{d-1}}ω_j\,\frac{π}2\operatorname{sign}⟨ω,ξ⟩\,dσ(ω) = ξ_j/|ξ|\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}sin}). For \(d\ge1\) and \(ξ\ne0\): \(c_d\int_{B(0,M)}K_j(y)\sin(2π⟨y,ξ⟩)\,dy\to ξ_j/|ξ|\) as \(M\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}mul\_\allowbreak{}inner}). For Schwartz \(f\), \(ξ\) and \(R\), the function \(y\mapsto K_j(y)\int_{B(0,R)}e^{-2πi⟨x,ξ⟩}\frac{f(x-y)-f(x+y)}2\,dx\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}sin}). For \(d\ge1\), \(y\mapsto K_j(y)\sin(2π⟨y,ξ⟩)\) is integrable on every ball \(B(0,R)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}mul\_\allowbreak{}pow\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}schwartz}). For Schwartz \(f\), \(|f(x - y) - f(x + y)| |x|^{d+1} ≤ A |y|\) when \(|y| ≤ 1 ≤ |x|/2\) (mean value theorem on \(\bar{B}(x, 1)\) and the decay \(|w|^{d+1} |Df(w)| ≤ C\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}compl\_\allowbreak{}ball\_\allowbreak{}inv\_\allowbreak{}pow}). The tail \(∫_{|x| ≥ R} |x|^{-(d+1)} dx → 0\) (dominated by \(2^{d+1} (1 + |x|)^{-(d+1)}\) for \(R ≥ 1\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}enorm\_\allowbreak{}ball\_\allowbreak{}odd\_\allowbreak{}sub\_\allowbreak{}le}). Since the full integral equals the limit \(-i\sin(2π⟨y,ξ⟩)\hat f(ξ)\), the error \(|J_R(y) + i\sin(2π⟨y,ξ⟩)\hat f(ξ)|\) is at most the tail of the integral outside \(B(0,R)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}one\_\allowbreak{}riesz\_\allowbreak{}odd}). The part \(|y| < 1\): \(∫_{B_1} |K_j(y)| ∫_{|x| ≥ R} |f(x - y) - f(x + y)| dx dy → 0\), bounded by \((∫_{B_1} |K_j| A |y|) \cdot  ∫_{|x| ≥ R} |x|^{-(d+1)}\) for \(R ≥ 2\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}compl\_\allowbreak{}shell\_\allowbreak{}le}). Inner shell bound \(∫_{|y| < R, |y - w| ≥ R} |y|^{-d} dy ≤ |B_1| ((R / (R - |w|))^d - 1)\) for \(|w| < R\), since the region lies in \(B(0, R) \ B(0, R - |w|)\) where \(|y|^{-d} ≤ (R - |w|)^{-d}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}shift\_\allowbreak{}far}). For \(g, |z|^d g ∈ L^{1}\), \(∫_{1 ≤ |y| < R} |y|^{-d} ∫_{|x| ≥ R} |g(x - y)| dx dy → 0\), by Tonelli, the inner shell bound, a volume bound otherwise, and dominated convergence.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}inner\_\allowbreak{}sub}). For Schwartz \(f\) and \(ξ\ne0\): \(\int_{B(0,R)}K_j(y)\left(J_R(y) + i\sin(2π⟨y,ξ⟩)\hat f(ξ)\right)dy\to0\) as \(R\to\infty\), where \(J_R(y) = \int_{B(0,R)}e^{-2πi⟨x,ξ⟩}\frac{f(x-y)-f(x+y)}2\,dx\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}lintegral\_\allowbreak{}compl\_\allowbreak{}ball\_\allowbreak{}shell\_\allowbreak{}le}). For \(R>0\) and \(w\): \(\int_{|y|\ge R,\,|y-w|<R}|y|^{-d}\,dy\le|B(0,1)|\left((1+|w|/R)^d-1\right)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}compl\_\allowbreak{}ball\_\allowbreak{}shift}). If \(g\) and \(|z|^dg\) are integrable, then \(\int_{|y|\ge R}|y|^{-d}\int_{B(0,R)}|g(x-y)|\,dx\,dy\to0\) as \(R\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}compl\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}inner}). For Schwartz \(f\) and \(ξ\ne0\): \(\int_{|y|\ge R}K_j(y)\,J_R(y)\,dy\to0\) as \(R\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}sub\_\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}split}). For measurable \(B\), if \(kJ\) is integrable and \(ks\) is integrable on \(B\), then \(\int kJ - \int_Bks = \int_Bk(J-s) + \int_{B^c}kJ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}riesz\_\allowbreak{}ball\_\allowbreak{}sub}). For Schwartz \(f\) and \(ξ\ne0\): \(c_d\int K_j(y)J_R(y)\,dy - c_d\int_{B(0,R)}K_j(y)(-i\sin(2π⟨y,ξ⟩))\hat f(ξ)\,dy\to0\) as \(R\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fourier\_\allowbreak{}riesz\allowbreak{}Transform}). Fourier transform of the Riesz transform: for Schwartz \(f\) and \(ξ\ne0\), \(\int_{B(0,R)}e^{-2πi⟨x,ξ⟩}R_jf(x)\,dx\to-i\frac{ξ_j}{|ξ|}\hat f(ξ)\) as \(R\to\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}bound\_\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}sin}). \(|∫_{B_M} y_j / |y|^{d+1} \sin (2π⟨y,ξ⟩) dy|\) is bounded uniformly in \(M\) and \(ξ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}odd\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}fourier}). Fourier inversion for the odd difference: \((f(x - y) - f(x + y)) / 2 = ∫ e^{2πi⟨ξ,x⟩} (-i \sin (2π⟨y,ξ⟩)) \hat{f}(ξ) dξ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Odd\_\allowbreak{}eq\_\allowbreak{}fourier}). On a ball, \(∫_{B_M} K_j(y) (f(x - y) - f(x + y)) / 2 dy = ∫ e^{2πi⟨ξ,x⟩} (-i ∫_{B_M} K_j(y) \sin (2π⟨y,ξ⟩) dy) \hat{f}(ξ) dξ\) (Fubini, \(|K_j \sin | \ensuremath{\lesssim} |ξ| |y|^{1-d}\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}fourier}). \(R_j f(x) = ∫ e^{2πi⟨ξ,x⟩} (-i ξ_j / |ξ|) \hat{f}(ξ) dξ\) for Schwartz \(f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}conj\_\allowbreak{}mul\_\allowbreak{}fourier\allowbreak{}Inv}). For integrable \(h\) and Schwartz \(φ\), \(∫ \operatorname{conj}(φ) 𝓕⁻ h = ∫ \operatorname{conj}(𝓕 φ) h\) (Fubini).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}conj\_\allowbreak{}mul\_\allowbreak{}fourier\allowbreak{}Inv\_\allowbreak{}L2}). For \(h ∈ L^{2}\) and Schwartz \(φ\), \(∫ \operatorname{conj}(φ) 𝓕⁻ h = ∫ \operatorname{conj}(𝓕 φ) h\) with the \(L^{2}\) inverse Fourier transform (Plancherel: \(𝓕\) preserves the \(L^{2}\) inner product and agrees with Schwartz \(𝓕\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fourier\allowbreak{}Inv\_\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}L2}). For \(h ∈ L^{1} ∩ L^{2}\) the inverse Fourier integral agrees a.e. with the \(L^{2}\) inverse Fourier transform.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}two\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}le}). For Schwartz \(f\): \(\|R_jf\|_2\le\|f\|_2\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}fourier}). The truncation \(c_d ∫_{|y| ≥ r} K_j(y) f(x - y) dy\) is the inverse Fourier integral of \(-i (ξ_j/|ξ| - c_d ∫_{B_r} K_j(y) \sin (2π⟨y,ξ⟩) dy) \hat{f}(ξ)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}two\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}fourier\_\allowbreak{}multiplier}). If \(g = 𝓕⁻(μ \hat{f})\) pointwise for a measurable multiplier with \(|μ| ≤ A\), then \(\ensuremath{\Vert}g\ensuremath{\Vert}_2 ≤ A \ensuremath{\Vert}f\ensuremath{\Vert}_2\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}two\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}le}). The truncations \(c_d ∫_{|y| ≥ r} K_j(y) f(x - y) dy\) are bounded on \(L^{2}\) uniformly in \(r\) for Schwartz \(f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}truncation}). The truncated kernel \(K_j 1_{|y| ≥ r}\) is in \(L^{2}\) (\(|K_j(y)| ≤ C |y|^{-d}\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}mul\_\allowbreak{}sub\_\allowbreak{}and\_\allowbreak{}enorm\_\allowbreak{}le}). For \(a, h ∈ L^{2}\), \(y ↦ a(y) h(x - y)\) is integrable and \(|∫ a(y) h(x - y) dy| ≤ \ensuremath{\Vert}a\ensuremath{\Vert}_2 \ensuremath{\Vert}h\ensuremath{\Vert}_2\) (Hölder).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}two\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}le\_\allowbreak{}mem\allowbreak{}Lp}). The uniform \(L^{2}\) bound for the truncations extends from Schwartz functions to all real \(g ∈ L^{2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}abs\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}sub\_\allowbreak{}le}). Smoothness of the Riesz kernel: \(|K_j(z') - K_j(z)| ≤ C_{1} |z' - z| |z|^{-d-1}\) when \(2|z' - z| ≤ |z|\) (mean value theorem on \(\bar{B}(z, |z|/2)\) and \(|\ensuremath{\nabla}K_j(w)| ≤ C |w|^{-d-1}\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}vol\_\allowbreak{}eq\_\allowbreak{}mul\_\allowbreak{}dist\_\allowbreak{}pow}). The Carleson volume function on \(ℝ^d\) is \(\operatorname{vol}(x, y) = V |x - y|^d\) with \(V = |B(0, 1)| > 0\) (Haar scaling of balls).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Two\allowbreak{}Sided\allowbreak{}Kernel\_\allowbreak{}riesz}). For all sufficiently large \(a\), the Riesz kernel \(k(x,y) = c_d(x-y)_j/|x-y|^{d+1}\) is a two-sided Calder\'{o}n--Zygmund kernel, with size and smoothness constant \(2^{a^3}\) relative to the volume function \(V|x-y|^d\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}cz\allowbreak{}Operator\_\allowbreak{}riesz\_\allowbreak{}of\allowbreak{}Real}). For real \(g ∈ L^{2}\), Carleson's truncated operator \(∫_{B(x,r)\textsuperscript{c}} k(x, y) g(y) dy\) of the Riesz kernel is well defined and equals the truncation \(c_d ∫_{|z| ≥ r} K_j(z) g(x - z) dz\) (\(z = x - y\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}has\allowbreak{}Bounded\allowbreak{}Strong\allowbreak{}Type\_\allowbreak{}cz\allowbreak{}Operator\_\allowbreak{}riesz}). The strong \((2,2)\) hypothesis of the Calder\'{o}n--Zygmund weak \((1,1)\) theorem for the Riesz kernel: the truncated Riesz operators are bounded on \(L^2\) uniformly in the truncation, treated through their real and imaginary parts.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}weak\allowbreak{}Type\_\allowbreak{}one\_\allowbreak{}riesz\allowbreak{}Truncation}). Weak type \((1,1)\) of the truncated Riesz operators, uniformly in \(r > 0\), on bounded real data with finite-measure support (the Calder\'{o}n--Zygmund weak \((1,1)\) theorem, with doubling constant \(2^d\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}weak\_\allowbreak{}bound\_\allowbreak{}of\_\allowbreak{}tendsto}). Weak-type bounds pass to pointwise limits: if \(F_n → G\) pointwise and \(t μ\{|F_n| > t\} ≤ B\) for all \(n\), then \(t μ\{|G| > t\} ≤ B\) (\(\{|G| > t\} ⊆ \ensuremath{\bigcup}_M ⋂_{n ≥ M} \{|F_n| > t\}\), continuity from below).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}weak\allowbreak{}Type\_\allowbreak{}one\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}schwartz}). Weak type \((1,1)\) of the truncated Riesz operators on Schwartz \(f\), uniformly in \(r>0\) (apply the bounded-data estimate to \(f\,1_{B(0,N+1)}\) and let \(N\to\infty\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}weak\allowbreak{}Type\_\allowbreak{}one\_\allowbreak{}riesz\allowbreak{}Transform}). Weak type \((1,1)\) of the Riesz transform on Schwartz functions: there is \(C\) with \(t\,|\{|R_jf|>t\}|\le C\|f\|_1\) for all Schwartz \(f\) and \(t>0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}riesz\allowbreak{}Truncation}). For \(r > 0\) and \(g ∈ L^{1} ∪ L^{2}\), \(z ↦ K_j(z) g(x - z)\) is integrable on \(\{|z| ≥ r\}\), so the truncated operator is additive on \(L^{1} ∪ L^{2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}aestrongly\allowbreak{}Measurable\_\allowbreak{}riesz\allowbreak{}Truncation}). The truncated Riesz operator maps a.e.-strongly measurable \(g\) to an a.e.-strongly measurable function (replace \(g\) by a measurable version, \(z ↦ x - z\) preserves volume; Fubini measurability).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}weak\allowbreak{}Type\_\allowbreak{}one\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}L1}). Weak type \((1,1)\) of the truncated Riesz operators on all of \(L^1\), uniformly in \(r>0\) (from bounded finitely supported data by cutoff and dominated convergence).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}lt\_\allowbreak{}two}). \(L^p\) bound of the truncated Riesz operators for \(1 < p < 2\), uniformly in \(r > 0\), by Marcinkiewicz interpolation between weak type \((1,1)\) and strong type \((2,2)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}two}). For \(d\ge1\) and \(1<p\le2\) there is \(C\) with \(\|R_jf\|_p\le C\|f\|_p\) for all Schwartz \(f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}abs\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}le\_\allowbreak{}const}). For Schwartz \(f\), the Riesz transform \(R_jf\) is bounded.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}le}). For Schwartz \(f\) and \(p ≥ 2\), \(R_j f ∈ L^p\): \(R_j f ∈ L^{2}\) and is bounded, so it equals its truncation at height \(B\), which is in \(L^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}enorm\_\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}le}). Hölder for real integrals, \(\ensuremath{\Vert}∫ u v\ensuremath{\Vert} ≤ \ensuremath{\Vert}u\ensuremath{\Vert}_P \ensuremath{\Vert}v\ensuremath{\Vert}_Q\) for conjugate \(P, Q\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}dual}). Norming function. If \(h ∈ L^p\), \(1 < p < ∞\), and \(\ensuremath{\Vert}∫ h G\ensuremath{\Vert} ≤ M \ensuremath{\Vert}G\ensuremath{\Vert}_{p'}\) for all \(G ∈ L^{p'}\), then \(\ensuremath{\Vert}h\ensuremath{\Vert}_p ≤ M\). Test against \(G = |h|^{p-2} h\), so \(h G = |h|^p\) and \(\ensuremath{\Vert}G\ensuremath{\Vert}_{p'} = \ensuremath{\Vert}h\ensuremath{\Vert}_p^{p-1}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}enorm\_\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}schwartz}). Density extension. If \(h\in L^P\) and \(|\int hg|\le M\|g\|_Q\) for every Schwartz \(g\) (\(P,Q\) conjugate, \(1\le Q<\infty\)), the same bound holds for every \(G\in L^Q\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}le}). For \(d\ge1\) and \(p\ge2\) there is \(C\) with \(\|R_jf\|_p\le C\|f\|_p\) for all Schwartz \(f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}mul}). Adjointness of the truncations on \(L^{1}\): \(∫ (T_r f) g = -∫ f (T_r g)\) for integrable \(f, g\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}le}). For \(g ∈ L^{1} ∩ L^{2}\), \(r > 0\) and \(p ≥ 2\), the truncation \(T_r g\) lies in \(L^p\): it is in \(L^{2}\) and bounded by \(c_d C r^{-d} \ensuremath{\Vert}g\ensuremath{\Vert}_{1}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}lt}). For \(p>2\), the truncated Riesz operators are bounded in \(L^p\) on \(g\in L^1\cap L^2\), uniformly in \(r>0\) (by duality and adjointness from the bound for \(p'<2\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}le}). \(L^p\) bound of the truncations for every \(1 < p < ∞\), uniformly in \(r > 0\), on \(L^{1} ∩ L^{2} ∩ L^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}global\allowbreak{}Maximal\allowbreak{}Function\_\allowbreak{}le}). The uncentred Hardy-Littlewood maximal function is bounded on \(L^p(ℝ^d)\) for \(1 < p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}cotlar\_\allowbreak{}riesz\allowbreak{}Truncation}). Cotlar's inequality for the Riesz truncations of a real bounded finitely supported \(g\) (Cotlar's estimate from Calder\'{o}n--Zygmund theory).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}cotlar\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}ball}). Nontangential Cotlar bound: for \(r < R\) and \(x' ∈ B(x, R)\), \(\ensuremath{\Vert}T_R g x'\ensuremath{\Vert}\textsubscript{e} ≤ 4 M(T_r g) x + C M g x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}measurable\_\allowbreak{}nontangential\allowbreak{}Sup}). The nontangential supremum \(x ↦ \sup_{R > r, x' ∈ B(x, R)} \ensuremath{\Vert}φ R x'\ensuremath{\Vert}\textsubscript{e}\) is lower semicontinuous, hence measurable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}nontangential\allowbreak{}Sup\_\allowbreak{}le}). The nontangential maximal truncation \(\sup_{R > r, x' ∈ B(x, R)} \ensuremath{\Vert}T_R g x'\ensuremath{\Vert}\textsubscript{e}\) is bounded on \(L^p\), uniformly in \(r > 0\), for real bounded finitely supported \(g\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}riesz\allowbreak{}Kernel\_\allowbreak{}truncation}). The truncated kernel \(K_j 1_{|y| ≥ r}\) is in \(L^q\) for every \(1 < q < ∞\) (\(|K_j(y)| ≤ C |y|^{-d}\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}mem\allowbreak{}Lp}). For \(f ∈ L^p\), \(1 < p\), the truncated integral at every \(x\) converges absolutely and is bounded by \(\ensuremath{\Vert}K_j 1_{|y| ≥ r}\ensuremath{\Vert}_{p'} \ensuremath{\Vert}f\ensuremath{\Vert}_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}le\_\allowbreak{}liminf\_\allowbreak{}ennreal}). Fatou's lemma for \(L^p\) norms of \([0,\infty]\)-valued functions: \(F ≤ \liminf  G_n\) pointwise gives \(\ensuremath{\Vert}F\ensuremath{\Vert}_p ≤ \liminf  \ensuremath{\Vert}G_n\ensuremath{\Vert}_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}nontangential\allowbreak{}Sup\_\allowbreak{}le\_\allowbreak{}mem\allowbreak{}Lp}). The nontangential maximal truncation is bounded on \(L^p\), uniformly in \(r > 0\), for every real \(f ∈ L^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}volume\_\allowbreak{}maximal\allowbreak{}Truncation\_\allowbreak{}gt\_\allowbreak{}le}). Weak-type bound for the maximal truncation \(T_* f = \sup_{R > 0} \ensuremath{\Vert}T_R f\ensuremath{\Vert}\textsubscript{e}\) of real \(f ∈ L^p\): \(|\{T_* f > t\}| ≤ (C \ensuremath{\Vert}f\ensuremath{\Vert}_p / t)^p\) (\(r = 1/(n+1)\), continuity from below, Chebyshev).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}approx}). A real function that is uniformly within every \(δ > 0\) of some convergent function along a nontrivial filter converges (Cauchy criterion; the Banach-principle step).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}ae\_\allowbreak{}exists\_\allowbreak{}tendsto\_\allowbreak{}riesz\allowbreak{}Truncation}). For real \(f ∈ L^p\), \(1 < p\), the truncations \(T_{ε} f(x)\) converge as \(ε → 0⁺\) for a.e. \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}riesz\allowbreak{}Transform}). M. Riesz's theorem: for \(d\ge1\) and \(p>1\) there is \(C\) such that for every \(f\in L^p\), \(R_jf\in L^p\) and \(\|R_jf\|_p\le C\|f\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}add}). For \(f,g\in L^p\), \(p>1\): \(R_j(f+g) = R_jf + R_jg\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}stein\allowbreak{}Coeff\_\allowbreak{}nonneg}). Each Stein coefficient is nonnegative: \(a_m\ge0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}ring\_\allowbreak{}choose\_\allowbreak{}mul\_\allowbreak{}succ}). For real \(r\) and \(m\in\mathbb N\): \((m+1)\binom r{m+1} = \binom rm(r-m)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}choose\_\allowbreak{}half\_\allowbreak{}mul\_\allowbreak{}neg\_\allowbreak{}one\_\allowbreak{}pow}). \(\binom{1/2}m(-1)^m = [m=0] - a_m\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}has\allowbreak{}Sum\_\allowbreak{}stein\allowbreak{}Coeff\_\allowbreak{}mul\_\allowbreak{}pow}). For \(0\le t<1\): \(\sum_ma_mt^m = 1-\sqrt{1-t}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}sqrt\_\allowbreak{}one\_\allowbreak{}sub\_\allowbreak{}eq}). For \(t\in[0,1]\): \(\sqrt{1-t} = 1-\sum_ma_mt^m\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}has\allowbreak{}Sum\_\allowbreak{}stein\allowbreak{}Coeff}). \(\sum_ma_m = 1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}potential\_\allowbreak{}two\_\allowbreak{}mul}). For \(m\in\mathbb N\), \(p\ge1\) and \(f\in L^p\): \(g_{2m}\star f\in L^p\) and \(\|g_{2m}\star f\|_p\le\|f\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}tsum\_\allowbreak{}stein}). For \(p\ge1\) and \(f\in L^p\): \(\sum_ma_m\,g_{2m}\star f\in L^p\) with norm at most \(\|f\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}stein\allowbreak{}Operator\_\allowbreak{}le}). For \(p\ge1\) and \(f\in L^p\): \(Tf\in L^p\) and \(\|Tf\|_p\le2\|f\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}sqrt\_\allowbreak{}one\_\allowbreak{}sub\_\allowbreak{}inv\_\allowbreak{}eq}). For \(ξ\inℝ\): \(\sqrt{1-(1+4π^2ξ^2)^{-1}} = 2π|ξ|(1+4π^2ξ^2)^{-1/2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fourier\_\allowbreak{}stein\allowbreak{}Operator}). For integrable \(f\): \(\widehat{Tf}(ξ) = 2π|ξ|(1+4π^2|ξ|^2)^{-1/2}\hat f(ξ)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}riesz\allowbreak{}Odd\_\allowbreak{}of\_\allowbreak{}lipschitz}). For a continuous integrable \(M\)-Lipschitz \(f\) (not only Schwartz): the odd part \(K_j(y) (f(x - y) - f(x + y)) / 2\) is integrable on \(ℝ^d\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}riesz\allowbreak{}Truncation\_\allowbreak{}eq\_\allowbreak{}half\_\allowbreak{}of\_\allowbreak{}integrable}). For integrable \(f\): the truncated integral equals the truncated integral of the odd part.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}eq\_\allowbreak{}odd\_\allowbreak{}of\_\allowbreak{}lipschitz}). For a continuous integrable \(M\)-Lipschitz \(f\): \(R_j f(x) = c_d ∫ K_j(y) (f(x - y) - f(x + y)) / 2 dy\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}odd\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}fourier\_\allowbreak{}of\_\allowbreak{}integrable}). For a continuous integrable \(f\) with integrable \(\hat{f}\): \((f(x - y) - f(x + y)) / 2 = ∫ e^{2πi⟨ξ,x⟩} (-i \sin (2π⟨y,ξ⟩)) \hat{f}(ξ) dξ\) (Fourier inversion).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}riesz\allowbreak{}Odd\_\allowbreak{}eq\_\allowbreak{}fourier\_\allowbreak{}of\_\allowbreak{}integrable}). The ball identity \(\int_{B_M}K_j(y)\frac{f(x-y)-f(x+y)}2\,dy = \int e^{2πi⟨ξ,x⟩}\big(-i\int_{B_M}K_j(y)\sin(2π⟨y,ξ⟩)\,dy\big)\hat f(ξ)\,dξ\) holds for every continuous integrable \(f\) with \(\hat f\) continuous and \(\hat f\), \(|ξ|\hat f\) integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}fourier\_\allowbreak{}of\_\allowbreak{}lipschitz}). For a continuous integrable Lipschitz \(f\) with \(\hat{f}\) continuous and \(\hat{f}\), \(|ξ| \hat{f}\) integrable: \(R_j f(x) = ∫ e^{2πi⟨ξ,x⟩} (-i ξ_j / |ξ|) \hat{f}(ξ) dξ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}norm\_\allowbreak{}potential\_\allowbreak{}sub\_\allowbreak{}le}). For \(α > 0\) the potential \(g_{α} \ensuremath{\star} f\) of a continuous \(M\)-Lipschitz \(f\) bounded by \(S\) is \(M\)-Lipschitz and bounded by \(S\) (\(g_{α} ≥ 0\), \(∫ g_{α} = 1\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}norm\_\allowbreak{}stein\allowbreak{}Operator\_\allowbreak{}sub\_\allowbreak{}le}). For a continuous \(M\)-Lipschitz \(f\) bounded by \(S\), \(T f\) is \(2M\)-Lipschitz.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}stein\allowbreak{}Operator\_\allowbreak{}eq}). For Schwartz \(f\), \(R_j (T f)(x) = ∫ e^{2πi⟨ξ,x⟩} (-i ξ_j / |ξ|) 2π|ξ| (1 + 4π^{2}|ξ|^{2})^{-1/2} \hat{f}(ξ) dξ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fourier\_\allowbreak{}fderiv\_\allowbreak{}basis\allowbreak{}Vec}). For Schwartz \(f\): \(\widehat{∂_jf}(ξ) = 2πiξ_j\hat f(ξ)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fderiv\_\allowbreak{}potential\_\allowbreak{}schwartz}). For \(α > 0\) and Schwartz \(f\), \(∂_j (g_{α} \ensuremath{\star} f) = g_{α} \ensuremath{\star} ∂_j f\) pointwise (differentiation under the integral, dominated by \(g_{α} \ensuremath{\Vert}Df\ensuremath{\Vert}_{∞}\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}potential\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}fourier}). For \(α > 0\) and Schwartz \(h\), \(g_{α} \ensuremath{\star} h (x) = ∫ e^{2πi⟨ξ,x⟩} (1 + 4π^{2}|ξ|^{2})^{-α/2} \hat{h}(ξ) dξ\) pointwise.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fderiv\_\allowbreak{}potential\_\allowbreak{}one\_\allowbreak{}schwartz}). For \(d\ge1\) and Schwartz \(f\): \(∂_j(g_1\star f)(x) = -R_j(Tf)(x)\) for every \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm}). If \(1\le q<\infty\), \(w_n\to h\) in \(L^q\) (all locally integrable) and \(ψ\) is continuous with compact support, then \(\int w_nψ\to\int hψ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}of\_\allowbreak{}tendsto}). Closedness of weak derivatives: if \(v_n = ∂^{α}u_n\) weakly, \(u_n\to f\) and \(v_n\to g\) in \(L^p\) (\(p\ge1\)), then \(g = ∂^{α}f\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}single\_\allowbreak{}of\_\allowbreak{}cont\allowbreak{}Diff}). For \(u\in C^1(ℝ^d)\), the classical partial derivative \(∂_iu\) is a weak derivative of \(u\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}cont\allowbreak{}Diff\_\allowbreak{}potential\_\allowbreak{}schwartz}). For \(α > 0\) and Schwartz \(f\), \(g_{α} \ensuremath{\star} f\) is \(C^{1}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}potential\_\allowbreak{}one\_\allowbreak{}schwartz}). For \(d\ge1\) and Schwartz \(φ\): \(∂_j(g_1\starφ) = -R_j(Tφ)\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}sub\_\allowbreak{}ae}). For \(f,g\in L^p\), \(p>1\): \(R_jf - R_jg = R_j(f-g)\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}ae\_\allowbreak{}summable\_\allowbreak{}stein}). For \(p\ge1\) and \(f\in L^p\), the Stein series \(\sum_ma_m(g_{2m}\star f)(x)\) converges for almost every \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}stein\allowbreak{}Operator\_\allowbreak{}sub\_\allowbreak{}ae}). For \(f,g\in L^p\), \(p\ge1\): \(Tf - Tg = T(f-g)\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}potential\_\allowbreak{}one}). For \(d\ge1\), \(p>1\) and \(f\in L^p\): \(∂_j(g_1\star f) = -R_j(Tf)\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}congr\_\allowbreak{}ae\_\allowbreak{}left}). If \(g = ∂^{α}f\) weakly and \(f' = f\) a.e., then \(g = ∂^{α}f'\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}one\_\allowbreak{}of\_\allowbreak{}bessel}). First half of Theorem 2.6 for \(k=1\): for \(p>1\) there is \(C\) such that every \(F\in\ensuremath{\mathcal{L}}^p_1\) lies in \(W^{1,p}\) with \(\|F\|_{W^{1,p}}\le C\|F\|_{\ensuremath{\mathcal{L}}^p_1}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}mul\_\allowbreak{}test\allowbreak{}Deriv}). For locally integrable \(f\) and a smooth compactly supported \(φ\): \(f\,∂^{α}φ\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}add}). Weak derivatives add: if \(g = ∂^{α}f\) and \(g' = ∂^{α}f'\) weakly, then \(g+g' = ∂^{α}(f+f')\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}le}). Triangle inequality for the Sobolev norm: for \(p\ge1\), \(\|f-h\|_{W^{k,p}}\le\|f-g\|_{W^{k,p}}+\|g-h\|_{W^{k,p}}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}neg}). If \(g = ∂^{α}f\) weakly then \(-g = ∂^{α}(-f)\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mollify\_\allowbreak{}eq\_\allowbreak{}convolution}). The mollification \(x\mapsto\int f(y)ψ(x-y)\,dy\) is the convolution \(f\starψ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}cont\allowbreak{}Diff\_\allowbreak{}mollify}). For locally integrable \(f\) and smooth compactly supported \(ψ\), \(f\starψ\) is smooth.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support\_\allowbreak{}mollify}). If \(f\) and \(ψ\) have compact support, so does \(f\starψ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}zero\_\allowbreak{}self}). A locally integrable \(f\) is its own weak derivative of order \(0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}fderiv\_\allowbreak{}mollify\_\allowbreak{}single}). If \(g = ∂_if\) weakly and \(ψ\) is smooth with compact support, then \(∂_i(f\starψ)(x) = (g\starψ)(x)\) for every \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}mollify}). For \(|α|\le1\): if \(g = ∂^{α}f\) weakly and \(ψ\) is smooth with compact support, then \(g\starψ = ∂^{α}(f\starψ)\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mollify\_\allowbreak{}eq\_\allowbreak{}swap}). \(\int h(y)ψ(x-y)\,dy = (ψ\star h)(x)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mollify\_\allowbreak{}of\_\allowbreak{}continuous}). For \(p\ge1\), continuous compactly supported \(h\) and an approximate identity \(ψ_n\ge0\) with \(\intψ_n = 1\) and support in \(B(0,1/(n+1))\): \(\|h\starψ_n-h\|_p\to0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}mul\_\allowbreak{}shift}). For locally integrable \(h\) and continuous compactly supported \(ψ\): \(y\mapsto h(y)ψ(x-y)\) is integrable for every \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}enorm\_\allowbreak{}mollify\_\allowbreak{}rpow\_\allowbreak{}le}). Jensen for mollification: if \(p\ge1\), \(ψ\ge0\) continuous integrable with \(\intψ=1\), then \(|(h\starψ)(x)|^p\le\int|h(y)|^pψ(x-y)\,dy\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}lintegral\_\allowbreak{}lintegral\_\allowbreak{}mul\_\allowbreak{}shift}). For measurable \(F\ge0\) and a probability density \(ψ\): \(\int\int F(y)ψ(x-y)\,dy\,dx = \int F\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mollify\_\allowbreak{}le}). For \(p\ge1\), \(h\in L^p\) and a continuous compactly supported probability density \(ψ\): \(\|h\starψ\|_p\le\|h\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mollify}). For \(p\ge1\), \(h\in L^p\) and an approximate identity \((ψ_n)\) shrinking to \(0\): \(\|h\starψ_n-h\|_p\to0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integrable\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support}). For locally integrable \(f\) and continuous compactly supported \(k\): \(fk\) is integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}smooth\_\allowbreak{}mul\_\allowbreak{}single}). Product rule: if \(g = ∂_if\) weakly and \(\ensuremath{\eta}\) is smooth, then \(\ensuremath{\eta}g + (∂_i\ensuremath{\eta})f = ∂_i(\ensuremath{\eta}f)\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}cutoff\_\allowbreak{}seq}). There are smooth compactly supported cutoffs \(0\le\ensuremath{\eta}_n\le1\) with \(\ensuremath{\eta}_n(x) = 1\) eventually for each \(x\) and \(|D\ensuremath{\eta}_n|\le C/(n+1)\) uniformly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mul\_\allowbreak{}sub\_\allowbreak{}self}). For \(p\ge1\), \(f\in L^p\) and continuous \(0\le\ensuremath{\eta}_n\le1\) with \(\ensuremath{\eta}_n\to1\) eventually pointwise: \(\|\ensuremath{\eta}_nf-f\|_p\to0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}le}). For \(f\in L^p\) and continuous \(k_n\) with \(|k_n|\le c_n\to0\): \(\|k_nf\|_p\to0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}compact\allowbreak{}Support\_\allowbreak{}tendsto\_\allowbreak{}mem\allowbreak{}W}). Compactly supported functions are dense in \(W^{1,p}\), \(p\ge1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}smooth\_\allowbreak{}tendsto\_\allowbreak{}mem\allowbreak{}W\_\allowbreak{}of\_\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support}). A compactly supported \(F\in W^{1,p}\), \(p\ge1\), is the \(W^{1,p}\)-limit of smooth compactly supported functions.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}smooth\_\allowbreak{}tendsto\_\allowbreak{}mem\allowbreak{}W}). Smooth compactly supported functions are dense in \(W^{1,p}\), \(p\ge1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}stein\allowbreak{}Operator\_\allowbreak{}fderiv\_\allowbreak{}eq}). For Schwartz \(φ\), \(R_j T (∂_j φ) = -g_1 \ensuremath{\star} ∂_j^{2} φ\) pointwise.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}sub\_\allowbreak{}sum\_\allowbreak{}schwartz}). For \(α>0\) and Schwartz \(ψ,φ_j\): \(g_{α}\starψ - \sum_jg_{α}\starφ_j = g_{α}\star(ψ-\sum_jφ_j)\) pointwise.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}two\_\allowbreak{}sub\_\allowbreak{}laplacian\_\allowbreak{}schwartz}). For Schwartz \(ψ\), \(g_2 \ensuremath{\star} (ψ - ∑_j ∂_j^{2} ψ) = ψ\) pointwise.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}eq\_\allowbreak{}potential\_\allowbreak{}of\_\allowbreak{}smooth}). For \(d\ge1\), every smooth compactly supported \(F\) satisfies \(F = g_1\star\left(g_1\star F + \sum_jR_jT(∂_jF)\right)\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}le\_\allowbreak{}mem\allowbreak{}W\_\allowbreak{}norm}). If \(|α|\le k\) and \(g = ∂^{α}F\) weakly, then \(\|g\|_p\le\|F\|_{W^{k,p}}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}stein\allowbreak{}Operator\_\allowbreak{}sub\_\allowbreak{}le}). If \(R_j\) is bounded on \(L^p\) with constant \(C\), then \(\ensuremath{\Vert}R_j T a - R_j T b\ensuremath{\Vert}_p ≤ 2 C \ensuremath{\Vert}a - b\ensuremath{\Vert}_p\) for \(a, b ∈ L^p\), \(p > 1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}potential\_\allowbreak{}one\_\allowbreak{}sub\_\allowbreak{}le}). For \(p\ge1\) and \(a,b\in L^p\): \(\|g_1\star a - g_1\star b\|_p\le\|a-b\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}eq\_\allowbreak{}potential\_\allowbreak{}of\_\allowbreak{}smooth\_\allowbreak{}any\_\allowbreak{}dim}). In every dimension, a smooth compactly supported \(F\) satisfies \(F = g_1\star\left(g_1\star F+\sum_jR_jT(∂_jF)\right)\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}bessel\_\allowbreak{}of\_\allowbreak{}mem\allowbreak{}W\_\allowbreak{}one}). Second half of Theorem 2.6 for \(k=1\): for \(p>1\) there is \(C\) such that every \(F\in W^{1,p}\) lies in \(\ensuremath{\mathcal{L}}^p_1\) with \(\|F\|_{\ensuremath{\mathcal{L}}^p_1}\le C\|F\|_{W^{1,p}}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}potential\_\allowbreak{}mul}). For \(f ∈ L^p\), \(p ≥ 1\), and a continuous compactly supported \(χ\), \(∫ (g_{α} \ensuremath{\star} f) χ = ∫ g_{α}(z) ∫ f(w) χ(w + z) dw dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}potential}). For \(α>0\), \(p>1\) and \(F,D\in L^p\) with \(D = ∂^{β}F\) weakly: \(g_{α}\star D = ∂^{β}(g_{α}\star F)\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}iterated\allowbreak{}F\allowbreak{}Deriv\_\allowbreak{}cons\_\allowbreak{}congr}). If two direction tuples give the same \(n\)-th derivative everywhere, prepending a direction preserves equality of the \((n+1)\)-th derivative.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}iterated\allowbreak{}F\allowbreak{}Deriv\_\allowbreak{}cons\_\allowbreak{}cons\_\allowbreak{}swap}). For a smooth \(f\) the first two directions of \(D^{n+2} f\) can be swapped.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}iterated\allowbreak{}F\allowbreak{}Deriv\_\allowbreak{}cast}). The \(n\)-th derivative is unchanged when the order \(n\) is replaced by an equal order \(n'\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}list\_\allowbreak{}get\_\allowbreak{}cons}). Reading the list \(a::l\) by position is the tuple obtained by prepending \(a\) to the positions of \(l\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}iterated\allowbreak{}F\allowbreak{}Deriv\_\allowbreak{}list\_\allowbreak{}perm}). \(D^n f x\) evaluated along a list of directions only depends on the list up to permutation.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}directions\_\allowbreak{}add\_\allowbreak{}single\_\allowbreak{}perm}). The direction list of \(α + e_j\) is a permutation of \(e_j :: \operatorname{directions} α\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}order\_\allowbreak{}add\_\allowbreak{}single}). For a multi-index \(α\) and \(j<d\): \(|α+e_j| = |α|+1\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}cont\allowbreak{}Diff\_\allowbreak{}test\allowbreak{}Deriv}). \(D^{α} φ\) is smooth for smooth \(φ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support\_\allowbreak{}test\allowbreak{}Deriv}). \(D^{α} φ\) has compact support when \(φ\) does.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}test\allowbreak{}Deriv\_\allowbreak{}add\_\allowbreak{}single}). \(D^{α+e_j} φ = ∂_j (D^{α} φ)\) for smooth \(φ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}add\_\allowbreak{}single}). If \(D = ∂_j F\) and \(g = D^{α} D\) weakly, then \(g = D^{α+e_j} F\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}of\_\allowbreak{}add\_\allowbreak{}single}). If \(D = ∂_j F\) and \(g = D^{α+e_j} F\) weakly, then \(g = D^{α} D\) weakly.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}succ\_\allowbreak{}iff}). For \(p\ge1\): \(F\in W^{k+1,p}\) iff \(F\in W^{1,p}\) and each \(∂_jF\) has a weak version \(D_j\in W^{k,p}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\_\allowbreak{}multi\allowbreak{}Indices\_\allowbreak{}iff}). A multi-index \(α\) belongs to the index set of \(W^{k,p}\) iff \(|α|\le k\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}i\allowbreak{}Inf\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}add\_\allowbreak{}single}). If \(D = ∂_jF\) weakly, then \(\inf\{\|g\|_p : g = ∂^{β+e_j}F\} = \inf\{\|g\|_p : g = ∂^{β}D\}\) (weak derivatives).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}i\allowbreak{}Inf\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}zero}). For locally integrable \(F\): \(\inf\{\|g\|_p : g = ∂^0F\text{ weakly}\} = \|F\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}eq\_\allowbreak{}add\_\allowbreak{}single}). Every nonzero multi-index has the form \(α = β+e_j\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}norm\_\allowbreak{}succ\_\allowbreak{}equiv}). For \(p\ge1\) there is \(C>0\) such that whenever \(D_j = ∂_jF\) weakly, \(\|F\|_{W^{k+1,p}}\le C(\|F\|_p+\sum_j\|D_j\|_{W^{k,p}})\) and conversely \(\|F\|_p+\sum_j\|D_j\|_{W^{k,p}}\le C\|F\|_{W^{k+1,p}}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}bessel\_\allowbreak{}succ\_\allowbreak{}iff}). For \(k\ge1\) and \(p>1\): \(F\in\ensuremath{\mathcal{L}}^p_{k+1}\) iff \(F = g_1\star G\) a.e. for some \(G\in\ensuremath{\mathcal{L}}^p_k\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}potential}). For \(α>0\), \(p\ge1\) and \(f\in L^p\): \(g_{α}\star f\in L^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Transform\_\allowbreak{}stein\allowbreak{}Operator\_\allowbreak{}potential}). For \(α>0\), \(p>1\) and \(h\in L^p\): \(R_jT(g_{α}\star h) = g_{α}\star(R_jTh)\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}eq\_\allowbreak{}potential\_\allowbreak{}of\_\allowbreak{}mem\allowbreak{}W\_\allowbreak{}one}). For \(p>1\), \(F\in W^{1,p}\) and weak derivatives \(D_j = ∂_jF\): \(F = g_1\star\left(g_1\star F+\sum_jR_jT(D_j)\right)\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}add\_\allowbreak{}sum\_\allowbreak{}ae}). For \(α>0\), \(p\ge1\), \(a,b_j\in L^p\): \(g_{α}\star(a+\sum_jb_j) = g_{α}\star a + \sum_jg_{α}\star b_j\) almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\_\allowbreak{}iff\_\allowbreak{}succ}). Induction step of Theorem 2.6: if \(\ensuremath{\mathcal{L}}^p_k = W^{k,p}\) (\(k\ge1\), \(p>1\)), then \(\ensuremath{\mathcal{L}}^p_{k+1} = W^{k+1,p}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}norm\_\allowbreak{}le\_\allowbreak{}succ}). \(\|F\|_{W^{k,p}}\le\|F\|_{W^{k+1,p}}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}norm\_\allowbreak{}lt\_\allowbreak{}top}). If \(F\in W^{k,p}\) then \(\|F\|_{W^{k,p}}<\infty\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}exists\_\allowbreak{}rep\_\allowbreak{}of\_\allowbreak{}norm\_\allowbreak{}lt\_\allowbreak{}top}). If \(\|F\|_{\ensuremath{\mathcal{L}}^p_{α}}<\infty\), then \(F = g_{α}\star f\) a.e. for some \(f\in L^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}riesz\allowbreak{}Stein\_\allowbreak{}bound}). For \(p>1\) there is \(C\) such that for all \(j\) and \(f\in L^p\): \(R_j(Tf)\in L^p\) and \(\|R_j(Tf)\|_p\le C\|f\|_p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}bessel\_\allowbreak{}norm\_\allowbreak{}succ\_\allowbreak{}le}). Induction step for the norm comparison: if the \(\ensuremath{\mathcal{L}}^p_k\) and \(W^{k,p}\) norms are equivalent, then \(\|F\|_{\ensuremath{\mathcal{L}}^p_{k+1}}\le C\|F\|_{W^{k+1,p}}\) on \(W^{k+1,p}\) for some \(C\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}norm\_\allowbreak{}succ\_\allowbreak{}le}). Induction step for the norm comparison: if the \(\ensuremath{\mathcal{L}}^p_k\) and \(W^{k,p}\) norms are equivalent, then \(\|F\|_{W^{k+1,p}}\le C\|F\|_{\ensuremath{\mathcal{L}}^p_{k+1}}\) on \(W^{k+1,p}\) for some \(C\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}norm\_\allowbreak{}equiv\_\allowbreak{}succ}). If the \(\ensuremath{\mathcal{L}}^p_k\) and \(W^{k,p}\) norms are equivalent (\(k\ge1\), \(p>1\)), so are the \(\ensuremath{\mathcal{L}}^p_{k+1}\) and \(W^{k+1,p}\) norms.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}is\allowbreak{}Probability\allowbreak{}Measure\_\allowbreak{}volume\_\allowbreak{}dim\_\allowbreak{}zero}). Lebesgue measure on \(ℝ^0\) is a probability measure.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}integral\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}dim\_\allowbreak{}zero}). In dimension \(0\), \(\int g_{α} = 1\) for \(α>0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}potential\_\allowbreak{}dim\_\allowbreak{}zero}). In dimension \(0\), \(g_{α}\star f = f\) for \(α>0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}dim\_\allowbreak{}zero}). In dimension \(0\), every function lies in \(L^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}dim\_\allowbreak{}zero}). In dimension \(0\), every weak derivative of \(F\) equals \(F\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}multi\allowbreak{}Indices\_\allowbreak{}dim\_\allowbreak{}zero}). In dimension \(0\), the only multi-index is \(0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}dim\_\allowbreak{}zero}). Theorem 2.6 in dimension \(0\): for \(k\ge1\) and \(p>1\), \(\ensuremath{\mathcal{L}}^p_k(ℝ^0) = W^{k,p}(ℝ^0)\) with equivalent norms.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}mem\_\allowbreak{}iff}). Theorem 2.6, set equality: for \(k\ge1\) and \(1<p<\infty\), \(F\in\ensuremath{\mathcal{L}}^p_k(ℝ^d)\) iff \(F\in W^{k,p}(ℝ^d)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6.\allowbreak{}norm\_\allowbreak{}equiv}). Theorem 2.6, norm equivalence: for \(k\ge1\) and \(p>1\) there are \(C_1,C_2>0\) with \(\|F\|_{\ensuremath{\mathcal{L}}^p_k}\le C_1\|F\|_{W^{k,p}}\) and \(\|F\|_{W^{k,p}}\le C_2\|F\|_{\ensuremath{\mathcal{L}}^p_k}\) for all \(F\in W^{k,p}\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/Theorem26Steps.lean}{WeakPathwiseIto/Bessel/Theorem26Steps.lean}}

\subsection{\texorpdfstring{Existence of the Wiener law \(\mathbb P_x\)}{Existence of the Wiener law \textbackslash mathbb P\_x}}\label{existence-of-the-wiener-law-mathbb-p_x}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Section 2.2, the law \(\mathbb P_x\) of Brownian motion (AI paraphrase)}

Let \(\Omega:=C([0,T],\mathbb R^d)\) be canonical path space, let \(B\) be the coordinate process on \(\Omega\), and let \(\mathbb P_x\) denote the Wiener measure for Brownian motion started at \(x\in\mathbb R^d\).
\end{sourcequote}

Existence and uniqueness of the law \(\mathbb P_x\) of \(d\)-dimensional Brownian motion started at \(x\) on the canonical path space \(\Omega = C([0,T],\mathbb R^d)\): the Borel \(\sigma\)-algebra of \(\Omega\) is generated by the coordinate maps, a measure on \(\Omega\) is determined by its finite-dimensional distributions, and the law obtained from \(d\) independent real Brownian motions satisfies the defining properties of \(\mathbb P_x\).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Law}). For every \(x\inℝ^d\), a law of \(d\)-dimensional Brownian motion started at \(x\) exists on \(Ω = C([0,T],ℝ^d)\).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}aemeasurable\_\allowbreak{}of\_\allowbreak{}aemeasurable\_\allowbreak{}eval}). A map into \(C(X, Y)\) whose evaluations are all a.e.-measurable is a.e.-measurable (evaluate on a countable dense set, then pass to limits).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}measurable\allowbreak{}Space\_\allowbreak{}eq\_\allowbreak{}comap\_\allowbreak{}coe}). The Borel σ-algebra of \(Ω = C([0, T], ℝ^d)\) is the one induced by the coordinate maps, i.e.~the pull-back of the product σ-algebra on \([0, T] → ℝ^d\).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}ext\_\allowbreak{}of\_\allowbreak{}map\_\allowbreak{}coe}). A measure on \(Ω\) is determined by the law of the coordinate process \((B(t))_{t ∈ [0, T]}\) on the product space.

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}map\_\allowbreak{}coords\_\allowbreak{}restrict}). For independent real Brownian motions \(W^1, …, W^d\) and a finite set of times \(I\), \((W^i_s)_{i, s ∈ I}\) has law \(⊗_i\) (Brownian f.d.d. on \(I\)).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}map\_\allowbreak{}restrict\_\allowbreak{}eq}). If \(P\) is a law of Brownian motion started at \(x\), its finite-dimensional distribution on \(J \ensuremath{\subset} [0, T]\) is the image of the Brownian f.d.d. at the times \(J\) under \(v ↦ (x + ∑_i v^i_t e_i)_{t ∈ J}\).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}is\allowbreak{}Law\_\allowbreak{}unique}). The law of Brownian motion is unique (finite dimensional distributions determine the law on \(C([0, T], ℝ^d)\)).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}is\allowbreak{}Law\_\allowbreak{}P}). \(\ensuremath{\mathbb{P}}_x\) is the law of Brownian motion started at \(x\).

\textbf{Theorem} (\texttt{Canonical\allowbreak{}Wiener\allowbreak{}Space.\allowbreak{}is\allowbreak{}Probability\allowbreak{}Measure\_\allowbreak{}P}). \(\mathbb P_x\) is a probability measure on \(Ω\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/WienerLawExists.lean}{WeakPathwiseIto/Bessel/WienerLawExists.lean}}\par\smallskip

\subsection{Hitting probabilities and excessive functions}\label{hitting-probabilities-and-excessive-functions}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Section 2.2, polarity and \(B_{1,2}\)-capacity (AI paraphrase)}

When \(E\subset\mathbb R^d\) is a Borel set, \(E\) is polar for Brownian motion exactly when its capacity for the Dirichlet form of Brownian motion vanishes ({[}FOT11, Theorem 4.2.1 and Section 4.2{]}); and that happens exactly when its Bessel \((1,2)\)-capacity vanishes. The reason is that the \(1\)-resolvent kernel of Brownian motion differs from \(g_2=g_1*g_1\) only by multiplication by a constant and a rescaling of the space variable. Each of these two kernels is bounded above and below by constant multiples of the other near the origin, and both stay bounded away from the origin; hence the dual description of Bessel capacity ({[}AH96, Sections 2.5--2.6{]}) shows that the energy capacity built from the resolvent kernel and \(B_{1,2}\) vanish on precisely the same sets (equivalently, on \(W^{1,2}(\mathbb R^d)\) the norm induced by the Brownian Dirichlet form is equivalent to the norm of \(\mathcal L_1^2\)). Therefore \(E\) is polar precisely when it is \((1,2)\)-polar. In this discussion polarity always means that Brownian motion meets the set at some strictly positive time, and the polar sets are the same whether one uses a fixed finite horizon \(T>0\) or the whole half-line \((0,\infty)\).
\end{sourcequote}

The paper (Section 2.2, after Definition 2.8) uses: ``\texttt{E} is polar iff \texttt{E} is \texttt{(1,\ 2)}-polar'' (v2 cited {[}Fuk93, p.~25{]}; v3 justifies it for Borel sets via {[}FOT11, Thm. 4.2.1{]} and {[}AH96, §§2.5--2.6{]}).

The direction \texttt{B\_\{1,2\}(E)\ =\ 0\ ⇒\ \ensuremath{\mathbb{P}}\_y(hit\ E)\ =\ 0} for Lebesgue-a.e. \texttt{y} is \texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}ae\_\allowbreak{}hitting\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Null}; the passage to every starting point is \texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}of\_\allowbreak{}ae\_\allowbreak{}hitting\_\allowbreak{}eq\_\allowbreak{}zero}. This file follows the Dirichlet-form proof for Brownian motion (generator \texttt{Δ/\allowbreak{}2}, form \texttt{\ensuremath{\mathcal{E}}(u,u)\ =\ 1/2∫\textbar{}\ensuremath{\nabla}u\textbar{}\textsuperscript{2}}, \texttt{\ensuremath{\mathcal{E}}\_1\ =\ \ensuremath{\mathcal{E}}\ +\ (·,·)\_\{L\textsuperscript{2}\}}): * \textbf{C} capacity side: \texttt{B\_\{1,2\}(S)\ =\ 0} gives open \texttt{U\ ⊇\ S} of arbitrarily small \texttt{1}-capacity \texttt{Cap\_\allowbreak{}1(U)} (\texttt{\ensuremath{\Vert}g\_1\ \ensuremath{\star}\ h\ensuremath{\Vert}\textsuperscript{2}\_\{L\textsuperscript{2}\}\ +\ \ensuremath{\Vert}\ensuremath{\nabla}(g\_1\ \ensuremath{\star}\ h)\ensuremath{\Vert}\textsuperscript{2}\_\{L\textsuperscript{2}\}\ =\ \ensuremath{\Vert}h\ensuremath{\Vert}\textsuperscript{2}\_\{L\textsuperscript{2}\}}, superlevel sets of the lower-semicontinuous potential are open); * \textbf{M} Markov property of the canonical process and the Gaussian law of \texttt{B(s)}; * \textbf{E} the (finite-horizon) \texttt{1}-equilibrium potential \texttt{e\_U(y)\ =\ \ensuremath{\mathbb{E}}\_y{[}e\^{}\{-σ\_U\};\ σ\_U\ ≤\ T{]}} is dominated by every \texttt{1}-excessive \texttt{v\ ≥\ 1} on \texttt{U} (supermartingale \texttt{e\^{}\{-t\}\ v(B\_t)}, optional stopping at dyadic first-entrance times, Fatou); * \textbf{O} the obstacle problem: every \texttt{u\ ∈\ H¹} with \texttt{u\ ≥\ 1} a.e. on \texttt{U} has a \texttt{1}-excessive majorant \texttt{v\ ≥\ 1} on \texttt{U} with \texttt{\ensuremath{\Vert}v\ensuremath{\Vert}\textsuperscript{2}\_\{L\textsuperscript{2}\}\ ≤\ \ensuremath{\mathcal{E}}\_1(u,u)}; * \textbf{G} assembly: \texttt{∫\ e\_\allowbreak{}U\textsuperscript{2}\ ≤\ Cap\_\allowbreak{}1(U)}, so capacity zero makes the equilibrium potentials tend to \texttt{0} in \texttt{L\textsuperscript{2}}, and \texttt{\ensuremath{\mathbb{P}}\_y(hit\ S)\ ≤\ e\^{}T\ e\_U(y)}; * \textbf{P} passage from Lebesgue-a.e. starting points to every starting point.

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}hit\allowbreak{}Event}). The event that the canonical path visits \(S\) during \([0, T]\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}first\allowbreak{}Hit}). The first hitting time \(σ_S = \inf  \{t ∈ [0, T] : ω(t) ∈ S\}\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}eq\allowbreak{}Pot\allowbreak{}T}). The finite-horizon \(1\)-equilibrium potential \(e_S(y) = \ensuremath{\mathbb{E}}_y[e^{-σ_S}; σ_S ≤ T]\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Semigroup}). The Brownian (heat) semigroup \(P_t v(y) = ∫ p_t(z - y) v(z) dz\) on \([0, ∞]\)-valued functions.

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}Is\allowbreak{}One\allowbreak{}Excessive}). \(v\) is \(1\)-excessive for Brownian motion: lower semicontinuous and \(e^{-t} P_t v ≤ v\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}energy\allowbreak{}One}). The \(1\)-order energy \(\ensuremath{\mathcal{E}}_1(u,u) = 1/2 ∫ |\ensuremath{\nabla}u|^{2} + ∫ u^{2}\) of the Dirichlet form of Brownian motion, for \(u\) with weak gradient \(G\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}cap\allowbreak{}One\allowbreak{}Open}). Fukushima's \(1\)-capacity of an open set: \(Cap_1(U) = \inf  \{\ensuremath{\mathcal{E}}_1(u,u) : u ≥ 1 \text{ a.e. } \text{ on } U\}\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}shift\allowbreak{}Path}). The shifted path \(θ_s ω = ω(s + \cdot )\) on \([0, T - s]\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}restrict\allowbreak{}Path}). The restriction of a path on \([0, T]\) to \([0, T']\), \(T' ≤ T\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}dyadic\allowbreak{}Hit\allowbreak{}Event}). The event that some dyadic time \(k T / 2^n\), \(k ≤ 2^n\), lies in \(S\).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}dyadic\allowbreak{}Hit}). The dyadic first-entrance time \(\min  \{k T / 2^n : k ≤ 2^n, B(k T / 2^n) ∈ S\}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Open\_\allowbreak{}superlevel\_\allowbreak{}nonneg\allowbreak{}Potential}). Superlevel sets of the potential \(g_1 \ensuremath{\star} h\), \(h ≥ 0\), are open (lower semicontinuity).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}lt\_\allowbreak{}top\_\allowbreak{}ae}). For \(0 ≤ h ∈ L^{2}\) the potential \(g_1 \ensuremath{\star} h\) is finite a.e. (Young: \(g_1 ∈ L^{1}\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}eq\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}of\_\allowbreak{}lt\_\allowbreak{}top}). Where it is finite, the \([0,∞]\)-valued potential is the real potential \(g_1 \ensuremath{\star} h\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}eq\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}ae}). For \(0 ≤ h ∈ L^{2}\), \(g_1 \ensuremath{\star} h\) agrees a.e. with its \([0,∞]\)-valued version.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}weak\allowbreak{}Gradient\_\allowbreak{}potential\_\allowbreak{}one}). \(g_1 \ensuremath{\star} h\) has an \(L^{2}\) weak gradient for \(h ∈ L^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}two\_\allowbreak{}sq}). For a.e.-strongly measurable \(f\), \(\ensuremath{\Vert}f\ensuremath{\Vert}^{2}_{L^{2}} = ∫ |f|^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}potential\_\allowbreak{}one\_\allowbreak{}sq\_\allowbreak{}schwartz}). For Schwartz \(ψ\), \(∫ |g_1 \ensuremath{\star} ψ|^{2} = ∫ |(1 + 4π^{2}|ξ|^{2})^{-1/2} \hat{ψ}(ξ)|^{2} dξ\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}plancherel\_\allowbreak{}potential\_\allowbreak{}one\_\allowbreak{}schwartz}). For Schwartz \(φ\), \(\ensuremath{\Vert}g_1 \ensuremath{\star} φ\ensuremath{\Vert}^{2}_2 + Σ_j \ensuremath{\Vert}g_1 \ensuremath{\star} ∂_j φ\ensuremath{\Vert}^{2}_2 = \ensuremath{\Vert}φ\ensuremath{\Vert}^{2}_2\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}plancherel\_\allowbreak{}potential\_\allowbreak{}one\_\allowbreak{}riesz\allowbreak{}Stein}). For \(d > 0\) and \(h ∈ L^{2}\), \(\ensuremath{\Vert}g_1 \ensuremath{\star} h\ensuremath{\Vert}^{2}_2 + Σ_j \ensuremath{\Vert}R_j T h\ensuremath{\Vert}^{2}_2 = \ensuremath{\Vert}h\ensuremath{\Vert}^{2}_2\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}weak\allowbreak{}Gradient\_\allowbreak{}sq\_\allowbreak{}eq}). For \(d > 0\), \(h ∈ L^{2}\) and any weak gradient \(G\) of \(g_1 \ensuremath{\star} h\), \(∫ |G|^{2} = Σ_j ∫ |R_j T h|^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}plancherel\_\allowbreak{}potential\_\allowbreak{}one}). \(\ensuremath{\Vert}g_1 \ensuremath{\star} h\ensuremath{\Vert}^{2}_{L^{2}} + \ensuremath{\Vert}\ensuremath{\nabla}(g_1 \ensuremath{\star} h)\ensuremath{\Vert}^{2}_{L^{2}} = \ensuremath{\Vert}h\ensuremath{\Vert}^{2}_{L^{2}}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}energy\allowbreak{}One\_\allowbreak{}potential\_\allowbreak{}le}). \(\ensuremath{\mathcal{E}}_1(g_1 \ensuremath{\star} h) ≤ \ensuremath{\Vert}h\ensuremath{\Vert}^{2}_{L^{2}}\) (the factor \(1/2\) only helps).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}const\_\allowbreak{}smul}). Weak gradients scale: \(\ensuremath{\nabla}(c u) = c \ensuremath{\nabla}u\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}energy\allowbreak{}One\_\allowbreak{}const\_\allowbreak{}smul}). \(\ensuremath{\mathcal{E}}_1(c u) = c^{2} \ensuremath{\mathcal{E}}_1(u)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}cap\allowbreak{}One\allowbreak{}Open\_\allowbreak{}superlevel\_\allowbreak{}le}). The open superlevel set \(\{g_1 \ensuremath{\star} h > 1 - δ\}\) has \(Cap_1 ≤ (1 - δ)^{-2} \ensuremath{\Vert}h\ensuremath{\Vert}^{2}_{L^{2}}\) (test function \((1-δ)^{-1} g_1 \ensuremath{\star} h\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}open\_\allowbreak{}cap\allowbreak{}One\allowbreak{}Open\_\allowbreak{}lt}). A \((1,2)\)-null set (Definition 2.7) lies in open sets of arbitrarily small \(1\)-capacity.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}ae\_\allowbreak{}B\_\allowbreak{}zero}). \(B(0) = y\) \(\ensuremath{\mathbb{P}}_y\)-a.s.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}map\_\allowbreak{}W\_\allowbreak{}eval\_\allowbreak{}eq\_\allowbreak{}pi}). For independent real Brownian motions \(W^1, …, W^d\), the vector \((W^i_s)_i\) has law \(N(0, s)^{⊗d}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}fin\_\allowbreak{}prod\_\allowbreak{}eq\_\allowbreak{}prod}). The lower integral of a product of coordinate functions with respect to a finite product of σ-finite measures is the product of the lower integrals.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}pi\_\allowbreak{}prod\_\allowbreak{}eq\_\allowbreak{}prod}). Tonelli for product measures over a finite index set: for σ-finite measures \(μ_i\) and measurable \(f_i\ge0\), \(\int\prod_if_i(x_i)\,d(\bigotimes_iμ_i)(x) = \prod_i\int f_i\,dμ_i\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}pi\_\allowbreak{}gaussian\allowbreak{}Real\_\allowbreak{}eq\_\allowbreak{}with\allowbreak{}Density}). \(N(0, s)^{⊗d}\) has density \(∏_i φ_s(x_i)\) w.r.t. Lebesgue measure on \(ℝ^{Fin d}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}prod\_\allowbreak{}gaussian\allowbreak{}PDF\_\allowbreak{}eq\_\allowbreak{}heat\allowbreak{}Kernel}). The product of \(d\) one-dimensional \(N(0,s)\) densities is the heat kernel \(p_s\) on \(ℝ^d\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}B\_\allowbreak{}eq\_\allowbreak{}heat\allowbreak{}Semigroup}). The law of \(B(s)\) under \(\ensuremath{\mathbb{P}}_y\) has density \(p_s(\cdot  - y)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measurable\_\allowbreak{}of\_\allowbreak{}eval}). A map into \(C([0,T'], ℝ^d)\) is measurable once every evaluation is (Borel = cylinder σ-algebra).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}map\_\allowbreak{}restrict\allowbreak{}Path}). Restricting \(\ensuremath{\mathbb{P}}_y\) on \(C([0,T])\) to \([0,T']\) gives \(\ensuremath{\mathbb{P}}_y\) on \(C([0,T'])\) (uniqueness of the law).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}indep\allowbreak{}Fun\_\allowbreak{}pi\_\allowbreak{}of\_\allowbreak{}i\allowbreak{}Indep\allowbreak{}Fun}). If \(X_1, …, X_d\) are independent and, for each \(i\), \(φ(X_i)\) and \(ψ(X_i)\) are independent, then the vectors \((φ(X_i))_i\) and \((ψ(X_i))_i\) are independent.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}indep\allowbreak{}Fun\_\allowbreak{}shift\_\allowbreak{}past}). For a real Brownian motion \(W\) with continuous paths, the increment path \(t ↦ W(s_{0}+t) - W(s_{0})\) and the past \((W(t))_{t ≤ s_{0}}\) are independent as \(C\)-valued random variables.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}i\allowbreak{}Indep\allowbreak{}Fun\_\allowbreak{}continuous\allowbreak{}Map}). The coordinate paths \(W^1, …, W^d\), as \(C(ℝ≥0, ℝ)\)-valued random variables, are independent.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}P\_\allowbreak{}eq\_\allowbreak{}map\_\allowbreak{}shift}). The shifted coordinates \(W^i(s_{0} + \cdot ) - W^i(s_{0})\) are again independent Brownian motions, so \(x + ∑_i (W^i(s_{0} + \cdot ) - W^i(s_{0})) e_i\) has law \(\ensuremath{\mathbb{P}}_x\) on \(C([0, T'], ℝ^d)\) (uniqueness of the law).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}shift\allowbreak{}Path\_\allowbreak{}of\allowbreak{}Coords}). The pathwise identity \(θ_s(y + W) = (y + W(s)) + (W(s + \cdot ) - W(s))\) for paths built from coordinates.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}P\_\allowbreak{}eq\_\allowbreak{}map\_\allowbreak{}add}). Translation invariance, \(\ensuremath{\mathbb{P}}_y = (ω ↦ ω + y)_* \ensuremath{\mathbb{P}}_0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measurable\_\allowbreak{}lintegral\_\allowbreak{}P}). \(y ↦ \ensuremath{\mathbb{E}}_y[F]\) is measurable for measurable \(F ≥ 0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}markov\_\allowbreak{}property}). Simple Markov property at time \(s\) for the natural filtration: \(\ensuremath{\mathbb{E}}_y[F(θ_s B); A] = \ensuremath{\mathbb{E}}_y[\ensuremath{\mathbb{E}}_{B(s)}[F]; A]\) for \(A ∈ 𝓕_s\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measurable\allowbreak{}Set\_\allowbreak{}hit\allowbreak{}Event}). Hitting an open set is an event (rational times).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measurable\_\allowbreak{}first\allowbreak{}Hit}). The first hitting time of an open set is measurable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}first\allowbreak{}Hit\_\allowbreak{}mem\_\allowbreak{}Icc}). On the hitting event, \(σ_U ∈ [0, T]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}hit\allowbreak{}Prob\_\allowbreak{}le\_\allowbreak{}eq\allowbreak{}Pot\allowbreak{}T}). \(\ensuremath{\mathbb{P}}_y(σ_U ≤ T) ≤ e^T e_U(y)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measurable\_\allowbreak{}eq\allowbreak{}Pot\allowbreak{}T}). The equilibrium potential of an open set is measurable in the starting point.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}supermartingale\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}One\allowbreak{}Excessive}). For \(1\)-excessive \(v\), \(e^{-t} v(B_t)\) is a \(\ensuremath{\mathbb{P}}_y\)-supermartingale for the natural filtration (Markov property).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}optional\_\allowbreak{}stopping\_\allowbreak{}dyadic\allowbreak{}Hit}). Optional stopping at a stopping time for the supermartingale \(e^{-t} v(B_t)\) at the dyadic first-entrance time (a stopping time with finitely many values).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}tendsto\_\allowbreak{}dyadic\allowbreak{}Hit}). On the hitting event of an open set the dyadic first-entrance times eventually exist and converge to \(σ_U\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}v\_\allowbreak{}dyadic\allowbreak{}Hit}). At the dyadic first-entrance time the path is in \(U\), so \(v(B) ≥ 1\) there.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}dyadic\allowbreak{}Stopped\_\allowbreak{}eq\_\allowbreak{}sum}). For \(T ≥ 0\), any function of \((τ_n, B(τ_n))\) on the event \(\{τ_n ≤ T\}\) is the sum over grid indices \(k ≤ 2^n\) of its value at \(t_k = k T / 2^n\) on \(\{B(t_k) ∈ U, B(t_m) ∉ U \text{ for } m < k\}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}eq\allowbreak{}Pot\allowbreak{}T\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}One\allowbreak{}Excessive}). Every \(1\)-excessive function \(v\ge1\) on the open set \(U\) dominates the equilibrium potential \(e_U\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}congr\_\allowbreak{}ae}). If \(G\) is a weak gradient of \(u\), \(u' = u\) a.e. and \(G' = G\) a.e., then \(G'\) is a weak gradient of \(u'\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}add}). Weak gradients add.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}of\_\allowbreak{}tendsto}). If \(u_n → w\) and \(G_n → W\) in \(L^{2}\) with \(G_n\) a weak gradient of \(u_n\), then \(W\) is a weak gradient of \(w\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}ae\_\allowbreak{}restrict\_\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}tendsto}). If \(f_n → g\) in \(L^{2}\) and \(f_n ≥ 1\) a.e. on \(U\), then \(g ≥ 1\) a.e. on \(U\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}sq}). For \(f ∈ L^{2}\), \(∫ |f|^{2} = \ensuremath{\Vert}f\ensuremath{\Vert}^{2}_{L^{2}}\) (as \([0,\infty]\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}pair\_\allowbreak{}of\_\allowbreak{}energy\allowbreak{}One}). A pair \((w, W)\) with \(W\) a weak gradient of \(w\) and finite \(\ensuremath{\mathcal{E}}_1(w,w)\) lies in \(L^{2} × L^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}energy\_\allowbreak{}minimizer}). The obstacle problem \(\min  \{\ensuremath{\mathcal{E}}_1(w,w) : w ≥ 1 \text{ a.e. } \text{ on } U\}\) has a minimizer.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}enorm\_\allowbreak{}sq\_\allowbreak{}eq\_\allowbreak{}of\allowbreak{}Real}). For \(f\in L^2\), the \([0,\infty]\)-valued integral \(\int|f|^2\) equals the real integral \(\int|f|^2\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}energy\allowbreak{}One\_\allowbreak{}eq\_\allowbreak{}of\allowbreak{}Real}). For \(u, G ∈ L^{2}\) the energy \(\ensuremath{\mathcal{E}}_1(u,u)\) is the real number \(1/2 ∫ \ensuremath{\Vert}G\ensuremath{\Vert}^{2} + ∫ u^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}minimizer\_\allowbreak{}variational}). If \(w\) minimizes \(\ensuremath{\mathcal{E}}_1\) among \(w' ≥ 1\) a.e. on \(U\), then \(\ensuremath{\mathcal{E}}_1(w, v) = 1/2 ∫ \ensuremath{\langle\!\langle}W, V\ensuremath{\rangle\!\rangle} + ∫ w v ≥ 0\) for every \(v ≥ 0\) in \(W^{1,2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}fderiv\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative}). The weak-derivative identity \(∫ u ∂_j ψ = -∫ g ψ\) extends from compactly supported test functions to smooth \(ψ\) with \(ψ, ∂_j ψ ∈ L^{2}\), when \(u, g ∈ L^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}ae\_\allowbreak{}nonneg\_\allowbreak{}of\_\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}nonneg}). An \(L^{2}\) function with \(∫ f φ ≥ 0\) for every smooth compactly supported \(φ ≥ 0\) is \(≥ 0\) a.e.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}fourier\allowbreak{}Inv\_\allowbreak{}eq\_\allowbreak{}integral\_\allowbreak{}exp}). The inverse Fourier integral as an explicit exponential integral, \(𝓕⁻ g(ξ) = ∫ e^{2πi\ensuremath{\langle\!\langle}x,ξ\ensuremath{\rangle\!\rangle}} g(x) dx\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}conj\_\allowbreak{}mul\_\allowbreak{}fourier}). For integrable \(h\) and Schwartz \(φ\), \(∫ \operatorname{conj}(φ) 𝓕 h = ∫ \operatorname{conj}(𝓕⁻ φ) h\) (Fubini; mirror of T2.5e).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}conj\_\allowbreak{}mul\_\allowbreak{}fourier\_\allowbreak{}L2}). For \(h ∈ L^{2}\) and Schwartz \(φ\), \(∫ \operatorname{conj}(φ) 𝓕 h = ∫ \operatorname{conj}(𝓕⁻ φ) h\) with the \(L^{2}\) Fourier transform (Plancherel; mirror of T2.5f).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}fourier\_\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}L2}). For \(h ∈ L^{1} ∩ L^{2}\) the Fourier integral agrees a.e. with the \(L^{2}\) Fourier transform (test against smooth compactly supported functions; mirror of T2.5g).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}conj\_\allowbreak{}fderiv\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative}). For complex Schwartz test functions, \(∫ u \operatorname{conj}(∂_j ψ) = -∫ g \operatorname{conj}(ψ)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}fourier\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative}). For \(u, g ∈ L^{2}\) with \(g = ∂_j u\) weakly, the \(L^{2}\) Fourier transforms satisfy \(\hat{g}(ξ) = 2πi ξ_j \hat{u}(ξ)\) a.e.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}of\_\allowbreak{}fourier}). Converse of. If \(u, g ∈ L^{2}\) and \(\hat{g}(ξ) = 2πi ξ_j \hat{u}(ξ)\) a.e., then \(g = ∂_j u\) weakly.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}eq\_\allowbreak{}cexp}). The heat kernel as a complex Gaussian, \(p_s(x) = (2πs)^{-d/2} \exp (-(2s)^{-1} \ensuremath{\Vert}x\ensuremath{\Vert}^{2})\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}fourier\_\allowbreak{}heat\allowbreak{}Kernel}). The Fourier transform of the heat kernel: \(\hat p_s(ξ) = \exp(-2π^2 s|ξ|^2)\) (the Gaussian Fourier transform).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}sub\_\allowbreak{}comm}). \(p_s(x - y) = p_s(y - x)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integrable\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}complex}). The heat kernel is integrable (complex form).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integrable\_\allowbreak{}heat\allowbreak{}Kernel}). The heat kernel is integrable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}fourier\_\allowbreak{}heat\allowbreak{}Conv}). For integrable \(f\), the Fourier transform of \(P_s f = ∫ p_s(z - \cdot ) f(z) dz\) is \(\exp (-2π^{2} s \ensuremath{\Vert}ξ\ensuremath{\Vert}^{2}) \hat{f}(ξ)\) (convolution theorem).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}heat\allowbreak{}Kernel}). \(∫ p_s = 1\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}nonneg}). \(p_s ≥ 0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integrable\_\allowbreak{}heat\allowbreak{}Conv}). \(P_s f\) is integrable for integrable \(f\) (Young, \(L^{1} \ensuremath{\star} L^{1}\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}abs\_\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}le}). \(|P_s f| ≤ C\) when \(|f| ≤ C\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}heat\allowbreak{}Conv}). \(P_s f ∈ L^{2}\) for bounded integrable \(f\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}fourier\_\allowbreak{}L2\_\allowbreak{}heat\allowbreak{}Conv}). For bounded integrable \(f\) the \(L^{2}\) Fourier transform of \(P_s f\) is \(\exp (-2π^{2} s \ensuremath{\Vert}ξ\ensuremath{\Vert}^{2}) \hat{f}(ξ)\) a.e.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}conj\_\allowbreak{}fourier\_\allowbreak{}mul\_\allowbreak{}fourier}). For real \(f, g ∈ L^{2}\), \(∫ \operatorname{conj}(\hat{f}) \hat{g} = ∫ f g\) with the \(L^{2}\) Fourier transform.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integrable\_\allowbreak{}conj\_\allowbreak{}mul\_\allowbreak{}L2}). \(\operatorname{conj}(F) G ∈ L^{1}\) for \(F, G ∈ L^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}energy\_\allowbreak{}pair\_\allowbreak{}fourier}). The Fourier form of the Dirichlet form, \(1/2 ∫ \ensuremath{\langle\!\langle}W, V\ensuremath{\rangle\!\rangle} + ∫ w v = ∫ (1 + 2π^{2} \ensuremath{\Vert}ξ\ensuremath{\Vert}^{2}) \operatorname{conj}(\hat{w}) \hat{v}\) for \(w, v ∈ W^{1,2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}facts\_\allowbreak{}of\_\allowbreak{}compact}). For continuous compactly supported \(f\), \(f ∈ L^{1}\) and \(P_s f ∈ L^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}coord\_\allowbreak{}sum\_\allowbreak{}smul\_\allowbreak{}basis\allowbreak{}Vec}). \((Σ_j c_j e_j)_i = c_i\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}heat\allowbreak{}Conv}). For smooth compactly supported \(φ\), \(P_s φ\) has weak gradient \(P_s \ensuremath{\nabla}φ\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integrable\_\allowbreak{}weight\_\allowbreak{}conj\_\allowbreak{}mul\_\allowbreak{}fourier}). For smooth compactly supported \(φ\) and \(F ∈ L^{2}\), \((1 + 2π^{2}|ξ|^{2}) \operatorname{conj}(F) \hat{φ} ∈ L^{1}\) (the weighted \(\hat{φ}\) is Schwartz).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}eq\_\allowbreak{}fourier\_\allowbreak{}of\_\allowbreak{}compact}). \(∫ w φ = ∫ \operatorname{conj}(\hat{w}) \hat{φ}\) for \(w ∈ L^{2}\) and continuous compactly supported \(φ\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}eq\_\allowbreak{}fourier}). \(∫ w P_s φ = ∫ e^{-2π^{2} s|ξ|^{2}} \operatorname{conj}(\hat{w}) \hat{φ}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}Ioc\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}neg}). \(∫_0^t a e^{-s a} ds = 1 - e^{-t a}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}minimizer\_\allowbreak{}integral\_\allowbreak{}sub\_\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}nonneg}). For the obstacle minimizer \(w\) and every smooth compactly supported \(φ\ge0\): \(\int w\,(φ-e^{-t}P_tφ)\ge0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}norm\_\allowbreak{}to\allowbreak{}Lp\_\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}le}). \(P_s\) is an \(L^{2}\) contraction on continuous compactly supported functions (Plancherel \(|e^{-2π^{2} s|ξ|^{2}}| ≤ 1\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}abs\_\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}le\_\allowbreak{}norm\_\allowbreak{}to\allowbreak{}Lp}). Cauchy--Schwarz, \(|∫ f g| ≤ \ensuremath{\Vert}f\ensuremath{\Vert}_{2} \ensuremath{\Vert}g\ensuremath{\Vert}_{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}minimizer\_\allowbreak{}ae\_\allowbreak{}nonneg}). The obstacle minimizer is \(≥ 0\) a.e.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}heat\allowbreak{}Kernel}). The heat kernel is in \(L^{2}\) (bounded by \((2πs)^{-d/2}\) and integrable).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integrable\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}mem\allowbreak{}Lp}). For \(w ∈ L^{2}\), \(z ↦ p_s(z - y) w(z)\) is integrable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}of\_\allowbreak{}mem\allowbreak{}Lp}). \(P_s\) maps \(L^{2}\) into \(L^{2}\) (Young's inequality \(\ensuremath{\Vert}p_s \ensuremath{\star} w\ensuremath{\Vert}_{2} ≤ \ensuremath{\Vert}p_s\ensuremath{\Vert}_{1} \ensuremath{\Vert}w\ensuremath{\Vert}_{2}\) with \(q = 2\), \(∫ p_s = 1\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integrable\_\allowbreak{}prod\_\allowbreak{}heat\allowbreak{}Kernel}). Integrability on \(ℝ^d × ℝ^d\) of \((x, z) ↦ w(x) p_s(z - x) φ(z)\) for \(w ∈ L^{2}\) and continuous compactly supported \(φ\) (Tonelli: the iterated integral of the absolute value is \(∫ |w| P_s|φ| ≤ \ensuremath{\Vert}w\ensuremath{\Vert}_{2} \ensuremath{\Vert}P_s|φ|\ensuremath{\Vert}_{2}\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}comm}). For \(w ∈ L^{2}\) and continuous compactly supported \(φ\), \(∫ w P_s φ = ∫ (P_s w) φ\) (Fubini and \(p_s(z - x) = p_s(x - z)\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}minimizer\_\allowbreak{}heat\allowbreak{}Conv\_\allowbreak{}le}). The obstacle minimizer satisfies \(e^{-t} P_t w ≤ w\) a.e.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}eq}). For \(w\in L^2\) with \(w\ge0\) a.e., the \([0,\infty]\)-valued heat semigroup applied to \(w\) agrees with the real one: \(P_tw(y) = \int p_t(z-y)w(z)\,dz\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}minimizer\_\allowbreak{}supermedian}). The obstacle minimizer is a.e. \(1\)-supermedian, \(e^{-t} P_t w ≤ w\) a.e.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lower\allowbreak{}Semicontinuous\_\allowbreak{}heat\allowbreak{}Semigroup}). \(P_t f\) is lower semicontinuous for \(t > 0\) (Fatou, continuity of \(p_t\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}gaussian\_\allowbreak{}sub}). \(∫ e^{-c|a-m|^{2}} da = (π/c)^{d/2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}mul\_\allowbreak{}eq}). \(p_s(a) p_t(b-a) = K(b) e^{-((s+t)/(2st))|a - (s/(s+t)) b|^{2}}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}mul\_\allowbreak{}heat\allowbreak{}Kernel}). \(∫ p_s(z-y) p_t(w-z) dz = p_{s+t}(w-y)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}add}). Semigroup property \(P_s P_t = P_{s+t}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}one}). The Gaussian \(p_1\) has total mass one: \(\int p_1 = 1\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}eq\_\allowbreak{}lintegral\_\allowbreak{}scaled}). \(P_t g(y) = ∫ p_1(v) g(y + √t v) dv\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}tendsto\_\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}indicator}). \(P_t 1_U(x) → 1\) as \(t ↓ 0\) for \(x\) in the open set \(U\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}tendsto\_\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}of\_\allowbreak{}continuous}). \(P_t φ → φ\) pointwise as \(t ↓ 0\) for continuous compactly supported \(φ\) (Brownian scaling and dominated convergence).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}set\allowbreak{}Of\_\allowbreak{}lt\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}eq\_\allowbreak{}ball}). Every superlevel set \(\{w | s < p_t(w)\}\), \(s > 0\), is a ball centred at \(0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}ball\_\allowbreak{}le\_\allowbreak{}maximal}). \(∫_{B(x,r)} g ≤ |B(x,r)| \cdot  M g(x)\) for the centred maximal function \(M\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}le\_\allowbreak{}maximal}). The heat semigroup is dominated by the centred maximal function, \(P_t g ≤ C \cdot  M g\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}meas\_\allowbreak{}maximal\_\allowbreak{}gt\_\allowbreak{}le}). Weak-type bound for the centred maximal function: there is \(C<\infty\) such that for Borel \(g\ge0\) and \(c>0\), \(|\{Mg>c\}|\le C\|g\|_2^2/c^2\), where \(Mg(x) = \sup_{r>0}|B(x,r)|^{-1}\int_{B(x,r)}g\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}tendsto\_\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}of\_\allowbreak{}approx}). If \(g ≤ ψ_k + D_k\) and \(ψ_k ≤ g + D_k\) everywhere, \(P_t ψ_k(x) → ψ_k(x)\) as \(t ↓ 0\), and eventually in \(k\) both \(D_k(x)\) and \(\sup _{t>0} P_t D_k(x)\) are \(≤ e_k → 0\), then \(P_t g(x) → g(x)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}ae\_\allowbreak{}eventually\_\allowbreak{}small\_\allowbreak{}maximal}). If \(∫ D_k^{2} ≤ 16^{-k}\), then for a.e. \(x\), eventually in \(k\), both \(D_k(x)\) and the centred maximal function \(M D_k(x)\) are \(≤ 2^{-k}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}tendsto\_\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}ae}). \(P_t f → f\) a.e. as \(t ↓ 0\) for \(f ∈ L^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}antitone\_\allowbreak{}of\_\allowbreak{}supermedian}). If \(e^{-r} P_r g ≤ g\) a.e. for every \(r > 0\), then \(t ↦ e^{-t} P_t g(y)\) is antitone on \((0, ∞)\) at every point \(y\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}One\allowbreak{}Excessive\_\allowbreak{}version}). An a.e. \(1\)-supermedian \(w ∈ L^{2}\) with \(w ≥ 1\) a.e. on the open \(U\) has a \(1\)-excessive version \(v ≥ 1\) everywhere on \(U\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}of\_\allowbreak{}energy\allowbreak{}One\_\allowbreak{}lt\_\allowbreak{}top}). If \(W\) is a weak gradient of \(w\) and \(\ensuremath{\mathcal{E}}_1(w,w)<\infty\), then \(w\in L^2\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}One\allowbreak{}Excessive\_\allowbreak{}top}). The constant function \(\infty\) is \(1\)-excessive.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}energy\allowbreak{}One}). The \(L^2\) part of the energy bounds the square integral of the positive part: \(\int(w^+)^2\le\ensuremath{\mathcal{E}}_1(w,w)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}ae\_\allowbreak{}eq}). If \(v = w^+\) almost everywhere, then \(\int v^2 = \int(w^+)^2\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}One\allowbreak{}Excessive\_\allowbreak{}majorant}). Every \(u\) with \(u ≥ 1\) a.e. on the open \(U\) has a \(1\)-excessive majorant \(v ≥ 1\) on \(U\) with \(∫ v^{2} ≤ \ensuremath{\mathcal{E}}_1(u,u)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}eq\allowbreak{}Pot\allowbreak{}T\_\allowbreak{}sq\_\allowbreak{}le}). For \(T\ge0\) and open \(U\): \(\|e_U\|_2^2\le\mathrm{Cap}_1(U)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}open\_\allowbreak{}lintegral\_\allowbreak{}eq\allowbreak{}Pot\allowbreak{}T\_\allowbreak{}lt}). A \((1,2)\)-null \(S\) lies in open \(U\) with \(\ensuremath{\Vert}e_U\ensuremath{\Vert}^{2}_{L^{2}} < ε\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}forall\_\allowbreak{}le}). A function dominated by measurable functions of arbitrarily small \(L^{2}\) norm vanishes a.e.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}hit\allowbreak{}Event\_\allowbreak{}mono}). Hitting events are monotone in the target set.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}hit\allowbreak{}Pos\_\allowbreak{}eq\_\allowbreak{}i\allowbreak{}Union}). Visiting \(S\) at a positive time means visiting it during some \([1/(n+1), T]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}hit\allowbreak{}After\_\allowbreak{}eq\_\allowbreak{}preimage\_\allowbreak{}shift}). Visiting \(S\) during \([s, T]\) is visiting it with the shifted path during \([0, T - s]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}analytic\allowbreak{}Set\_\allowbreak{}hit\allowbreak{}Event}). The hitting event of a Borel set is analytic: it is the projection to \(Ω\) of the Borel set \(\{(t, ω) : ω(t) ∈ S\}\) of the Polish space \([0,T] × Ω\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measure\_\allowbreak{}image\_\allowbreak{}eq\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}bounded}). For any \(f : ℕ^{ℕ} → X\), \(μ(f(S)) = \sup _k μ(f(S ∩ \{x_m ≤ k\}))\) (continuity of the outer measure from below).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Compact\_\allowbreak{}bounded\allowbreak{}Seqs}). \(\{x ∈ ℕ^{ℕ} : x_i ≤ k_i ∀ i\}\) is compact (Tychonoff).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}null\allowbreak{}Measurable\allowbreak{}Set\_\allowbreak{}of\_\allowbreak{}forall\_\allowbreak{}compact}). A set approximable from inside by compact sets up to every \(ε > 0\) (for finite \(μ\)) is \(μ\)-null-measurable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}i\allowbreak{}Inter\_\allowbreak{}closure\_\allowbreak{}image\_\allowbreak{}subset}). For continuous \(f : ℕ^{ℕ} → X\), \(X\) Hausdorff, \(⋂_m cl f(\{x_i ≤ k_i, i < m\}) ⊆ f(\{x_i ≤ k_i ∀ i\})\) (cylinder basis + compactness).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}bounds\_\allowbreak{}measure\_\allowbreak{}image\_\allowbreak{}ge}). For finite \(μ\) and \(ε > 0\) there are bounds \(k_i\) with \(μ(\operatorname{range} f) ≤ μ(f(\{x_i ≤ k_i, i < m\})) + ε\) for every \(m\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}compact\_\allowbreak{}subset\_\allowbreak{}measure\_\allowbreak{}ge}). An analytic set has compact subsets of measure within \(ε\) of its (outer) measure, for finite Borel \(μ\) on a Hausdorff space.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}null\allowbreak{}Measurable\allowbreak{}Set\_\allowbreak{}of\_\allowbreak{}analytic\allowbreak{}Set}). Analytic subsets of a Polish space are universally measurable, in particular null-measurable for every finite Borel measure.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}null\allowbreak{}Measurable\allowbreak{}Set\_\allowbreak{}hit\allowbreak{}Event}). The hitting event of a Borel set is \(\ensuremath{\mathbb{P}}_y\)-null-measurable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}ae\_\allowbreak{}hitting\_\allowbreak{}horizon\_\allowbreak{}mono}). A.e.-non-hitting on \([0,T]\) gives a.e.-non-hitting on \([0,T']\), \(0 ≤ T' ≤ T\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measure\_\allowbreak{}shift\_\allowbreak{}preimage\_\allowbreak{}eq\_\allowbreak{}zero}). If an analytic \(A\) is \(\ensuremath{\mathbb{P}}_z\)-null for a.e. \(z\), then \(θ_s^{-1} A\) is \(\ensuremath{\mathbb{P}}_x\)-null for every \(x\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/HittingSteps.lean}{WeakPathwiseIto/Bessel/HittingSteps.lean}}

\subsection{Theorem 2.6}\label{theorem-2.6}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Theorem 2.6 (AI paraphrase)}

\textbf{Theorem 2.6 ({[}Ste70{]}).} For every integer \(k\geq 1\) and every \(1<p<\infty\), the Bessel potential space and Sobolev space coincide: \[\mathcal L_k^p(\mathbb R^d)=W^{k,p}(\mathbb R^d),\] meaning that a function lies in \(\mathcal L_k^p(\mathbb R^d)\) if and only if it lies in \(W^{k,p}(\mathbb R^d)\), with equivalent norms \(\|\cdot\|_{\mathcal L_k^p(\mathbb R^d)}\) and \(\|\cdot\|_{W^{k,p}(\mathbb R^d)}\).
\end{sourcequote}

\textbf{Theorem 2.6} ({[}Ste70{]}).

For \texttt{k\ ≥\ 1} and \texttt{1\ \textless{}\ p\ \textless{}\ ∞}, \texttt{\ensuremath{\mathcal{L}}\^{}p\_k(ℝ\^{}d)\ =\ W\^{}\{k,p\}(ℝ\^{}d)}: \texttt{F\ ∈\ \ensuremath{\mathcal{L}}\^{}p\_k} iff \texttt{F\ ∈\ W\^{}\{k,p\}}, and the norms \texttt{\ensuremath{\Vert}·\ensuremath{\Vert}\_\{\ensuremath{\mathcal{L}}\^{}p\_k\}} and \texttt{\ensuremath{\Vert}·\ensuremath{\Vert}\_\{W\^{}\{k,p\}\}} are equivalent.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}6}). \textbf{Theorem 2.6} ({[}Ste70{]}). For \(k ≥ 1\) and \(1 < p < ∞\), \(\ensuremath{\mathcal{L}}^p_k(ℝ^d) = W^{k,p}(ℝ^d)\): \(F ∈ \ensuremath{\mathcal{L}}^p_k\) iff \(F ∈ W^{k,p}\), and the norms \(\ensuremath{\Vert}\cdot \ensuremath{\Vert}_{\ensuremath{\mathcal{L}}^p_k}\) and \(\ensuremath{\Vert}\cdot \ensuremath{\Vert}_{W^{k,p}}\) are equivalent.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/Theorem26.lean}{WeakPathwiseIto/Bessel/Theorem26.lean}}\par\smallskip

\subsection{Theorem 2.9: proof steps}\label{theorem-2.9-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Theorem 2.9 (AI paraphrase)}

As a consequence of {[}BH93, Corollary 4{]}:

\textbf{Theorem 2.9 ({[}BH93{]}).} For every \(k\in\mathbb N\) and \(1<p<\infty\), any function \(F\in W^{k,p}(\mathbb R^d)\) has a \((k,p)\)-polar set of non-Lebesgue points.
\end{sourcequote}

\texttt{k\ =\ 0}: \texttt{(0,\ p)}-null sets are the Lebesgue-null sets, and non-Lebesgue points of an \texttt{L\^{}p} function form a null set (Lebesgue differentiation).

\texttt{k\ ≥\ 1}: by Theorem 2.6, \texttt{F\ =\ g\_\allowbreak{}k\ \ensuremath{\star}\ f} a.e. with \texttt{f\ ∈\ L\^{}p}; approximate \texttt{f} by continuous compactly supported \texttt{f\_\allowbreak{}j} with \texttt{\ensuremath{\Vert}f\ -\ f\_j\ensuremath{\Vert}\_p\ ≤\ 4\^{}\{-j\}}; \texttt{M\_1(g\_k\ \ensuremath{\star}\ \textbar{}u\textbar{})\ ≤\ g\_k\ \ensuremath{\star}\ M\_1\textbar{}u\textbar{}} and the Hardy--Littlewood bound give the capacitary weak-type estimate \texttt{B\_\{k,p\}(\{M\_1(g\_k\ \ensuremath{\star}\ \textbar{}u\textbar{})\ \textgreater{}\ λ\})\ ≤\ C\ λ\^{}\{-p\}\ \ensuremath{\Vert}u\ensuremath{\Vert}\_p\^{}p}; the sets \texttt{S\_j\ =\ \{M\_1(g\_k\ \ensuremath{\star}\ \textbar{}f\ -\ f\_j\textbar{})\ \textgreater{}\ 2\^{}\{-j\}\}} have summable capacities, so \texttt{limsup\ S\_\allowbreak{}j} is null; off it, \texttt{M\_1\textbar{}F\ -\ F\_j\textbar{}(x)\ →\ 0} with \texttt{F\_\allowbreak{}j\ =\ g\_\allowbreak{}k\ \ensuremath{\star}\ f\_\allowbreak{}j} continuous, so \texttt{x} is a Lebesgue point.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}volume\_\allowbreak{}non\allowbreak{}Lebesgue\_\allowbreak{}eq\_\allowbreak{}zero}). The non-Lebesgue points of a locally integrable function form a Lebesgue-null set.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}volume\_\allowbreak{}eq\_\allowbreak{}zero}). Lebesgue-null sets are \((0, p)\)-null (\(g_0 \ensuremath{\star} h = h\); take \(h = 1\) on a Borel null superset).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point\_\allowbreak{}congr\_\allowbreak{}ae}). If \(F = F'\) almost everywhere, then \(x\) is a Lebesgue point of \(F\) iff it is one of \(F'\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}exists\_\allowbreak{}potential\_\allowbreak{}rep}). For \(k ≥ 1\), \(F ∈ W^{k,p}\) is \(g_k \ensuremath{\star} f\) a.e. for some \(f ∈ L^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}exists\_\allowbreak{}continuous\_\allowbreak{}approx}). \(f ∈ L^p\), \(p < ∞\), is approximated by continuous compactly supported \(f_j\) with \(\ensuremath{\Vert}f - f_j\ensuremath{\Vert}_p ≤ 4^{-j}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}continuous\_\allowbreak{}potential}). For \(k\ge1\) and continuous compactly supported \(f\), the potential \(g_k\star f\) is continuous.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}local\allowbreak{}Maximal\_\allowbreak{}potential\_\allowbreak{}le}). For \(u ∈ L^p\), \(p > 1\), \(M_1(g_k \ensuremath{\star} u)(x) ≤ (g_k \ensuremath{\star} M_1|u|)(x)\) (Fubini: averages commute with convolution; \(M_1|u|\) is finite a.e.).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}superlevel\_\allowbreak{}le}). For measurable \(h ≥ 0\) and \(λ > 0\), \(B_{α,p}(\{g_{α} \ensuremath{\star} h > λ\}) ≤ λ^{-p} \ensuremath{\Vert}h\ensuremath{\Vert}_p^p\) (\(h/λ\) is feasible).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}maximal\_\allowbreak{}superlevel\_\allowbreak{}le}). Capacitary weak-type estimate: for \(k\ge1\) and \(p>1\) there is \(C\) such that for every \(u\in L^p\) and every \(\lambda>0\), \(B_{k,p}(\{M_1(g_k\star u)>\lambda\})\le C\,\lambda^{-p}\,\|u\|_p^p\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}limsup\_\allowbreak{}of\_\allowbreak{}summable}). If \(∑_j B_{α,p}(S_j) < ∞\) then \(\limsup _j S_j\) is \((α, p)\)-null (countable subadditivity).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point\_\allowbreak{}of\_\allowbreak{}tendsto\_\allowbreak{}maximal}). If continuous \(F_j\) satisfy \(M_1|F-F_j|(x)\to0\), then \(x\) is a Lebesgue point of \(F\), with value \(\lim_jF_j(x)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}proof\_\allowbreak{}zero}). Theorem 2.9 for \(k=0\): for \(F\in L^p\), the set of non-Lebesgue points of \(F\) is Lebesgue-null, hence \((0,p)\)-null.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}potential\_\allowbreak{}sub\_\allowbreak{}approx\_\allowbreak{}ae}). For \(k ≥ 1\), \(f ∈ L^p\) and continuous compactly supported \(f_j\), \(g_k \ensuremath{\star} f - g_k \ensuremath{\star} f_j = g_k \ensuremath{\star} (f - f_j)\) a.e.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}superlevel\_\allowbreak{}approx\_\allowbreak{}le}). With \(S_j = \{M_1(g_k \ensuremath{\star} f - g_k \ensuremath{\star} f_j) > 2^{-j}\}\) and \(\ensuremath{\Vert}f - f_j\ensuremath{\Vert}_p ≤ 4^{-j}\), \(B_{k,p}(S_j) ≤ C (2^{-p})^j\) (\(M_1\) depends only on the a.e. class, and the capacitary maximal inequality gives \(C 2^{jp} 4^{-jp} = C (2^{-p})^j\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}tsum\_\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}superlevel\_\allowbreak{}lt\_\allowbreak{}top}). The capacities \(B_{k,p}(S_j)\) of the sets \(S_j = \{M_1(g_k\star f-g_k\star f_j)>2^{-j}\}\) have a finite sum (geometric series with ratio \(2^{-p}<1\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point\_\allowbreak{}of\_\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}limsup}). If \(x ∉ \limsup  S_j\) then eventually \(M_1(g_k \ensuremath{\star} f - F_j)(x) ≤ 2^{-j} → 0\) with \(F_j = g_k \ensuremath{\star} f_j\) continuous, so \(x\) is a Lebesgue point of \(g_k \ensuremath{\star} f\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}non\allowbreak{}Lebesgue\_\allowbreak{}subset\_\allowbreak{}limsup}). If \(F = g_k\star f\) a.e., every non-Lebesgue point of \(F\) lies in \(\limsup_jS_j\), where \(S_j = \{M_1(g_k\star f - g_k\star f_j)>2^{-j}\}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}proof\_\allowbreak{}pos}). Theorem 2.9 for \(k\ge1\): for \(F\in W^{k,p}\), \(1<p<\infty\), the set of non-Lebesgue points of \(F\) is \((k,p)\)-null; it is contained in \(\limsup_jS_j\), whose capacities are summable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}proof}). \textbf{Theorem 2.9.} For \(d,k\in\mathbb N\), \(1<p<\infty\) and \(F\in W^{k,p}(ℝ^d)\), the set \(\{x : x\text{ is not a Lebesgue point of }F\}\) is \((k,p)\)-null.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/Theorem29Steps.lean}{WeakPathwiseIto/Bessel/Theorem29Steps.lean}}

\subsection{\texorpdfstring{Choquet capacitability of \(B_{1,2}\)}{Choquet capacitability of B\_\{1,2\}}}\label{choquet-capacitability-of-b_12}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Section 2.2, polarity and \(B_{1,2}\)-capacity (AI paraphrase)}

When \(E\subset\mathbb R^d\) is a Borel set, \(E\) is polar for Brownian motion exactly when its capacity for the Dirichlet form of Brownian motion vanishes ({[}FOT11, Theorem 4.2.1 and Section 4.2{]}); and that happens exactly when its Bessel \((1,2)\)-capacity vanishes. The reason is that the \(1\)-resolvent kernel of Brownian motion differs from \(g_2=g_1*g_1\) only by multiplication by a constant and a rescaling of the space variable. Each of these two kernels is bounded above and below by constant multiples of the other near the origin, and both stay bounded away from the origin; hence the dual description of Bessel capacity ({[}AH96, Sections 2.5--2.6{]}) shows that the energy capacity built from the resolvent kernel and \(B_{1,2}\) vanish on precisely the same sets (equivalently, on \(W^{1,2}(\mathbb R^d)\) the norm induced by the Brownian Dirichlet form is equivalent to the norm of \(\mathcal L_1^2\)). Therefore \(E\) is polar precisely when it is \((1,2)\)-polar. In this discussion polarity always means that Brownian motion meets the set at some strictly positive time, and the polar sets are the same whether one uses a fixed finite horizon \(T>0\) or the whole half-line \((0,\infty)\).
\end{sourcequote}

Step P1 of the polar-implies-null chain (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar}): a Borel set of positive \texttt{(1,2)}-capacity contains a compact set of positive capacity.

Route: \texttt{B\_\{1,2\}} is a Choquet capacity for the paving of compact sets (P1.1: continuity along decreasing compacts, from outer regularity on compacts; P1.2: continuity along increasing sequences, from the uniform convexity of \texttt{L\textsuperscript{2}}). Choquet capacitability (the theorem) is reused from the vendored \texttt{Brownian\allowbreak{}Motion.\allowbreak{}Choquet.\allowbreak{}Capacity} (\texttt{Measure\allowbreak{}Theory.\allowbreak{}Is\allowbreak{}Paving\allowbreak{}Analytic.\allowbreak{}is\allowbreak{}Capacitable}, R. Degenne, pruned copy of RemyDegenne/brownian-motion \texttt{497e5e2}, see \texttt{PROVENANCE.\allowbreak{}md}), applied on the compact Polish space \texttt{closed\allowbreak{}Ball\ 0\ R}, where closed sets are compact (P1.3--P1.5). The Chebyshev-type capacity bound is reused from \texttt{theorem\_\allowbreak{}2\_\allowbreak{}9.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}superlevel\_\allowbreak{}le}.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}admissible\_\allowbreak{}lt}). \(B_{1,2}(S) < c\) gives an admissible measurable \(h ≥ 0\) with \(g_1 \ensuremath{\star} h ≥ 1\) on \(S\) and \(\ensuremath{\Vert}h\ensuremath{\Vert}_{2}^{2} < c\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Open\_\allowbreak{}lt\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Compact}). If \(B_{1,2}(K) < c\), some open \(U ⊇ K\) has \(B_{1,2}(U) < c\) (compactness of \(K\) is not needed).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}subset\_\allowbreak{}of\_\allowbreak{}antitone\_\allowbreak{}is\allowbreak{}Compact}). If decreasing compacts have intersection inside an open \(U\), one of them already lies in \(U\) (finite intersection property).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}i\allowbreak{}Inter\_\allowbreak{}antitone\_\allowbreak{}is\allowbreak{}Compact}). \(B_{1,2}\) is continuous along decreasing sequences of compact sets.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}add}). \(g_1 \ensuremath{\star} (h_{1} + h_{2}) = g_1 \ensuremath{\star} h_{1} + g_1 \ensuremath{\star} h_{2}\) for measurable \(h_{1}, h_{2} ≥ 0\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}le\_\allowbreak{}midpoint}). If \(h_{1}\) is admissible for \(S_{1}\) and \(h_{2}\) for \(S_{2} ⊇ S_{1}\), then \((h_{1} + h_{2})/2\) is admissible for \(S_{1}\), so \(B(S_{1}) ≤ \ensuremath{\Vert}(h_{1} + h_{2})/2\ensuremath{\Vert}_{2}^{2}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}integral\_\allowbreak{}sq\_\allowbreak{}half\_\allowbreak{}sub}). \(\ensuremath{\Vert}(f - g)/2\ensuremath{\Vert}^{2} = (\ensuremath{\Vert}f\ensuremath{\Vert}^{2} + \ensuremath{\Vert}g\ensuremath{\Vert}^{2})/2 - \ensuremath{\Vert}(f + g)/2\ensuremath{\Vert}^{2}\), as real integrals of squares.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}rpow\_\allowbreak{}two\_\allowbreak{}eq\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}integral}). For \(f\in L^2(ℝ^d)\): \(\|f\|_2^2 = \int f^2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}integral\_\allowbreak{}sq\_\allowbreak{}half\_\allowbreak{}sub\_\allowbreak{}le}). For \(n ≤ m\), near-optimal admissible \(h_n, h_m\) satisfy \(∫ ((h_n - h_m)/2)^{2} ≤ (B(A_m) - B(A_n))/2 + 1/(n+1)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}dist\_\allowbreak{}to\allowbreak{}Lp\_\allowbreak{}sq}). For \(f,g\in L^2\), the \(L^2\) distance of their classes satisfies \(\operatorname{dist}(f,g)^2 = 4\int((f-g)/2)^2\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}cauchy\allowbreak{}Seq\_\allowbreak{}of\_\allowbreak{}sq\_\allowbreak{}dist\_\allowbreak{}le}). If \(b\) is monotone and bounded above and \(\operatorname{dist} (F n, F m)^{2} ≤ 2 (b m - b n) + 4/(n+1)\) for \(n ≤ m\), then \(F\) is Cauchy.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}cauchy\allowbreak{}Seq\_\allowbreak{}admissible}). For increasing \(A_n\) with \(B(A_n) ≤ L < ∞\), admissible \(h_n\) with \(\ensuremath{\Vert}h_n\ensuremath{\Vert}_{2}^{2} ≤ B(A_n) + 1/(n+1)\) form a Cauchy sequence in \(L^{2}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}cauchy\allowbreak{}Seq}). An \(L^{2}\)-Cauchy sequence of nonnegative functions converges in \(L^{2}\) to a measurable \(h ≥ 0\) (\(Lp\) is complete; take a Borel version of the limit and its positive part, which is a.e. equal).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}fast\_\allowbreak{}subseq}). \(L^{2}\) convergence gives a strictly increasing subsequence with \(\ensuremath{\Vert}h_{n_j} - g\ensuremath{\Vert}_{2} ≤ (1/4)^j\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}tendsto}). If \(\ensuremath{\Vert}h_n\ensuremath{\Vert}_{2}^{2} ≤ b_n\) and \(h_n → g\) in \(L^{2}\), then \(\ensuremath{\Vert}g\ensuremath{\Vert}_{2}^{2} ≤ \liminf  b_n\); stated with an eventual bound \(b_n ≤ L + 1/(n+1)\) (continuity of the \(L^{2}\) norm).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}le\_\allowbreak{}add\_\allowbreak{}abs\_\allowbreak{}sub}). For measurable \(h,h'\): \(g_1\star h'\le g_1\star h + g_1\star|h'-h|\) pointwise.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}i\allowbreak{}Union\_\allowbreak{}exceptional\_\allowbreak{}le}). If \(\ensuremath{\Vert}u_j\ensuremath{\Vert}_{2} ≤ (1/4)^j\), the sets \(E_j = \{g_1 \ensuremath{\star} |u_j| > (1/2)^j\}\) satisfy \(B(\ensuremath{\bigcup}_{j ≥ J} E_j) ≤ ∑_j 4^{-(j+J)}\) (countable subadditivity and the Chebyshev bound \(B(E_j) ≤ 4^j \ensuremath{\Vert}u_j\ensuremath{\Vert}_{2}^{2} ≤ 4^{-j}\)).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}off\_\allowbreak{}exceptional}). If \(h_{n_j}\to g\) fast in \(L^2\), where \(h_n\) is admissible for \(A_n\), then every \(x\in\bigcup_nA_n\) outside \(\bigcup_{j\ge J}E_j\) satisfies \((g_1\star g)(x)\ge1\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}admissible}). If \(h ≥ 0\) is measurable with \(g_1 \ensuremath{\star} h ≥ 1\) on \(S\), then \(B_{1,2}(S) ≤ \ensuremath{\Vert}h\ensuremath{\Vert}_{2}^{2}\) (the infimum in Definition 2.7).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}le\_\allowbreak{}add\_\allowbreak{}of\_\allowbreak{}admissible\_\allowbreak{}off}). If \(g ≥ 0\) is measurable with \(g_1 \ensuremath{\star} g ≥ 1\) on \(S \ E\), then \(B_{1,2}(S) ≤ \ensuremath{\Vert}g\ensuremath{\Vert}_{2}^{2} + B_{1,2}(E)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}admissible\_\allowbreak{}seq}). If every \(B_{1,2}(A_n)\) is finite, there are admissible \(h_n\) for \(A_n\) with \(\|h_n\|_2^2\le B_{1,2}(A_n)+1/(n+1)\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}tendsto\_\allowbreak{}tsum\_\allowbreak{}quarter\_\allowbreak{}pow}). \(\sum_j4^{-(j+J)} = \tfrac43\,4^{-J}\to0\) as \(J\to\infty\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}i\allowbreak{}Union\_\allowbreak{}monotone}). \(B_{1,2}\) is continuous along increasing sequences of arbitrary sets.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}is\allowbreak{}Compact\_\allowbreak{}image\_\allowbreak{}ball}). A closed subset of the closed ball \(\bar B(0,R)\) has compact image in \(ℝ^d\).

\textbf{Definition} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}ball\allowbreak{}Capacity}). The capacity \(S\mapsto B_{1,2}(S)\) on subsets of the closed ball \(\bar B(0,R)\), regarded as a Choquet capacity: it is monotone, continuous along increasing sequences and along decreasing sequences of compact sets.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}is\allowbreak{}Paving\allowbreak{}Analytic\_\allowbreak{}ball}). The trace \(A\cap\bar B(0,R)\) of a Borel set \(A\) is analytic for the paving of closed sets (the ball is Polish).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}is\allowbreak{}Closed\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}countable\allowbreak{}Inf\allowbreak{}Closure}). Countable intersections of closed subsets of the ball are closed.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Compact\_\allowbreak{}of\_\allowbreak{}ball}). If the trace \(A\cap\bar B(0,R)\) of a Borel set \(A\) has positive capacity, then \(A\) contains a compact set of positive capacity (Choquet's capacitability theorem).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}ball\_\allowbreak{}ne\_\allowbreak{}zero}). If a Borel set \(A\) has positive capacity, then so does \(A\cap\bar B(0,R)\) for some \(R\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/Capacitability.lean}{WeakPathwiseIto/Bessel/Capacitability.lean}}

\subsection{Finite-energy measures on compact sets}\label{finite-energy-measures-on-compact-sets}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Section 2.2, polarity and \(B_{1,2}\)-capacity (AI paraphrase)}

When \(E\subset\mathbb R^d\) is a Borel set, \(E\) is polar for Brownian motion exactly when its capacity for the Dirichlet form of Brownian motion vanishes ({[}FOT11, Theorem 4.2.1 and Section 4.2{]}); and that happens exactly when its Bessel \((1,2)\)-capacity vanishes. The reason is that the \(1\)-resolvent kernel of Brownian motion differs from \(g_2=g_1*g_1\) only by multiplication by a constant and a rescaling of the space variable. Each of these two kernels is bounded above and below by constant multiples of the other near the origin, and both stay bounded away from the origin; hence the dual description of Bessel capacity ({[}AH96, Sections 2.5--2.6{]}) shows that the energy capacity built from the resolvent kernel and \(B_{1,2}\) vanish on precisely the same sets (equivalently, on \(W^{1,2}(\mathbb R^d)\) the norm induced by the Brownian Dirichlet form is equivalent to the norm of \(\mathcal L_1^2\)). Therefore \(E\) is polar precisely when it is \((1,2)\)-polar. In this discussion polarity always means that Brownian motion meets the set at some strictly positive time, and the polar sets are the same whether one uses a fixed finite horizon \(T>0\) or the whole half-line \((0,\infty)\).
\end{sourcequote}

Step P2 of the polar-implies-null chain (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar}): a compact set \texttt{K} with \texttt{B\_\{1,2\}(K)\ \textgreater{}\ 0} carries a nonzero finite measure of finite energy \texttt{\ensuremath{\Vert}g\_1\ \ensuremath{\star}\ μ\ensuremath{\Vert}\_2\textsuperscript{2}\ \textless{}\ ∞}.

Route (divergence of \emph{route} only, not of statement; the paper proves nothing here): Adams--Hedberg {[}AH96, Thm 2.2.7{]} derive this from the dual definition of capacity via the minimax theorem. We instead reuse the Meyers equilibrium measures already formalized in \texttt{Bessel\allowbreak{}Capacity.\allowbreak{}lean} (\texttt{exists\_\allowbreak{}equilibrium}, S4; \texttt{one\_\allowbreak{}le\_\allowbreak{}lintegral\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}of\_\allowbreak{}ae}, S3; Prokhorov, S4a; lower semicontinuity of the energy, S4b), on the compact neighbourhoods \texttt{K\_\allowbreak{}n\ =\ cthickening\ (1/\allowbreak{}(n+1))\ K} of positive volume: the equilibrium measure \texttt{μ\_\allowbreak{}n} of \texttt{K\_\allowbreak{}n} has energy \texttt{W\_\allowbreak{}n} with \texttt{B\_\{1,2\}(K)\ ≤\ B\_\{1,2\}(int\ K\_n)\ ≤\ W\_n⁻¹} (P2.1), so the energies are bounded by \texttt{B\_\{1,2\}(K)⁻¹}; a weak limit lives on \texttt{⋂\ K\_\allowbreak{}n\ =\ K} and has energy \texttt{≤\ B\_\{1,2\}(K)⁻¹\ \textless{}\ ∞}.

\textbf{Alignment notes.} The paper gives no proof of this step. Adams--Hedberg use minimax; we use Meyers' equilibrium measures on shrinking compact neighbourhoods. Route divergence only.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}le\_\allowbreak{}inv\_\allowbreak{}of\_\allowbreak{}ae}). If a finite measure \(μ\) has energy \(W ∈ (0, ∞)\) and \(g_1 \ensuremath{\star} (g_1 \ensuremath{\star} μ) ≥ W\) a.e. on an open \(G\), then \(B_{1,2}(G) ≤ W^{-1}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}probability\allowbreak{}Measure\_\allowbreak{}energy\_\allowbreak{}le}). A compact \(L\) of positive volume carries a probability measure whose energy is at most \(B_{1,2}(\operatorname{int} L)^{-1}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}nonempty\_\allowbreak{}of\_\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}ne\_\allowbreak{}zero}). A set of nonzero \(B_{1,2}\)-capacity is nonempty.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}volume\_\allowbreak{}cthickening\_\allowbreak{}pos}). The closed \(δ\)-neighbourhood of a nonempty set has positive volume.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}subset\_\allowbreak{}interior\_\allowbreak{}cthickening}). \(K\) lies in the interior of its closed \(δ\)-neighbourhood.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}i\allowbreak{}Inter\_\allowbreak{}cthickening\_\allowbreak{}eq}). A closed set is the intersection of its closed \(1/(n+1)\)-neighbourhoods.

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}seq\_\allowbreak{}energy\_\allowbreak{}le}). A compact \(K\) with \(B_{1,2}(K) ≠ 0\) carries, on each neighbourhood \(K_n = \operatorname{cthickening} (1/(n+1)) K\), a probability measure of energy at most \(B_{1,2}(K)^{-1}\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}measure\_\allowbreak{}compl\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}tendsto}). A weak limit of probability measures eventually carried by a closed set \(F\) is carried by \(F\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}exists\_\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}cthickening}). Probability measures carried by the shrinking neighbourhoods \(K_n\) of a compact \(K\) have a weakly convergent subsequence whose limit is carried by \(K\).

\textbf{Theorem} (\texttt{bessel\allowbreak{}Capacity.\allowbreak{}energy\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}tendsto}). A weak limit of probability measures of energy \(≤ C\) has energy \(≤ C\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/FiniteEnergy.lean}{WeakPathwiseIto/Bessel/FiniteEnergy.lean}}\par\smallskip

\subsection{Second-moment hitting bound}\label{second-moment-hitting-bound}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Section 2.2, polarity and \(B_{1,2}\)-capacity (AI paraphrase)}

When \(E\subset\mathbb R^d\) is a Borel set, \(E\) is polar for Brownian motion exactly when its capacity for the Dirichlet form of Brownian motion vanishes ({[}FOT11, Theorem 4.2.1 and Section 4.2{]}); and that happens exactly when its Bessel \((1,2)\)-capacity vanishes. The reason is that the \(1\)-resolvent kernel of Brownian motion differs from \(g_2=g_1*g_1\) only by multiplication by a constant and a rescaling of the space variable. Each of these two kernels is bounded above and below by constant multiples of the other near the origin, and both stay bounded away from the origin; hence the dual description of Bessel capacity ({[}AH96, Sections 2.5--2.6{]}) shows that the energy capacity built from the resolvent kernel and \(B_{1,2}\) vanish on precisely the same sets (equivalently, on \(W^{1,2}(\mathbb R^d)\) the norm induced by the Brownian Dirichlet form is equivalent to the norm of \(\mathcal L_1^2\)). Therefore \(E\) is polar precisely when it is \((1,2)\)-polar. In this discussion polarity always means that Brownian motion meets the set at some strictly positive time, and the polar sets are the same whether one uses a fixed finite horizon \(T>0\) or the whole half-line \((0,\infty)\).
\end{sourcequote}

Step P3 of the polar-implies-null chain (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar}): if a compact \texttt{K} carries a nonzero finite measure \texttt{μ} with \texttt{\ensuremath{\Vert}g\_1\ \ensuremath{\star}\ μ\ensuremath{\Vert}\_2\ \textless{}\ ∞}, Brownian motion hits \texttt{K} at positive times with positive probability.

The paper gives no proof (v3 justifies the equivalence for Borel sets via {[}FOT11, Thm. 4.2.1{]} and {[}AH96, §§2.5--2.6{]}). We follow the lower-bound half of the proof of {[}MP, Thm 8.23{]} (P. Mörters, Y. Peres, \emph{Brownian Motion}, draft of May 25 2008, pp.~228--230), step by step: * MP1: the occupation variable \texttt{Z\_ε\ =\ ∫∫\ 1\{B(t)\ ∈\ B(y,ε)\}\ /\ h\_ε(0,y)\ dt\ dν(y)}; * MP2: its first moment (\texttt{E\_\allowbreak{}0\ Z\_\allowbreak{}ε\ =\ 1}); * MP3: symmetrization \texttt{E\ Z\_ε\textsuperscript{2}\ =\ 2\ E\ ∫∫\_\{s\textless{}t\}}; * MP4: the Markov property at the earlier time \texttt{s}; * MP5: a uniform bound of the kernel by the Martin kernel (Prop 8.21) and \texttt{ε\ ↓\ 0}, giving \texttt{lim\ E\ Z\_\allowbreak{}ε\textsuperscript{2}\ ≤\ 2\ I\_\allowbreak{}M(ν)}; * MP6: Paley--Zygmund, \texttt{P(Z\_ε\ \textgreater{}\ 0)\ ≥\ (E\ Z\_ε)\textsuperscript{2}\ /\ E\ Z\_ε\textsuperscript{2}}; * MP7: compactness: a path visiting every \texttt{ε}-neighbourhood of \texttt{A} hits \texttt{A}. Divergence (of route; MP's result does not cover our setting): MP's ``transient Brownian motion'' is (1) \texttt{d\ ≥\ 3}, \texttt{T\ =\ ∞}, (2) exponential killing, or (3) exit from a bounded domain, and MP explicitly exclude a fixed horizon; their capacity is the Martin capacity. Our setting is a fixed horizon \texttt{T}, any \texttt{d}, and the Bessel capacity \texttt{B\_\{1,2\}}. So we keep MP's skeleton and change: * MP1: normalize by \texttt{\textbar{}B(0,ε)\textbar{}} instead of \texttt{h\_\allowbreak{}ε(0,y)} and integrate over \texttt{t\ ∈\ (s,\ T)}, \texttt{s\ =\ T/\allowbreak{}2}, so \texttt{Z\_ε\ =\ ∫\_s\^{}T\ f\_ε(B\_t)\ dt} with the mollified density \texttt{f\_ε(z)\ =\ μ(B(z,ε))\ /\ \textbar{}B(0,ε)\textbar{}}; * MP2: a uniform lower bound \texttt{E\_x\ Z\_ε\ ≥\ c\ \textgreater{}\ 0} (heat kernel bounded below on \texttt{{[}s,T{]}\ ×\ bounded}) instead of \texttt{=\ 1}; * MP4--MP5: instead of the supremum \texttt{h*\_\allowbreak{}ε} and Prop 8.21 (harmonic-measure bounds, which MP prove only for cases (1), (3)), the exact two-time formula, \texttt{p\_t\ ≤\ (2πs)\^{}\{-d/2\}} for \texttt{t\ ≥\ s}, the truncated Green kernel \texttt{∫\_0\^{}T\ p\_r\ ≤\ 2e\^{}\{T/2\}\ g\_2\ =\ 2e\^{}\{T/2\}\ g\_1\ \ensuremath{\star}\ g\_1} (subordination), and \texttt{\ensuremath{\Vert}g\_\allowbreak{}1\ \ensuremath{\star}\ f\_\allowbreak{}ε\ensuremath{\Vert}\_\allowbreak{}2\ ≤\ \ensuremath{\Vert}g\_\allowbreak{}1\ \ensuremath{\star}\ μ\ensuremath{\Vert}\_\allowbreak{}2}: a bound uniform in \texttt{ε}, so no \texttt{ε\ ↓\ 0} limit of moments; * MP7: times stay in \texttt{{[}s,\ T{]}}, so the hitting time is automatically positive.

\textbf{Alignment notes.} Adapted from Mörters--Peres Theorem 8.23, which is stated for transient Brownian motion, \(d\ge 2\), and Martin capacity, and excludes a fixed horizon. We need a fixed horizon \(T\), every dimension \(d\), and Bessel capacity \(B_{1,2}\). The skeleton is kept; the kernel bounds are replaced.

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}mollified}). The mollified density \(f_{ε}(z) = μ(B(z, ε)) / |B(0, ε)|\) of a measure \(μ\) (auxiliary, not a paper definition).

\textbf{Definition} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}occupation}). The occupation functional \(Z_{ε}(ω) = ∫_s^T f_{ε}(B_t(ω)) dt\) (auxiliary).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}ge}). For \(0 < s ≤ t ≤ T\) and \(\ensuremath{\Vert}w\ensuremath{\Vert} ≤ R\), \(p_t(w) ≥ (2πT)^{-d/2} e^{-R^{2}/(2s)}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le}). For \(0<s\le t\) and \(w\inℝ^d\): \(p_t(w)\le(2πs)^{-d/2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}two\_\allowbreak{}eq\_\allowbreak{}lintegral\_\allowbreak{}heat\allowbreak{}Kernel}). Off the origin, \(g_2(w) = ∫_0^{∞} 1/2 e^{-r/2} p_r(w) dr\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}conv}). Off the origin, \(∫_0^T p_r(w) dr ≤ 2 e^{T/2} (g_1 \ensuremath{\star} g_1)(w)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}conv\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}zero}). For \(d = 0\), \(∫_0^T p_r(w) dr ≤ 2 e^{T/2} (g_1 \ensuremath{\star} g_1)(w)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}B\_\allowbreak{}eq\_\allowbreak{}heat\allowbreak{}Semigroup}). For \(0 ≤ t < u ≤ T\) and \(A ∈ 𝓕_t\), \(\ensuremath{\mathbb{E}}_x[g(B_u); A] = \ensuremath{\mathbb{E}}_x[P_{u-t} g(B_t); A]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}B\_\allowbreak{}mul\_\allowbreak{}B\_\allowbreak{}eq}). For \(0 ≤ t < u ≤ T\), \(\ensuremath{\mathbb{E}}_x[f(B_t) g(B_u)] = \ensuremath{\mathbb{E}}_x[f(B_t) P_{u-t} g(B_t)]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}mul\_\allowbreak{}mollified}). Integrating a function against the mollified density averages it over \(ε\)-balls: \(∫ φ f_{ε} = ∫ (|B(0,ε)|^{-1} ∫_{B(y,ε)} φ) dμ(y)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measurable\_\allowbreak{}mollified}). \(z ↦ f_{ε}(z) = μ(B(z,ε))/|B(0,ε)|\) is measurable (\(μ(B(z,ε)) = ∫ 1_{|y - z| < ε} dμ(y)\), Tonelli measurability).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measurable\_\allowbreak{}B\_\allowbreak{}uncurry}). The map \((t,ω)\mapsto B_t(ω)\) is jointly measurable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}le\_\allowbreak{}lintegral\_\allowbreak{}occupation}). For \(0 < s < T\) and \(μ\) finite, nonzero, carried by the compact \(K\), \(\ensuremath{\mathbb{E}}_x Z_{ε}\) is bounded below by a positive constant uniformly in \(ε ∈ (0, 1]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}eq\_\allowbreak{}two\_\allowbreak{}mul}). \((∫_I F)^{2} = 2 ∫∫_{t < u} F(t) F(u)\) for \(F ≥ 0\) on an interval \(I\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}Ioo\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}sub\_\allowbreak{}le}). For \(t\ge0\): \(\int_t^Tp_{u-t}(w)\,du\le\int_0^Tp_r(w)\,dr\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}f\_\allowbreak{}B\_\allowbreak{}mul\_\allowbreak{}f\_\allowbreak{}B\_\allowbreak{}le}). For \(0<s\le t<u\le T\) and Borel \(f\ge0\): \(E_x[f(B_t)f(B_u)]\le(2πs)^{-d/2}\int f(z)\int f(z')\,p_{u-t}(z'-z)\,dz'\,dz\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}occupation\_\allowbreak{}sq\_\allowbreak{}eq}). For \(0<s<T\) and a finite measure \(μ\): \(E_xZ_{ε}^2 = 2\int_s^T\int_t^TE_x[f_{ε}(B_t)f_{ε}(B_u)]\,du\,dt\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}occupation\_\allowbreak{}sq\_\allowbreak{}le}). The second moment is controlled by the truncated Green kernel: \(\ensuremath{\mathbb{E}}_x Z_{ε}^{2} ≤ 2 (T - s) (2πs)^{-d/2} ∫∫ f_{ε}(z) f_{ε}(z') ∫_0^T p_r(z' - z) dr dz' dz\) (the factor \(T - s\) from the outer time integral was missing in the first stub).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}mul\_\allowbreak{}conv\_\allowbreak{}eq\_\allowbreak{}sq}). \(∫∫ f(z) f(z') (g_1 \ensuremath{\star} g_1)(z' - z) dz' dz = ∫ (g_1 \ensuremath{\star} f)^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}conv\_\allowbreak{}mollified\_\allowbreak{}sq\_\allowbreak{}le}). Mollifying does not increase the energy: \(\ensuremath{\Vert}g_1 \ensuremath{\star} f_{ε}\ensuremath{\Vert}_2^{2} ≤ \ensuremath{\Vert}g_1 \ensuremath{\star} μ\ensuremath{\Vert}_2^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}occupation\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}energy}). For \(0 < s < T\), \(\ensuremath{\mathbb{E}}_x Z_{ε}^{2}\) is bounded uniformly in \(ε > 0\) by a finite multiple of the energy.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}mul\_\allowbreak{}measure\_\allowbreak{}ne\_\allowbreak{}zero}). For a probability measure \(P\) and measurable \(Z ≥ 0\), \((\ensuremath{\mathbb{E}} Z)^{2} ≤ \ensuremath{\mathbb{E}} Z^{2} \cdot  P(Z ≠ 0)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}mem\_\allowbreak{}dist\_\allowbreak{}lt\_\allowbreak{}of\_\allowbreak{}mollified\_\allowbreak{}ne\_\allowbreak{}zero}). If \(f_{ε}(z) ≠ 0\) for \(μ\) carried by \(K\), then \(z\) is within \(ε\) of \(K\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}exists\_\allowbreak{}near\_\allowbreak{}of\_\allowbreak{}occupation\_\allowbreak{}ne\_\allowbreak{}zero}). If \(Z_{ε}(ω) ≠ 0\), the path comes within \(ε\) of \(K\) at some time in \([s, T]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}is\allowbreak{}Open\_\allowbreak{}near}). The event ``the path comes within \(ε\) of \(K\) during \([s, T]\)'' is open in the sup-norm topology.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}i\allowbreak{}Inter\_\allowbreak{}near\_\allowbreak{}subset}). A path that comes within \(1/(n+1)\) of the compact \(K\) during \([s, T]\) for every \(n\) visits \(K\) during \([s, T]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Hitting.\allowbreak{}measure\_\allowbreak{}visit\_\allowbreak{}pos}). With \(s = T/2\), the path visits \(K\) during \([s, T]\) with positive probability.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/SecondMoment.lean}{WeakPathwiseIto/Bessel/SecondMoment.lean}}

\subsection{Polar sets (Definition 2.8)}\label{polar-sets-definition-2.8}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Definition 2.8 and the following paragraph (AI paraphrase)}

Following {[}Fuk93{]}, Brownian polarity is defined probabilistically as follows:

\textbf{Definition 2.8 (Polar set).} A subset \(E\subset\mathbb R^d\) is polar if \[\mathbb P_x\big(B(t)\in E\text{ for some }t>0\big)=0,\qquad \forall x\in\mathbb R^d.\]

When the set is Borel, it is polar for Brownian motion exactly when its capacity for the Dirichlet form of Brownian motion vanishes ({[}FOT11, Theorem 4.2.1 and Section 4.2{]}), and that happens exactly when its Bessel \((1,2)\)-capacity vanishes. Indeed, the \(1\)-resolvent kernel of Brownian motion differs from \(g_2=g_1*g_1\) only by multiplication by a positive constant and a rescaling of the space variable; each kernel is bounded above and below by constant multiples of the other near \(0\), and both stay bounded away from \(0\), so the dual description of Bessel capacity ({[}AH96, Sections 2.5--2.6{]}) shows that the energy capacity built from the resolvent kernel and \(B_{1,2}\) vanish on precisely the same sets (equivalently, on \(W^{1,2}(\mathbb R^d)\) the norm induced by the Brownian Dirichlet form is equivalent to the norm of \(\mathcal L_1^2\)). Therefore \(E\) is polar precisely when it is \((1,2)\)-polar. Polarity always means that Brownian motion meets the set at some strictly positive time, and the polar sets do not change if hitting is only considered up to a finite time horizon.
\end{sourcequote}

A polar set for Brownian motion (Definition 2.8), on the canonical space \texttt{Ω\ =\ C({[}0,\ T{]},\ ℝ\^{}d)}: \texttt{\ensuremath{\mathbb{P}}\_x(B(t)\ ∈\ E\ for\ some\ t\ \textgreater{}\ 0)\ =\ 0} for all \texttt{x\ ∈\ ℝ\^{}d}.

\textbf{Alignment notes.} v3 attributes Definition 2.8 to {[}Fuk93{]} and now justifies ``polar iff \((1,2)\)-polar'' for Borel sets through the Dirichlet-form capacity of {[}FOT11, Thm. 4.2.1{]} and the dual characterisation of Bessel capacity {[}AH96, §§2.5--2.6{]} (v2 cited only {[}Fuk93, p.~25{]}, which does not contain it). The formalization proves the equivalence for arbitrary \(E\subset\mathbb R^d\) by its own route (\texttt{iff\_\allowbreak{}is\allowbreak{}Null}): a Borel hull, Choquet capacitability, a finite-energy equilibrium measure and a second-moment hitting bound, with the fixed horizon \(T\).

\textbf{Definition} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar}). A polar set for Brownian motion (Definition 2.8), on the canonical space \(Ω = C([0, T], ℝ^d)\): \(\ensuremath{\mathbb{P}}_x(B(t) ∈ E \text{ for } \text{ some } t > 0) = 0\) for all \(x ∈ ℝ^d\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}mono}). Subsets of Brownian-polar sets are Brownian-polar: if \(S\subset S'\) and \(S'\) is polar, so is \(S\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}hit\allowbreak{}Prob\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}subset\_\allowbreak{}is\allowbreak{}Open}). If \(S\subset U\) with \(U\) open, then \(\mathbb P_y(B\) hits \(S\) during \([0,T])\le e^Te_U(y)\) for every \(y\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}exists\_\allowbreak{}measurable\_\allowbreak{}dominating\_\allowbreak{}hit\allowbreak{}Prob}). For a \((1,2)\)-null \(S\) and \(T ≥ 0\), the hitting probability is dominated by measurable functions of arbitrarily small \(L^{2}\) norm.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}hit\allowbreak{}After\_\allowbreak{}eq\_\allowbreak{}empty\_\allowbreak{}of\_\allowbreak{}lt}). No time in \([0, T]\) is \(≥ s\) when \(s > T\), so visiting \(S\) during \([s, T]\) is impossible.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}measure\_\allowbreak{}hit\allowbreak{}After\_\allowbreak{}eq\_\allowbreak{}zero}). If a Borel \(S\) is a.e. not hit during \([0, T]\), then for \(0 < s ≤ T\) and every start \(x\), \(S\) is a.s. not visited during \([s, T]\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}ae\_\allowbreak{}hitting\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Null}). A \((1,2)\)-null set is hit during \([0, T]\) from Lebesgue-almost every starting point with probability \(0\) (\(B_{1,2}\) is the \(1\)-order capacity of the Dirichlet form of Brownian motion, \(\ensuremath{\Vert}g_1 \ensuremath{\star} h\ensuremath{\Vert}_{H^{1}} = \ensuremath{\Vert}h\ensuremath{\Vert}_2\)).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}of\_\allowbreak{}ae\_\allowbreak{}hitting\_\allowbreak{}eq\_\allowbreak{}zero}). If a Borel set is a.e.-not hit, it is not hit at positive times from any start.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Compact\_\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}ne\_\allowbreak{}zero}). A Borel set of positive \((1,2)\)-capacity contains a compact set of positive capacity.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}exists\_\allowbreak{}measure\_\allowbreak{}energy\_\allowbreak{}lt\_\allowbreak{}top}). A compact set of positive \((1,2)\)-capacity carries a nonzero finite measure of finite energy \(∫ (g_1 \ensuremath{\star} μ)^{2} < ∞\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}exists\_\allowbreak{}hitting\_\allowbreak{}pos\_\allowbreak{}of\_\allowbreak{}energy}). If a compact \(K\) carries a nonzero finite measure of finite energy, Brownian motion hits \(K\) at positive times with positive probability from some starting point.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar\_\allowbreak{}of\_\allowbreak{}measurable\allowbreak{}Set}). For \(T > 0\), a Borel polar set is \((1,2)\)-null.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Compact\_\allowbreak{}disjoint\_\allowbreak{}compl\_\allowbreak{}lt}). An outer-null set of paths \(E\) is avoided by a compact set of paths \(K\) with \(\ensuremath{\mathbb{P}}_x(K\textsuperscript{c}) < ε\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}continuous\_\allowbreak{}shift\allowbreak{}Path}). The time shift \(θ_s : C([0,T]) → C([0,T-s])\) is continuous (it is precomposition with \(u ↦ u + s\)).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}measure\_\allowbreak{}shift\allowbreak{}Path\_\allowbreak{}preimage\_\allowbreak{}eq\_\allowbreak{}heat\allowbreak{}Semigroup}). For a measurable set of paths \(A\), \(\ensuremath{\mathbb{P}}_x(θ_s^{-1} A) = (P_s φ)(x)\) with \(φ(z) = \ensuremath{\mathbb{P}}_z(A)\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}zero}). If \((P_s g)(x_{0}) = 0\) for one \(x_{0}\) then \(g = 0\) a.e. (as \(p_s > 0\)), hence \((P_s g)(x) = 0\) for every \(x\).

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}exists\_\allowbreak{}borel\_\allowbreak{}hull\_\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar}). A polar set \(S\) (Definition 2.8, outer probability) is contained in a Borel polar set. Hence ``polar'' in the paper's sense is the same as ``contained in a Borel polar set'' (Fukushima's sense of a polar set being contained in a nearly Borel set never hit), so the equivalence for Borel sets (v3: {[}FOT11, Thm. 4.2.1{]} and {[}AH96, §§2.5--2.6{]}) extends to arbitrary sets.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar}). For \(T>0\), every Brownian-polar set is \((1,2)\)-null, i.e.~has Bessel capacity \(B_{1,2}\) zero. (The paper gives no proof; v3 justifies the equivalence for Borel sets via {[}FOT11, Thm. 4.2.1{]} and {[}AH96, §§2.5--2.6{]}; the argument follows Fukushima and Adams--Hedberg: if \(B_{1,2}(K)>0\) for a compact \(K\subset S\), the equilibrium potential \(\mathbb P_y(\text{hit }K)\) is positive on a set of positive measure; capacitability extends this to Borel sets, and every polar set lies in a Borel polar set.)

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}iff\_\allowbreak{}is\allowbreak{}Null}). For \(T>0\) and an arbitrary \(E\subset\mathbb R^d\), \(E\) is Brownian-polar iff \(E\) is \((1, 2)\)-polar. v3 cites {[}Fuk93{]} for Definition 2.8 and justifies the equivalence for Borel sets via {[}FOT11, Thm. 4.2.1{]} and {[}AH96, §§2.5--2.6{]}; this Lean proof covers arbitrary sets.

\textbf{Theorem} (\texttt{Is\allowbreak{}Brownian\allowbreak{}Polar.\allowbreak{}i\allowbreak{}Union}). A countable union of Brownian-polar sets is Brownian-polar.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/IsBrownianPolar.lean}{WeakPathwiseIto/Bessel/IsBrownianPolar.lean}}\par\smallskip

\subsection{Theorem 2.9}\label{theorem-2.9}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~8, Theorem 2.9 (AI paraphrase)}

As a consequence of {[}BH93, Corollary 4{]}:

\textbf{Theorem 2.9 ({[}BH93{]}).} For every \(k\in\mathbb N\) and \(1<p<\infty\), any function \(F\in W^{k,p}(\mathbb R^d)\) has a \((k,p)\)-polar set of non-Lebesgue points.
\end{sourcequote}

\textbf{Theorem 2.9} ({[}BH93, Cor. 4{]}).

For \texttt{k\ ∈\ ℕ} and \texttt{1\ \textless{}\ p\ \textless{}\ ∞}, the set of non-Lebesgue points of any \texttt{F\ ∈\ W\^{}\{k,p\}(ℝ\^{}d)} is \texttt{(k,\ p)}-polar.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}2\_\allowbreak{}9}). \textbf{Theorem 2.9} ({[}BH93, Cor. 4{]}). For \(k ∈ ℕ\) and \(1 < p < ∞\), the set of non-Lebesgue points of any \(F ∈ W^{k,p}(ℝ^d)\) is \((k, p)\)-polar.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Bessel/Theorem29.lean}{WeakPathwiseIto/Bessel/Theorem29.lean}}\par\smallskip

\clearpage
\section{Ananova--Cont §3 Change of variable for smooth functions}\label{ananovacont-3-change-of-variable-for-smooth-functions}

Paper §3 (v3 pp.~9--10) treats continuous paths of finite quadratic variation along a sequence of partitions, the Föllmer integral, pathwise covariation, and the \(C^2\) change-of-variable formula (Proposition 3.1, Corollary 3.2).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section3-90745d93ce.png}
\caption{Module dependencies within Ananova--Cont §3 Change of variable for smooth functions}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{The Föllmer integral}\label{the-fuxf6llmer-integral}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~10, Corollary 3.2, the left Riemann sums (AI paraphrase)}

The smooth pathwise integral is defined by the limit of left Riemann sums: \[\int_0^t\nabla f(\omega(s))\,d^\pi\omega(s):=\lim_{n\to\infty}\sum_{t_k^n<t}\nabla f(\omega(t_k^n))\cdot\big(\omega(t_{k+1}^n\wedge t)-\omega(t_k^n)\big).\]
\end{sourcequote}

Left Riemann sum \texttt{∑\_k\ ⟨g(ω(t\_k\ ∧\ t)),\ ω(t\_\{k+1\}\ ∧\ t)\ -\ ω(t\_k\ ∧\ t)⟩} along \texttt{π\_\allowbreak{}n}.

\textbf{Definition} (\texttt{follmer\allowbreak{}Integral.\allowbreak{}riemann\allowbreak{}Sum}). Left Riemann sum \(∑_k ⟨g(ω(t_k ∧ t)), ω(t_{k+1} ∧ t) - ω(t_k ∧ t)⟩\) along \(π_n\).

\textbf{Definition} (\texttt{follmer\allowbreak{}Integral}). The pathwise (Föllmer) integral \(∫_0^t g(ω) d^{π} ω\), given by the limit, along \((π_n)\), of the left Riemann sums (Corollary 3.2, {[}Föl81{]}).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/FollmerIntegral.lean}{WeakPathwiseIto/Smooth/FollmerIntegral.lean}}\par\smallskip

\subsection{Discrete quadratic variation (eq. (5))}\label{discrete-quadratic-variation-eq.-5}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~9, Section 3, eq. (5) (AI paraphrase)}

Following {[}Föl81, AC17{]}, let \(\pi_n=\{0=t_0^n<t_1^n<\dots<t_{m(n)}^n=T\}\) be a sequence of partitions of \([0,T]\). A continuous scalar path \(x\in C^0([0,T],\mathbb R)\) has finite \textbf{quadratic variation} along \(\pi=(\pi_n)_{n\geq 1}\) if for every \(t\in[0,T]\) the limit \[[x]_\pi(t):=\lim_{n\to\infty}\sum_{t_{i+1}^n\leq t}\big(x(t_{i+1}^n)-x(t_i^n)\big)^2<\infty\tag{5}\] exists (and is continuous and increasing in \(t\)).
\end{sourcequote}

The discrete quadratic variation of eq. (5): \texttt{∑\_\{t\_\{i+1\}\ ≤\ t\}\ (x(t\_\{i+1\})\ -\ x(t\_i))\textsuperscript{2}} along a partition \texttt{π\_\allowbreak{}n}.

\textbf{Definition} (\texttt{discrete\allowbreak{}Quadratic\allowbreak{}Variation}). The discrete quadratic variation of eq. (5): \(∑_{t_{i+1} ≤ t} (x(t_{i+1}) - x(t_i))^{2}\) along a partition \(π_n\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/DiscreteQuadraticVariation.lean}{WeakPathwiseIto/Smooth/DiscreteQuadraticVariation.lean}}\par\smallskip

\subsection{\texorpdfstring{Scalar quadratic variation along \(\pi\)}{Scalar quadratic variation along \textbackslash pi}}\label{scalar-quadratic-variation-along-pi}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~9, Section 3, eq. (5) (AI paraphrase)}

Following {[}Föl81, AC17{]}, let \(\pi_n=\{0=t_0^n<t_1^n<\dots<t_{m(n)}^n=T\}\) be a sequence of partitions of \([0,T]\). A continuous path \(x\in C^0([0,T],\mathbb R)\) has finite \textbf{quadratic variation} along \(\pi=(\pi_n)_{n\geq 1}\) if for every \(t\in[0,T]\) the limit \[[x]_\pi(t):=\lim_{n\to\infty}\sum_{t_{i+1}^n\leq t}\big(x(t_{i+1}^n)-x(t_i^n)\big)^2<\infty\tag{5}\] exists and defines a continuous nondecreasing function \(t\mapsto [x]_\pi(t)\). The collection of all such paths is written \(Q^\pi([0,T],\mathbb R)\).
\end{sourcequote}

A real path \texttt{x} has finite quadratic variation along \texttt{π\ =\ (π\_\allowbreak{}n)} (eq. (5), {[}Föl81{]}): for every \texttt{t\ ∈\ {[}0,\ T{]}} the discrete quadratic variations converge to \texttt{{[}x{]}\_π(t)}, and \texttt{t\ ↦\ {[}x{]}\_π(t)} is continuous and increasing on \texttt{{[}0,\ T{]}}.

\textbf{Structure} (\texttt{Has\allowbreak{}Scalar\allowbreak{}Quadratic\allowbreak{}Variation}). A real path \(x\) has finite quadratic variation along \(π = (π_n)\) (eq. (5), {[}Föl81{]}): for every \(t ∈ [0, T]\) the discrete quadratic variations converge to \([x]_{π}(t)\), and \(t ↦ [x]_{π}(t)\) is continuous and increasing on \([0, T]\).

\textbf{Definition} (\texttt{Has\allowbreak{}Scalar\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}qv\allowbreak{}Ext}). \([x]_{π}\) extended constantly outside \([0, T]\), \(t ↦ [x]_{π}(\max  0 (\min  t T))\), a monotone function on \(ℝ\) carrying the measure \(d[x]_{π}\).

\textbf{Theorem} (\texttt{Has\allowbreak{}Scalar\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}qv\allowbreak{}Ext\_\allowbreak{}monotone}). The extension \(t\mapsto[x]_{π}(\max(0,\min(t,T)))\) is monotone on \(ℝ\).

\textbf{Definition} (\texttt{Has\allowbreak{}Scalar\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}stieltjes\allowbreak{}Measure}). The Stieltjes measure \(d[x]_{π}\) on \(ℝ\).

\textbf{Definition} (\texttt{Has\allowbreak{}Scalar\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}integral}). The Riemann--Stieltjes integral \(∫_0^t g(u) d[x]_{π}(u)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/HasScalarQuadraticVariation.lean}{WeakPathwiseIto/Smooth/HasScalarQuadraticVariation.lean}}\par\smallskip

\subsection{Matrix quadratic variation}\label{matrix-quadratic-variation}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~9, Section 3, quadratic covariation (AI paraphrase)}

In dimension \(d\), a continuous path \(x=(x^1,\ldots,x^d)\in C^0([0,T],\mathbb R^d)\) has finite quadratic variation along \(\pi\) if \(x^i\in Q^\pi([0,T],\mathbb R)\) and \(x^i+x^j\in Q^\pi([0,T],\mathbb R)\) for all \(1\leq i,j\leq d\). By polarization, \[\sum_{t_k^n\in\pi_n,\,t_{k+1}^n\leq t}\big(x^i(t_{k+1}^n)-x^i(t_k^n)\big)\big(x^j(t_{k+1}^n)-x^j(t_k^n)\big)\xrightarrow{n\to\infty}[x]_{ij}(t)=\frac{[x^i+x^j](t)-[x^i](t)-[x^j](t)}{2}.\] The resulting \(S_d^+\)-valued map \([x]_\pi:[0,T]\to S_d^+\) with entries \([x]_{ij}\) is the quadratic covariation of \(x\); the increment of \([x]_\pi\) over any subinterval is a positive semidefinite matrix, so \(d[x]_\pi\) is a matrix-valued measure taking positive semidefinite values.
\end{sourcequote}

A path \texttt{ω\ =\ (ω\^{}1,\ …,\ ω\^{}d)} has finite quadratic variation along \texttt{π} (Section 3): every \texttt{ω\^{}i} and every \texttt{ω\^{}i\ +\ ω\^{}j} has finite quadratic variation along \texttt{π}.

The quadratic covariation \texttt{{[}ω{]}\_\{ij\}} is then obtained by polarization.

\textbf{Structure} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation}). A path \(ω = (ω^1, …, ω^d)\) has finite quadratic variation along \(π\) (Section 3): every \(ω^i\) and every \(ω^i + ω^j\) has finite quadratic variation along \(π\). The quadratic covariation \([ω]_{ij}\) is then obtained by polarization.

\textbf{Definition} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}covariation}). The quadratic covariation \([ω]_{ij} = ([ω^i + ω^j] - [ω^i] - [ω^j]) / 2\).

\textbf{Definition} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}trace}). The trace \(\operatorname{tr}[ω]_{π}(t) = \sum_i[ω^i]_{π}(t)\).

\textbf{Theorem} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}trace\_\allowbreak{}monotone\allowbreak{}On}). \(\operatorname{tr}[ω]_{π}\) is nondecreasing on \([0,T]\).

\textbf{Definition} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}trace\allowbreak{}Ext}). \(tr [ω]_{π}\) extended constantly outside \([0, T]\).

\textbf{Theorem} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}trace\allowbreak{}Ext\_\allowbreak{}monotone}). The extended trace is monotone on \(ℝ\).

\textbf{Definition} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}trace\allowbreak{}Measure}). The Stieltjes measure \(d\operatorname{tr}[ω]_{π}\) on \(ℝ\).

\textbf{Definition} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}matrix\allowbreak{}Integral}). The matrix Stieltjes integral \(∫_0^t ⟨G(u), d[ω]_{π}(u)⟩ = ∑_{i,j} ∫_0^t G_{ij}(u) d[ω]_{ij}(u)\), computed by polarization.

\textbf{Theorem} (\texttt{Has\allowbreak{}Quadratic\allowbreak{}Variation.\allowbreak{}tendsto\_\allowbreak{}cross}). Section 3: the discrete cross sums \(∑_{t_{k+1} ≤ t} (ω^i(t_{k+1}) - ω^i(t_k))(ω^j(t_{k+1}) - ω^j(t_k))\) converge to \([ω]_{ij}(t)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/HasQuadraticVariation.lean}{WeakPathwiseIto/Smooth/HasQuadraticVariation.lean}}\par\smallskip

\subsection{Vanishing path oscillation (eq. (6))}\label{vanishing-path-oscillation-eq.-6}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~9, Section 3, eq. (6) (AI paraphrase)}

Fix a partition sequence \(\pi\) and assume vanishing oscillation of \(\omega\): \[\operatorname{osc}(\omega,\pi_n):=\max_{0\leq i\leq m(n)-1}\sup_{t\in[t_i^n,t_{i+1}^n]}|\omega(t)-\omega(t_i^n)|\longrightarrow 0.\tag{6}\] Alternatively, assuming \(|\pi_n|\to 0\), where \(|\pi_n|:=\sup\{|t_{i+1}^n-t_i^n|: i=0,\ldots,m(n)-1\}\) is the mesh size, automatically implies (6) because \(\omega\) is continuous.
\end{sourcequote}

The oscillation of \texttt{ω} along \texttt{π\_\allowbreak{}n} (eq. (6)): \texttt{osc(ω,\ π\_n)\ :=\ max\_i\ sup\_\{t\ ∈\ {[}t\_i,\ t\_\{i+1\}{]}\}\ \textbar{}ω(t)\ -\ ω(t\_i)\textbar{}}.

\textbf{Definition} (\texttt{path\allowbreak{}Oscillation}). The oscillation of \(ω\) along \(π_n\) (eq. (6)): \(\operatorname{osc}(ω, π_n) := \max _i \sup _{t ∈ [t_i, t_{i+1}]} |ω(t) - ω(t_i)|\).

\textbf{Definition} (\texttt{path\allowbreak{}Oscillation.\allowbreak{}Vanishes}). Condition (6): \(\operatorname{osc}(ω,π_n)\to0\) as \(n\to\infty\).

\textbf{Theorem} (\texttt{path\allowbreak{}Oscillation.\allowbreak{}vanishes\_\allowbreak{}of\_\allowbreak{}mesh}). Section 3: if \(ω\) is continuous on \([0,T]\) and \(|π_n|\to0\), condition (6) holds.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/PathOscillation.lean}{WeakPathwiseIto/Smooth/PathOscillation.lean}}\par\smallskip

\subsection{Pathwise covariation}\label{pathwise-covariation}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~9, Proposition 3.1 (AI paraphrase)}

\textbf{Proposition 3.1.} Assume \(\omega\in C^0([0,T],\mathbb R^d)\cap Q^\pi([0,T],\mathbb R^d)\) obeys (6). Then for every \(f\in C_b^1(\mathbb R^d,\mathbb R^d)\), the covariation limit \begin{align*}
[f(\omega),\omega]_\pi(t):=\lim_{n\to\infty}\sum_{k=0}^{m(n)-1}&\big(f(\omega(t_{k+1}^n\wedge t))-f(\omega(t_k^n\wedge t))\big)\\
&\cdot\big(\omega(t_{k+1}^n\wedge t)-\omega(t_k^n\wedge t)\big)
\end{align*} exists and coincides with the Riemann--Stieltjes integral \[\int_0^t\langle\nabla f(\omega(u)),\,d[\omega]_\pi(u)\rangle.\]
\end{sourcequote}

Discrete covariation \texttt{∑\_k\ (f(ω(t\_\{k+1\}\ ∧\ t))\ -\ f(ω(t\_k\ ∧\ t)))\ ·\ (ω(t\_\{k+1\}\ ∧\ t)\ -\ ω(t\_k\ ∧\ t))} along \texttt{π\_\allowbreak{}n}.

\textbf{Definition} (\texttt{pathwise\allowbreak{}Covariation.\allowbreak{}riemann\allowbreak{}Sum}). Discrete covariation \(∑_k (f(ω(t_{k+1} ∧ t)) - f(ω(t_k ∧ t))) \cdot  (ω(t_{k+1} ∧ t) - ω(t_k ∧ t))\) along \(π_n\).

\textbf{Definition} (\texttt{pathwise\allowbreak{}Covariation}). The pathwise covariation \([f(ω), ω]_{π}(t)\) (Proposition 3.1), as the limit of the discrete covariations along \((π_n)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/PathwiseCovariation.lean}{WeakPathwiseIto/Smooth/PathwiseCovariation.lean}}\par\smallskip

\subsection{Proposition 3.1}\label{proposition-3.1}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~9, Proposition 3.1 (AI paraphrase)}

\textbf{Proposition 3.1.} Assume \(\omega\in C^0([0,T],\mathbb R^d)\cap Q^\pi([0,T],\mathbb R^d)\) obeys (6). Then for every \(f\in C_b^1(\mathbb R^d,\mathbb R^d)\), the covariation limit \begin{align*}
[f(\omega),\omega]_\pi(t):=\lim_{n\to\infty}\sum_{k=0}^{m(n)-1}&\big(f(\omega(t_{k+1}^n\wedge t))-f(\omega(t_k^n\wedge t))\big)\\
&\cdot\big(\omega(t_{k+1}^n\wedge t)-\omega(t_k^n\wedge t)\big)
\end{align*} exists and coincides with the Riemann--Stieltjes integral \[\int_0^t\langle\nabla f(\omega(u)),\,d[\omega]_\pi(u)\rangle.\]
\end{sourcequote}

\textbf{Proposition 3.1.} Let \texttt{ω\ ∈\ C\^{}0({[}0,T{]},\ ℝ\^{}d)\ ∩\ Q\^{}π} satisfy (6).

For \texttt{f\ ∈\ C\^{}1\_b(ℝ\^{}d,\ ℝ\^{}d)} the limit \texttt{{[}f(ω),\ ω{]}\_π(t)} exists and equals \texttt{∫\_0\^{}t\ ⟨\ensuremath{\nabla}f(ω(u)),\ d{[}ω{]}\_π(u)⟩}.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}stieltjes\allowbreak{}Measure\_\allowbreak{}Ioc}). For \(0 ≤ a ≤ b ≤ T\), \(d[x]_{π}((a, b]) = [x]_{π}(b) - [x]_{π}(a)\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}abs\_\allowbreak{}integral\_\allowbreak{}sub\_\allowbreak{}grid\_\allowbreak{}le}). With the grid \(s_k = k t / K\) and \(g\) continuous on \([0,T]\) varying by at most \(\ensuremath{\eta}\) over distances \(≤ t/K\) in \([0,t]\), \(|∫_0^t g d[x]_{π} - ∑_{k<K} g(s_{k+1}) ([x](s_{k+1}) - [x](s_k))| ≤ \ensuremath{\eta} ([x](t) - [x](0))\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}tendsto\_\allowbreak{}riemann\allowbreak{}Stieltjes}). For \(g\) continuous on \([0,T]\) and \(t ∈ [0,T]\), \(∑_{t_{k+1} ≤ t} g(t_{k+1}) (x(t_{k+1}) - x(t_k))^{2} → ∫_0^t g d[x]_{π}\) (weak convergence of the discrete quadratic-variation measures).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}left\_\allowbreak{}le}). For \(s ∈ [t_k, t_{k+1}]\), \(|ω(s) - ω(t_k)| ≤ \operatorname{osc}(ω, π_n)\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}norm\_\allowbreak{}taylor\_\allowbreak{}le}). If \(|\ensuremath{\nabla}f(z) - \ensuremath{\nabla}f(y)| ≤ ε\) on the segment \([x, y]\), then \(|f(y) - f(x) - \ensuremath{\nabla}f(y)(y - x)| ≤ ε |y - x|\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}riemann\allowbreak{}Sum\_\allowbreak{}eq}). The stopped sum equals the sum over complete intervals \(t_{k+1} ≤ t\) plus the straddling interval \(t_k < t < t_{k+1}\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}inner\_\allowbreak{}apply\_\allowbreak{}eq}). \(⟨A v, v⟩ = ∑_{i,j} A_{ij} ((v_i + v_j)^{2} - v_i^{2} - v_j^{2}) / 2\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}tendsto\_\allowbreak{}main}). Let \(ω\) be continuous on \([0,T]\) with quadratic variation along \(π\), \(f\in C^1_b(ℝ^d,ℝ^d)\) and \(t\in[0,T]\). Then \(\sum_{t_{k+1}\le t}⟨Df(ω(t_{k+1}))Δ_kω,Δ_kω⟩\to\int_0^t⟨Df(ω(u)),d[ω]_{π}(u)⟩\), where \(Δ_kω = ω(t_{k+1})-ω(t_k)\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}tendsto\_\allowbreak{}remainder}). Under the hypotheses of Proposition 3.1 (\(ω\) continuous with quadratic variation along \(π\) and (6), \(f\in C^1_b(ℝ^d,ℝ^d)\)): \(\sum_{t_{k+1}\le t}\big(⟨f(ω(t_{k+1}))-f(ω(t_k)),Δ_kω⟩-⟨Df(ω(t_{k+1}))Δ_kω,Δ_kω⟩\big)\to0\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1.\allowbreak{}tendsto\_\allowbreak{}boundary}). If \(ω\) is continuous on \([0,T]\) with (6), \(f\in C^1_b(ℝ^d,ℝ^d)\) and \(t\in[0,T]\), the contribution of the interval straddling \(t\) vanishes: \(\sum_{t_k<t<t_{k+1}}⟨f(ω(t))-f(ω(t_k)),ω(t)-ω(t_k)⟩\to0\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}3\_\allowbreak{}1}). \textbf{Proposition 3.1.} Let \(ω ∈ C^0([0,T], ℝ^d) ∩ Q^{π}\) satisfy (6). For \(f ∈ C^1_b(ℝ^d, ℝ^d)\) the limit \([f(ω), ω]_{π}(t)\) exists and equals \(∫_0^t ⟨\ensuremath{\nabla}f(ω(u)), d[ω]_{π}(u)⟩\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/Proposition31.lean}{WeakPathwiseIto/Smooth/Proposition31.lean}}

\subsection{\texorpdfstring{Föllmer's \(C^2\) It\^{o} formula}{Föllmer's C\^{}2 It\^{o} formula}}\label{fuxf6llmers-c2-ituxf4-formula}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~11, proof of Corollary 3.2, the Föllmer--It\^{o} formula (AI paraphrase)}

Applying the Föllmer--It\^{o} change-of-variable formula {[}Föl81{]} along the partitions truncated at \(t\) yields \[f(\omega(t))=f(\omega(0))+\int_0^t\nabla f(\omega)\,d^\pi\omega+\frac12\int_0^t\langle\nabla^2 f(\omega),\,d[\omega]_\pi(s)\rangle.\]
\end{sourcequote}

Föllmer's pathwise It\^{o} formula {[}Föl81{]}: for a path \(\omega\) continuous on \([0,T]\) with quadratic variation along the partitions \(\pi\) and vanishing oscillation (6), and for \(f\in C^2_b(\mathbb R^d)\), \(f(\omega(T)) = f(\omega(0)) + \int_0^T\nabla f(\omega)\,d^\pi\omega + \tfrac12\int_0^T\langle\nabla^2 f(\omega),d[\omega]_\pi\rangle\), obtained from the second-order Taylor expansion along the partition intervals; used in the proof of Corollary 3.2.

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula.\allowbreak{}cont\allowbreak{}Diff\allowbreak{}Bounded\_\allowbreak{}gradient}). If \(f\in C^2_b\), then \(\ensuremath{\nabla}f\in C^1_b\).

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula.\allowbreak{}hessian\_\allowbreak{}symm}). For \(f\in C^2\) the Hessian is symmetric: \(⟨\ensuremath{\nabla}^2f(x)u,v⟩ = ⟨u,\ensuremath{\nabla}^2f(x)v⟩\).

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula.\allowbreak{}riemann\allowbreak{}Sum\_\allowbreak{}eq}). At time \(T\) the left Riemann sum is the sum over all intervals: \(\sum_k⟨g(ω(t_k)),ω(t_{k+1})-ω(t_k)⟩\).

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula.\allowbreak{}sub\_\allowbreak{}eq\_\allowbreak{}sum}). Telescoping: \(f(ω(T))-f(ω(0)) = \sum_k\big(f(ω(t_{k+1}))-f(ω(t_k))\big)\).

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula.\allowbreak{}abs\_\allowbreak{}taylor2\_\allowbreak{}le}). If \(\ensuremath{\Vert}\ensuremath{\nabla}^{2}f(z) - \ensuremath{\nabla}^{2}f(x)\ensuremath{\Vert} ≤ ε\) on the segment \([x, y]\), then \(|f(y) - f(x) - \ensuremath{\nabla}f(x)\cdot (y-x) - 1/2⟨\ensuremath{\nabla}^{2}f(x)(y-x), y-x⟩| ≤ ε |y-x|^{2}\).

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula.\allowbreak{}tendsto\_\allowbreak{}hessian\_\allowbreak{}left}). Let \(ω\) be continuous on \([0,T]\) with quadratic variation along \(π\) and satisfying (6), and let \(f\in C^2_b\). Then, with \(Δ_kω = ω(t_{k+1})-ω(t_k)\), \(\sum_k⟨\ensuremath{\nabla}^2f(ω(t_k))Δ_kω,Δ_kω⟩\to\int_0^T⟨\ensuremath{\nabla}^2f(ω(u)),d[ω]_{π}(u)⟩\).

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula.\allowbreak{}tendsto\_\allowbreak{}remainder}). Let \(ω\) be continuous on \([0,T]\) with quadratic variation along \(π\) and satisfying (6), and let \(f\in C^2_b\). Then the second-order Taylor remainders vanish in the limit: \(\sum_k\big(f(ω(t_{k+1}))-f(ω(t_k))-⟨\ensuremath{\nabla}f(ω(t_k)),Δ_kω⟩-\tfrac12⟨\ensuremath{\nabla}^2f(ω(t_k))Δ_kω,Δ_kω⟩\big)\to0\).

\textbf{Theorem} (\texttt{follmer\_\allowbreak{}ito\_\allowbreak{}formula}). Föllmer's pathwise It\^{o} formula {[}Föl81{]}, used in the proof of Corollary 3.2: for \(f ∈ C^2_b\) the left Riemann sums converge and \(f(ω(T)) = f(ω(0)) + ∫_0^T \ensuremath{\nabla}f(ω) d^{π} ω + 1/2 ∫_0^T ⟨\ensuremath{\nabla}^{2}f(ω), d[ω]_{π}⟩\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/FollmerItoFormula.lean}{WeakPathwiseIto/Smooth/FollmerItoFormula.lean}}\par\smallskip

\subsection{Corollary 3.2}\label{corollary-3.2}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~10, Corollary 3.2 (AI paraphrase)}

\textbf{Corollary 3.2.} Suppose \(\omega\in C([0,T],\mathbb R^d)\cap Q^\pi([0,T],\mathbb R^d)\) obeys (6), and let \(f\in C_b^2(\mathbb R^d,\mathbb R)\). Then for all \(t\in[0,T]\), \[f(\omega(t))=f(\omega(0))+\int_0^t\nabla f(\omega(s))\,d^\pi\omega(s)+\frac12[\nabla f(\omega),\omega]_\pi(t),\] with the pathwise integral defined as the limit of left Riemann sums \[\int_0^t\nabla f(\omega(s))\,d^\pi\omega(s):=\lim_{n\to\infty}\sum_{t_k^n<t}\nabla f(\omega(t_k^n))\cdot\big(\omega(t_{k+1}^n\wedge t)-\omega(t_k^n)\big).\]
\end{sourcequote}

\textbf{Corollary 3.2.} For \texttt{ω\ ∈\ C({[}0,T{]},\ ℝ\^{}d)\ ∩\ Q\^{}π} (in the paper, (6) is imposed as a standing assumption throughout Section 3, so it is a hypothesis here) and \texttt{f\ ∈\ C\^{}2\_b(ℝ\^{}d,\ ℝ)}, the left Riemann sums of \texttt{\ensuremath{\nabla}f(ω)} converge and \texttt{f(ω(T))\ =\ f(ω(0))\ +\ ∫\_0\^{}T\ \ensuremath{\nabla}f(ω)\ d\^{}π\ ω\ +\ 1/2\ {[}\ensuremath{\nabla}f(ω),\ ω{]}\_π(T)}.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}3\_\allowbreak{}2.\allowbreak{}pathwise\allowbreak{}Covariation\_\allowbreak{}eq}). For \(f ∈ C^2_b\), \([\ensuremath{\nabla}f(ω), ω]_{π}(T) = ∫_0^T ⟨\ensuremath{\nabla}^{2}f(ω(t)), d[ω]_{π}(t)⟩\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}3\_\allowbreak{}2}). \textbf{Corollary 3.2.} For \(ω ∈ C([0,T], ℝ^d) ∩ Q^{π}\) (the paper states (6) as a standing assumption of Section 3, which from that point on works with a fixed sequence of partitions π for which (6) is assumed, so it is a hypothesis here) and \(f ∈ C^2_b(ℝ^d, ℝ)\), the left Riemann sums of \(\ensuremath{\nabla}f(ω)\) converge and \(f(ω(T)) = f(ω(0)) + ∫_0^T \ensuremath{\nabla}f(ω) d^{π} ω + 1/2 [\ensuremath{\nabla}f(ω), ω]_{π}(T)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Smooth/Corollary32.lean}{WeakPathwiseIto/Smooth/Corollary32.lean}}\par\smallskip

\clearpage
\section{Ananova--Cont §4 Occupation measures and the pathwise Sobolev space}\label{ananovacont-4-occupation-measures-and-the-pathwise-sobolev-space}

Paper §4 (v3 pp.~11--16) defines discrete weighted occupation densities (eq. (7)), compares them to the weighted occupation measure (Lemma 4.2), introduces the seminorm \(\|\cdot\|_{W^0_{\omega,\pi}}\) and the pathwise Sobolev space \(W^2_{\omega,\pi}\) (Definition 4.3), and records Remarks 4.4 (paths with an occupation density, and the Brownian counterexample) and 4.5 (dimension one).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section4-c819a8a06b.png}
\caption{Module dependencies within Ananova--Cont §4 Occupation measures and the pathwise Sobolev space}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{\texorpdfstring{Increment balls \(Q_i^n\)}{Increment balls Q\_i\^{}n}}\label{increment-balls-q_in}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~11, Section 4.1, the balls \(Q^n_i\) (AI paraphrase)}

The increment ball \(Q_i^n\) is the closed ball with diameter \([\omega(t_i^n),\omega(t_{i+1}^n)]\): \[Q_i^n:=\left\{x:\left|x-\frac{\omega(t_i^n)+\omega(t_{i+1}^n)}{2}\right|\leq\frac{|\omega(t_{i+1}^n)-\omega(t_i^n)|}{2}\right\}.\]
\end{sourcequote}

The ball \texttt{Q\^{}n\_i\ :=\ \{x\ :\ \textbar{}x\ -\ (a\ +\ b)/2\textbar{}\ ≤\ \textbar{}b\ -\ a\textbar{}\ /\ 2\}} spanned by an increment from \texttt{a\ =\ ω(t\_\allowbreak{}i)} to \texttt{b\ =\ ω(t\_\{i+1\})} (eq. (7)).

\textbf{Definition} (\texttt{increment\allowbreak{}Ball}). The ball \(Q^n_i := \{x : |x - (a + b)/2| ≤ |b - a| / 2\}\) spanned by an increment from \(a = ω(t_i)\) to \(b = ω(t_{i+1})\) (eq. (7)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/IncrementBall.lean}{WeakPathwiseIto/Occupation/IncrementBall.lean}}\par\smallskip

\subsection{\texorpdfstring{The dimensional constant \(c_d\) (eq. (7))}{The dimensional constant c\_d (eq. (7))}}\label{the-dimensional-constant-c_d-eq.-7}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~11, Section 4.1, the constant \(c_d\) (AI paraphrase)}

The dimensional normalization constant \(c_d\) is set to \[\{ c_d:=\left[\int_{B(0 \},1/2)}\left(\frac{1}{|x-\frac12 e_1|^{d-2}}+\frac{1}{|x+\frac12 e_1|^{d-2}}\right)\,dx\right]^{-1}=\frac{2}{|B(0,1)|},\] so homogeneity yields \(\int_{\mathbb R^d}L_\omega^{n,i}(x)\,dx=|\omega(t_{i+1}^n)-\omega(t_i^n)|^2\) and \(\int_{\mathbb R^d}L_\omega^{\pi_n}(x)\,dx=\sum_{i=0}^{m(n)-1}|\omega(t_{i+1}^n)-\omega(t_i^n)|^2\).
\end{sourcequote}

The normalising constant \texttt{c\_d\ :=\ 2\ /\ \textbar{}B(0,1)\textbar{}} of eq. (7).

\textbf{Definition} (\texttt{occupation\allowbreak{}Constant}). The normalising constant \(c_d := 2 / |B(0,1)|\) of eq. (7).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}volume\_\allowbreak{}ball\_\allowbreak{}half}). \(|B(0,1/2)| = 2^{-d} |B(0,1)|\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}integral\_\allowbreak{}reflect}). The two terms of eq. (7) have the same integral over \(B(0,1/2)\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}term}). \(x ↦ |x - y|^{2-d}\) is integrable on a ball.

\textbf{Definition} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}sphere\allowbreak{}Mean}). The \emph{sphere mean} \(m_r(y)\): the average of \(θ\mapsto|rθ-y|^{2-d}\) over the unit sphere \(S^{d-1}\) with respect to surface measure \(σ\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}polar}). For \(f\) integrable on \(B(0,R)\), \(∫_{B(0,R)} f = ∫_0^R r^{d-1} ∫_{S^{d-1}} f(rω) dσ(ω) dr\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}integral\_\allowbreak{}to\allowbreak{}Sphere\_\allowbreak{}isometry}). The surface measure on \(S^{d-1}\) is invariant under linear isometries.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}sphere\allowbreak{}Mean\_\allowbreak{}radial}). The sphere mean \(m_r(y)\) depends only on \(|y|\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}has\allowbreak{}F\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}norm\_\allowbreak{}rpow\_\allowbreak{}of\_\allowbreak{}ne}). For \(x ≠ 0\) and any real \(p\), \(D(|\cdot |^p)(x) = p |x|^{p-2} ⟨x, \cdot ⟩\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}fderiv\_\allowbreak{}fderiv\_\allowbreak{}norm\_\allowbreak{}rpow\_\allowbreak{}apply}). For \(z ≠ 0\), \(D^{2}(|\cdot |^p)(z)(e, e) = p(p-2)|z|^{p-4}⟨z,e⟩^{2} + p|z|^{p-2}|e|^{2}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}laplacian\_\allowbreak{}newton\allowbreak{}Kernel}). For \(d ≥ 3\) and \(z ≠ 0\), \(Δ |z|^{2-d} = 0\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}has\allowbreak{}F\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}integral\_\allowbreak{}sphere}). If \(K(\cdot , ω)\) has derivative \(K'(\cdot , ω)\) on an open \(U\), with \(K\) and \(K'\) jointly continuous on \(U × S^{d-1}\), then \(y ↦ ∫ K(y, ω) dσ(ω)\) has derivative \(∫ K'(y, ω) dσ(ω)\) on \(U\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}integral\_\allowbreak{}sphere}). If \(K\) is jointly continuous on \(U × S^{d-1}\) with \(U\) open, \(y ↦ ∫ K(y, ω) dσ(ω)\) is continuous on \(U\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}fderiv\_\allowbreak{}fderiv\_\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}rpow\_\allowbreak{}apply}). For \(y ≠ c\), \(D^{2}(|\cdot  - c|^p)(y)(e, e) = p(p-2)|y-c|^{p-4}⟨y-c,e⟩^{2} + p|y-c|^{p-2}|e|^{2}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}sum\_\allowbreak{}fderiv\_\allowbreak{}fderiv\_\allowbreak{}newton\allowbreak{}Kernel\_\allowbreak{}sub}). For \(d ≥ 3\) and any orthonormal basis \(b\), \(∑_i D^{2}(|\cdot  - c|^{2-d})(y)(b_i, b_i) = 0\) when \(y ≠ c\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}cont\allowbreak{}Diff\allowbreak{}On\_\allowbreak{}norm\_\allowbreak{}rpow}). \(z ↦ |z|^p\) is \(C^n\) on \(ℝ^d \ensuremath{\setminus} \{0\}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}sphere\allowbreak{}Mean\_\allowbreak{}eq\_\allowbreak{}integral}). \(m_r(y) = σ(S^{d-1})^{-1}\int_{S^{d-1}}|y-rθ|^{2-d}\,dσ(θ)\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}has\allowbreak{}F\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}sphere\allowbreak{}Mean}). Off the sphere \(|y| = r\), the sphere mean is differentiable with derivative the sphere integral of the kernel derivative.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}has\allowbreak{}F\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}fderiv\_\allowbreak{}sphere\allowbreak{}Mean}). Off the sphere \(|y| = r\), the derivative of the sphere mean is itself differentiable, with derivative the sphere integral of the kernel Hessian.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}fderiv\_\allowbreak{}fderiv\_\allowbreak{}sphere\allowbreak{}Mean}). The sphere integral of the kernel Hessian is continuous on \(\{|y| ≠ r\}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}clm\_\allowbreak{}integral\_\allowbreak{}sphere}). For \(φ : S^{d-1} → L(ℝ^d, F)\) continuous and \(L\) continuous linear, \(L (∫ φ dσ) = ∫ L (φ ω) dσ(ω)\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}harmonic\allowbreak{}At\_\allowbreak{}sphere\allowbreak{}Mean}). For \(d\ge3\), \(r>0\) and \(|y|\ne r\), the sphere mean \(m_r\) is harmonic at \(y\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}radial\_\allowbreak{}eq\_\allowbreak{}profile}). A radial \(u\) on \(ℝ^d\), \(d > 0\), satisfies \(u y = u(|y| e_{0})\) with \(e_{0}\) the first unit vector.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}has\allowbreak{}F\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}comp\_\allowbreak{}norm}). For \(x ≠ 0\) and \(f\) differentiable at \(|x|\), \(D(f ∘ |\cdot |)(x) = (f'(|x|)/|x|) ⟨x, \cdot ⟩\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}fderiv\_\allowbreak{}fderiv\_\allowbreak{}comp\_\allowbreak{}norm\_\allowbreak{}apply}). For \(y ≠ 0\) and \(f\) \(C^{2}\) at \(|y|\), with \(s = |y|\), \(D^{2}(f ∘ |\cdot |)(y)(e, e) = (f''(s) - f'(s)/s)/s^{2} ⟨y,e⟩^{2} + (f'(s)/s) |e|^{2}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}laplacian\_\allowbreak{}comp\_\allowbreak{}norm}). For \(y ≠ 0\) and \(f\) \(C^{2}\) at \(s = |y|\), \(Δ(f ∘ |\cdot |)(y) = f''(s) + (d-1)/s f'(s)\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}radial\_\allowbreak{}ode\_\allowbreak{}eq}). For \(d ≥ 3\) and \(r ≥ 0\), if \(f'' + (d-1)/s f' = 0\) on \((r, ∞)\), then \(f = a + b s^{2-d}\) there.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}radial\_\allowbreak{}harmonic\_\allowbreak{}eq}). For \(d ≥ 3\), a radial function harmonic on \(\{|y| > r\}\) is \(a + b |y|^{2-d}\) there.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}sphere\allowbreak{}Mean\_\allowbreak{}bounds}). For \(d\ge3\) and \(0<r<|y|\): \((1+r/|y|)^{2-d}\le|y|^{d-2}m_r(y)\le(1-r/|y|)^{2-d}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}tendsto\_\allowbreak{}sphere\allowbreak{}Mean}). For \(d\ge3\) and \(r>0\): \(|y|^{d-2}m_r(y)\to1\) as \(|y|\to\infty\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}sphere\allowbreak{}Mean\_\allowbreak{}outside}). For \(d\ge3\) and \(0<r<|y|\): \(m_r(y) = |y|^{2-d}\) (Newton's theorem for spheres).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}to\allowbreak{}Sphere\_\allowbreak{}real\_\allowbreak{}univ}). For \(d > 0\), \(σ(S^{d-1}) = d |B(0,1)|\), and it is positive.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}integral\_\allowbreak{}sphere\_\allowbreak{}eq\_\allowbreak{}sphere\allowbreak{}Mean}). For \(d>0\): \(\int_{S^{d-1}}|\ensuremath{\rho}θ-y|^{2-d}\,dσ(θ) = σ(S^{d-1})\,m_{\ensuremath{\rho}}(y)\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}volume\_\allowbreak{}ball\_\allowbreak{}eq}). For \(d > 0\) and \(R ≥ 0\), \(|B(0,R)| = R^d |B(0,1)|\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}integral\_\allowbreak{}Ioo\_\allowbreak{}pow\_\allowbreak{}mul}). For \(d > 0\) and \(R > 0\), \(∫_0^R \ensuremath{\rho}^{d-1} c d\ensuremath{\rho} = c R^d / d\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}newton\_\allowbreak{}ball\_\allowbreak{}of\_\allowbreak{}three\_\allowbreak{}le}). Newton's theorem for a ball, \(d\ge3\): if \(|y| = R>0\), then \(\int_{B(0,R)}|x-y|^{2-d}\,dx = |B(0,R)|\,R^{2-d}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}newton\_\allowbreak{}ball\_\allowbreak{}dim\_\allowbreak{}one}). Newton's theorem for an interval (\(d = 1\)): if \(|y| = R>0\), then \(\int_{-R}^{R}|x-y|\,dx = 2R\cdot R\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}newton\_\allowbreak{}ball\_\allowbreak{}dim\_\allowbreak{}two}). Newton's theorem for a disc (\(d = 2\)), where the kernel \(|x-y|^{0}\) is identically \(1\): \(\int_{B(0,R)}|x-y|^0\,dx = |B(0,R)|\,R^0\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}newton\_\allowbreak{}ball}). For \(|y| = R > 0\), \(∫_{B(0,R)} |x - y|^{2-d} dx = |B(0,R)| R^{2-d}\) (mean value property of the Newton kernel).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant.\allowbreak{}eq\_\allowbreak{}inv\_\allowbreak{}integral}). Eq. (7): \(c_d = [∫_{B(0,1/2)} (|x - e_1/2|^{2-d} + |x + e_1/2|^{2-d}) dx]^{-1}\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/OccupationConstant.lean}{WeakPathwiseIto/Occupation/OccupationConstant.lean}}

\subsection{Discrete occupation densities (eq. (7))}\label{discrete-occupation-densities-eq.-7}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~11, Section 4.1, eq. (7) (AI paraphrase)}

Given a partition sequence \(\pi_n=\{0=t_0^n<t_1^n<\dots<t_{m(n)}^n=T\}\) of \([0,T]\) and a continuous path \(\omega\in C([0,T],\mathbb R^d)\) having finite quadratic variation \([\omega]_\pi\) along \(\pi\) under (6), define---in analogy with one-dimensional discrete local-time approximations {[}Ber87, PP15, CD23, CP19, CJ24, DOS18{]} and motivated by the order-\(2\) potential bound in Lemma 2.2---the \(L^1(\mathbb R^d)\) discrete weighted occupation densities \[L_\omega^{\pi_n}(x):=\sum_{i=0}^{m(n)-1}\underbrace{c_d\left(\frac{1}{|x-\omega(t_i^n)|^{d-2}}+\frac{1}{|x-\omega(t_{i+1}^n)|^{d-2}}\right)\mathbf{1}_{Q_i^n}(x)}_{L_\omega^{n,i}(x)},\tag{7}\] taking \(L_\omega^{n,i}\equiv 0\) whenever \(\omega(t_{i+1}^n)=\omega(t_i^n)\). Here \(Q_i^n:=\big\{x:\big|x-\frac{\omega(t_i^n)+\omega(t_{i+1}^n)}{2}\big|\leq \frac{|\omega(t_{i+1}^n)-\omega(t_i^n)|}{2}\big\}\) is the closed ball whose diameter is the increment, and the normalization constant \[\{ c_d:=\left[\int_{B(0 \},1/2)}\left(\frac{1}{|x-\frac12 e_1|^{d-2}}+\frac{1}{|x+\frac12 e_1|^{d-2}}\right)\,dx\right]^{-1}=\frac{2}{|B(0,1)|}\] ensures by scaling that \(\int_{\mathbb R^d}L_\omega^{n,i}(x)\,dx=|\omega(t_{i+1}^n)-\omega(t_i^n)|^2\) and therefore \(\int_{\mathbb R^d}L_\omega^{\pi_n}(x)\,dx=\sum_{i=0}^{m(n)-1}|\omega(t_{i+1}^n)-\omega(t_i^n)|^2\).
\end{sourcequote}

The single-increment density \texttt{\ensuremath{\mathcal{L}}\^{}\{n,i\}\_ω(x)\ =\ c\_d\ (\textbar{}x\ -\ a\textbar{}\^{}\{2-d\}\ +\ \textbar{}x\ -\ b\textbar{}\^{}\{2-d\})\ 1\_\{Q\}(x)} for an increment from \texttt{a} to \texttt{b}, set to \texttt{0} when \texttt{a\ =\ b} (eq. (7)).

\textbf{Definition} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}piece}). The single-increment density \(\ensuremath{\mathcal{L}}^{n,i}_{ω}(x) = c_d (|x - a|^{2-d} + |x - b|^{2-d}) 1_{Q}(x)\) for an increment from \(a\) to \(b\), set to \(0\) when \(a = b\) (eq. (7)).

\textbf{Definition} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density}). The discrete weighted occupation density \(\ensuremath{\mathcal{L}}^{π_n}_{ω} := ∑_i \ensuremath{\mathcal{L}}^{n,i}_{ω}\) (eq. (7)).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}piece\_\allowbreak{}nonneg}). The single-increment density is nonnegative: \(\ensuremath{\mathcal{L}}_{a,b}(x)\ge0\).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}integral\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}affine}). For \(λ > 0\) and a linear isometry \(L\), \(∫_{\bar{B}(m, λ/2)} g = λ^d ∫_{\bar{B}(0,1/2)} g(m + λ L z) dz\).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}exists\_\allowbreak{}isometry\_\allowbreak{}basis\allowbreak{}Vec}). For \(d > 0\) and \(|u| = 1\) there is a linear isometry \(L\) of \(ℝ^d\) with \(L e_1 = u\).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}closed\allowbreak{}Ball\_\allowbreak{}eq\_\allowbreak{}ball}). For \(d > 0\), the set integrals of any function over \(\bar{B}(0,r)\) and \(B(0,r)\) agree (the sphere is Lebesgue-null).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}integral\_\allowbreak{}piece}). By homogeneity, \(\int\ensuremath{\mathcal{L}}_{a,b}(x)\,dx = |b-a|^2\).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}integrable\_\allowbreak{}piece}). The single-increment density \(\ensuremath{\mathcal{L}}_{a,b}\) is Lebesgue integrable on \(ℝ^d\).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}integral\_\allowbreak{}eq}). \(∫ \ensuremath{\mathcal{L}}^{π_n}_{ω} = ∑_i |ω(t_{i+1}) - ω(t_i)|^{2}\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/DiscreteOccupationDensity.lean}{WeakPathwiseIto/Occupation/DiscreteOccupationDensity.lean}}\par\smallskip

\subsection{\texorpdfstring{The seminorm \(\|\cdot\|_{W^0_{\omega,\pi}}\)}{The seminorm \textbackslash\textbar\textbackslash cdot\textbackslash\textbar\_\{W\^{}0\_\{\textbackslash omega,\textbackslash pi\}\}}}\label{the-seminorm-cdot_w0_omegapi}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~13, Section 4.2, the seminorm (AI paraphrase)}

Given a measurable scalar-, vector-, or matrix-valued function \(h\), set \[\|h\|_{W^0_{\omega,\{ \pi}}:=\limsup_{n\to\infty}\int_{\mathbb R^d}|h(x)|L_\omega^{\pi_n}(x)\ \},dx,\] using the Euclidean or Frobenius norm \(|\cdot|\) as appropriate. This defines an extended-valued seminorm on Lebesgue a.e.-equivalence classes, and a genuine seminorm where it is finite.
\end{sourcequote}

The seminorm \texttt{\ensuremath{\Vert}f\ensuremath{\Vert}\_\{W\^{}0\_\{ω,π\}\}\ :=\ limsup\_n\ ∫\ \textbar{}f(x)\textbar{}\ \ensuremath{\mathcal{L}}\^{}\{π\_n\}\_ω(x)\ dx} (Section 4.2).

\textbf{Alignment notes.} The triangle inequality \texttt{add\_\allowbreak{}le} assumes a.e.-strong measurability of the integrands (without it Lean's lower integral is merely superadditive); v3 states the seminorm for measurable functions, so this is the paper's standing assumption. The helper estimates numbered (10) and (11) in v2 assume continuity of \(\omega\) on \([0,T]\).

\textbf{Definition} (\texttt{occupation\allowbreak{}Seminorm}). The seminorm \(\ensuremath{\Vert}f\ensuremath{\Vert}_{W^0_{ω,π}} := \limsup _n ∫ |f(x)| \ensuremath{\mathcal{L}}^{π_n}_{ω}(x) dx\) (Section 4.2).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Seminorm.\allowbreak{}add\_\allowbreak{}le}). Subadditivity: for almost everywhere strongly measurable \(f,g\), \(\|f+g\|_{W^0_{ω,π}}\le\|f\|_{W^0_{ω,π}}+\|g\|_{W^0_{ω,π}}\). (Measurability is the paper's standing assumption; the seminorm is only applied to Hessians of Sobolev functions.)

\textbf{Theorem} (\texttt{occupation\allowbreak{}Seminorm.\allowbreak{}congr\_\allowbreak{}ae}). The seminorm depends only on the Lebesgue class: if \(f = g\) a.e., then \(\|f\|_{W^0_{ω,π}} = \|g\|_{W^0_{ω,π}}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Seminorm.\allowbreak{}neg}). Symmetry: \(\|-f\|_{W^0_{ω,π}} = \|f\|_{W^0_{ω,π}}\).

\textbf{Theorem} (\texttt{occupation\allowbreak{}Seminorm.\allowbreak{}smul}). Absolute homogeneity: \(\|cf\|_{W^0_{ω,π}} = |c|\,\|f\|_{W^0_{ω,π}}\) for \(c\inℝ\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/OccupationSeminorm.lean}{WeakPathwiseIto/Occupation/OccupationSeminorm.lean}}\par\smallskip

\subsection{Approximating sequences (eq. (8))}\label{approximating-sequences-eq.-8}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~13, Definition 4.3, eq. (8) (AI paraphrase)}

There exists an approximating sequence \((F_m)_{m\geq 1}\subset C_b^2(\mathbb R^d)\cap W^{2,1}(\mathbb R^d)\) such that \[\begin{aligned}
F_m(\omega(t))&\longrightarrow F(\omega(t)),\qquad t\in[0,T],\\
\|\nabla^2 F_m-\nabla^2 F\|_{W^0_{\omega,\pi}}&\longrightarrow 0.
\end{aligned}\tag{8}\]
\end{sourcequote}

An approximating sequence for \texttt{F} with weak Hessian \texttt{H} along \texttt{(ω,\ π)} (eq. (8)), indexed by \texttt{m\ ≥\ 1} (the value at \texttt{m\ =\ 0} is unconstrained): \texttt{F\_m\ ∈\ C\^{}2\_b\ ∩\ W\^{}\{2,1\}}, \texttt{F\_\allowbreak{}m(ω(t))\ →\ F(ω(t))} for all \texttt{t\ ∈\ {[}0,\ T{]}}, and \texttt{\ensuremath{\Vert}\ensuremath{\nabla}\textsuperscript{2}F\_m\ -\ \ensuremath{\nabla}\textsuperscript{2}F\ensuremath{\Vert}\_\{W\^{}0\_\{ω,π\}\}\ →\ 0}.

\textbf{Structure} (\texttt{Approximating\allowbreak{}Sequence}). An \emph{approximating sequence} for \(F\) with weak Hessian \(H\) along \((ω,π)\) (eq. (8)) is a sequence \((F_m)_{m\ge1}\) of functions \(ℝ^d\toℝ\) (the value at \(m=0\) is unconstrained) such that \(F_m\in C^2_b\cap W^{2,1}\) for every \(m\ge1\), \(F_m(ω(t))\to F(ω(t))\) for every \(t\in[0,T]\), and \(\|\ensuremath{\nabla}^2F_m-H\|_{W^0_{ω,π}}\to0\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/ApproximatingSequence.lean}{WeakPathwiseIto/Occupation/ApproximatingSequence.lean}}\par\smallskip

\subsection{Discrete local times of {[}DOS18{]}}\label{discrete-local-times-of-dos18}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~15, Remark 4.5, discrete local times (AI paraphrase)}

\textbf{Remark 4.5 (One dimensional case).} In dimension \(d=1\), the Definition 4.3 seminorm links directly to the discrete local times of Davis--Ob\l{}\'{o}j--Siorpaes {[}DOS18{]}. Writing \(\lambda_T^{n,+}\) for the discrete local time of \(\omega\) along \(\pi_n\) and \(\lambda_T^{n,-}\) for that of the time-reversed path \(\overleftarrow{\omega}(t):=\omega(T-t)\) along the reversed partition \(\overleftarrow{\pi}_n\), one has (ignoring endpoint conventions) \[L_\omega^{\pi_n}(u)=\frac12\big(\lambda_T^{n,+}(u)+\lambda_T^{n,-}(u)\big).\] Specifically, on a single step from \(a\) to \(b\), the forward and time-reversed discrete local-time pieces equal \(2|b-u|\mathbf{1}_{[a\wedge b,a\vee b)}(u)\) and \(2|a-u|\mathbf{1}_{[a\wedge b,a\vee b)}(u)\), whose average is \(|b-a|\mathbf{1}_{[a\wedge b,a\vee b)}(u)\), matching the \(d=1\) increment density in \(L_\omega^{\pi_n}\).
\end{sourcequote}

The discrete local time of a real path \texttt{x} along a partition \texttt{π} of \texttt{{[}0,\ T{]}}, at level \texttt{u} (Davis--Ob\l{}\'{o}j--Siorpaes {[}DOS18{]}, as used in Remark 4.5): each increment from \texttt{a\ =\ x(t\_\allowbreak{}i)} to \texttt{b\ =\ x(t\_\{i+1\})} contributes \texttt{2\ \textbar{}b\ -\ u\textbar{}\ 1\_\{{[}a\ ∧\ b,\ a\ ∨\ b)\}(u)}.

\textbf{Definition} (\texttt{discrete\allowbreak{}Local\allowbreak{}Time}). The discrete local time of a real path \(x\) along a partition \(π\) of \([0, T]\), at level \(u\) (Davis--Ob\l{}\'{o}j--Siorpaes {[}DOS18{]}, as used in Remark 4.5): each increment from \(a = x(t_i)\) to \(b = x(t_{i+1})\) contributes \(2 |b - u| 1_{[a ∧ b, a ∨ b)}(u)\).

\textbf{Definition} (\texttt{discrete\allowbreak{}Local\allowbreak{}Time.\allowbreak{}reverse\allowbreak{}Path}). The reversed path \(←x(t) := x(T - t)\) (Remarks 4.1 and 4.5).

\textbf{Definition} (\texttt{discrete\allowbreak{}Local\allowbreak{}Time.\allowbreak{}reversed}). \(λ^{n,-}_T\): the discrete local time of the reversed path \(←x\) along the reversed partition \(←π\) (Remark 4.5).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/DiscreteLocalTime.lean}{WeakPathwiseIto/Occupation/DiscreteLocalTime.lean}}\par\smallskip

\subsection{The weighted occupation measure}\label{the-weighted-occupation-measure}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~12, Lemma 4.2, the weighted occupation measure (AI paraphrase)}

\textbf{Lemma 4.2.} For any path \(\omega\in Q^\pi([0,T],\mathbb R^d)\) satisfying (6), the densities \(L_\omega^{\pi_n}\) converge weakly to the weighted occupation measure \(\mu_\omega^T\), given for every Borel set \(A\in\mathcal B(\mathbb R^d)\) by \[\mu_\omega^T(A):=\operatorname{tr}\int_0^T 1_A(\omega(t))\,d[\omega]_\pi(t).\]
\end{sourcequote}

The quadratic-variation weighted occupation measure (Lemma 4.2): \texttt{μ\^{}T\_ω(A)\ :=\ tr\ ∫\_0\^{}T\ 1\_A(ω(t))\ d{[}ω{]}\_π(t)}, i.e.~the image of \texttt{d\ tr{[}ω{]}\_π} on \texttt{{[}0,\ T{]}} under \texttt{ω}.

\textbf{Definition} (\texttt{weighted\allowbreak{}Occupation\allowbreak{}Measure}). The quadratic-variation weighted occupation measure (Lemma 4.2): \(μ^T_{ω}(A) := tr ∫_0^T 1_A(ω(t)) d[ω]_{π}(t)\), i.e.~the image of \(d tr[ω]_{π}\) on \([0, T]\) under \(ω\).

\textbf{Theorem} (\texttt{weighted\allowbreak{}Occupation\allowbreak{}Measure.\allowbreak{}integral\_\allowbreak{}eq}). \(∫ φ dμ^T_{ω} = ∫_0^T φ(ω(t)) d tr[ω]_{π}(t)\) for continuous \(φ\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/WeightedOccupationMeasure.lean}{WeakPathwiseIto/Occupation/WeightedOccupationMeasure.lean}}\par\smallskip

\subsection{Lemma 4.2}\label{lemma-4.2}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~12, Lemma 4.2 (AI paraphrase)}

\textbf{Lemma 4.2.} Whenever \(\omega\in Q^\pi([0,T],\mathbb R^d)\) satisfies (6), the densities \(L_\omega^{\pi_n}\) converge weakly as measures to the weighted occupation measure \(\mu_\omega^T\), defined on Borel sets \(A\in\mathcal B(\mathbb R^d)\) by \[\mu_\omega^T(A):=\operatorname{tr}\int_0^T 1_A(\omega(t))\,d[\omega]_\pi(t).\] That is, for all \(\phi\in C_c(\mathbb R^d)\), \[\int_{\mathbb R^d}\phi(x)L_\omega^{\pi_n}(x)\,dx\xrightarrow{n\to\infty}\int_{\mathbb R^d}\phi(x)\,d\mu_\omega^T(x)=\int_0^T\phi(\omega(s))\,d\operatorname{tr}[\omega]_\pi(s).\]
\end{sourcequote}

\textbf{Lemma 4.2.} For \texttt{ω\ ∈\ Q\_π({[}0,T{]},\ ℝ\^{}d)} satisfying (6), the densities \texttt{\ensuremath{\mathcal{L}}\^{}\{π\_n\}\_ω} converge weakly to the weighted occupation measure \texttt{μ\^{}T\_ω}: for every \texttt{φ\ ∈\ C\_c(ℝ\^{}d)}, \texttt{∫\ φ\ \ensuremath{\mathcal{L}}\^{}\{π\_n\}\_ω\ dx\ →\ ∫\ φ\ dμ\^{}T\_ω}.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}tendsto\_\allowbreak{}discrete\allowbreak{}Trace}). For \(t ∈ [0, T]\), \(∑_{t_{i+1} ≤ t} |ω(t_{i+1}) - ω(t_i)|^{2} → tr[ω]_{π}(t)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}sq}). \(∑_i |ω(t_{i+1}) - ω(t_i)|^{2} → tr[ω]_{π}(T)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}norm\_\allowbreak{}increment\_\allowbreak{}le}). \(|ω(t_{i+1}) - ω(t_i)| ≤ \operatorname{osc}(ω, π_n)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}trace\allowbreak{}Measure\_\allowbreak{}Ioc}). For \(0 ≤ a ≤ b ≤ T\), \(d tr[ω]_{π}((a, b]) = tr[ω]_{π}(b) - tr[ω]_{π}(a)\), and \(d tr[ω]_{π}\) does not charge \(\{0\}\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}abs\_\allowbreak{}sum\_\allowbreak{}sub\_\allowbreak{}grid\_\allowbreak{}le}). For points \(r_i ∈ (0, T]\) with weights \(w_i ≥ 0\) and the grid \(s_k = kT/K\), if \(g\) varies by at most \(\ensuremath{\eta}\) on \([0,T]\) over distances \(≤ T/K\), then \(|∑_i g(r_i) w_i - ∑_{k<K} g(s_{k+1}) (W(s_{k+1}) - W(s_k))| ≤ \ensuremath{\eta} ∑_i w_i\), where \(W(s) = ∑_{r_i ≤ s} w_i\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}abs\_\allowbreak{}integral\_\allowbreak{}sub\_\allowbreak{}grid\_\allowbreak{}le}). With the grid \(s_k = kT/K\) and \(g\) continuous on \([0,T]\) varying by at most \(\ensuremath{\eta}\) over distances \(≤ T/K\), \(|∫_{[0,T]} g d tr[ω]_{π} - ∑_{k<K} g(s_{k+1}) (tr(s_{k+1}) - tr(s_k))| ≤ \ensuremath{\eta} (tr(T) - tr(0))\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}tendsto\_\allowbreak{}riemann\allowbreak{}Stieltjes}). For \(g\) continuous on \([0, T]\), \(∑_i g(t_{i+1}) |ω(t_{i+1}) - ω(t_i)|^{2} → ∫_{[0,T]} g d tr[ω]_{π}\) (weak convergence of the discrete quadratic-variation measures, from pointwise convergence of their distribution functions to the continuous \(tr[ω]_{π}\)).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}abs\_\allowbreak{}integral\_\allowbreak{}sub\_\allowbreak{}le}). If \(|φ(x) - φ(y)| ≤ ε\) whenever \(|x - y| ≤ \operatorname{osc}(ω, π_n)\), then \(|∫ φ \ensuremath{\mathcal{L}}^{π_n}_{ω} - ∑_i φ(ω(t_i)) |ω(t_{i+1}) - ω(t_i)|^{2}| ≤ ε ∑_i |ω(t_{i+1}) - ω(t_i)|^{2}\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2.\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}left}). With \(φ\) uniformly continuous and (6), \(∑_i φ(ω(t_i)) |ω(t_{i+1}) - ω(t_i)|^{2} → ∫_0^T φ(ω(t)) d tr[ω]_{π}(t)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}4\_\allowbreak{}2}). \textbf{Lemma 4.2.} For \(ω ∈ Q_{π}([0,T], ℝ^d)\) satisfying (6), the densities \(\ensuremath{\mathcal{L}}^{π_n}_{ω}\) converge weakly to the weighted occupation measure \(μ^T_{ω}\): for every \(φ ∈ C_c(ℝ^d)\), \(∫ φ \ensuremath{\mathcal{L}}^{π_n}_{ω} dx → ∫ φ dμ^T_{ω}\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/Lemma42.lean}{WeakPathwiseIto/Occupation/Lemma42.lean}}

\subsection{The pathwise Sobolev space (Definition 4.3)}\label{the-pathwise-sobolev-space-definition-4.3}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~13, Definition 4.3 (AI paraphrase)}

\textbf{Definition 4.3 (Pathwise Sobolev space \(W^2_{\omega,\pi}\)).} Given \(\omega\in Q^\pi([0,T],\mathbb R^d)\) obeying (6), let \(W^2_{\omega,\pi}\) consist of all \(F\in W^{2,1}(\mathbb R^d)\) such that the precise representative (3) of \(F\) exists and is finite at every point of the range \(\omega([0,T])\), and there is a sequence \((F_m)_{m\geq 1}\subset C_b^2(\mathbb R^d)\cap W^{2,1}(\mathbb R^d)\) satisfying \[\begin{aligned}
F_m(\omega(t))&\longrightarrow F(\omega(t)),\qquad t\in[0,T],\\
\|\nabla^2 F_m-\nabla^2 F\|_{W^0_{\omega,\pi}}&\longrightarrow 0.
\end{aligned}\tag{8}\]
\end{sourcequote}

The pathwise Sobolev space \texttt{W\^{}2\_\{ω,π\}} (Definition 4.3): the set of \texttt{F\ ∈\ W\^{}\{2,1\}(ℝ\^{}d)} whose precise representative (3) exists and is finite at every point of \texttt{ω({[}0,T{]})}, and for which there is a sequence \texttt{(F\_m)\_\{m\ ≥\ 1\}\ \ensuremath{\subset}\ C\^{}2\_b(ℝ\^{}d)\ ∩\ W\^{}\{2,1\}(ℝ\^{}d)} satisfying (8), with \texttt{F(ω(t))} evaluated through the precise representative.

The paper states the definition for \texttt{ω\ ∈\ Q\^{}π} satisfying (6); the set itself makes sense for every \texttt{ω}.

\textbf{Definition} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space}). The pathwise Sobolev space \(W^2_{ω,π}\) (Definition 4.3): the set of \(F ∈ W^{2,1}(ℝ^d)\) whose precise representative (3) exists and is finite at every point of \(ω([0,T])\), and for which there is a sequence \((F_m)_{m ≥ 1} \ensuremath{\subset} C^2_b(ℝ^d) ∩ W^{2,1}(ℝ^d)\) satisfying (8), with \(F(ω(t))\) evaluated through the precise representative. The paper states the definition for \(ω ∈ Q^{π}\) satisfying (6); the set itself makes sense for every \(ω\).

\textbf{Theorem} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}directions\_\allowbreak{}single\_\allowbreak{}add\_\allowbreak{}single}). For \(i ≤ j\) the direction list of \(e_i + e_j\) is \([e_i, e_j]\).

\textbf{Theorem} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}test\allowbreak{}Deriv\_\allowbreak{}single\_\allowbreak{}add\_\allowbreak{}single}). \(D^{e_i + e_j} φ = ∂_i ∂_j φ\) for a smooth \(φ\).

\textbf{Theorem} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}fderiv\_\allowbreak{}fderiv}). \(∫ F ∂_u ∂_v φ = ∫ (∂_v ∂_u F) φ\) for \(F ∈ C^{2}\) and a smooth compactly supported \(φ\).

\textbf{Theorem} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}coord\_\allowbreak{}smooth\allowbreak{}Hessian}). \(⟨\ensuremath{\nabla}^{2}F(x) e_j, e_i⟩ = ∂_j ∂_i F(x)\) for \(F ∈ C^{2}\).

\textbf{Theorem} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Hessian\_\allowbreak{}smooth\allowbreak{}Hessian}). The classical Hessian of a \(C^{2}\) function is a weak Hessian.

\textbf{Theorem} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}occupation\allowbreak{}Seminorm\_\allowbreak{}sub\_\allowbreak{}self}). For every \(G\): \(\|G-G\|_{W^0_{ω,π}} = 0\).

\textbf{Theorem} (\texttt{Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}cont\allowbreak{}Diff\allowbreak{}Bounded\_\allowbreak{}subset}). Section 4.2: \(C^2_b(ℝ^d)\cap W^{2,1}(ℝ^d)\subset W^2_{ω,π}\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/PathwiseSobolevSpace.lean}{WeakPathwiseIto/Occupation/PathwiseSobolevSpace.lean}}\par\smallskip

\subsection{Remark 4.4}\label{remark-4.4}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~13, Remark 4.4 (AI paraphrase)}

\textbf{Remark 4.4 (Case of paths with weighted occupation density).} Suppose \(\omega\in C([0,T];\mathbb R^d)\cap Q^\pi([0,T];\mathbb R^d)\) admits a nonnegative \(\ell_T^{\omega,\pi}\in L^r(\mathbb R^d)\) such that \[L_\omega^{\pi_n}\rightharpoonup \ell_T^{\omega,\pi}\qquad\text{in }L^r(\mathbb R^d)\] (weak-\(*\) convergence if \(r=\infty\)), where \[
\begin{cases}
1<r\leq\infty,& d=1,2,\\
1<r<d/(d-2),& d\geq 3.
\end{cases}
\] For \(d\in\{1,2\}\), every discrete density is bounded and compactly supported. For \(d\geq 3\), any nonzero increment density blows up like \(|z-a|^{2-d}\) at an endpoint \(a\) of its increment ball, and near \(a\) the ball contains a truncated cone whose opening has positive solid angle; integrating in polar coordinates shows that it lies in \(L^r\) (for \(1\leq r\leq\infty\)) if and only if \(r<d/(d-2)\), and by nonnegativity the same range applies to every nonzero \(L_\omega^{\pi_n}\) (excluding identically zero densities). The conjugate exponent \(r'=r/(r-1)\) (\(r'=1\) for \(r=\infty\)) satisfies \(r'>d/2\) when \(d\geq 3\).

In particular, weak \(L^r\) convergence fails whenever a path has a Lebesgue-null range yet nonzero quadratic-variation trace, because its weighted occupation measure and Lebesgue measure are mutually singular. Almost every \(d\)-dimensional Brownian path for \(d\geq 2\) has this property (points are polar, so Fubini's theorem makes the range Lebesgue-null); Section 5's Brownian trace theorems do not assume an occupation density.
\end{sourcequote}

\textbf{Remark 4.4} (density of the occupation measure).

Let \texttt{ω\ ∈\ C({[}0,T{]};\ ℝ\^{}d)\ ∩\ Q\_π} with (6) and \texttt{\ensuremath{\mathcal{L}}\^{}\{π\_n\}\_ω\ \ensuremath{\rightharpoonup}\ \ensuremath{\ell}\^{}\{ω,π\}\_T} in \texttt{L\^{}r(ℝ\^{}d)}, \texttt{r\ ∈\ (1,\ ∞{]}} (weak-* for \texttt{r\ =\ ∞}), \texttt{\ensuremath{\ell}\ ≥\ 0}. Then \texttt{\ensuremath{\ell}} is the density of the quadratic-variation occupation measure: \texttt{∫\ φ\ \ensuremath{\ell}\ dx\ =\ ∫\_0\^{}T\ φ(ω(t))\ d\ tr{[}ω{]}\_π(t)} for \texttt{φ\ ∈\ C\_c(ℝ\^{}d)}.

\textbf{Alignment notes.} Formalized for \(r\in(1,\infty]\), with weak-\(*\) convergence at \(r=\infty\). The v3 last paragraph (Brownian paths under \(\sum_n|\pi_n|<\infty\) have a Lebesgue-null range, so no weak \(L^r\) limit density exists) is formalized in full. Route note: the paper says in one line that singletons are polar for \(d\ge2\); here \(B_{1,2}(\{x\})=0\) is proved directly with the truncated-kernel test functions \(\min(g_1,n)\mathbf 1_{\text{ball}}/a_n\), \(a_n=\|\cdot\|_2^2\to\infty\) (since \(|z|^{2-2d}\) is not integrable at \(0\) for \(d\ge2\)), followed by the polar\(\iff(1,2)\)-polar equivalence; Lebesgue-nullity of the range uses Fubini on the closed set \(\{(w,y):y\in w([0,T])\}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}density}). \textbf{Remark 4.4} (density of the occupation measure). Let \(ω ∈ C([0,T]; ℝ^d) ∩ Q_{π}\) with (6) and \(\ensuremath{\mathcal{L}}^{π_n}_{ω} \ensuremath{\rightharpoonup} \ensuremath{\ell}^{ω,π}_T\) in \(L^r(ℝ^d)\), \(r ∈ (1, ∞]\) (weak-* for \(r = ∞\)), \(\ensuremath{\ell} ≥ 0\). Then \(\ensuremath{\ell}\) is the density of the quadratic-variation occupation measure: \(∫ φ \ensuremath{\ell} dx = ∫_0^T φ(ω(t)) d tr[ω]_{π}(t)\) for \(φ ∈ C_c(ℝ^d)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}integrable\_\allowbreak{}mul\_\allowbreak{}conj}). For \(1 < r\), \(g ∈ L^{r'}\) and \(f ∈ L^r\), \(g f\) is integrable.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}lintegral\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}mul\_\allowbreak{}eq}). For nonnegative \(f, g\) with \(g f\) integrable, \(∫⁻ g f = ∫ g f\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}seminorm}). \textbf{Remark 4.4} (explicit seminorm). Under the hypotheses of Remark 4.4 (density of the occupation measure), for every \(h ∈ L^{r'}(ℝ^d)\), \(\ensuremath{\Vert}h\ensuremath{\Vert}_{W^0_{ω,π}} = ∫ |h(x)| \ensuremath{\ell}^{ω,π}_T(x) dx = \ensuremath{\Vert}h\ensuremath{\Vert}_{L^1(μ^{π}_{ω,T})}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}tendsto\_\allowbreak{}mollify\_\allowbreak{}of\_\allowbreak{}continuous\allowbreak{}At}). Mollifications \(F \ensuremath{\star} ψ_n\) of a locally integrable \(F\) converge to \(F(x)\) at every point of continuity \(x\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}lintegral\_\allowbreak{}le\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mul}). For \(\ensuremath{\ell} ≥ 0\), \(∫ |g| \ensuremath{\ell} ≤ \ensuremath{\Vert}g\ensuremath{\Vert}_{L^{r'}} \ensuremath{\Vert}\ensuremath{\ell}\ensuremath{\Vert}_{L^r}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}conj\allowbreak{}Exponent\_\allowbreak{}facts}). For \(r>1\) the conjugate exponent \(r' = r/(r-1)\) is finite and \(r'\ge1\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}aestrongly\allowbreak{}Measurable\_\allowbreak{}mollify\_\allowbreak{}sub}). \(ψ \ensuremath{\star} H - H\) is a.e. strongly measurable for a continuous compactly supported \(ψ\) and a locally integrable \(H\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}tendsto\_\allowbreak{}seminorm\_\allowbreak{}mollify\_\allowbreak{}sub}). For \(H ∈ L^{r'}\) and a mollifier \(ψ_n\), \(\ensuremath{\Vert}ψ_n \ensuremath{\star} H - H\ensuremath{\Vert}_{W^0_{ω,π}} → 0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4}). \textbf{Remark 4.4} (inclusion). Under the hypotheses of Remark 4.4 (density of the occupation measure), \(\{F ∈ W^{2,1}(ℝ^d) ∩ C(ℝ^d) : \ensuremath{\nabla}^{2}F ∈ L^{r'}(ℝ^d)\} ⊆ \ensuremath{\mathcal{W}}^2_{ω,π}\), \(r' = r/(r-1)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}occupation\allowbreak{}Constant\_\allowbreak{}pos}). The constant \(c_d\) of (7) is positive.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}piece\_\allowbreak{}self}). The single-increment density of a degenerate increment vanishes: \(\ensuremath{\mathcal{L}}_{a,a} = 0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}piece\_\allowbreak{}eq\_\allowbreak{}indicator}). For \(a\ne b\): \(\ensuremath{\mathcal{L}}_{a,b}(x) = c_d\big(|x-a|^{2-d}+|x-b|^{2-d}\big)1_{Q}(x)\), where \(Q\) is the increment ball of \(a,b\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}measurable\allowbreak{}Set\_\allowbreak{}increment\allowbreak{}Ball}). Increment balls are measurable.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}increment\allowbreak{}Ball\_\allowbreak{}subset\_\allowbreak{}ball}). The increment ball of \(a,b\) lies in the open ball about the origin of radius \(|\tfrac{a+b}2|+\tfrac12|b-a|+1\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}dist\_\allowbreak{}midpoint\_\allowbreak{}half}). The radius of the increment ball: \(|\tfrac{a+b}2-a| = \tfrac12|a-b|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}left\_\allowbreak{}le}). On the increment ball, \(|x - a| ≤ |b - a|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}right\_\allowbreak{}le}). On the increment ball, \(|x - b| ≤ |b - a|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}piece\_\allowbreak{}le}). For \(d\le2\) the single-increment density is bounded: \(\ensuremath{\mathcal{L}}_{a,b}(x)\le2c_d|a-b|^{2-d}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}bounded\_\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support}). \textbf{Remark 4.4}: each discrete density \(\ensuremath{\mathcal{L}}^{π_n}_{ω}\) is bounded and has compact support.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}rpow\_\allowbreak{}neg}). For \(s < d\), \(x ↦ |x - y|^{-s}\) is integrable on balls.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}piece}). For \(1 ≤ r < d/(d-2)\), a single-increment density is in \(L^r\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}not\_\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}rpow\_\allowbreak{}closed\allowbreak{}Ball}). For \(s ≥ d\) and \(m ≠ 0\), \(z ↦ |z|^{-s}\) is not integrable on \(\bar{B}(m, |m|)\), a ball with \(0\) on its boundary (it contains its own image under \(z ↦ z/2\), which multiplies the integral by \(2^{s-d} ≥ 1\)).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}not\_\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}piece\_\allowbreak{}of\_\allowbreak{}le}). For \(a ≠ b\) and finite \(r ≥ d/(d-2)\), the single-increment density is not in \(L^r\) (its \(|x - a|^{2-d}\) singularity at the endpoint \(a\) of the increment ball).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}piece\_\allowbreak{}iff}). \textbf{Remark 4.4} (\(d ≥ 3\), single increment): a nonzero single-increment density \(\ensuremath{\mathcal{L}}^{n,i}_{ω}\) (an increment from \(a\) to \(b ≠ a\)) belongs to \(L^r\), \(1 ≤ r ≤ ∞\), iff \(r < d/(d-2)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}iff}). \textbf{Remark 4.4}: since the densities are nonnegative, every nonzero \(\ensuremath{\mathcal{L}}^{π_n}_{ω}\) belongs to \(L^r\), \(1 ≤ r ≤ ∞\), iff \(r < d/(d-2)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}not\_\allowbreak{}weak\allowbreak{}Lp\allowbreak{}Tendsto}). \textbf{Remark 4.4} (failure of the weak-\(L^r\) hypothesis): if the range \(ω([0,T])\) is Lebesgue-null and \(tr[ω]_{π}\) charges \([0,T]\), then \(\ensuremath{\mathcal{L}}^{π_n}_{ω}\) has no weak \(L^r\) limit \(\ensuremath{\ell} ≥ 0\): the weighted occupation measure is singular.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}lintegral\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}sq\_\allowbreak{}eq\_\allowbreak{}top}). \(∫_{\bar{B}(0,δ)} g_1^{2} = ∞\) for every \(δ > 0\) when \(d ≥ 2\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}admissible}). Every admissible test function bounds the capacity (Definition 2.7).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}measurable\_\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}one}). \(g_1\) is measurable.

\textbf{Definition} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}trunc\allowbreak{}Kernel}). The truncated kernel \(v_n = \min (g_1, n) 1_{\bar{B}(0,1)}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}trunc\allowbreak{}Kernel.\allowbreak{}measurable}). The truncated kernel \(v_n\) is measurable.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}trunc\allowbreak{}Kernel.\allowbreak{}nonneg}). The truncated kernel is nonnegative: \(v_n\ge0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}trunc\allowbreak{}Kernel.\allowbreak{}le\_\allowbreak{}kernel}). The truncated kernel is dominated by the Bessel kernel: \(v_n\le g_1\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}trunc\allowbreak{}Kernel.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}lt\_\allowbreak{}top}). \(a_n = \ensuremath{\Vert}v_n\ensuremath{\Vert}_{2}^{2} < ∞\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}trunc\allowbreak{}Kernel.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}sq}). \(a_n → ∞\) (monotone convergence and \(∫_{\bar{B}(0,1)} g_1^{2} = ∞\)).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}singleton}). For \(d ≥ 2\) every singleton is \((1,2)\)-polar, \(B_{1,2}(\{x\}) = 0\). Test functions \(h_n(y) = a_n^{-1} v_n(x - y)\): \(g_1 \ensuremath{\star} h_n(x) ≥ 1\) and \(\ensuremath{\Vert}h_n\ensuremath{\Vert}_{2}^{2} = a_n^{-1} → 0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar\_\allowbreak{}singleton}). For \(d ≥ 2\), \(T > 0\), singletons are polar for Brownian motion (Definition 2.8, cited by v3 to {[}Fuk93{]}).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}brownian\_\allowbreak{}range\_\allowbreak{}null}). \textbf{Remark 4.4} (Brownian range): for \(d ≥ 2\) and \(T > 0\), the Brownian range \(B([0,T])\) has Lebesgue measure zero \(\ensuremath{\mathbb{P}}_x\)-almost surely, for every starting point \(x\) (singletons are polar, then Fubini over \((ω, y)\)).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}brownian\_\allowbreak{}path\_\allowbreak{}range\_\allowbreak{}null}). \textbf{Remark 4.4} (Brownian range, path form): for \(d ≥ 2\), \(T > 0\), \(\ensuremath{\mathbb{P}}_x\)-a.s. the path \(t ↦ B(t)\) has Lebesgue-null range \(B([0,T])\), which is the null-range hypothesis in the failure statement of Remark 4.4.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}brownian\allowbreak{}Path}). Every path \(t\mapsto B(t)\) of the canonical Wiener space is continuous on \([0,T]\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}discrete\allowbreak{}Quadratic\allowbreak{}Variation\_\allowbreak{}add\_\allowbreak{}self}). \(∑ (2Δy)^{2} = 4 ∑ (Δy)^{2}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}trace\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}covariation}). If \([ω]_{ii}(t) = t\) on \([0,T]\) for all \(i\), then \(tr[ω]_{π}(t) = d t\) there.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}4.\allowbreak{}remark\_\allowbreak{}4\_\allowbreak{}4\_\allowbreak{}brownian\_\allowbreak{}not\_\allowbreak{}weak\allowbreak{}Lp\allowbreak{}Tendsto}). \textbf{Remark 4.4} (Brownian motion, \(d ≥ 2\)): for \(T > 0\) and \(∑_n |π_n| < ∞\), \(\ensuremath{\mathbb{P}}_x\)-almost surely the Brownian path has Lebesgue-null range and quadratic variation with nonzero trace, so the weak-\(L^r\) hypothesis of Remark 4.4 fails: \(\ensuremath{\mathcal{L}}^{π_n}_B\) has no weak \(L^r\) limit \(\ensuremath{\ell} ≥ 0\), \(1 < r ≤ ∞\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/Remark44.lean}{WeakPathwiseIto/Occupation/Remark44.lean}}

\subsection{Remark 4.5}\label{remark-4.5}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~16, Remark 4.5, left sums and covariation sums (AI paraphrase)}

In dimension \(d=1\), for \(F\in W^2_{\omega,\pi}\), the pathwise integral and covariation of Theorem 5.1 coincide with the standard limits of left Riemann sums and covariation sums along \(\pi\). Writing \(H:=F-F_m\) with \((F_m)\) from Definition 4.3, absolute continuity of \(H'\) implies that on each completed step from \(a\) to \(b\), \begin{align*}
|(H'(b)-H'(a))(b-a)|&\leq |b-a|\int_{a\wedge b}^{a\vee b}|H''(u)|\,du,\\
|H(b)-H(a)-H'(a)(b-a)|&\leq |b-a|\int_{a\wedge b}^{a\vee b}|H''(u)|\,du,
\end{align*} so summing over completed increments bounds either total error by \(\int_{\mathbb R}|H''(u)|L_\omega^{\pi_n}(u)\,du\). For fixed \(m\), continuity of \(H\) and \(H'\) together with (6) forces the single truncated step at \(t\) to vanish as \(n\to\infty\). Applying telescoping to the second bound, taking \(\limsup_{n\to\infty}\), and then sending \(m\to\infty\) via (8) establishes both identifications.
\end{sourcequote}

\textbf{Remark 4.5} (one-dimensional case, identity).

For \texttt{d\ =\ 1}, up to the choice of interval endpoints (i.e.~for a.e. level \texttt{u}), \texttt{\ensuremath{\mathcal{L}}\^{}\{π\_n\}\_ω(u)\ =\ 1/2\ (λ\^{}\{n,+\}\_T(u)\ +\ λ\^{}\{n,-\}\_T(u))}, where \texttt{λ\^{}\{n,+\}\_T} is the discrete local time of \texttt{ω} along \texttt{π\_\allowbreak{}n} and \texttt{λ\^{}\{n,-\}\_T} that of the reversed path along the reversed partition. (\texttt{ℝ} is identified with \texttt{ℝ\^{}1} through the coordinate.)

\textbf{Alignment notes.} Two readings are made explicit: \(F\) is its continuous representative, and the proviso that both pathwise constructions apply is read as the hypothesis that the Davis--Ob\l{}\'{o}j--Siorpaes formula holds with the same pathwise integral. Route note for the v3 left-sum statement: absolute continuity of \(F'\) is derived from scratch (see \texttt{Sobolev/\allowbreak{}Weak\allowbreak{}Deriv\allowbreak{}Real.\allowbreak{}lean}); the straddling increment is bounded by \(\operatorname{osc}(\omega,\pi_n)\int_{-R}^R|F''|\), so no uniform-continuity argument is needed.

\textbf{Theorem} (\texttt{Rd.\allowbreak{}coord\_\allowbreak{}one\_\allowbreak{}apply}). The coordinate of \(v ∈ ℝ^1\) is \(v 0\).

\textbf{Theorem} (\texttt{Rd.\allowbreak{}norm\_\allowbreak{}one\_\allowbreak{}eq}). \(|v| = |v^0|\) on \(ℝ^1\).

\textbf{Theorem} (\texttt{Rd.\allowbreak{}coord\_\allowbreak{}one\_\allowbreak{}injective}). The coordinate map \(ℝ^1\toℝ\), \(v\mapsto v^0\), is injective.

\textbf{Theorem} (\texttt{occupation\allowbreak{}Constant\_\allowbreak{}one}). \(c_1 = 2 / |B(0,1)| = 1\).

\textbf{Theorem} (\texttt{increment\allowbreak{}Ball\_\allowbreak{}one\_\allowbreak{}iff}). The increment ball \(Q\) from \(a\) to \(b\) in \(ℝ^1\) is the closed interval \([a ∧ b, a ∨ b]\) (in coordinates).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Occupation\allowbreak{}Density.\allowbreak{}piece\_\allowbreak{}one}). The single-increment density from \(a\) to \(b\) is \((|u - a| + |u - b|) 1_{[a ∧ b, a ∨ b]}(u)\) at the level \(u = x^0\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}reverse\_\allowbreak{}left}). The \(j\)-th left endpoint of \(←π\) is \(T - t_{m-j}\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}reverse\_\allowbreak{}right}). The \(j\)-th right endpoint of \(←π\) is \(T - t_{m-j-1}\).

\textbf{Theorem} (\texttt{discrete\allowbreak{}Local\allowbreak{}Time.\allowbreak{}reversed\_\allowbreak{}eq}). Reindexing \(j ↦ m-1-j\), the reversed increment from \(b = x(t_{i+1})\) to \(a = x(t_i)\) contributes \(2 |a - u| 1_{[a ∧ b, a ∨ b)}(u)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}term\_\allowbreak{}eq}). If \(u ≠ a, b\) then \((|u-a|+|u-b|) 1_{[a∧b, a∨b]}(u) = 1/2 (2|b-u| + 2|a-u|) 1_{[a∧b, a∨b)}(u)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}identity}). \textbf{Remark 4.5} (one-dimensional case, identity). For \(d = 1\), up to the choice of interval endpoints (i.e.~for a.e. level \(u\)), \(\ensuremath{\mathcal{L}}^{π_n}_{ω}(u) = 1/2 (λ^{n,+}_T(u) + λ^{n,-}_T(u))\), where \(λ^{n,+}_T\) is the discrete local time of \(ω\) along \(π_n\) and \(λ^{n,-}_T\) that of the reversed path along the reversed partition. (\(ℝ\) is identified with \(ℝ^1\) through the coordinate.)

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}weak\allowbreak{}Lp\allowbreak{}Tendsto\_\allowbreak{}congr}). If \(f_n = f'_n\) and \(\ensuremath{\ell} = \ensuremath{\ell}'\) a.e., then \(f_n \ensuremath{\rightharpoonup} \ensuremath{\ell}\) in \(L^r\) implies \(f'_n \ensuremath{\rightharpoonup} \ensuremath{\ell}'\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}weak\allowbreak{}Lp\allowbreak{}Tendsto\_\allowbreak{}half\_\allowbreak{}add}). If \(a_n \ensuremath{\rightharpoonup} \ensuremath{\ell}\) and \(b_n \ensuremath{\rightharpoonup} \ensuremath{\ell}\) in \(L^r\), \(1 < r\), then \(1/2 (a_n + b_n) \ensuremath{\rightharpoonup} \ensuremath{\ell}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}ae\_\allowbreak{}nonneg\_\allowbreak{}of\_\allowbreak{}weak\allowbreak{}Lp\allowbreak{}Tendsto}). A weak \(L^r\) limit, \(1 < r\), of nonnegative functions is a.e. nonnegative.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}weak\allowbreak{}Lp\allowbreak{}Tendsto\_\allowbreak{}pos\allowbreak{}Part}). A weak \(L^r\) limit \(\ensuremath{\ell}\), \(1 < r\), of nonnegative functions is also the weak limit as \(\ensuremath{\ell}⁺ = \max  \ensuremath{\ell} 0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}seminorm}). \textbf{Remark 4.5} (convergence and seminorm). For \(d = 1\), if some \(r ∈ (1, ∞]\) is such that the two discrete local-time sequences have a common weak limit \(\ensuremath{\ell}_T\), \(λ^{n,\ensuremath{\pm}}_T \ensuremath{\rightharpoonup} \ensuremath{\ell}_T\) in \(L^r(ℝ)\), then \(\ensuremath{\mathcal{L}}^{π_n}_{ω} \ensuremath{\rightharpoonup} \ensuremath{\ell}_T\) in \(L^r(ℝ)\) and \(\ensuremath{\Vert}h\ensuremath{\Vert}_{W^0_{ω,π}} = ∫ |h(u)| \ensuremath{\ell}_T(u) du\) for \(h ∈ L^{r'}(ℝ)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}subset}). \textbf{Remark 4.5} (inclusion). Under the hypotheses of Remark 4.5 (convergence and seminorm), \(\{F ∈ W^{2,1}(ℝ) : F'' ∈ L^{r'}(ℝ)\} ⊆ \ensuremath{\mathcal{W}}^2_{ω,π}\); \(F\) is taken to be its continuous representative, which is what makes the trace condition automatic.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}top\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}abs\_\allowbreak{}le}). If \(∫_s |f| ≤ C |s|\) for every measurable \(s\) of finite measure, then \(\ensuremath{\Vert}f\ensuremath{\Vert}_{∞} ≤ C\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}pairing}). For \(f ∈ L^{∞}\), \(g ↦ ∫ g f\) is a continuous linear functional on \(L^1\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}abs\_\allowbreak{}le\_\allowbreak{}op\allowbreak{}Norm}). If \(L g = ∫ g f\) on \(L^1\), then \(∫_s |f| ≤ \ensuremath{\Vert}L\ensuremath{\Vert} |s|\) for measurable \(s\) of finite measure.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}uniform\_\allowbreak{}bound}). A weakly-* convergent sequence in \(L^{∞}\) is bounded in \(L^{∞}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}bounded}). \textbf{Remark 4.5} (bounded local-time case). For \(d = 1\), if \(\ensuremath{\mathcal{L}}^{π_n}_{ω} →* \ensuremath{\ell}_T\) weakly-* in \(L^{∞}(ℝ)\), then \(\sup _n \ensuremath{\Vert}\ensuremath{\mathcal{L}}^{π_n}_{ω}\ensuremath{\Vert}_{L^{∞}} < ∞\) (Banach--Steinhaus) and \(\ensuremath{\mathcal{W}}^2_{ω,π} = W^{2,1}(ℝ)\) (for continuous representatives).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}local\_\allowbreak{}time}). \textbf{Remark 4.5} (comparison with Davis--Ob\l{}\'{o}j--Siorpaes). For \(d = 1\), let \(F ∈ W^2_{ω,π}\), taken in its continuous representative, with \((F_m)\) as in Definition 4.3. If a local time \((\ensuremath{\ell}_t)_{t ∈ [0,T]}\) exists in the sense of {[}DOS18{]} and the DOS change-of-variable formula \(F(ω(t)) - F(ω(0)) = ∫_0^t F'(ω(s)) d^{π} ω(s) + 1/2 ∫ \ensuremath{\ell}_t(u) F''(u) du\) applies to the same \(F\), with the same pathwise integral (eq. (11)), then comparison with eq. (14) gives \([F'(ω), ω]_{π}(t) = ∫ \ensuremath{\ell}_t(u) F''(u) du\) for \(t ∈ [0, T]\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}of\_\allowbreak{}weak}). A continuous \(f\) with weak derivative \(g\) whose weak derivative is \(h\) (all locally integrable) is differentiable, with a continuous derivative \(G\) satisfying \(G(y) - G(x) = ∫_x^y h\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}abs\_\allowbreak{}sub\_\allowbreak{}le\_\allowbreak{}integral}). If \(G(y) - G(x) = ∫_x^y k\) then \(|G(b) - G(a)| ≤ ∫_{a∧b}^{a∨b} |k|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}abs\_\allowbreak{}taylor\_\allowbreak{}le}). If \(D' = Dp\) is continuous with \(Dp(y) - Dp(x) = ∫_x^y k\), then \(|D(b) - D(a) - Dp(a)(b - a)| ≤ |b - a| ∫_{a∧b}^{a∨b} |k|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}deriv}). If \(D^{e_0} F = g\) and \(D^{2 e_0} F = h\) weakly on \(ℝ^1\), then \(D^{e_0} g = h\) weakly.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}deriv}). A continuous \(F ∈ W^{2,1}(ℝ^1)\) with weak Hessian \(H\) is differentiable along the line with a continuous derivative \(G\), \(G(y) - G(x) = ∫_x^y F''\) (so \(F'\) is absolutely continuous), and \(\ensuremath{\nabla}F(v) = G(v^{0}) e_0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}abs\_\allowbreak{}coord\_\allowbreak{}apply\_\allowbreak{}le}). For a linear map \(M\) of \(ℝ^1\): \(|(Me_0)^0|\le\|M\|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}riemann\allowbreak{}Sum\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}gradient}). With \(\ensuremath{\nabla}F(v) = G(v^{0}) e_0\), the left sum is \(∑_k G(a_k)(b_k - a_k)\), \(a_k = ω(t_k ∧ t)^{0}\), \(b_k = ω(t_{k+1} ∧ t)^{0}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}cov\allowbreak{}Sum\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}gradient}). With \(\ensuremath{\nabla}F(v) = G(v^{0}) e_0\), the covariation sum is \(∑_k (G(b_k) - G(a_k))(b_k - a_k)\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}card\_\allowbreak{}straddle\_\allowbreak{}le\_\allowbreak{}one}). At most one interval of a partition straddles \(t\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}enorm\_\allowbreak{}le\_\allowbreak{}lintegral}). If \(|φ(a,b)|\le|b-a|\int_{a\wedge b}^{a\vee b}|k|\) for all \(a,b\), with \(k\) locally integrable, the same bound holds in \([0,\infty]\)-valued form.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}sum\_\allowbreak{}completed\_\allowbreak{}le}). The sum over completed increments is bounded by \(∫ |k(u)| \ensuremath{\mathcal{L}}^{π_n}_{ω}(u) du\), since the one-dimensional increment density \(|u - a| + |u - b|\) dominates \(|b - a|\) on \([a ∧ b, a ∨ b]\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}sum\_\allowbreak{}straddle\_\allowbreak{}le}). The straddling increment at \(t\) is bounded by \(\operatorname{osc}(ω, π_n) ∫_{-R}^{R} |k|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}enorm\_\allowbreak{}stopped\_\allowbreak{}sum\_\allowbreak{}le}). For \(φ\) vanishing on the diagonal and bounded by \(|b - a| ∫_{a∧b}^{a∨b} |k|\), the stopped sum along \(p\) is bounded by \(∫ |k| \ensuremath{\mathcal{L}}^p_{ω} + \operatorname{osc}(ω, p) ∫_{-R}^{R} |k|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}lintegral\_\allowbreak{}line\_\allowbreak{}le}). If \(|f(s)| ≤ \ensuremath{\Vert}M(s e_0)\ensuremath{\Vert}\) then \(∫_{ℝ} |f| \ensuremath{\mathcal{L}} ≤ ∫_{ℝ^1} \ensuremath{\Vert}M\ensuremath{\Vert} \ensuremath{\mathcal{L}}\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5.\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}approx}). A double-limit principle: if \(y_m(n)\to Y_m\) as \(n\to\infty\) for each \(m\ge1\), \(Y_m\to L\), \(c_m\to0\), \(\limsup_na_m(n)\to0\) as \(m\to\infty\), \(b_m(n)\to0\) as \(n\to\infty\) for each \(m\ge1\), and \(|x_n-y_m(n)-c_m|\le a_m(n)+b_m(n)\) for all \(m\ge1\) and \(n\), then \(x_n\to L\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}left\_\allowbreak{}sums}). \textbf{Remark 4.5} (one-dimensional case, left sums and covariation sums). For \(d = 1\) and \(F ∈ W^2_{ω,π}\) (continuous representative, \(W^{2,1}(ℝ) \ensuremath{\subset} C^1(ℝ)\), so \(\ensuremath{\nabla}F = F'\) is the classical derivative), the integral and covariation of Theorem 5.1 coincide with the standard limits of left Riemann sums and of covariation sums along \(π\): for \(t ∈ [0,T]\), \(∑_k F'(ω(t_k ∧ t))(ω(t_{k+1} ∧ t) - ω(t_k ∧ t)) → ∫_0^t \ensuremath{\nabla}F(ω) d^{π} ω\) and \(∑_k (F'(ω(t_{k+1} ∧ t)) - F'(ω(t_k ∧ t)))(ω(t_{k+1} ∧ t) - ω(t_k ∧ t)) → [\ensuremath{\nabla}F(ω), ω]_{π}(t)\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Occupation/Remark45.lean}{WeakPathwiseIto/Occupation/Remark45.lean}}

\clearpage
\section{Ananova--Cont §5 Change of variable formulas}\label{ananovacont-5-change-of-variable-formulas}

Paper §5 (v3 pp.~17--24) is the main body: the pathwise It\^{o} formula in \(W^2_{\omega,\pi}\) with the trace of the weak Hessian (Theorem 5.1, eqs. (9)--(15)); mesh summability (16); convergence of weighted occupation measures along Brownian paths (Theorem 5.2, eqs. (17)--(20), formalized twice: an alternative proof developed for this formalization and the original authors' proof); the Sobolev trace along Brownian paths (Corollary 5.3); the relation with the Föllmer--Protter formula (Proposition 5.4); convergence of pathwise Riemann sums under Assumption 1 (Proposition 5.5) and Remark 5.6. The \(L^2\) It\^{o}-integral infrastructure inherited from v2 is also here.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Section5-fb807810c9.png}
\caption{Module dependencies within Ananova--Cont §5 Change of variable formulas}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Assumption 1 (balanced partitions, eq. (27))}\label{assumption-1-balanced-partitions-eq.-27}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~22, Assumption 1, eq. (27) (AI paraphrase)}

\textbf{Assumption 1 (Balanced partitions).} The partition sequence \(\pi\) satisfies \[\{ M_1:=\sup_n\frac{|\pi_n|}{|\underline\pi_n|}<\infty \},
\qquad |\underline\pi_n|:=\min_i\Delta t_i^n.\tag{27}\]
\end{sourcequote}

\textbf{Assumption 1} (balanced partitions), eq. (27): \texttt{M₁\ :=\ sup\_\{n\ ≥\ 1\}\ \textbar{}π\_n\textbar{}\ /\ \textbar{}π\_n\textbar{}\_\ \textless{}\ ∞}.

\textbf{Definition} (\texttt{Balanced\allowbreak{}Partitions}). \textbf{Assumption 1} (balanced partitions), eq. (27): \(M_{1} := \sup _{n ≥ 1} |π_n| / |π_n|_ < ∞\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/BalancedPartitions.lean}{WeakPathwiseIto/Main/BalancedPartitions.lean}}\par\smallskip

\subsection{Weak pathwise covariation (eq. (12))}\label{weak-pathwise-covariation-eq.-12}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~17, Theorem 5.1, eqs. (12)--(13) (AI paraphrase)}

For each \(t\in[0,T]\), the limits \begin{align*}
\int_0^t\nabla F(\omega(s))\,d^\pi\omega(s)
&:=\lim_{m\to\infty}\int_0^t\nabla F_m(\omega(s))\,d^\pi\omega(s),\tag{11}\\
[\nabla F(\omega),\omega]_\pi(t)
&:=\lim_{m\to\infty}[\nabla F_m(\omega),\omega]_\pi(t)\tag{12}\end{align*} exist, and do not depend on which approximating sequence \((F_m)\) is used; moreover, (12) converges in total variation on \([0,T]\) and satisfies the Stieltjes representation \[[\nabla F(\omega),\omega]_\pi(t)=\int_0^t
\left\langle\mathcal T_{\omega,\pi}(\nabla^2 F)(\omega(s)),d[\omega]_\pi(s)\right\rangle.\tag{13}\]
\end{sourcequote}

The covariation of a weak gradient (eq. (12)): \texttt{{[}\ensuremath{\nabla}F(ω),\ ω{]}\_π(t)\ :=\ lim\_m\ {[}\ensuremath{\nabla}F\_m(ω),\ ω{]}\_π(t)} along an approximating sequence.

\textbf{Definition} (\texttt{weak\allowbreak{}Covariation}). The covariation of a weak gradient (eq. (12)): \([\ensuremath{\nabla}F(ω), ω]_{π}(t) := \lim _m [\ensuremath{\nabla}F_m(ω), ω]_{π}(t)\) along an approximating sequence.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/WeakCovariation.lean}{WeakPathwiseIto/Main/WeakCovariation.lean}}\par\smallskip

\subsection{\texorpdfstring{The smooth It\^{o} formula at a time \(t\)}{The smooth It\^{o} formula at a time t}}\label{the-smooth-ituxf4-formula-at-a-time-t}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~18, proof of Theorem 5.1, the smooth pathwise It\^{o} formula (AI paraphrase)}

By the smooth pathwise It\^{o} formula applied to each \(F_m\), \[\int_0^t\nabla F_m(\omega(s))\,d^\pi\omega(s)=F_m(\omega(t))-F_m(\omega(0))-\frac12[\nabla F_m(\omega),\omega]_\pi(t).\]
\end{sourcequote}

Corollary 3.2 is stated at \texttt{t\ =\ T}; the proof of Theorem 5.1 uses it at every \texttt{t\ ∈\ {[}0,T{]}} (eq. (14); v2 eq. (21)).

We derive it from Proposition 3.1 by the trapezoid rule on each stopped increment.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}ito\_\allowbreak{}at.\allowbreak{}abs\_\allowbreak{}trapezoid\_\allowbreak{}le}). If \(\ensuremath{\Vert}\ensuremath{\nabla}^{2}f(z) - \ensuremath{\nabla}^{2}f(x)\ensuremath{\Vert} ≤ ε\) on the segment \([x, y]\), then \(|f(y) - f(x) - \ensuremath{\nabla}f(x)\cdot (y-x) - 1/2(\ensuremath{\nabla}f(y) - \ensuremath{\nabla}f(x))\cdot (y-x)| ≤ 2ε|y-x|^{2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}ito\_\allowbreak{}at.\allowbreak{}stopped\_\allowbreak{}sum\_\allowbreak{}eq}). For \(φ\) vanishing on the diagonal, \(∑_k φ(ω(t_k ∧ t), ω(t_{k+1} ∧ t))\) is the sum over complete intervals \(t_{k+1} ≤ t\) plus the straddling interval \(t_k < t < t_{k+1}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}ito\_\allowbreak{}at.\allowbreak{}sub\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}stopped}). For \(t\in[0,T]\) and any partition: \(f(ω(t))-f(ω(0)) = \sum_k\big(f(ω(t_{k+1}\wedge t))-f(ω(t_k\wedge t))\big)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}ito\_\allowbreak{}at.\allowbreak{}tendsto\_\allowbreak{}trapezoid}). For \(f ∈ C^{2}_b\) and \(t ∈ [0,T]\), \(∑_k (f(b_k) - f(a_k) - \ensuremath{\nabla}f(a_k)\cdot (b_k - a_k) - 1/2(\ensuremath{\nabla}f(b_k) - \ensuremath{\nabla}f(a_k))\cdot (b_k - a_k)) → 0\) with \(a_k = ω(t_k ∧ t)\), \(b_k = ω(t_{k+1} ∧ t)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}ito\_\allowbreak{}at}). The smooth pathwise It\^{o} formula at every \(t ∈ [0,T]\): for \(f ∈ C^{2}_b\) the left Riemann sums converge to \(f(ω(t)) - f(ω(0)) - 1/2 [\ensuremath{\nabla}f(ω), ω]_{π}(t)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/SmoothItoAt.lean}{WeakPathwiseIto/Main/SmoothItoAt.lean}}\par\smallskip

\subsection{\texorpdfstring{Theorem 5.1: covariation bound for \(C^2_b\) functions}{Theorem 5.1: covariation bound for C\^{}2\_b functions}}\label{theorem-5.1-covariation-bound-for-c2_b-functions}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~18, proof of Theorem 5.1, the covariation bound (AI paraphrase)}

Because the matrix measure \(d[\omega]_\pi\) is positive semidefinite, it has a Radon--Nikodym derivative \(A_\omega(s)\) with respect to \(d\operatorname{tr}[\omega]_\pi\) that is positive semidefinite of trace \(1\) almost everywhere for \(d\operatorname{tr}[\omega]_\pi\). Thus the right-hand side of (13) means \[\int_0^t\langle\mathcal T_{\omega,\pi}(\nabla^2 F)(\omega(s)),A_\omega(s)\rangle\,d\operatorname{tr}[\omega]_\pi(s),\] which does not depend on the \(\mu_\omega^T\)-representative of \(\mathcal T_{\omega,\pi}(\nabla^2 F)\). By Proposition 3.1 and \(|A_\omega|\leq 1\), the total variation on \([0,T]\) of the difference between \([\nabla F_m(\omega),\omega]_\pi\) and this integral is at most \[\|\nabla^2 F_m-\mathcal T_{\omega,\pi}(\nabla^2 F)\|_{L^1(\mu_\omega^T)},\] which converges to \(0\) as \(m\to\infty\).
\end{sourcequote}

v2 numbered this bound eq. (18) (in v3, eq. (18) is the Brownian seminorm identity of Theorem 5.2).

Formerly \texttt{Main/\allowbreak{}Eq18.\allowbreak{}lean}; the namespace \texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}eq\_\allowbreak{}18} is now \texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cov\allowbreak{}Bound} and the bound is \texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}covariation\_\allowbreak{}bound}.

\textbf{Alignment notes.} Route difference. The v3 proof of Theorem 5.1 bounds the total variation of \([\nabla F_m(\omega),\omega]_\pi\) minus the trace covariation via Proposition 3.1 and \(|A_\omega|\le1\). The Lean proof uses this file's bound: for \(H\in C^2_b\cap W^{2,1}\) the covariation of \(\nabla H(\omega)\) with \(\omega\) is at most the seminorm of \(\nabla^2H\), proved from uniform continuity of \(\nabla^2H\) and \(\int\mathcal L^{n,i}_\omega=|b-a|^2\) (constant \(1\)). In v2 this bound was eq. (18), derived there from the incorrect form of Theorem 2.1.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cov\allowbreak{}Bound.\allowbreak{}abs\_\allowbreak{}inner\_\allowbreak{}increment\_\allowbreak{}le}). If \(\ensuremath{\Vert}\ensuremath{\nabla}^{2}H\ensuremath{\Vert} ≤ M\) on the increment ball \(Q\) of \(a, b\), then \(|(\ensuremath{\nabla}H(b) - \ensuremath{\nabla}H(a)) \cdot  (b - a)| ≤ M |b - a|^{2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cov\allowbreak{}Bound.\allowbreak{}le\_\allowbreak{}lintegral\_\allowbreak{}piece}). If \(m ≤ \ensuremath{\Vert}G\ensuremath{\Vert}\) on the increment ball \(Q\) of \(a, b\), then \(m |b - a|^{2} ≤ ∫ |G| \ensuremath{\mathcal{L}}^{n,i}_{ω}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cov\allowbreak{}Bound.\allowbreak{}abs\_\allowbreak{}inner\_\allowbreak{}increment\_\allowbreak{}le\_\allowbreak{}lintegral}). If \(\ensuremath{\nabla}^{2}H\) varies by at most \(ε\) on the increment ball \(Q\) of \(a, b\) (from \(a\)), then \(|(\ensuremath{\nabla}H(b) - \ensuremath{\nabla}H(a)) \cdot  (b - a)| ≤ ∫ |\ensuremath{\nabla}^{2}H| \ensuremath{\mathcal{L}}^{n,i}_{ω} + 2ε |b - a|^{2}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cov\allowbreak{}Bound.\allowbreak{}eventually\_\allowbreak{}hessian\_\allowbreak{}close}). For \(H ∈ C^{2}_b\) and \(ε > 0\), eventually \(\ensuremath{\Vert}\ensuremath{\nabla}^{2}H(z) - \ensuremath{\nabla}^{2}H(ω(t_k))\ensuremath{\Vert} ≤ ε\) on every increment ball of \(π_n\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cov\allowbreak{}Bound.\allowbreak{}eventually\_\allowbreak{}sum\_\allowbreak{}abs\_\allowbreak{}le}). For \(H ∈ C^{2}_b\) and \(ε > 0\), eventually \(∑_k |(\ensuremath{\nabla}H(ω(t_{k+1})) - \ensuremath{\nabla}H(ω(t_k))) \cdot  δω_k| ≤ ∫ |\ensuremath{\nabla}^{2}H| \ensuremath{\mathcal{L}}^{π_n}_{ω} + ε\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cov\allowbreak{}Bound.\allowbreak{}abs\_\allowbreak{}riemann\allowbreak{}Sum\_\allowbreak{}le}). For \(H ∈ C^{2}_b\) and \(t ∈ [0,T]\), \(|∑_k (\ensuremath{\nabla}H(ω(t_{k+1} ∧ t)) - \ensuremath{\nabla}H(ω(t_k ∧ t))) \cdot  (ω(t_{k+1} ∧ t) - ω(t_k ∧ t))|\) is at most the full sum \(∑_k |(\ensuremath{\nabla}H(ω(t_{k+1})) - \ensuremath{\nabla}H(ω(t_k))) \cdot  δω_k|\) plus a term \(→ 0\) (the straddling interval).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}covariation\_\allowbreak{}bound}). For \(H\in C^2_b(ℝ^d)\) and \(t\in[0,T]\): \(|[\ensuremath{\nabla}H(ω),ω]_{π}(t)|\le C_d\,\|\ensuremath{\nabla}^2H\|_{W^0_{ω,π}}\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Theorem51CovariationBound.lean}{WeakPathwiseIto/Main/Theorem51CovariationBound.lean}}\par\smallskip

\subsection{The weak pathwise integral (eq. (11))}\label{the-weak-pathwise-integral-eq.-11}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~17, Theorem 5.1, eq. (11) (AI paraphrase)}

For each \(t\in[0,T]\), both limits \begin{align*}
\int_0^t\nabla F(\omega(s))\,d^\pi\omega(s)
&:=\lim_{m\to\infty}\int_0^t\nabla F_m(\omega(s))\,d^\pi\omega(s),\tag{11}\\
[\nabla F(\omega),\omega]_\pi(t)
&:=\lim_{m\to\infty}[\nabla F_m(\omega),\omega]_\pi(t)\tag{12}\end{align*} exist and do not depend on the approximating sequence \((F_m)\).
\end{sourcequote}

The pathwise integral of a weak gradient (eq. (11)): \texttt{∫\_0\^{}t\ \ensuremath{\nabla}F(ω(s))\ d\^{}π\ ω(s)\ :=\ lim\_m\ ∫\_0\^{}t\ \ensuremath{\nabla}F\_m(ω(s))\ d\^{}π\ ω(s)} along an approximating sequence.

\textbf{Definition} (\texttt{weak\allowbreak{}Pathwise\allowbreak{}Integral}). The pathwise integral of a weak gradient (eq. (11)): \(∫_0^t \ensuremath{\nabla}F(ω(s)) d^{π} ω(s) := \lim _m ∫_0^t \ensuremath{\nabla}F_m(ω(s)) d^{π} ω(s)\) along an approximating sequence.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/WeakPathwiseIntegral.lean}{WeakPathwiseIto/Main/WeakPathwiseIntegral.lean}}\par\smallskip

\subsection{Theorem 5.1: proof steps}\label{theorem-5.1-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~17, proof of Theorem 5.1 (AI paraphrase)}

\emph{Proof outline.} Whenever \(h\) is continuous on \(\mathbb R^d\), Lemma 4.2 implies \[\|h\|_{W^0_{\omega,\pi}}=\int_{\mathbb R^d}|h(z)|\,d\mu_\omega^T(z),\tag{15}\] because all measures \(L_\omega^{\pi_n}(z)\,dz\) are supported inside a single compact set. Evaluating (15) at \(\nabla^2 F_m-\nabla^2 F_k\) gives \begin{align*}
\|\nabla^2 F_m-\nabla^2 F_k\|_{L^1(\mu_\omega^T)}
&=\|\nabla^2 F_m-\nabla^2 F_k\|_{W^0_{\omega,\pi}}\\
&\leq\|\nabla^2 F_m-\nabla^2 F\|_{W^0_{\omega,\pi}}
+\|\nabla^2 F_k-\nabla^2 F\|_{W^0_{\omega,\pi}},
\end{align*} which vanishes as \(m,k\to\infty\) by (8). Completeness of \(L^1(\mu_\omega^T;\mathbb S^d)\) yields (9); applying the same bound to two approximating sequences proves uniqueness of the limit, and the reverse triangle inequality for \(\|\cdot\|_{W^0_{\omega,\pi}}\) together with (15) gives (10).

Next, the positive semidefinite matrix measure \(d[\omega]_\pi\) has a \(d\operatorname{tr}[\omega]_\pi\)-a.e. positive semidefinite Radon--Nikodym derivative \(A_\omega(s)\) of trace \(1\), defining the right-hand side of (13) as \[\int_0^t\langle\mathcal T_{\omega,\pi}(\nabla^2 F)(\omega(s)),A_\omega(s)\rangle\,d\operatorname{tr}[\omega]_\pi(s),\] independently of the \(\mu_\omega^T\)-representative of the trace. Proposition 3.1 and \(|A_\omega|\leq 1\) bound the total variation of the error between \([\nabla F_m(\omega),\omega]_\pi\) and this integral by \(\|\nabla^2 F_m-\mathcal T_{\omega,\pi}(\nabla^2 F)\|_{L^1(\mu_\omega^T)}\to 0\), proving (12) and (13); continuity follows because \(d\operatorname{tr}[\omega]_\pi\) is atomless. Finally, the smooth pathwise It\^{o} formula \[\int_0^t\nabla F_m(\omega(s))\,d^\pi\omega(s)=F_m(\omega(t))-F_m(\omega(0))-\frac12[\nabla F_m(\omega),\omega]_\pi(t)\] yields (11), (14), and sequence-independence upon letting \(m\to\infty\) via (8) and (12).
\end{sourcequote}

Steps of the proof of Theorem 5.1.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}cont\allowbreak{}Diff\allowbreak{}Bounded\_\allowbreak{}sub}). \(C^2_b(ℝ^d)\) is closed under differences: if \(F,G\in C^2_b\) then \(F-G\in C^2_b\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}gradient\_\allowbreak{}smooth\allowbreak{}Hessian\_\allowbreak{}sub}). For \(F,G\in C^2\): \(\ensuremath{\nabla}(F-G) = \ensuremath{\nabla}F-\ensuremath{\nabla}G\) and \(\ensuremath{\nabla}^2(F-G) = \ensuremath{\nabla}^2F-\ensuremath{\nabla}^2G\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}pathwise\allowbreak{}Covariation\_\allowbreak{}sub}). \([\ensuremath{\nabla}(F - G)(ω), ω]_{π}(t) = [\ensuremath{\nabla}F(ω), ω]_{π}(t) - [\ensuremath{\nabla}G(ω), ω]_{π}(t)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}ae\_\allowbreak{}unique}). Weak derivatives are unique almost everywhere: if \(g\) and \(g'\) are both \(∂^{α}f\) weakly, then \(g = g'\) a.e.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Hessian\_\allowbreak{}ae}). A weak Hessian \(H\) of \(F\) is almost everywhere strongly measurable, and any two weak Hessians \(H,H'\) of \(F\) agree almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}abs\_\allowbreak{}covariation\_\allowbreak{}sub\_\allowbreak{}le}). For \(C^2_b\) functions \(F, G\) and a.e.-equal measurable \(H, H'\), \(|[\ensuremath{\nabla}F(ω), ω]_{π}(t) - [\ensuremath{\nabla}G(ω), ω]_{π}(t)| ≤ C_d (\ensuremath{\Vert}\ensuremath{\nabla}^{2}F - H\ensuremath{\Vert}_{W^0} + \ensuremath{\Vert}\ensuremath{\nabla}^{2}G - H'\ensuremath{\Vert}_{W^0})\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}tendsto\_\allowbreak{}covariation}). The covariations along an approximating sequence form a Cauchy sequence, hence converge to \([\ensuremath{\nabla}F(ω), ω]_{π}(t)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}tendsto\_\allowbreak{}integral}). The pathwise integrals along an approximating sequence converge to \(F(ω(t)) - F(ω(0)) - 1/2 [\ensuremath{\nabla}F(ω), ω]_{π}(t)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Theorem51Steps.lean}{WeakPathwiseIto/Main/Theorem51Steps.lean}}\par\smallskip

\subsection{Corollary 5.3: mollification}\label{corollary-5.3-mollification}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, proof of Corollary 5.3, the mollification estimates (AI paraphrase)}

The Lebesgue differentiation theorem gives \(u_m\to 0\) almost everywhere on \(\mathbb R^d\), whence \(u_m(B(s))\to 0\) for Lebesgue-almost every \(s\) almost surely. In addition, \[u_m\leq C M(|\nabla^2 F|)+|\nabla^2 F|=:G\quad\text{a.e.},\] where \(G\in L^p(\mathbb R^d)\) by the Hardy--Littlewood maximal theorem.
\end{sourcequote}

Formerly \texttt{Main/\allowbreak{}Theorem52Mollify.\allowbreak{}lean}; namespace \texttt{corollary\_\allowbreak{}5\_\allowbreak{}3} (was \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2}).

The purely analytic mollification lemmas of the proof of Corollary 5.3 (v2 Appendix C) (\texttt{F\_\allowbreak{}m\ :=\ \ensuremath{\eta}\_\allowbreak{}m\ \ensuremath{\star}\ F} is \texttt{C\textsuperscript{2}\_b\ ∩\ W\^{}\{2,1\}}, \texttt{\ensuremath{\nabla}\textsuperscript{2}(F\ \ensuremath{\star}\ ψ)\ =\ H\ \ensuremath{\star}\ ψ}, translation continuity and \texttt{\ensuremath{\Vert}ψ\_\allowbreak{}n\ \ensuremath{\star}\ f\ -\ f\ensuremath{\Vert}\_\allowbreak{}p\ →\ 0}), split out of \texttt{Main.\allowbreak{}Theorem52Steps} unchanged so that they do not depend on the probabilistic steps.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient}). For \(k\ge1\), every \(F\in W^{k,1}\) has a weak gradient \(G\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}coord\_\allowbreak{}to\allowbreak{}Euclidean\allowbreak{}CLM}). For a matrix \(M\), the \(i\)-th coordinate of \(Me_j\) is the entry \(M_{ij}\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Hessian}). Every \(F\in W^{2,1}\) has a weak Hessian \(H:ℝ^d\to L(ℝ^d,ℝ^d)\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}norm\_\allowbreak{}convolution\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}bound}). For a bounded bilinear map \(L\), integrable real \(F\) and \(\|g\|\le C\): \(\|(F\star_Lg)(x)\|\le\|L\|\,C\,\|F\|_1\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}cont\allowbreak{}Diff\allowbreak{}Bounded\_\allowbreak{}convolution}). For \(F\in W^{2,1}\) and smooth compactly supported \(ψ\), the mollification \(F\starψ\) lies in \(C^2_b\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}zero}). A locally integrable \(f\) is its own weak derivative of order \(0\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}single\_\allowbreak{}of\_\allowbreak{}cont\allowbreak{}Diff}). For \(f\in C^1\), the classical partial derivative \(∂_if\) is a weak derivative of \(f\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}le\_\allowbreak{}one\_\allowbreak{}cases}). A multi-index of order at most \(1\) is \(0\) or a unit vector \(e_i\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}order\_\allowbreak{}le\_\allowbreak{}two\_\allowbreak{}cases}). A multi-index of order at most \(2\) is \(0\), \(e_i\), or \(e_i+e_j\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}fderiv\_\allowbreak{}convolution\_\allowbreak{}apply}). For locally integrable \(F\) and \(g\in C^1_c\): the directional derivative \(D(F\star g)(x)v\) equals \((F\star Dg(\cdot)v)(x)\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}convolution}). For \(F\in W^{2,1}\) and smooth compactly supported \(ψ\): \(F\starψ\in W^{2,1}\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}mollify\_\allowbreak{}mem}). For \(F\in W^{2,1}\) and smooth compactly supported \(ψ\): \(F\starψ\in C^2_b\cap W^{2,1}\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}comp\_\allowbreak{}sub\_\allowbreak{}sub\_\allowbreak{}of\_\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support}). Continuity of translation for continuous compactly supported \(g\): \(\|g(\cdot-z)-g\|_p\to0\) as \(z\to0\) (\(p\ge1\)).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}comp\_\allowbreak{}sub\_\allowbreak{}sub}). Continuity of translation in \(L^p\), \(1\le p<\infty\): \(\|f(\cdot-z)-f\|_p\to0\) as \(z\to0\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}mollify\_\allowbreak{}sub\_\allowbreak{}eq}). For \(f\in L^p\) and a continuous compactly supported \(ψ\) with \(\intψ=1\): \((ψ\star f)(x)-f(x) = \int ψ(z)(f(x-z)-f(x))\,dz\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mollify\_\allowbreak{}sub\_\allowbreak{}le}). For \(f\in L^p\) and a probability density \(ψ\) supported in \(B(0,r)\): \(\|ψ\star f-f\|_p\le\sup_{|z|<r}\|f(\cdot-z)-f\|_p\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}mollify\_\allowbreak{}sub}). For \(f\in L^p\), \(p\ge1\), and an approximate identity \((ψ_n)\) with shrinking supports: \(\|ψ_n\star f-f\|_p\to0\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}of\_\allowbreak{}mem\allowbreak{}W}). For \(k\ge1\), every \(F\in W^{k,q}\) has a weak gradient.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}smooth\allowbreak{}Hessian\_\allowbreak{}convolution}). If \(G\) and \(H\) are the weak gradient and weak Hessian of \(F\) and \(ψ\) is smooth with compact support, then \(\ensuremath{\nabla}^2(F\starψ)(x) = (H\starψ)(x)\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Hessian}). For \(F\in W^{2,p}\), every weak Hessian \(H\) of \(F\) lies in \(L^p\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Corollary53Mollify.lean}{WeakPathwiseIto/Main/Corollary53Mollify.lean}}

\subsection{Theorem 5.2: the alternative proof}\label{theorem-5.2-the-alternative-proof}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~19, Theorem 5.2 (AI paraphrase)}

\textbf{Theorem 5.2 (Convergence of weighted occupation measures).} Fix \(1<p<\infty\), set \(r=\min(p,2)\), and assume \(\pi\) satisfies (16). For every finite-valued function \(h\in L^p_{\rm loc}(\mathbb R^d)\), one can find a polar set \(E_h\subset\mathbb R^d\) such that for all starting points \(x\notin E_h\), almost surely under \(\mathbb P_x\), \[\sup_{0\leq t\leq T}\left|\sum_{t_{i+1}^n\leq t}\int_{\mathbb R^d} h(z)L_B^{n,i}(z)\,dz-d\int_0^t h(B(s))\,ds\right|\longrightarrow 0.\tag{17}\] As a consequence, \[\|h\|_{W^0_{B,\pi}}=d\int_0^T|h(B(s))|\,ds<\infty.\tag{18}\] Moreover, on the same full-probability event (after enlarging \(E_h\) if needed), both right-endpoint sums converge uniformly in \(t\in[0,T]\): \begin{align*}
\sum_{t_{i+1}^n\leq t}\Delta t_i^n h(b_{i+1}^n)&\longrightarrow\int_0^t h(B(s))\,ds,\tag{19}\\
\sum_{t_{i+1}^n\leq t}|\Delta_i^n B|^2 h(b_{i+1}^n)&\longrightarrow d\int_0^t h(B(s))\,ds.\tag{20}\end{align*}
\end{sourcequote}

arXiv:2608.07365v3, Section 5.2, Theorem 5.2 (eqs. (17)-(20)), proved in Appendix B.

This file holds an \textbf{alternative proof} developed for this formalization (whose novelty in the literature is unknown; truncation / L\^{}2 / Borel-Cantelli), not the paper's Appendix B argument (discrete martingale L\^{}r moment inequalities, eqs. (39)-(40)). The route: eq. (36) one-step moments, eqs. (37)-(38), the fluctuation step by truncation at level 1 and exact L\^{}2 orthogonality, eq. (41) via truncation of Mh at \textbar pi\_n\textbar\^{}\{-1\}, the smooth case for continuous h, uniformity in t by monotonicity, density of continuous compactly supported functions in L\^{}r, localization to L\^{}p\_loc, and eq. (18) from (17).

\textbf{Alignment notes.} This is an \textbf{alternative proof}, developed for this formalization (its novelty in the literature is unknown); it verifies the v3 statement of Theorem 5.2, not the authors' argument (which is verified separately by \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}original}). In the shared reward argument (\texttt{appendix\_\allowbreak{}B.\allowbreak{}occ\allowbreak{}Reward}, \texttt{appendix\_\allowbreak{}B.\allowbreak{}Eq41Statement}, \texttt{appendix\_\allowbreak{}B.\allowbreak{}theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}41}), the first interval reward integrates \(|h|\) (and \(h\) in eq. (17)) against the weighted density \(\mathcal L^{n,i}_B(z)=c_d(|z-B(t_i)|^{2-d}+|z-B(t_{i+1})|^{2-d})\,\mathbf 1_{Q_{n,i}}(z)\) in eq. (7), supported on the closed ball \(Q_{n,i}\) whose diameter is the Brownian increment from \(B(t_i)\) to \(B(t_{i+1})\) (and \(0\) when \(B(t_i)=B(t_{i+1})\)). Readings: a finite-valued \(h\in L^p_{\rm loc}\) is a Borel function \(h:\mathbb R^d\to\mathbb R\) whose truncations to every closed ball lie in \(L^p\); \(d\ge1\) is explicit; ``\(<\infty\)'' in (18) is the integrability conjunct; uniformity in \(t\) is uniform convergence on \([0,T]\). Route: eq. (36) one-step bounds; eqs. (37)--(38) summed; eqs. (39)--(40) replaced by truncation at level \(1\), exact \(L^2\) orthogonality and Tonelli/Borel--Cantelli; the martingale step before (41) replaced by truncation of \(Mh\) at \(K_n=|\pi_n|^{-1}\); density step with continuous compactly supported \(h_j\) and \(\sum_j\int|h-h_j|^r<\infty\) (paper: \(C^\infty_c\), \(\sum_j\|h-h_j\|_r<\infty\), \(G=\sum_jM|h-h_j|\)); uniformity in \(t\) by P\'{o}lya's theorem on monotone functions (paper: step-function approximation); localization by boundedness of the path; (18) read off (17) at \(t=T\) for \(|h|\). Why the alternative route is easier to formalize: Mathlib has Chebyshev's inequality, the Borel--Cantelli lemma, Tonelli's theorem and the second moments of independent Gaussian increments, but no discrete Burkholder--Davis--Gundy or von Bahr--Esseen inequality in \(L^r\), \(1<r\le2\), and no Doob \(L^r\) inequality. Truncating each interval reward at level \(1\) (and the maximal function at level \(|\pi_n|^{-1}\)) turns the \(L^r\) martingale estimate into an \(L^2\) orthogonality computation for bounded variables plus a first-moment bound for the large part, and the conditional expectations \(\mathbb E_x[\,\cdot\,|\mathcal F_{t_i}]\) are never formed: they are replaced by explicit integrals against the Gaussian density \(p_{\Delta t_i}(u)\,du\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}41}). Assume eq. (41) holds in its general reward form. Let \(T>0\), \(p>1\), let \((π_n)\) be a sequence of partitions of \([0,T]\) with \(\sum_n |π_n|^{r-1}<\infty\) for \(r = \min(p,2)\) (eq. (16)), and let \(h:ℝ^d\toℝ\) be Borel measurable with \(h\,\mathbf 1_{\bar B(0,R)}\in L^p\) for every \(R\). Then there is a Brownian-polar set \(E\subsetℝ^d\) such that for every \(x\) outside \(E\), \(\mathbb P_x\)-almost every Brownian path \(B\) satisfies (17) \(\sum_{t_{i+1}\le t}\int h(z)\,L^{n,i}_B(z)\,dz \to d\int_0^t h(B(s))\,ds\) uniformly in \(t\in[0,T]\), where \(L^{n,i}_B(z)=c_d(|z-B(t_i)|^{2-d}+|z-B(t_{i+1})|^{2-d})\,\mathbf 1_{Q_{n,i}}(z)\) is the weighted density in eq. (7) supported on the ball \(Q_{n,i}\) whose diameter is the Brownian increment from \(B(t_i)\) to \(B(t_{i+1})\) (set to \(0\) when \(B(t_i)=B(t_{i+1})\)); (18) \(s\mapsto h(B(s))\) is integrable on \([0,T]\) and \(\|h\|_{W^0_{B,\pi}} = d\int_0^T |h(B(s))|\,ds\); (19) \(\sum_{t_{i+1}\le t}(t_{i+1}-t_i)\,h(B(t_{i+1})) \to \int_0^t h(B(s))\,ds\) uniformly on \([0,T]\); and (20) \(\sum_{t_{i+1}\le t}|B(t_{i+1})-B(t_i)|^2\,h(B(t_{i+1})) \to d\int_0^t h(B(s))\,ds\) uniformly on \([0,T]\). Thus the conclusion of Theorem 5.2 follows from eq. (41) by density and localization; both proofs of Theorem 5.2 pass through this step.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}2}). \textbf{Theorem 5.2} (convergence of weighted occupation measures; alternative proof). Let \(d\ge1\), \(T>0\), \(1<p<\infty\), let \((π_n)\) be partitions of \([0,T]\) satisfying eq. (16) \(\sum_n|π_n|^{r-1}<\infty\) with \(r=\min(p,2)\), and let \(h:ℝ^d\toℝ\) be a finite-valued Borel function in \(L^p_{loc}(ℝ^d)\), i.e.~\(h\,\mathbf 1_{\bar B(0,R)}\in L^p\) for every \(R\). Then there exists a polar set \(E = E_h\) such that for every \(x\) outside \(E\), \(\mathbb P_x\)-almost every Brownian path \(B\) satisfies (17) \(\sum_{t_{i+1}\le t}\int h(z)\,L^{n,i}_B(z)\,dz \to d\int_0^t h(B(s))\,ds\) uniformly in \(t\in[0,T]\), where \(L^{n,i}_B(z)=c_d(|z-B(t_i)|^{2-d}+|z-B(t_{i+1})|^{2-d})\,\mathbf 1_{Q_{n,i}}(z)\) is the weighted density in eq. (7) supported on the ball \(Q_{n,i}\) whose diameter is the Brownian increment from \(B(t_i)\) to \(B(t_{i+1})\) (set to \(0\) when \(B(t_i)=B(t_{i+1})\)); (18) \(s\mapsto h(B(s))\) is integrable on \([0,T]\) and \(\|h\|_{W^0_{B,\pi}} = d\int_0^T |h(B(s))|\,ds\); (19) \(\sum_{t_{i+1}\le t}(t_{i+1}-t_i)\,h(B(t_{i+1})) \to \int_0^t h(B(s))\,ds\) uniformly on \([0,T]\); and (20) \(\sum_{t_{i+1}\le t}|B(t_{i+1})-B(t_i)|^2\,h(B(t_{i+1})) \to d\int_0^t h(B(s))\,ds\) uniformly on \([0,T]\). The proof is an alternative truncation / \(L^2\) / Borel--Cantelli route developed for this formalization (whose novelty in the literature is unknown), which establishes eq. (41) directly for the shared reward argument (integrating \(|h|\) against the ball-supported weighted density \(L^{n,i}_B\) of eq. (7)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Theorem52.lean}{WeakPathwiseIto/Main/Theorem52.lean}}\par\smallskip

\subsection{Corollary 5.3: proof steps}\label{corollary-5.3-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~19, proof of Corollary 5.3 (AI paraphrase)}

\emph{Proof outline.} By Theorem 2.9, the non-Lebesgue points of \(F\) form a \((2,p)\)-polar set, which is \((1,2)\)-polar by {[}AM71, Theorem 1{]} because \(2p>2\). For starting points outside this polar set, Brownian motion almost surely avoids it at all times \(t\in[0,T]\), so \(F_m(B(t))\to F(B(t))\) for all \(t\in[0,T]\) and the precise representative takes finite values at every point of the path.

Put \(\{ u_m:=|\nabla^2 F_m-\nabla^2 F|\in L^p\cap L^1 \}\). Theorem 5.2 yields, outside a polar set formed as a countable union, \[\|\nabla^2 F_m-\nabla^2 F\|_{W^0_{B,\pi}}=d\int_0^T u_m(B(s))\,ds,\qquad m\geq 1,\tag{22}\] almost surely. By Lebesgue differentiation, \(u_m\to 0\) a.e. on \(\mathbb R^d\) and thus \(u_m(B(s))\to 0\) for a.e. \(s\), almost surely. Furthermore, \[u_m\leq C M(|\nabla^2 F|)+|\nabla^2 F|=:G\quad\text{a.e.},\] with \(G\in L^p(\mathbb R^d)\) by the maximal inequality. Applying Lemma A.1 to \(G^p\) gives \(\mathbb E_x\int_0^T G^p(B(s))\,ds<\infty\) outside a polar set, so the dominated convergence theorem yields \(\int_0^T u_m(B(s))\,ds\to 0\) almost surely, proving (8). Because \(\mu_B^T=d\int_0^T\delta_{B(s)}\,ds\), uniqueness in Theorem 5.1 then yields (21); the choice of representative does not matter, because for any given set of Lebesgue measure zero, Brownian motion almost surely spends only a null amount of time in it.
\end{sourcequote}

Helper lemmas for Corollary 5.3 of arXiv:2608.07365v3 (Sobolev trace along Brownian paths for the full sequence of standard mollifications \texttt{F\_\allowbreak{}m\ =\ \ensuremath{\eta}\_\allowbreak{}m\ *\ F}): the rescaled kernels \texttt{\ensuremath{\eta}\_\allowbreak{}m}, the domination \texttt{\textbar{}\ensuremath{\eta}\_m\ *\ H\ -\ H\textbar{}\ ≤\ C\ M\textbar{}H\textbar{}\ +\ \textbar{}H\textbar{}} by the (global) maximal function, and the a.e. convergence \texttt{\ensuremath{\eta}\_\allowbreak{}m\ *\ H\ →\ H} (Lebesgue differentiation).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support\_\allowbreak{}of}). A standard mollifier \(\ensuremath{\eta}\) has compact support.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}exists\_\allowbreak{}bound}). A standard mollifier \(\ensuremath{\eta}\) is bounded above.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}cont\allowbreak{}Diff\_\allowbreak{}scale}). Each rescaled mollifier \(\ensuremath{\eta}_m(x) = m^d\ensuremath{\eta}(mx)\) is smooth.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}has\allowbreak{}Compact\allowbreak{}Support\_\allowbreak{}scale}). For \(m\ge1\), \(\ensuremath{\eta}_m\) has compact support.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}nonneg\_\allowbreak{}scale}). \(\ensuremath{\eta}_m\ge0\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}support\_\allowbreak{}scale}). For \(m\ge1\), \(\operatorname{supp}\ensuremath{\eta}_m\subset B(0,1/m)\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}integral\_\allowbreak{}scale}). For \(m\ge1\), \(\int\ensuremath{\eta}_m = 1\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}scale\_\allowbreak{}le}). If \(\ensuremath{\eta}\le C\), then \(\ensuremath{\eta}_m\le Cm^d\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}lintegral\_\allowbreak{}kernel\_\allowbreak{}le}). A kernel supported in \(B(0, δ)\) and bounded by \(K\) integrates against \(g ≥ 0\) to at most \(K ∫_{B(x, δ)} g\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}enorm\_\allowbreak{}conv\_\allowbreak{}le}). \(\left|\int\ensuremath{\eta}_m(x-y)H(y)\,dy\right|\le\int\ensuremath{\eta}_m(x-y)|H(y)|\,dy\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}enorm\_\allowbreak{}conv\_\allowbreak{}sub\_\allowbreak{}le}). For \(\ensuremath{\eta}\le C\) and \(m\ge1\): \(|(\ensuremath{\eta}_m\star H)(x)-H(x)|\le C\,|B(0,1)|\,M_{1/m}|H-H(x)|(x)\), a local maximal average of \(|H-H(x)|\) at scale \(1/m\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}tendsto\_\allowbreak{}one\_\allowbreak{}div\_\allowbreak{}nhds\allowbreak{}GT}). \(1/m\to0^+\) as \(m\to\infty\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}conv\_\allowbreak{}sub}). For locally integrable \(H\), \(\ensuremath{\eta}_m * H → H\) almost everywhere, along the full sequence \(m → ∞\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}exists\_\allowbreak{}measurable\allowbreak{}Set\_\allowbreak{}of\_\allowbreak{}ae}). An almost-sure property holds on a measurable set of full probability.

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}ae\_\allowbreak{}ae\_\allowbreak{}not\allowbreak{}Mem\_\allowbreak{}of\_\allowbreak{}null}). For every starting point, almost surely \(B(s) ∉ N\) for a.e. \(s ∈ (0, T]\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}tendsto\_\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}of\_\allowbreak{}dominated}). Dominated convergence along a path: if \(u_m\le G\), \(\int_0^TG(B(s,ω))\,ds<\infty\) and \(u_m(B(s,ω))\to u(B(s,ω))\) for a.e. \(s\), then \(\int_0^Tu_m(B(s,ω))\,ds\to\int_0^Tu(B(s,ω))\,ds\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}qv\_\allowbreak{}eq}). Any quadratic-variation structure along a Brownian path with \([⟨B, e_i⟩]_{π}(t) = t\) has \([B^i]_{π}(t) = t\) on \([0, T]\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}trace\_\allowbreak{}eq}). Along a Brownian path, \(tr[B]_{π}(t) = d t\) on \([0, T]\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}trace\allowbreak{}Measure\_\allowbreak{}restrict}). Along a Brownian path with \([B]_{π} = t I_d\), \(d tr[B]_{π}\) restricted to \([0, T]\) is \(d\) times Lebesgue measure on \((0, T]\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}lintegral\_\allowbreak{}weighted\allowbreak{}Occupation\allowbreak{}Measure}). \(∫ f dμ_B^T = d ∫_0^T f(B(s)) ds\) for measurable \(f ≥ 0\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}abs\_\allowbreak{}set\allowbreak{}Average\_\allowbreak{}sub\_\allowbreak{}le}). For \(f\) integrable on \(s\) with \(0<|s|<\infty\) and \(c\inℝ\): \(|\ensuremath{\fint}_sf - c|\le\ensuremath{\fint}_s|f-c|\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}precise\allowbreak{}Representative\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}tendsto}). If \(\ensuremath{\fint}_{B(x,r)}|F-c|\to0\) as \(r\downarrow0\), then the precise representative satisfies \(F^*(x) = c\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}abs\_\allowbreak{}mollify\_\allowbreak{}sub\_\allowbreak{}le}). For a probability density \(ψ\le K\) supported in \(B(0,r)\): \(|(F\starψ)(x)-c|\le K\int_{B(x,r)}|F-c|\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}tendsto\_\allowbreak{}mollify\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point}). If \((ψ_n)\) is an approximate identity with support in \(B(0,1/(n+1))\) and \(ψ_n\le C(n+1)^d\), then \((F\starψ_n)(x)\to F^*(x)\) at every Lebesgue point \(x\) of \(F\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3.\allowbreak{}ae\_\allowbreak{}forall\_\allowbreak{}path\_\allowbreak{}not\_\allowbreak{}mem}). If \(E\) is Brownian-polar, then for every starting point \(x_0\notin E\), almost every path avoids \(E\) at all times in \([0,T]\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Corollary53Steps.lean}{WeakPathwiseIto/Main/Corollary53Steps.lean}}

\subsection{Theorem 5.1: the trace of the weak Hessian}\label{theorem-5.1-the-trace-of-the-weak-hessian}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~17, proof of Theorem 5.1, the trace of the weak Hessian (AI paraphrase)}

For any continuous \(h\) on \(\mathbb R^d\), Lemma 4.2 gives \[\|h\|_{W^0_{\omega,\pi}}=\int_{\mathbb R^d}|h(z)|\,d\mu_\omega^T(z),\tag{15}\] since the measures \(L_\omega^{\pi_n}(z)\,dz\) share a common compact support. Applying (15) to \(\nabla^2 F_m-\nabla^2 F_k\) yields \begin{align*}
\|\nabla^2 F_m-\nabla^2 F_k\|_{L^1(\mu_\omega^T)}
&=\|\nabla^2 F_m-\nabla^2 F_k\|_{W^0_{\omega,\pi}}\\
&\leq\|\nabla^2 F_m-\nabla^2 F\|_{W^0_{\omega,\pi}}
+\|\nabla^2 F_k-\nabla^2 F\|_{W^0_{\omega,\pi}},
\end{align*} which tends to \(0\) by (8). Completeness of \(L^1(\mu_\omega^T;\mathbb S^d)\) gives (9), comparing two approximating sequences establishes independence of the sequence, and the reverse triangle inequality with (15) proves (10).
\end{sourcequote}

Steps of the proof of Theorem 5.1: the trace of the weak Hessian (eqs. (9), (10), (13), (15)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}exists\_\allowbreak{}norm\_\allowbreak{}le}). A path continuous on \([0,T]\) is bounded there: there is \(R\ge0\) with \(|ω(t)|\le R\) for all \(t\in[0,T]\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}piece\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}lt\_\allowbreak{}norm}). If \(|a|,|b|\le R\) and \(|x|>2R\), the single-increment weighted density \(\ensuremath{\mathcal{L}}_{a,b}(x)\) in eq. (7) (supported on the ball with diameter \([a,b]\)) vanishes.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}density\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}lt\_\allowbreak{}norm}). If \(|ω(t)|\le R\) on \([0,T]\), then for every partition \(p\) the discrete occupation density \(L^p_{ω}(x)\) vanishes for \(|x|>2R\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}is\allowbreak{}Finite\allowbreak{}Measure\_\allowbreak{}occupation}). For a path with quadratic variation along \(π\), the weighted occupation measure \(μ^T_{ω}\) is finite.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}ae\_\allowbreak{}norm\_\allowbreak{}le}). If \(ω\) is continuous on \([0,T]\) with quadratic variation along \(π\) and \(|ω(t)|\le R\) there, then \(|x|\le R\) for \(μ^T_{ω}\)-almost every \(x\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}occupation\allowbreak{}Seminorm\_\allowbreak{}eq\_\allowbreak{}lintegral}). For continuous \(h\), \(\ensuremath{\Vert}h\ensuremath{\Vert}_{W^0_{ω,π}} = ∫ |h| dμ^T_{ω}\), by Lemma 4.2, since a single compact set contains the supports of all the measures \(L^{π_n}_{ω}(z) dz\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}smooth\allowbreak{}Hessian\_\allowbreak{}continuous\_\allowbreak{}bounded}). For \(F\in C^2_b\), the Hessian \(\ensuremath{\nabla}^2F\) is continuous and bounded.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}sub\_\allowbreak{}le}). For an approximating sequence, \(\ensuremath{\Vert}\ensuremath{\nabla}^{2}F_m - \ensuremath{\nabla}^{2}F_k\ensuremath{\Vert}_{L^1(μ^T_{ω})} ≤ \ensuremath{\Vert}\ensuremath{\nabla}^{2}F_m - \ensuremath{\nabla}^{2}F\ensuremath{\Vert}_{W^0} + \ensuremath{\Vert}\ensuremath{\nabla}^{2}F_k - \ensuremath{\nabla}^{2}F\ensuremath{\Vert}_{W^0}\); more generally for two approximating sequences of the same \(F\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}exists\_\allowbreak{}trace}). The Hessians of an approximating sequence form a Cauchy sequence in \(L^1(μ^T_{ω})\); by completeness they converge to a limit \(𝒯_{ω,π}(\ensuremath{\nabla}^{2}F)\), which is symmetric \(μ^T_{ω}\)-almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}stieltjes\allowbreak{}Measure\_\allowbreak{}le}). If \(f\) and \(g\) are continuous and monotone with \(g - f\) monotone, then \(df ≤ dg\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}continuous\_\allowbreak{}qv\allowbreak{}Ext}). The clamped quadratic variations are continuous.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}discrete\allowbreak{}QV\_\allowbreak{}sub}). Increments of discrete quadratic variations over \((s, t]\) are sums over the completed intervals in \((s, t]\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}qv\_\allowbreak{}add\_\allowbreak{}increment\_\allowbreak{}le}). \([x + y]_{π}(t) - [x + y]_{π}(s) ≤ 2([x]_{π}(t) - [x]_{π}(s)) + 2([y]_{π}(t) - [y]_{π}(s))\) for \(0 ≤ s ≤ t ≤ T\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}stieltjes\allowbreak{}Measure\_\allowbreak{}le\_\allowbreak{}four\_\allowbreak{}trace}). Every measure \(d[ω^i]_{π}\) and \(d[ω^i + ω^j]_{π}\) entering the polarization formula is dominated by \(4 d tr[ω]_{π}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}enorm\_\allowbreak{}add}). For \(f\) almost everywhere strongly measurable and \(g\ge0\): \(\int(|f|+g)\,dμ = \int|f|\,dμ+\int g\,dμ\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}exists\_\allowbreak{}trace\_\allowbreak{}strongly\allowbreak{}Measurable}). The trace may be chosen strongly measurable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}trace\_\allowbreak{}ae\_\allowbreak{}eq}). Limits in \(L^1(μ^T_{ω})\) of the Hessians of two approximating sequences of the same \(F\) coincide \(μ^T_{ω}\)-almost everywhere.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}trace\_\allowbreak{}eq}). \(\ensuremath{\Vert}𝒯_{ω,π}(\ensuremath{\nabla}^{2}F)\ensuremath{\Vert}_{L^1(μ^T_{ω})} = \ensuremath{\Vert}\ensuremath{\nabla}^{2}F\ensuremath{\Vert}_{W^0_{ω,π}}\), by eq. (15) and the reverse triangle inequality for the seminorm.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}abs\_\allowbreak{}coord\_\allowbreak{}apply\_\allowbreak{}basis\allowbreak{}Vec\_\allowbreak{}le}). The matrix entries satisfy \(|L_{ij}| ≤ \ensuremath{\Vert}L\ensuremath{\Vert}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}Ioc\_\allowbreak{}le\_\allowbreak{}four}). Integrals against a measure dominated by \(4 d tr[ω]_{π}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}Ioc\_\allowbreak{}trace\_\allowbreak{}le}). \(∫_{(a,b]} |M(ω(u))| d tr[ω]_{π}(u) ≤ ∫ |M| dμ^T_{ω}\) for \(0 ≤ a\), \(b ≤ T\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}coord}). For \(M ∈ L^1(μ^T_{ω})\), the entries \(u ↦ M(ω(u))_{ij}\) are integrable on \((0,T]\) with respect to every measure dominated by \(4 d tr[ω]_{π}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}Ioc\_\allowbreak{}sub}). Increments of the indefinite integral \(t ↦ ∫_{(0,t]} g dν\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}null\allowbreak{}Singleton\allowbreak{}Class\_\allowbreak{}stieltjes\allowbreak{}Measure}). The Stieltjes measure \(d[x]_{π}\) of a scalar quadratic variation has no atoms.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}integral}). The indefinite Stieltjes integral \(t ↦ ∫_0^t g d[x]_{π}\) is continuous on \([0,T]\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}e\allowbreak{}Variation\allowbreak{}On\_\allowbreak{}le\_\allowbreak{}measure}). If \(|φ(b) - φ(a)| ≤ \ensuremath{\rho}((a,b])\) for \(0 ≤ a ≤ b ≤ T\), then the variation of \(φ\) on \([0,T]\) is at most \(\ensuremath{\rho}((0,T])\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}edist\_\allowbreak{}matrix\allowbreak{}Integral\_\allowbreak{}le}). The increments of \(t ↦ ∫_0^t ⟨M(ω(s)), d[ω]_{π}(s)⟩\) over \((a, b]\) are bounded by \(6 d^{2} ∫_{(a,b]} |M(ω(s))| d tr[ω]_{π}(s)\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}e\allowbreak{}Variation\allowbreak{}On\_\allowbreak{}matrix\allowbreak{}Integral\_\allowbreak{}le}). The total variation on \([0,T]\) of \(t ↦ ∫_0^t ⟨M(ω(s)), d[ω]_{π}(s)⟩\) is at most \(6 d^{2} \ensuremath{\Vert}M\ensuremath{\Vert}_{L^1(μ^T_{ω})}\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}matrix\allowbreak{}Integral\_\allowbreak{}sub}). Linearity of \(M ↦ ∫_0^t ⟨M(ω(s)), d[ω]_{π}(s)⟩\) on \(L^1(μ^T_{ω})\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}pathwise\allowbreak{}Covariation\_\allowbreak{}eq\_\allowbreak{}matrix\allowbreak{}Integral}). For \(F_m ∈ C^2_b\), \([\ensuremath{\nabla}F_m(ω), ω]_{π}(t) = ∫_0^t ⟨\ensuremath{\nabla}^{2}F_m(ω(s)), d[ω]_{π}(s)⟩\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}matrix\allowbreak{}Integral}). \(t ↦ ∫_0^t ⟨M(ω(s)), d[ω]_{π}(s)⟩\) is continuous on \([0,T]\), since \(d tr[ω]_{π}\) has no atoms.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}matrix\allowbreak{}Integral\_\allowbreak{}zero}). \(\int_0^0⟨G(s),d[ω]_{π}(s)⟩ = 0\).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}integrable\_\allowbreak{}smooth\allowbreak{}Hessian}). Hessians of \(C^2_b\) functions are \(μ^T_{ω}\)-integrable.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}matrix\allowbreak{}Integral\_\allowbreak{}congr\_\allowbreak{}ae}). The right-hand side of (13) is independent of the \(μ^T_{ω}\)-representative of the integrand.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1.\allowbreak{}covariation\_\allowbreak{}trace}). For a strongly measurable representative \(𝒯\) of the trace, the covariations \([\ensuremath{\nabla}F_m(ω), ω]_{π}\) converge in total variation on \([0,T]\) to \(t ↦ ∫_0^t ⟨𝒯(ω(s)), d[ω]_{π}(s)⟩\), which therefore equals \([\ensuremath{\nabla}F(ω), ω]_{π}\) on \([0,T]\); it is continuous, of finite variation, and vanishes at \(0\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Theorem51Trace.lean}{WeakPathwiseIto/Main/Theorem51Trace.lean}}

\subsection{Corollary 5.3}\label{corollary-5.3}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~19, Corollary 5.3 (AI paraphrase)}

\textbf{Corollary 5.3.} Suppose \(\pi\) satisfies (16) and let \(F\in W^{2,p}(\mathbb R^d)\cap W^{2,1}(\mathbb R^d)\) for some \(1<p<\infty\). Then one can find a polar set \(E_F\subset\mathbb R^d\) such that for every \(x\notin E_F\), \(F\in W^2_{B,\pi}\) holds \(\mathbb P_x\)-almost surely. Specifically, for every \(x\notin E_F\) there is a measurable event \(A_x\in\mathcal B(\Omega)\) with \(\mathbb P_x(A_x)=1\) on which the standard mollifications \(F_m=\eta_m*F\) satisfy (8), using the precise representative (3) for \(F\). Moreover, on \(A_x\), \[\mathcal T_{B,\pi}(\nabla^2 F)=\nabla^2 F\quad\text{in }L^1(\mu_B^T),\tag{21}\] where the right-hand side may be computed with any Borel representative of the weak Hessian that takes only finite values.
\end{sourcequote}

arXiv:2608.07365v3, Section 5.2, Corollary 5.3 (eqs. (21) and (22)).

Proof as in the paper: the non-Lebesgue points of \texttt{F\ ∈\ W\^{}\{2,p\}} form a polar set; for the full sequence of standard mollifications, \texttt{u\_m\ =\ \textbar{}\ensuremath{\nabla}\textsuperscript{2}F\_m\ -\ \ensuremath{\nabla}\textsuperscript{2}F\textbar{}} satisfies eq. (18) of Theorem 5.2 (eq. (21)), \texttt{u\_\allowbreak{}m\ →\ 0} a.e. (Lebesgue differentiation), \texttt{u\_m\ ≤\ C\ M\textbar{}\ensuremath{\nabla}\textsuperscript{2}F\textbar{}\ +\ \textbar{}\ensuremath{\nabla}\textsuperscript{2}F\textbar{}\ =:\ G\ ∈\ L\^{}p} (maximal inequality), Lemma A.1 for \texttt{G\^{}p} gives \texttt{∫\_0\^{}T\ G(B)\ \textless{}\ ∞} off a polar set, Brownian motion spends zero time in the Lebesgue-null set where \texttt{u\_\allowbreak{}m\ ↛\ 0}, and dominated convergence. Eq. (22) follows from \texttt{μ\_B\^{}T\ =\ d\ ∫\_0\^{}T\ δ\_\{B(s)\}\ ds} (since \texttt{{[}B{]}\_π\ =\ t\ I\_d}).

\textbf{Alignment notes.} Readings: \(\eta\) is any standard mollifier (smooth, nonnegative, supported in the unit ball, integral one), which is stronger than one fixed bump; the freedom to use any finite-valued Borel representative in eq. (21) is read for each fixed strongly measurable weak Hessian \(H\), almost surely on \(A_x\), as in the paper's proof; eq. (8) on \(A_x\) holds simultaneously for all versions because the seminorm ignores null sets; \(\mathcal T_{B,\pi}(\nabla^2F)=\nabla^2F\) is stated as \(L^1(\mu_B^T)\) convergence of \(\nabla^2F_m\) to \(H\).

\textbf{Theorem} (\texttt{corollary\_\allowbreak{}5\_\allowbreak{}3}). \textbf{Corollary 5.3} (Sobolev trace along Brownian paths). Let \(π\) satisfy eq. (16) and let \(F ∈ W^{2,p}(ℝ^d) ∩ W^{2,1}(ℝ^d)\), \(1 < p < ∞\). Then there exists a polar set \(E_F\) such that for every \(x ∉ E_F\), \(F ∈ W^2_{B,π}\) almost surely under \(\ensuremath{\mathbb{P}}_x\). More precisely, for every \(x ∉ E_F\) there exists \(A_x ∈ \ensuremath{\mathcal{B}}(Ω)\) with \(\ensuremath{\mathbb{P}}_x(A_x) = 1\) such that the sequence of standard mollifications \(F_m = \ensuremath{\eta}_m * F\) satisfies (8) on \(A_x\) (for every version \(\ensuremath{\nabla}^{2}F\) of the weak Hessian), with \(F\) evaluated using its precise representative (3). We have \(𝒯_{B,π}(\ensuremath{\nabla}^{2}F) = \ensuremath{\nabla}^{2}F\) in \(L^1(μ_B^T)\) (22) on \(A_x\), where the right-hand side may be computed with any Borel representative of the weak Hessian that takes only finite values (for each fixed representative, on \(A_x\) up to a \(\ensuremath{\mathbb{P}}_x\)-null set): \(\ensuremath{\nabla}^{2}F\) is \(μ_B^T\)-integrable, \(\ensuremath{\nabla}^{2}F_m → \ensuremath{\nabla}^{2}F\) in \(L^1(μ_B^T)\), and so every \(L^1(μ_B^T)\)-limit of \(\ensuremath{\nabla}^{2}F_m\) (in particular the trace of Theorem 5.1) equals \(\ensuremath{\nabla}^{2}F\) \(μ_B^T\)-a.e.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Corollary53.lean}{WeakPathwiseIto/Main/Corollary53.lean}}\par\smallskip

\subsection{Theorem 5.1}\label{theorem-5.1}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~17, Theorem 5.1 (AI paraphrase)}

\textbf{Theorem 5.1 (Pathwise integration and weak change-of-variable formula).} Suppose \(\omega\in Q^\pi([0,T];\mathbb R^d)\) satisfies (6) and \(F\in W^2_{\omega,\pi}\). Given any approximating sequence \((F_m)_{m\geq 1}\) as in Definition 4.3, there is a unique element \[\mathcal T_{\omega,\pi}(\nabla^2 F)\in L^1(\mu_\omega^T;\mathbb S^d)\] (where \(\mathbb S^d\) is the space of symmetric \(d\times d\) matrices) fulfilling \[\nabla^2 F_m\longrightarrow\mathcal T_{\omega,\pi}(\nabla^2 F)\quad\text{in }L^1(\mu_\omega^T).\tag{9}\] This weak-Hessian trace does not depend on the choice of \((F_m)\) and obeys the norm identity \[\|\mathcal T_{\omega,\pi}(\nabla^2 F)\|_{L^1(\mu_\omega^T)}=\|\nabla^2 F\|_{W^0_{\omega,\pi}}.\tag{10}\] Moreover, for each \(t\in[0,T]\), both limits \begin{align*}
\int_0^t\nabla F(\omega(s))\,d^\pi\omega(s)
&:=\lim_{m\to\infty}\int_0^t\nabla F_m(\omega(s))\,d^\pi\omega(s),\tag{11}\\
[\nabla F(\omega),\omega]_\pi(t)
&:=\lim_{m\to\infty}[\nabla F_m(\omega),\omega]_\pi(t)\tag{12}\end{align*} exist, and neither limit depends on which approximating sequence is used. Moreover, the convergence in (12) takes place in the total variation norm on \([0,T]\), and the covariation has the Stieltjes representation \[[\nabla F(\omega),\omega]_\pi(t)=\int_0^t
\left\langle\mathcal T_{\omega,\pi}(\nabla^2 F)(\omega(s)),d[\omega]_\pi(s)\right\rangle,\tag{13}\] so \([\nabla F(\omega),\omega]_\pi\) is continuous, of finite variation, and vanishes at \(t=0\). Finally, the change-of-variable identity holds: \[F(\omega(t))-F(\omega(0))=\int_0^t\nabla F(\omega(s))\,d^\pi\omega(s)+\frac12[\nabla F(\omega),\omega]_\pi(t).\tag{14}\]
\end{sourcequote}

The statement is split into its parts: the trace of the weak Hessian (eqs. (9), (10)), the limits (11) and (12), their independence of the approximating sequence, the total-variation convergence in (12) with the trace representation (13), and the change of variable formula (14).

Throughout, \texttt{F\ ∈\ W\^{}2\_\{ω,π\}} (Definition 4.3), \texttt{H} is a weak Hessian of \texttt{F}, and \texttt{(F\_\allowbreak{}m)} is a sequence satisfying Definition 4.3, i.e.~an \texttt{Approximating\allowbreak{}Sequence} for the precise representative \texttt{\ensuremath{\tilde{F}}} of \texttt{F} (eq. (3)) and \texttt{H}. An element of \texttt{L\^{}1(μ\^{}T\_ω;\ 𝕊\^{}d)} is represented by a \texttt{μ\^{}T\_ω}-integrable matrix field that is symmetric \texttt{μ\^{}T\_ω}-almost everywhere; uniqueness is up to \texttt{μ\^{}T\_ω}-a.e. equality, and \texttt{L\^{}1(μ\^{}T\_ω)} convergence is convergence of \texttt{∫\ \textbar{}\ensuremath{\nabla}\textsuperscript{2}F\_m\ -\ 𝒯\textbar{}\ dμ\^{}T\_ω} to \texttt{0}.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1\_\allowbreak{}trace}). \textbf{Theorem 5.1} (trace of the weak Hessian, eqs. (9) and (10)). Let \(ω ∈ Q^{π}([0,T]; ℝ^d)\) satisfy (6) and \(F ∈ W^2_{ω,π}\). For any sequence \((F_m)_{m ≥ 1}\) satisfying Definition 4.3 there exists a unique \(𝒯_{ω,π}(\ensuremath{\nabla}^{2}F) ∈ L^1(μ^T_{ω}; 𝕊^d)\) with \(\ensuremath{\nabla}^{2}F_m → 𝒯_{ω,π}(\ensuremath{\nabla}^{2}F)\) in \(L^1(μ^T_{ω})\) (9). The resulting trace of the weak Hessian does not depend on which approximating sequence is chosen, and it satisfies \(\ensuremath{\Vert}𝒯_{ω,π}(\ensuremath{\nabla}^{2}F)\ensuremath{\Vert}_{L^1(μ^T_{ω})} = \ensuremath{\Vert}\ensuremath{\nabla}^{2}F\ensuremath{\Vert}_{W^0_{ω,π}}\) (10).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1\_\allowbreak{}tendsto}). \textbf{Theorem 5.1} (existence of the limits (11) and (12)). For every \(t ∈ [0, T]\) the limits \(∫_0^t \ensuremath{\nabla}F(ω(s)) d^{π} ω(s) := \lim _m ∫_0^t \ensuremath{\nabla}F_m(ω(s)) d^{π} ω(s)\) and \([\ensuremath{\nabla}F(ω), ω]_{π}(t) := \lim _m [\ensuremath{\nabla}F_m(ω), ω]_{π}(t)\) exist.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1\_\allowbreak{}unique}). \textbf{Theorem 5.1} (independence of the approximating sequence): the limits (11) and (12) do not depend on the sequence \((F_m)\) satisfying Definition 4.3 (nor on the version of the weak Hessian).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1\_\allowbreak{}covariation}). \textbf{Theorem 5.1} (total-variation convergence in (12) and the trace representation (13)). For any representative \(𝒯\) of the trace \(𝒯_{ω,π}(\ensuremath{\nabla}^{2}F)\) (eq. (9)), the convergence in (12) holds in total variation on \([0, T]\), and for \(t ∈ [0, T]\) \([\ensuremath{\nabla}F(ω), ω]_{π}(t) = ∫_0^t ⟨𝒯_{ω,π}(\ensuremath{\nabla}^{2}F)(ω(s)), d[ω]_{π}(s)⟩\) (13), the matrix Stieltjes integral \(∑_{i,j} ∫_0^t 𝒯_{ij}(ω(s)) d[ω]_{π,ij}(s)\) (computed by polarization). Consequently the generalized covariation is continuous and of finite variation on \([0, T]\), and equals zero at time zero.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}1}). \textbf{Theorem 5.1} (pathwise integration and weak change-of-variable formula, eq. (14)). Let \(ω ∈ Q^{π}([0,T]; ℝ^d)\) satisfy (6), \(F ∈ W^2_{ω,π}\) and \((F_m)\) satisfy Definition 4.3. Then for all \(t ∈ [0, T]\), with \(F\) evaluated through its precise representative (3), \(F(ω(t)) - F(ω(0)) = ∫_0^t \ensuremath{\nabla}F(ω(s)) d^{π} ω(s) + 1/2 [\ensuremath{\nabla}F(ω), ω]_{π}(t)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Theorem51.lean}{WeakPathwiseIto/Main/Theorem51.lean}}\par\smallskip

\subsection{\texorpdfstring{Definition 4.3: \(W^2_{\omega,\pi}\) is a vector subspace}{Definition 4.3: W\^{}2\_\{\textbackslash omega,\textbackslash pi\} is a vector subspace}}\label{definition-4.3-w2_omegapi-is-a-vector-subspace}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~13, after Definition 4.3 (AI paraphrase)}

Because the finite-limit convention (3) is linear wherever the limits exist and the \(W^0_{\omega,\pi}\) seminorm satisfies the triangle inequality, \(W^2_{\omega,\pi}\) is a linear subspace of \(W^{2,1}(\mathbb R^d)\). Every \(F\in W^2_{\omega,\pi}\) satisfies \(\|\nabla^2 F\|_{W^0_{\omega,\pi}}<\infty\), as the approximating smooth Hessians are bounded and the discrete occupation measures have uniformly bounded total mass. No pointwise representative of \(\nabla F\) or \(\nabla^2 F\) along the range of \(\omega\) is needed.

Rather than being the image of a classical trace map, \(W^2_{\omega,\pi}\) acts as a Sobolev trace domain along \((\omega,\pi)\): it consists of those Sobolev functions whose path values and second-order quadratic-variation occupation contributions are consistently determined by smooth approximation. Clearly \[C_b^2(\mathbb R^d)\cap W^{2,1}(\mathbb R^d)\subset W^2_{\omega,\pi}.\]
\end{sourcequote}

The paragraph following Definition 4.3 in v3 notes that the precise-value convention (3) respects linear combinations wherever those values exist.

Combined with the triangle inequality of the Hessian seminorm, this makes \texttt{W\^{}2\_\{ω,π\}} a linear subspace of \texttt{W\^{}\{2,1\}(ℝ\^{}d)}, and every function in it has a Hessian whose \texttt{W\^{}0\_\{ω,π\}} seminorm is finite.

\textbf{Alignment notes.} Placed in \texttt{Main/\allowbreak{}} rather than next to Definition 4.3 because it imports Theorem 5.1 (merging it into \texttt{Occupation/\allowbreak{}Pathwise\allowbreak{}Sobolev\allowbreak{}Space.\allowbreak{}lean} would create an import cycle).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}add}). If \(g_1 = ∂^{α}f_1\) and \(g_2 = ∂^{α}f_2\) weakly, then \(g_1+g_2 = ∂^{α}(f_1+f_2)\) weakly.

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}smul}). If \(g = ∂^{α}f\) weakly and \(c\inℝ\), then \(cg = ∂^{α}(cf)\) weakly.

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}add}). \(W^{k,p}\) is closed under addition.

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}smul}). \(W^{k,p}\) is closed under scalar multiplication.

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Hessian\_\allowbreak{}add}). If \(H\) and \(H'\) are weak Hessians of \(f\) and \(g\), then \(H+H'\) is a weak Hessian of \(f+g\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Hessian\_\allowbreak{}smul}). If \(H\) is a weak Hessian of \(f\), then \(cH\) is a weak Hessian of \(cf\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}average\_\allowbreak{}ball\_\allowbreak{}add}). For locally integrable \(f,g\): \(\ensuremath{\fint}_{B(x,r)}(f+g) = \ensuremath{\fint}_{B(x,r)}f + \ensuremath{\fint}_{B(x,r)}g\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}precise\allowbreak{}Representative\_\allowbreak{}add}). If the precise representatives \(f^*(x)\) and \(g^*(x)\) exist (as limits of ball averages), then \((f+g)^*(x)\) exists and equals \(f^*(x)+g^*(x)\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}precise\allowbreak{}Representative\_\allowbreak{}smul}). If \(f^*(x)\) exists, then \((cf)^*(x)\) exists and equals \(c\,f^*(x)\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}cont\allowbreak{}Diff\allowbreak{}Bounded\_\allowbreak{}add}). \(C^k_b\) is closed under addition.

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}cont\allowbreak{}Diff\allowbreak{}Bounded\_\allowbreak{}smul}). \(C^k_b\) is closed under scalar multiplication.

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}gradient\_\allowbreak{}add}). For differentiable \(f,g\): \(\ensuremath{\nabla}(f+g) = \ensuremath{\nabla}f+\ensuremath{\nabla}g\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}gradient\_\allowbreak{}smul}). For differentiable \(f\): \(\ensuremath{\nabla}(cf) = c\ensuremath{\nabla}f\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}smooth\allowbreak{}Hessian\_\allowbreak{}add}). For \(f,g\in C^2_b\): \(\ensuremath{\nabla}^2(f+g)(x) = \ensuremath{\nabla}^2f(x)+\ensuremath{\nabla}^2g(x)\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}smooth\allowbreak{}Hessian\_\allowbreak{}smul}). For \(f\in C^2_b\): \(\ensuremath{\nabla}^2(cf)(x) = c\ensuremath{\nabla}^2f(x)\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3.\allowbreak{}zero\_\allowbreak{}mem}). The zero function belongs to the pathwise Sobolev space \(W^{2,0}_{ω,π}\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3\_\allowbreak{}subspace}). \textbf{Definition 4.3} (subspace). Wherever the limits in the finite-value convention (3) exist, that convention respects linear combinations; combining this with the triangle inequality for the Hessian seminorm shows that \(W^2_{ω,π}\) is a vector subspace of \(W^{2,1}(ℝ^d)\).

\textbf{Theorem} (\texttt{definition\_\allowbreak{}4\_\allowbreak{}3\_\allowbreak{}hessian\_\allowbreak{}finite}). \textbf{Definition 4.3} (finite Hessian seminorm). Let \(ω ∈ Q^{π}([0,T]; ℝ^d)\) satisfy (6). The weak Hessian of any member of \(W^2_{ω,π}\) has finite \(W^0_{ω,π}\) seminorm.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Definition43Subspace.lean}{WeakPathwiseIto/Main/Definition43Subspace.lean}}\par\smallskip

\subsection{\texorpdfstring{Doob's \(L^2\) maximal inequality}{Doob's L\^{}2 maximal inequality}}\label{doobs-l2-maximal-inequality}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, the \(L^2\) isometry for stopped martingales (AI paraphrase)}

If a sequence of continuous local martingales starting at \(0\) converges to \(0\) uniformly in probability, then their quadratic variations at time \(T\) converge to \(0\) in probability as well---for instance, by stopping upon first reaching level \(\varepsilon\) in absolute value and applying the \(L^2\) It\^{o} isometry to the resulting bounded stopped martingales.
\end{sourcequote}

Used for the Burkholder--Davis--Gundy inequality with \texttt{p\ =\ 2} in the proof of Proposition 5.4 (v2 Proposition 5.3).

Derived from the weak-type maximal inequality \texttt{Measure\allowbreak{}Theory.\allowbreak{}maximal\_\allowbreak{}ineq} by the layer-cake formula and Cauchy--Schwarz: \texttt{E\ (max\_\{k\ ≤\ n\}\ \textbar{}M\_k\textbar{})\textsuperscript{2}\ ≤\ 4\ E\ \textbar{}M\_n\textbar{}\textsuperscript{2}}.

\textbf{Theorem} (\texttt{Doob\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}weak\_\allowbreak{}type}). If \(0 ≤ Y\), \(X\) measurable, \(E Y^{2} < ∞\) and \(t μ(Y ≥ t) ≤ ∫_{Y ≥ t} X\) for all \(t > 0\), then \(E Y^{2} ≤ 4 E X^{2}\) (layer cake: \(E Y^{2} = 2 ∫_0^{∞} t μ(Y ≥ t) dt ≤ 2 E[X Y] ≤ 2 \ensuremath{\Vert}X\ensuremath{\Vert}_{2} \ensuremath{\Vert}Y\ensuremath{\Vert}_{2}\)).

\textbf{Theorem} (\texttt{Doob\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}sq\_\allowbreak{}le}). For a real martingale \(M\) with \(M_k ∈ L^{2}\), \(E (\max _{k ≤ n} |M_k|)^{2} ≤ 4 E |M_n|^{2}\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/DoobL2.lean}{WeakPathwiseIto/Main/DoobL2.lean}}\par\smallskip

\subsection{The It\^{o} integral}\label{the-ituxf4-integral}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, proof of Proposition 5.4, the smooth It\^{o} martingales (AI paraphrase)}

To prove stochastic integrability of \(\nabla F\) and identify the pathwise integral, introduce the smooth It\^{o} martingales \[J_m(t)=\int_0^t\nabla F_m(B(s))\,dB(s).\] Because the second-order term in both the stochastic and pathwise It\^{o} formulas for \(F_m\) equals \(\frac12\int_0^t\Delta F_m(B(s))\,ds\), the two formulas agree simultaneously for all \(m\) and \(t\) on a single full-probability event; Theorem 5.1 therefore implies that \(J_m(t)\) converges almost surely for every \(t\) to the pathwise integral.
\end{sourcequote}

The natural \texttt{σ}-algebra \texttt{𝓕\_\allowbreak{}u\ =\ σ(B(v)\ :\ 0\ ≤\ v\ ≤\ u)} of the canonical process on \texttt{Ω}.

\textbf{Definition} (\texttt{Is\allowbreak{}Ito\allowbreak{}Integral.\allowbreak{}natural\allowbreak{}Sigma}). The natural \(σ\)-algebra \(𝓕_u = σ(B(v) : 0 ≤ v ≤ u)\) of the canonical process on \(Ω\).

\textbf{Definition} (\texttt{Is\allowbreak{}Ito\allowbreak{}Integral.\allowbreak{}elementary\allowbreak{}Value}). Value at time \(u\) of the elementary predictable integrand \(∑_j ξ_j 1_{(s_j, s_{j+1}]}(u)\).

\textbf{Definition} (\texttt{Is\allowbreak{}Ito\allowbreak{}Integral.\allowbreak{}elementary\allowbreak{}Integral}). Elementary stochastic integral \(∑_j ⟨ξ_j, B(s_{j+1}) - B(s_j)⟩\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/IsItoIntegral.lean}{WeakPathwiseIto/Main/IsItoIntegral.lean}}\par\smallskip

\subsection{Progressively measurable integrands}\label{progressively-measurable-integrands}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, the Brownian filtration (AI paraphrase)}

By the weak \(L^1\) Doob maximal inequality, \(J_m\) converges uniformly in probability to the martingale \(J(t)=\mathbb E_x[Y\mid\mathcal F_t]\) where \((\mathcal F_t)\) is the usual augmentation of the filtration generated by Brownian motion.
\end{sourcequote}

A process \texttt{H\ :\ {[}0,\ ∞)\ ×\ Ω\ →\ ℝ\^{}d} is progressively measurable for the natural filtration \texttt{𝓕\_\allowbreak{}r\ =\ σ(B(v)\ :\ v\ ≤\ r)} of the canonical process: for every \texttt{r\ ≥\ 0}, \texttt{(u,\ ω)\ ↦\ H(u,\ ω)} on \texttt{{[}0,\ r{]}\ ×\ Ω} is \texttt{\ensuremath{\mathcal{B}}({[}0,\ r{]})\ ⊗\ 𝓕\_r}-measurable (the class of integrands of the standard It\^{o} integral used in the proof of Proposition 5.4, v2 Proposition 5.3).

\textbf{Definition} (\texttt{Is\allowbreak{}Progressive}). A process \(H : [0, ∞) × Ω → ℝ^d\) is progressively measurable for the natural filtration \(𝓕_r = σ(B(v) : v ≤ r)\) of the canonical process: for every \(r ≥ 0\), \((u, ω) ↦ H(u, ω)\) on \([0, r] × Ω\) is \(\ensuremath{\mathcal{B}}([0, r]) ⊗ 𝓕_r\)-measurable (the class of integrands of the standard It\^{o} integral used in the proof of Proposition 5.4,).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/IsProgressive.lean}{WeakPathwiseIto/Main/IsProgressive.lean}}\par\smallskip

\subsection{\texorpdfstring{The \(L^2\) It\^{o} integral}{The L\^{}2 It\^{o} integral}}\label{the-l2-ituxf4-integral}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, proof of Proposition 5.4, the smooth It\^{o} martingales (AI paraphrase)}

To verify stochastic integrability of the weak gradient and match it with the pathwise integral, set \[J_m(t)=\int_0^t\nabla F_m(B(s))\,dB(s).\]
\end{sourcequote}

\texttt{I\ ∈\ L\textsuperscript{2}(\ensuremath{\mathbb{P}}\_\allowbreak{}x)} is (a version of) the \texttt{L\textsuperscript{2}} stochastic integral \texttt{∫\_0\^{}t\ H(s)\ ·\ dB(s)} under \texttt{\ensuremath{\mathbb{P}}\_\allowbreak{}x} of a progressively measurable integrand \texttt{H} with \texttt{E\ ∫\_0\^{}t\ \textbar{}H(s)\textbar{}\textsuperscript{2}\ ds\ \textless{}\ ∞} (the integral used for the stopped integrals \texttt{J\^{}R(t)} in the proof of Proposition 5.4, v2 Proposition 5.3): there are elementary predictable integrands \texttt{H\_n\ =\ ∑\_j\ ξ\_\{n,j\}\ 1\_\{(s\_\{n,j\},\ s\_\{n,j+1\}{]}\}} on grids \texttt{0\ =\ s\_\{n,0\}\ ≤\ …\ ≤\ s\_\{n,k\_n\}\ =\ t}, with \texttt{ξ\_\{n,j\}\ ∈\ L\textsuperscript{2}(\ensuremath{\mathbb{P}}\_x)} \texttt{𝓕\_\{s\_\{n,j\}\}}-measurable, such that \texttt{H\_\allowbreak{}n\ →\ H} in \texttt{L\textsuperscript{2}(d\ensuremath{\mathbb{P}}\_\allowbreak{}x\ ⊗\ ds)} on \texttt{(0,\ t{]}} and \texttt{∫\ H\_\allowbreak{}n\ d\allowbreak{}B\ →\ I} in \texttt{L\textsuperscript{2}(\ensuremath{\mathbb{P}}\_\allowbreak{}x)} (the limit through the It\^{o} isometry).

\textbf{Definition} (\texttt{Is\allowbreak{}L2Ito\allowbreak{}Integral}). \(I ∈ L^{2}(\ensuremath{\mathbb{P}}_x)\) is (a version of) the \(L^{2}\) stochastic integral \(∫_0^t H(s) \cdot  dB(s)\) under \(\ensuremath{\mathbb{P}}_x\) of a progressively measurable integrand \(H\) with \(E ∫_0^t |H(s)|^{2} ds < ∞\) (the integral used for the stopped integrals \(J^R(t)\) in the proof of Proposition 5.4,): there are elementary predictable integrands \(H_n = ∑_j ξ_{n,j} 1_{(s_{n,j}, s_{n,j+1}]}\) on grids \(0 = s_{n,0} ≤ … ≤ s_{n,k_n} = t\), with \(ξ_{n,j} ∈ L^{2}(\ensuremath{\mathbb{P}}_x)\) \(𝓕_{s_{n,j}}\)-measurable, such that \(H_n → H\) in \(L^{2}(d\ensuremath{\mathbb{P}}_x ⊗ ds)\) on \((0, t]\) and \(∫ H_n dB → I\) in \(L^{2}(\ensuremath{\mathbb{P}}_x)\) (the limit through the It\^{o} isometry).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/IsL2ItoIntegral.lean}{WeakPathwiseIto/Main/IsL2ItoIntegral.lean}}\par\smallskip

\subsection{\texorpdfstring{Martingale and BDG theory for the \(L^2\) integral}{Martingale and BDG theory for the L\^{}2 integral}}\label{martingale-and-bdg-theory-for-the-l2-integral}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, the classical It\^{o} formula for \(F_m\) (AI paraphrase)}

To identify the limit as a stochastic It\^{o} integral, apply the classical It\^{o} formula to \(F_m\) at time \(T\): \[J_m(T)=F_m(B(T))-F_m(x)-\frac12\int_0^T\Delta F_m(B(s))\,ds.\]
\end{sourcequote}

The paper invokes the standard \texttt{L\textsuperscript{2}} stochastic integral (for the stopped integrals \texttt{J\^{}R}, for \texttt{J\_\allowbreak{}m}, and for \texttt{D\_m\^{}R}) and the Burkholder--Davis--Gundy inequality.

Neither is in Mathlib or the vendored code for the \texttt{d}-dimensional canonical process, so they are built here. * \textbf{L2.M} (martingale structure): increments are orthogonal to the past; conditional expectation of an elementary integral; common refinement of two elementary integrands; the isometry in \texttt{∫⁻} form; uniqueness of the \texttt{L\textsuperscript{2}} integral; \texttt{E{[}I(t)\ \textbar{}\ 𝓕\_\{t\textquotesingle{}\}{]}\ =\ I(t\textquotesingle{})}. * \textbf{L2.BDG} (\texttt{p\ =\ 2}): Doob's \texttt{L\textsuperscript{2}} inequality along finite time sets, then the supremum over \texttt{{[}0,\ T{]}} by path continuity; this proves \texttt{brownian\allowbreak{}Ito.\allowbreak{}bdg\_\allowbreak{}two} with \texttt{C\ =\ 4}. * \textbf{L2.E} (existence): density of elementary integrands in \texttt{L\textsuperscript{2}(d\ensuremath{\mathbb{P}}\ ⊗\ ds)} for progressive integrands (bounded continuous adapted; bounded progressive; truncation), existence at a fixed time, and a version with continuous paths on \texttt{{[}0,\ T{]}}.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}set\allowbreak{}Integral\_\allowbreak{}inner\_\allowbreak{}increment\_\allowbreak{}eq\_\allowbreak{}zero}). For \(a ≤ c ≤ b ≤ T\), \(ξ ∈ L^{2}\) \(𝓕_a\)-measurable and \(A ∈ 𝓕_c\), \(∫_A ⟨ξ, B(b) - B(c)⟩ d\ensuremath{\mathbb{P}}_x = 0\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}natural\allowbreak{}Sigma\_\allowbreak{}mono}). The natural filtration is increasing: \(𝓕_u\subset𝓕_v\) for \(u\le v\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}natural\allowbreak{}Sigma\_\allowbreak{}le}). \(𝓕_u\) is contained in the Borel \(σ\)-algebra of \(Ω\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}measurable\_\allowbreak{}B\_\allowbreak{}natural\allowbreak{}Sigma}). \(B(t)\) is \(𝓕_u\)-measurable for \(t ∈ [0, T]\), \(t ≤ u\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}of\_\allowbreak{}add}). If \(f = g + h\) with \(g\) \(𝓕\)-measurable and integrable, \(h\) integrable with \(∫_A h = 0\) for all \(A ∈ 𝓕\), then \(E[f | 𝓕] = g\) a.e.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}inner\_\allowbreak{}increment}). The conditional expectation of one increment term: \(E[⟨ξ, B(b) - B(a)⟩ | 𝓕_r] = ⟨ξ, B(b ∧ r) - B(a ∧ r)⟩\) for \(ξ\) \(𝓕_a\)-measurable in \(L^{2}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}elementary\allowbreak{}Integral}). For \(0 ≤ r ≤ T\), \(E[∫_0^{s_k} H dB | 𝓕_r] = ∫_0^{s_k ∧ r} H dB\) for an elementary predictable \(H\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}merge\_\allowbreak{}grid}). Two grids of \([0, t]\) have a common refinement containing all of their points.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}sum\_\allowbreak{}succ\_\allowbreak{}sub\_\allowbreak{}cast\allowbreak{}Succ}). Telescoping: for \(f:\{0,\dots,n\}\to M\) in an additive group, \(\sum_{i<n}(f(i+1)-f(i)) = f(n)-f(0)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}sum\_\allowbreak{}indicator\_\allowbreak{}Ioc\_\allowbreak{}telescope}). For a monotone grid \(p\), the indicators of the cells \((p_i,p_{i+1}]\) sum to the indicator of \((p_0,p_n]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}clamp\_\allowbreak{}eq\_\allowbreak{}or}). For \(a\le b\), if neither \(a\) nor \(b\) lies strictly between \(x\) and \(y\), then either \(a\le x\) and \(y\le b\), or \(x\) and \(y\) have the same clamp \(\max(a,\min(\cdot,b))\) to \([a,b]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}not\allowbreak{}Mem\_\allowbreak{}between\_\allowbreak{}refinement}). If the monotone grid \(s''\) contains every point of \(s\), then no point \(s_j\) lies strictly inside a cell \((s''_i,s''_{i+1})\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}refine\_\allowbreak{}elementary}). An adapted elementary integrand on \(s\) is an adapted elementary integrand on any finer grid \(s''\) of \([0, t]\), with the same values and the same elementary integral (on a cell \((s''_i, s''_{i+1}] \ensuremath{\subset} (s_j, s_{j+1}]\) take \(ξ''_i = ξ_j\), which is \(𝓕_{s_j} \ensuremath{\subset} 𝓕_{s''_i}\)-measurable; telescoping of increments).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}elementary\_\allowbreak{}sub\_\allowbreak{}same\_\allowbreak{}grid}). For two adapted elementary integrands on the same grid \(s\), the difference of the elementary integrals is the elementary integral of \(ξ-ξ'\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}elementary\_\allowbreak{}sub}). The difference of two elementary integrands on grids of \([0, t]\) is an elementary integrand on the merged grid, and the elementary integrals subtract.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}elementary\allowbreak{}Integral\_\allowbreak{}sq}). It\^{o} isometry for elementary integrands: for an adapted elementary \(H = \sum_jξ_j1_{(s_j,s_{j+1}]}\) with \(ξ_j\in L^2\), \(E_x\left|\int_0^{s_k}H\,dB\right|^2 = E_x\int_0^{s_k}|H(u)|^2\,du\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}two\_\allowbreak{}sq}). For a.e.-strongly measurable \(f\): \(\|f\|_2^2 = \int|f|^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm}). If \(X_n\to I\) and \(Y_n\to I'\) in \(L^2\) and \(X_n-Y_n\to0\) in \(L^2\), then \(I = I'\) almost everywhere.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}ennreal\_\allowbreak{}add\_\allowbreak{}sq\_\allowbreak{}le}). For \(x,y\in[0,\infty]\): \((x+y)^2\le2x^2+2y^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}sub\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}two\_\allowbreak{}mul}). In \(L^2(dμ\otimes dν)\): \(\int\int|f-h|^2\le2\int\int|f-g|^2+2\int\int|g-h|^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}elementary\allowbreak{}Value}). An elementary integrand \(\sum_jξ_j1_{(s_j,s_{j+1}]}\) with \(ξ_j\) \(𝓕_{s_j}\)-measurable is progressively measurable.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}aemeasurable\_\allowbreak{}lintegral\_\allowbreak{}sub\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Progressive}). For progressive \(H\), \(H'\), \(u ↦ |H(u) - H'(u)|^{2}\) is measurable on \((0, t]\) for each path and \(ω ↦ ∫_0^t |H - H'|^{2}\) is measurable.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}aemeasurable\_\allowbreak{}uncurry\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Progressive}). A progressive process is jointly measurable on \(Ω\times(0,t]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}elementary\allowbreak{}Integral}). For a monotone grid \(0 = s_0\le\dots\le s_k\le T\) and adapted \(ξ_j\in L^2(\mathbb P_x)\), the elementary integral lies in \(L^2(\mathbb P_x)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}measurable\_\allowbreak{}path\_\allowbreak{}natural\allowbreak{}Sigma}). \(B(u)\) is \(𝓕_t\)-measurable for \(0\le u\le t\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}measurable\_\allowbreak{}elementary\allowbreak{}Integral\_\allowbreak{}natural\allowbreak{}Sigma}). For a grid \(0 = s_0\le\dots\le s_k\le t\le T\) and adapted \(ξ\), the elementary integral is \(𝓕_t\)-measurable.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}elementary\allowbreak{}Integral\_\allowbreak{}sub\_\allowbreak{}sq}). For two adapted elementary integrands on grids of \([0, t]\), \(E |I_n - I'_n|^{2} = E ∫_0^t |H_n - H'_n|^{2}\) (common refinement and the elementary isometry).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}of\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm}). If \(X_n\to I\) in \(L^2\) with \(I\in L^2\), then \(E|X_n|^2\to E|I|^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}energy}). \(E∫|H_n - H|^{2} → 0\) and \(E∫|H|^{2} < ∞\) give \(E∫|H_n|^{2} → E∫|H|^{2}\) (Minkowski in \(L^{2}(d\ensuremath{\mathbb{P}} ⊗ ds)\) via Tonelli).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}truncated\_\allowbreak{}elementary}). On the grid \(s ∧ r\), with \(ξ'_j = ξ_j\) if \(s_j < r\) and \(0\) otherwise, the integrand is adapted, equals \(H 1_{u ≤ r}\), and has elementary integral \(∫_0^{s ∧ r} H dB\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}tendsto\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}cond\allowbreak{}Exp}). Conditional expectation is \(L^2\)-continuous: if \(X_n\to Y\) in \(L^2\) on a finite measure space, then \(E[X_n\mid𝓖]\to E[Y\mid𝓖]\) in \(L^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}self\_\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral}). \(E[I(t) | 𝓕_t] = I(t)\) (it is the \(L^{2}\) limit of \(𝓕_t\)-measurable elementary integrals).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}unique}). The \(L^{2}\) stochastic integral at a time \(t ∈ [0, T]\) is unique up to \(\ensuremath{\mathbb{P}}_x\)-null sets.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral}). It\^{o} isometry: if \(I = \int_0^tH\,dB\) in \(L^2(\mathbb P_x)\) with \(t\in[0,T]\), then \(E_x|I|^2 = E_x\int_0^t|H(s)|^2\,ds\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral}). Martingale property: for \(0\le t'\le t\le T\), if \(I = \int_0^tH\,dB\) and \(I' = \int_0^{t'}H\,dB\), then \(E_x[I\mid𝓕_{t'}] = I'\) almost surely.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}martingale\_\allowbreak{}sample}). Along \(0 ≤ r_0 ≤ \ensuremath{\cdots} ≤ r_N ≤ T\), \(M_j := E[I(r_N) | 𝓕_{r_{j ∧ N}}]\) is a martingale for the filtration \((𝓕_{r_{j ∧ N}})_j\), \(M_j ∈ L^{2}\), and \(M_j = I(r_j)\) a.s. for \(j ≤ N\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}sq\_\allowbreak{}finite\_\allowbreak{}le}). Doob's \(L^{2}\) inequality along times \(0 ≤ r_0 ≤ \ensuremath{\cdots} ≤ r_N ≤ T\): \(E \max _j |I(r_j)|^{2} ≤ 4 E |I(r_N)|^{2}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}Icc\_\allowbreak{}eq\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}dyadic}). For \(f\) continuous on \([0, T]\), \(T ≥ 0\), \(\sup _{t ∈ [0, T]} |f t|^{2} = \sup _n \max _{j ≤ 2^n} |f (j T / 2^n)|^{2}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}monotone\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}dyadic}). \(n\mapsto\max_{j\le2^n}|f(jT/2^n)|^2\) is nondecreasing.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}sq\_\allowbreak{}eq}). For finitely many \(a_j\in[0,\infty]\): \((\max_ja_j)^2 = \max_ja_j^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}sq\_\allowbreak{}le}). For an \(L^{2}\) integral process with continuous paths on \([0, T]\), \(E \sup _{t ≤ T} |I(t)|^{2} ≤ 4 E ∫_0^T |H(s)|^{2} ds\) (finite dyadic time sets increase to a dense set; continuity and monotone convergence).

\textbf{Definition} (\texttt{ito\allowbreak{}L2.\allowbreak{}dyadic\allowbreak{}Grid}). The dyadic grid \(s_j = jt/2^n\), \(j = 0,\dots,2^n\), of \([0,t]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}dyadic\allowbreak{}Grid\_\allowbreak{}props}). For \(t\ge0\), the dyadic grid is monotone with \(s_0 = 0\) and \(s_{2^n} = t\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}measurable\_\allowbreak{}sample}). For a progressive \(H\) and \(r\ge0\), \(H(r)\) is \(𝓕_r\)-measurable.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}two\_\allowbreak{}of\_\allowbreak{}bounded}). A measurable random vector bounded by \(C\) lies in \(L^2(\mathbb P_x)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}tendsto\_\allowbreak{}elementary\allowbreak{}Value\_\allowbreak{}dyadic}). For \(H(\cdot , ω)\) continuous and \(u ∈ (0, t]\), \(H(\ensuremath{\eta}_n(u)) → H(u)\) along the dyadic grids of \([0, t]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}of\_\allowbreak{}bounded}). Uniformly bounded progressive integrands converging \(ds\)-a.e. on \((0, t]\) along every path converge in \(L^{2}(d\ensuremath{\mathbb{P}} ⊗ ds)\).

\textbf{Definition} (\texttt{ito\allowbreak{}L2.\allowbreak{}moving\allowbreak{}Average}). The backward moving average \(H_n(u) = n\int_{(\max(u-1/n,0),\,u]}H(v)\,dv\) of a process \(H\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}moving\allowbreak{}Average}). The moving average \(H_n\) of a bounded progressive process is progressive.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}norm\_\allowbreak{}moving\allowbreak{}Average\_\allowbreak{}le}). If \(|H|\le C\) with \(C\ge0\), then \(|H_n|\le C\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}continuous\_\allowbreak{}moving\allowbreak{}Average}). For a bounded progressive \(H\), every path \(u\mapsto H_n(u,ω)\) is continuous.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}tendsto\_\allowbreak{}moving\allowbreak{}Average}). Lebesgue differentiation: \(H_n(u)\to H(u)\) for a.e. \(u\in(0,t]\).

\textbf{Definition} (\texttt{ito\allowbreak{}L2.\allowbreak{}truncate}). The truncation \(H^{(n)}(u) = H(u)\) if \(|H(u)|\le n\) and \(0\) otherwise.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}truncate}). Truncations of a progressive process are progressive.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}norm\_\allowbreak{}truncate\_\allowbreak{}le}). \(|H^{(n)}|\le n\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}truncate}). If \(H\) is progressive with \(E_x\int_0^t|H|^2<\infty\), then \(E_x\int_0^t|H^{(n)}-H|^2\to0\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm\_\allowbreak{}tendsto\_\allowbreak{}of\_\allowbreak{}cauchy}). Completeness of \(L^2\): every \(L^2\)-Cauchy sequence has an \(L^2\) limit.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}elementary\_\allowbreak{}approx\_\allowbreak{}of\_\allowbreak{}continuous}). A bounded adapted \(H\) with continuous paths is the \(L^{2}(d\ensuremath{\mathbb{P}} ⊗ ds)\) limit on \((0, t]\) of the elementary integrands \(H(\ensuremath{\eta}_n(s))\) along dyadic grids.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}continuous\_\allowbreak{}approx\_\allowbreak{}of\_\allowbreak{}bounded}). A bounded progressive \(H\) is the \(L^{2}(d\ensuremath{\mathbb{P}} ⊗ ds)\) limit on \((0, t]\) of the bounded progressive processes with continuous paths \(H_n(u) = n ∫_{(u - 1/n) ∨ 0}^u H(v) dv\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}bounded\_\allowbreak{}approx}). A progressive \(H\) with \(E ∫_0^t |H|^{2} < ∞\) is the \(L^{2}(d\ensuremath{\mathbb{P}} ⊗ ds)\) limit on \((0, t]\) of its bounded truncations.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}elementary\_\allowbreak{}approx}). Elementary predictable integrands are dense in the progressive \(L^{2}(d\ensuremath{\mathbb{P}} ⊗ ds)\) on \((0, t]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral}). The elementary integrals of an approximating sequence are Cauchy in \(L^{2}(\ensuremath{\mathbb{P}}_x)\) by the isometry; their limit is the \(L^{2}\) integral.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}elementary\allowbreak{}Integral\_\allowbreak{}min}). For every path, \(t\mapsto\int_0^{t}H\,dB\) (the elementary integral on the grid \(s\wedge t\)) is continuous on \([0,T]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}elementary}). For \(t\in[0,T]\) and an adapted elementary integrand \(H\) on a grid covering \([0,t]\), the elementary integral on the grid \(s\wedge t\) is the \(L^2\) stochastic integral \(\int_0^tH\,dB\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}of\_\allowbreak{}fast}). If \(E \sup _{t ≤ T} |X_{k+1}(t) - X_k(t)|^{2} ≤ 8^{-k}\), then almost surely \(X_k\) converges uniformly on \([0, T]\) (Chebyshev: \(\ensuremath{\mathbb{P}}(\sup  |X_{k+1} - X_k| > 2^{-k}) ≤ 2^{-k}\)).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}tendsto\_\allowbreak{}ae\_\allowbreak{}of\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm}). If \(X_n\to Y\) almost surely and \(X_n\to I\) in \(L^2\), then \(Y = I\) almost surely.

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}congr\_\allowbreak{}ae}). If \(I = \int_0^tH\,dB\) and \(I' = I\) \(\mathbb P_x\)-a.s., then \(I' = \int_0^tH\,dB\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}sub}). \(∫_0^t H dB = I\) and \(∫_0^t H' dB = I'\) give \(∫_0^t (H - H') dB = I - I'\) (merged-grid approximants).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}elementary\_\allowbreak{}sub\_\allowbreak{}le}). For two adapted elementary integrands on grids of \([0, T]\), \(E \sup _t |X_t - X'_t|^{2} ≤ 4 E∫_0^T |V - V'|^{2}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}L2.\allowbreak{}exists\_\allowbreak{}continuous\_\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral}). The \(L^{2}\) integral process has a version with continuous paths on \([0, T]\) (elementary integral processes are continuous; Doob's \(L^{2}\) inequality and Borel--Cantelli along a fast subsequence give uniform convergence).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/ItoL2Theory.lean}{WeakPathwiseIto/Main/ItoL2Theory.lean}}

\subsection{It\^{o} Riemann sums}\label{ituxf4-riemann-sums}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, stochastic and pathwise integrals of \(F_m\) (AI paraphrase)}

On a single full-probability event, for all \(m\) and all \(t\in[0,T]\), the stochastic and pathwise It\^{o} formulas for \(F_m\) agree because both have second-order term \(\frac12\int_0^t\Delta F_m(B(s))\,ds\). Hence Theorem 5.1 implies that \(J_m(t)\) converges almost surely for every \(t\) to the pathwise integral.
\end{sourcequote}

The non-anticipative Riemann sum of the proof of Proposition 5.4 (v2 Proposition 5.3) along a partition \texttt{π\ =\ \{t\_0\ \textless{}\ \ensuremath{\cdots}\ \textless{}\ t\_m\}} of \texttt{{[}0,\ T{]}}, for a vector field \texttt{g} (the paper takes \texttt{g\ =\ \ensuremath{\nabla}F\_\allowbreak{}m}): \texttt{S(t)\ :=\ ∑\_\{i=0\}\^{}\{m-1\}\ g(B(t\_i))\ ·\ (B(t\_\{i+1\}\ ∧\ t)\ -\ B(t\_i\ ∧\ t))} (the paper's \texttt{S\_n\^{}m(t)} for \texttt{π\ =\ π\_\allowbreak{}n}, \texttt{g\ =\ \ensuremath{\nabla}F\_\allowbreak{}m}).

\textbf{Definition} (\texttt{ito\allowbreak{}Riemann\allowbreak{}Sum}). The non-anticipative Riemann sum of the proof of Proposition 5.4 along a partition \(π = \{t_0 < \ensuremath{\cdots} < t_m\}\) of \([0, T]\), for a vector field \(g\) (the paper takes \(g = \ensuremath{\nabla}F_m\)): \(S(t):= ∑_{i=0}^{m-1} g(B(t_i)) \cdot  (B(t_{i+1} ∧ t) - B(t_i ∧ t))\) (the paper's \(S_n^m(t)\) for \(π = π_n\), \(g = \ensuremath{\nabla}F_m\)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/ItoRiemannSum.lean}{WeakPathwiseIto/Main/ItoRiemannSum.lean}}\par\smallskip

\subsection{Mesh summability (eq. (16))}\label{mesh-summability-eq.-16}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~18, eq. (16) (AI paraphrase)}

For \(1<p<\infty\), set \(r=\min(p,2)\) and impose the mesh summability hypothesis \[\sum_{n\geq1}|\pi_n|^{r-1}<\infty.\tag{16}\] In particular \(\sum_n|\pi_n|<\infty\), which implies (Appendix B) that for every starting point \(x\), Brownian paths lie in \(Q^\pi([0,T];\mathbb R^d)\) with \([B]_\pi(t)=t I_d\) almost surely.
\end{sourcequote}

\textbf{Eq. (16)} (mesh summability): for \texttt{1\ \textless{}\ p\ \textless{}\ ∞} and \texttt{r\ =\ min(p,\ 2)}, \texttt{∑\_\{n\ ≥\ 1\}\ \textbar{}π\_n\textbar{}\^{}\{r-1\}\ \textless{}\ ∞}.

\textbf{Alignment notes.} Eq. (16) with \(r=\min(p,2)\), as \texttt{Mesh\allowbreak{}Summable\ π\ (min\ p\ 2)}, imposed for \(n\ge1\); it implies \(\sum_n|\pi_n|<\infty\) (\texttt{summable\_\allowbreak{}mesh}). v3 replaces the v2 Assumption 2 (geometric mesh decay) by this condition.

\textbf{Definition} (\texttt{Mesh\allowbreak{}Summable}). \textbf{Eq. (16)} (mesh summability): for \(1 < p < ∞\) and \(r = \min (p, 2)\), \(∑_{n ≥ 1} |π_n|^{r-1} < ∞\).

\textbf{Theorem} (\texttt{Mesh\allowbreak{}Summable.\allowbreak{}mesh\_\allowbreak{}le}). The mesh of a partition of \([0,T]\) is at most \(T\).

\textbf{Theorem} (\texttt{Mesh\allowbreak{}Summable.\allowbreak{}summable\_\allowbreak{}mesh}). For \(1 < r ≤ 2\), mesh summability implies summability of the mesh sizes.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/MeshSummability.lean}{WeakPathwiseIto/Main/MeshSummability.lean}}\par\smallskip

\subsection{\texorpdfstring{The left grid point \(\eta_n\)}{The left grid point \textbackslash eta\_n}}\label{the-left-grid-point-eta_n}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, stochastic and pathwise integrals of \(F_m\) (AI paraphrase)}

On a single full-probability event, for all \(m\) and all \(t\in[0,T]\), the stochastic and pathwise It\^{o} formulas for \(F_m\) agree because both have second-order term \(\frac12\int_0^t\Delta F_m(B(s))\,ds\). Hence Theorem 5.1 implies that \(J_m(t)\) converges almost surely for every \(t\) to the pathwise integral.
\end{sourcequote}

The left grid point of the proof of Proposition 5.4 (v2 Proposition 5.3): for a partition \texttt{π\ =\ \{t\_0\ \textless{}\ \ensuremath{\cdots}\ \textless{}\ t\_m\}} of \texttt{{[}0,\ T{]}}, \texttt{\ensuremath{\eta}(s)\ :=\ t\_\allowbreak{}i} for \texttt{s\ ∈\ {[}t\_i,\ t\_\{i+1\})} (the paper's \texttt{\ensuremath{\eta}\_\allowbreak{}n} for \texttt{π\ =\ π\_\allowbreak{}n}), and \texttt{\ensuremath{\eta}(s)\ :=\ 0} off \texttt{{[}0,\ T)}.

\textbf{Definition} (\texttt{Partition.\allowbreak{}eta}). The left grid point of the proof of Proposition 5.4 : for a partition \(π = \{t_0 < \ensuremath{\cdots} < t_m\}\) of \([0, T]\), \(\ensuremath{\eta}(s) := t_i\) for \(s ∈ [t_i, t_{i+1})\) (the paper's \(\ensuremath{\eta}_n\) for \(π = π_n\)), and \(\ensuremath{\eta}(s) := 0\) off \([0, T)\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}cells\_\allowbreak{}disjoint}). Distinct cells \([t_i, t_{i+1})\) are disjoint.

\textbf{Theorem} (\texttt{Partition.\allowbreak{}eta\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}Ico}). On the \(i\)-th cell, \(\ensuremath{\eta}(s) = t_i\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}exists\_\allowbreak{}mem\_\allowbreak{}Ico}). The cells cover \([0, T)\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}measurable\_\allowbreak{}eta}). \(\ensuremath{\eta}\) is measurable.

\textbf{Theorem} (\texttt{Partition.\allowbreak{}eta\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}mem\_\allowbreak{}Ico}). For \(s\) in the \(i\)-th cell, \(0 ≤ s - \ensuremath{\eta}(s) ≤ |π|\).

\textbf{Theorem} (\texttt{Partition.\allowbreak{}eta\_\allowbreak{}mem\_\allowbreak{}Icc}). \(\ensuremath{\eta}(s) ∈ [0, T]\) for every \(s\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/PartitionEta.lean}{WeakPathwiseIto/Main/PartitionEta.lean}}\par\smallskip

\subsection{Proposition 5.4: the pathwise part}\label{proposition-5.4-the-pathwise-part}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, proof of Proposition 5.4, eq. (25) (AI paraphrase)}

With \(F_m\) the smooth mollifications from Corollary 5.3, combining the Stieltjes trace identity (13), the trace identification (21), and \([B]_\pi(t)=t I_d\) directly yields (25); in particular, (22) implies uniform convergence of \(\int_0^t\Delta F_m(B(s))\,ds\) to \(\int_0^t\Delta F(B(s))\,ds\).
\end{sourcequote}

Helper results for Proposition 5.4 of arXiv:2608.07365v3 (relation with the Föllmer-Protter formula).

This file holds the pathwise part, eq. (25): along Brownian paths the generalized covariation of Theorem 5.1 is the time integral of the weak Laplacian, \texttt{{[}\ensuremath{\nabla}F(B),\ B{]}\_π(t)\ =\ ∫\_0\^{}t\ ΔF(B(s))\ ds}, obtained from eq. (13) (trace representation), eq. (22) (Corollary 5.3) and \texttt{{[}B{]}\_π(t)\ =\ t\ I\_d}.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}stieltjes\allowbreak{}Measure\_\allowbreak{}restrict}). A scalar quadratic variation \([x]_{π}(t) = c t\) on \([0, T]\) has Stieltjes measure \(c\) times Lebesgue measure on \((0, T]\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}integral\_\allowbreak{}eq}). \(∫_0^t g d[x]_{π} = c ∫_0^t g(u) du\) when \([x]_{π}(t) = c t\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}norm\_\allowbreak{}basis\allowbreak{}Vec\_\allowbreak{}add\_\allowbreak{}sq}). \(|e_i + e_j|^2 = 4\) if \(i = j\) and \(2\) otherwise.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}matrix\allowbreak{}Integral\_\allowbreak{}eq}). Along a Brownian path with \([B]_{π} = t I_d\) the matrix Stieltjes integral is \(∫_0^t ⟨G(u), d[B]_{π}(u)⟩ = ∑_i ∫_0^t G_{ii}(u) du\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}weak\allowbreak{}Covariation\_\allowbreak{}eq\_\allowbreak{}of}). For a fixed Brownian path carrying the full quadratic variation \([B]_{π} = t I_d\) and an approximating sequence whose Hessians converge in \(L^1(μ)\) to \(H\), the generalized covariation equals \(∫_0^t ΔF(B(s)) ds\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}ae\_\allowbreak{}weak\allowbreak{}Covariation\_\allowbreak{}eq}). \textbf{Proposition 5.4, eq. (25)} (pathwise part). Under the hypotheses of Corollary 5.3, off a polar set of starting points, for every Borel version \(H\) of the weak Hessian, \(P_x\)-a.s. the standard mollifications form an approximating sequence along \(B\) and \([\ensuremath{\nabla}F(B), B]_{π}(t) = ∫_0^t ΔF(B(s)) ds\) for all \(t ∈ [0, T]\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Proposition54Steps.lean}{WeakPathwiseIto/Main/Proposition54Steps.lean}}\par\smallskip

\subsection{Proposition 5.4: the stochastic part}\label{proposition-5.4-the-stochastic-part}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, proof of Proposition 5.4, the smooth It\^{o} martingales (AI paraphrase)}

To establish stochastic integrability of \(\nabla F\) and identify the pathwise integral, consider the smooth It\^{o} martingales \[J_m(t)=\int_0^t\nabla F_m(B(s))\,dB(s).\] Since both the stochastic and pathwise It\^{o} formulas for \(F_m\) share the second-order term \(\frac12\int_0^t\Delta F_m(B(s))\,ds\), they coincide on one full-probability event for all \(m\) and \(t\), so Theorem 5.1 gives almost-sure convergence of \(J_m(t)\) to the pathwise integral for every \(t\).

Next, apply the classical It\^{o} formula at \(t=T\): \[J_m(T)=F_m(B(T))-F_m(x)-\frac12\int_0^T\Delta F_m(B(s))\,ds.\] Because \(F_m\to F\) in \(L^1(\mathbb R^d)\) and the heat kernel \(p_T\) is bounded, \(F_m(B(T))\to F(B(T))\) in \(L^1(\mathbb P_x)\); moreover \(F_m(x)\to F(x)\) outside the polar set of Corollary 5.3. From the proof of Corollary 5.3, \(|\nabla^2 F_m-\nabla^2 F|\leq G\in L^p\) with \(\mathbb E_x\int_0^T G^p(B(s))\,ds<\infty\) outside a polar set, so the dominated convergence theorem on \([0,T]\times\Omega\) yields \[\mathbb E_x\int_0^T|\Delta F_m-\Delta F|(B(s))\,ds\longrightarrow 0.\] Lemma A.1 gives \(\mathbb E_x\int_0^T|\Delta F(B(s))|\,ds<\infty\) outside a polar set. Therefore \(J_m(T)\) converges in \(L^1(\mathbb P_x)\) to \[Y=F(B(T))-F(x)-\frac12\int_0^T\Delta F(B(s))\,ds.\]
\end{sourcequote}

Helper results for Proposition 5.4 of arXiv:2608.07365v3 (relation with the Föllmer--Protter formula): the smooth It\^{o} martingales \texttt{J\_m(t)\ =\ ∫\_0\^{}t\ \ensuremath{\nabla}F\_m(B(s))\ dB(s)} of the standard mollifications \texttt{F\_\allowbreak{}m\ =\ \ensuremath{\eta}\_\allowbreak{}m\ *\ F}, the \texttt{L¹(\ensuremath{\mathbb{P}}\_\allowbreak{}x)} Cauchy property of \texttt{J\_\allowbreak{}m(T)} (classical It\^{o} formula for \texttt{F\_\allowbreak{}m} + domination by a single \texttt{L\^{}p} function + Lemma A.1), the \texttt{ds\ ⊗\ d\ensuremath{\mathbb{P}}\_\allowbreak{}x}-a.e. convergence \texttt{\ensuremath{\nabla}F\_\allowbreak{}m(B(s))\ →\ \ensuremath{\nabla}F(B(s))}, and the identification of the limit with the pathwise integral of Theorem 5.1.

ROUTE NOTE: the paper identifies the \texttt{L¹} limit \texttt{Y} of \texttt{J\_\allowbreak{}m(T)} through Doob's weak-\texttt{L¹} maximal inequality and the Brownian martingale representation theorem. Here the limit is constructed directly as a general local It\^{o} integral of \texttt{\ensuremath{\nabla}F(B)} (\texttt{ito\allowbreak{}Limit.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral\_\allowbreak{}limit}), without the martingale representation theorem.

\textbf{Alignment notes.} See the route notes under Proposition 5.4: the \(J_m\) are shown to have \(L^1\)-Cauchy terminal values and integrands converging \(ds\otimes d\mathbb P\)-a.e., and the abstract limit theorem of \texttt{Stochastic/\allowbreak{}Ito\allowbreak{}Limit.\allowbreak{}lean} replaces martingale representation.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}sup\_\allowbreak{}ito\allowbreak{}Riemann\allowbreak{}Sum\_\allowbreak{}sub\_\allowbreak{}of\_\allowbreak{}summable}). Let \(T>0\), \(\sum_n|π_n|<\infty\), \(x\inℝ^d\) and \(g:ℝ^d\toℝ^d\) \(K\)-Lipschitz, and let \(J(t)\) be the \(L^2\) It\^{o} integral \(\int_0^tg(B)\,dB\) under \(\mathbb P_x\) for \(t\in[0,T]\), with continuous paths. Then almost surely the non-anticipative Riemann sums \(\sum_{t_{i+1}\le t}g(B(t_i))\cdot(B(t_{i+1})-B(t_i))\) along \(π_n\) converge to \(J\) uniformly on \([0,T]\) (Burkholder--Davis--Gundy bound and Borel--Cantelli).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}gradient\_\allowbreak{}mollify\_\allowbreak{}eq}). The gradient of a mollification is the mollified weak gradient, \(\ensuremath{\nabla}(u \ensuremath{\star} ψ)(x) = ∫ ψ(x - y) G(y) dy\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}locally\allowbreak{}Integrable\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient}). A weak gradient is locally integrable (its coordinates are).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}lintegral\_\allowbreak{}dom\_\allowbreak{}rpow\_\allowbreak{}ne\_\allowbreak{}top}). \(c M f + k |f| ∈ L^p\) for \(f ∈ L^p\), \(p > 1\) (Hardy--Littlewood maximal inequality).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}le\_\allowbreak{}one\_\allowbreak{}add\_\allowbreak{}rpow}). For \(a\in[0,\infty]\) and \(p\ge1\): \(a\le1+a^p\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}lintegral\_\allowbreak{}B\_\allowbreak{}le}). The transition density at time \(T > 0\) is bounded, so \(E_x g(B(T)) ≤ 1 + (2πT)^{-d/2} ∫ g^p\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}lintegral\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}lt\_\allowbreak{}top}). For \(G^p\) integrable, \(E_x ∫_0^T G(B(s)) ds < ∞\) outside a polar set.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}exists\_\allowbreak{}hessian\_\allowbreak{}dominator}). A Borel version \(H_{0}\) of the weak Hessian and a single \(G ∈ L^p\) with \(|\ensuremath{\nabla}^{2}F_m - H_{0}| ≤ G\) for all \(m ≥ 1\), and \(\ensuremath{\nabla}^{2}F_m → H_{0}\) almost everywhere.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}exists\_\allowbreak{}function\_\allowbreak{}dominator}). A single \(G ∈ L^p\) with \(|F_m| ≤ G\) for all \(m ≥ 1\) (\(F ∈ L^p\), mollifier bound by the maximal function).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}lintegral\_\allowbreak{}cauchy\_\allowbreak{}of\_\allowbreak{}le}). If \(|X_m - X_k| ≤ Y_m + Y_k\) a.s. and \(E Y_m → 0\), then \(X_m\) is Cauchy in \(L^{1}\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}ae\_\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}gradient}). \(\ensuremath{\nabla}F_m = \ensuremath{\eta}_m * \ensuremath{\nabla}F → \ensuremath{\nabla}F\) almost everywhere in \(ℝ^d\) (Lebesgue differentiation), and Brownian motion spends zero time in Lebesgue-null sets. Holds for every starting point and every weak gradient.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}exists\_\allowbreak{}subseq\_\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}zero}). Convergence in probability \(\ensuremath{\mathbb{P}}(ε^{2} < X_m) → 0\) of nonnegative variables gives a subsequence with \(X_{φ(k)} → 0\) almost surely (Borel--Cantelli).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}norm\_\allowbreak{}coord\_\allowbreak{}apply\_\allowbreak{}le}). For a continuous linear map \(A\) on \(ℝ^d\): \(|⟨Ae_i,e_i⟩|\le\|A\|\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}enorm\_\allowbreak{}matrix\allowbreak{}Integral\_\allowbreak{}sub\_\allowbreak{}le}). Along a Brownian path with \([B]_{π} = t I_d\), the difference of the second-order terms of two \(C^2_b\) functions \(f, g\) is bounded by \(d ∫_0^T (|\ensuremath{\nabla}^{2}f - H_{0}| + |\ensuremath{\nabla}^{2}g - H_{0}|)(B(s)) ds\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}norm\_\allowbreak{}weak\allowbreak{}Laplacian\_\allowbreak{}le}). For a weak Hessian \(H\): \(|ΔF(z)| = |\operatorname{tr}H(z)|\le d\,\|H(z)\|\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}stochastic\_\allowbreak{}part}). Under the hypotheses of Corollary 5.3, off a polar set of starting points, for every finite-valued Borel weak gradient \(G\) there is a general local It\^{o} integral \(J = ∫ \ensuremath{\nabla}F(B) dB\) such that, for every Borel version \(H\) of the weak Hessian, almost surely the standard mollifications form an approximating sequence along \(B\) and, for all \(t ∈ [0, T]\), the pathwise integral of Theorem 5.1 is \(J(t)\), the generalized covariation is \(∫_0^t ΔF(B(s)) ds\), and the weak It\^{o} formula holds.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Proposition54Stochastic.lean}{WeakPathwiseIto/Main/Proposition54Stochastic.lean}}

\subsection{Proposition 5.4}\label{proposition-5.4}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, Proposition 5.4 (AI paraphrase)}

\textbf{Proposition 5.4.} Under the hypotheses of Corollary 5.3, there is a polar set \(E\subset\mathbb R^d\) such that for every \(x\notin E\), almost surely, \[\int_0^T|\nabla F(B(s))|^2\,ds<\infty,\tag{23}\] and simultaneously for every \(t\in[0,T]\), \begin{align*}
\int_0^t\nabla F(B(s))\,d^\pi B(s)&=\int_0^t\nabla F(B(s))\,dB(s),\tag{24}\\
[\nabla F(B),B]_\pi(t)&=\int_0^t\Delta F(B(s))\,ds,\tag{25}\end{align*} with \(\Delta F\) the weak Laplacian. In particular, \[F(B(t))-F(B(0))=\int_0^t\nabla F(B(s))\,dB(s)+\frac12\int_0^t\Delta F(B(s))\,ds.\tag{26}\] Any finite-valued Borel representatives may be chosen for \(\nabla F\) and \(\Delta F\), while \(F\) is evaluated via its precise representative (3).
\end{sourcequote}

Proposition 5.4 of arXiv:2608.07365v3: under the assumptions of Corollary 5.3, outside a polar set of starting points, almost surely the weak gradient is square integrable along the Brownian path (eq. (gradient-integrability)), the pathwise integral of Theorem 5.1 is the stochastic It\^{o} integral (eq. (stochastic-identification)), the generalized covariation is the time integral of the weak Laplacian (eq. (Laplacian-identification), eq. (25)), and the weak It\^{o} formula (eq. (weak-Brownian-Ito)) holds, simultaneously for all \texttt{t\ ∈\ {[}0,\ T{]}}.

The stochastic integral \texttt{∫\_0\^{}t\ \ensuremath{\nabla}F(B(s))\ dB(s)} is the general local It\^{o} integral (\texttt{Is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}): no square integrability \texttt{E\ ∫\ \textbar{}\ensuremath{\nabla}F(B)\textbar{}\textsuperscript{2}\ \textless{}\ ∞} is assumed, and \texttt{∫\_0\^{}T\ \textbar{}\ensuremath{\nabla}F(B(s))\textbar{}\textsuperscript{2}\ ds\ \textless{}\ ∞} a.s. is a conclusion. ROUTE NOTE: see \texttt{Main/\allowbreak{}Proposition54Stochastic.\allowbreak{}lean} (no martingale representation theorem; the limit of \texttt{J\_\allowbreak{}m\ =\ ∫\ \ensuremath{\nabla}F\_\allowbreak{}m(B)\ d\allowbreak{}B} is built directly as a general local It\^{o} integral).

\textbf{Alignment notes.} Readings: the paper's ``stochastic It\^{o} integral'' of a merely a.s. square-integrable integrand is the general local It\^{o} integral (localized at \(\sigma_n=\inf\{t:\int_0^t|\theta|^2>n\}\)); one polar set \(E\) serves every Borel representative of \(\nabla F\) and \(\Delta F\); \(F\) is evaluated through its precise representative; the pathwise integral and covariation are Theorem 5.1's limits along the standard mollifications. Route differences: no Brownian martingale representation theorem and no conditional expectation \(J(t)=\mathbb E[Y|\mathcal F_t]\) --- the limit of the \(J_m=\int\nabla F_m(B)\,dB\) is constructed directly as a general local integral of \(\nabla F(B)\) (Doob weak-\(L^1\) bound, an energy bound from discrete stopping, Fatou in probability); \(L^1\) convergence of \(J_m(T)\) by dominated convergence with the bounded transition density and the Hardy--Littlewood bound, proved as a Cauchy property without forming the paper's \(Y\); a.s. uniformly convergent subsequence by explicit Borel--Cantelli.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4}). \textbf{Proposition 5.4} (relation with the Föllmer--Protter formula). Under the assumptions of Corollary 5.3 (\(π\) satisfies eq. (16), \(F ∈ W^{2,p}(ℝ^d) ∩ W^{2,1}(ℝ^d)\), \(1 < p < ∞\)), there exists a polar set \(E\) such that for every \(x ∉ E\), almost surely under \(\ensuremath{\mathbb{P}}_x\), * eq. (gradient-integrability): \(∫_0^T |\ensuremath{\nabla}F(B(s))|^{2} ds < ∞\); and, simultaneously for all \(t ∈ [0, T]\), * eq. (stochastic-identification): \(∫_0^t \ensuremath{\nabla}F(B(s)) d^{π} B(s) = ∫_0^t \ensuremath{\nabla}F(B(s)) dB(s)\); * eq. (Laplacian-identification): \([\ensuremath{\nabla}F(B), B]_{π}(t) = ∫_0^t ΔF(B(s)) ds\); * eq. (weak-Brownian-Ito): \(F(B(t)) - F(B(0)) = ∫_0^t \ensuremath{\nabla}F(B(s)) dB(s) + 1/2 ∫_0^t ΔF(B(s)) ds\). The gradient \(G\) and the Laplacian \(L\) may be any finite-valued Borel representatives (\(L = tr H\) a.e. for a Borel version \(H\) of the weak Hessian), and \(F\) is evaluated through its precise representative (eq. (3)). The pathwise integral and covariation are those of Theorem 5.1 along the standard mollifications \(F_m = \ensuremath{\eta}_m * F\) (Corollary 5.3); \(∫_0^t \ensuremath{\nabla}F(B(s)) dB(s) = J(t)\) is the (general local) stochastic It\^{o} integral of \(\ensuremath{\nabla}F(B)\), which exists because of eq. (gradient-integrability).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}4.\allowbreak{}ae\_\allowbreak{}continuous\allowbreak{}On}). \textbf{Proposition 5.4} (consequence used in Proposition 5.5): off the polar set of Proposition 5.4, \(t ↦ F(B(t))\) (precise representative) is almost surely continuous on \([0, T]\), by eq. (weak-Brownian-Ito).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Proposition54.lean}{WeakPathwiseIto/Main/Proposition54.lean}}\par\smallskip

\subsection{Proposition 5.5: endpoint control}\label{proposition-5.5-endpoint-control}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~22, proof of Proposition 5.5, endpoint control (30) (AI paraphrase)}

For every index \(i\geq 1\), applying Theorem 2.3 in both endpoint directions yields \begin{align*}
|H_m(b_{i+1}^n)-H_m(b_i^n)-\nabla H_m(b_i^n)\cdot\Delta_i^n B|
&\leq C_d |\Delta_i^n B|^2\big(g_m(b_i^n)+g_m(b_{i+1}^n)\big),\\
|\big(\nabla H_m(b_{i+1}^n)-\nabla H_m(b_i^n)\big)\cdot\Delta_i^n B|
&\leq 2C_d |\Delta_i^n B|^2\big(g_m(b_i^n)+g_m(b_{i+1}^n)\big).
\end{align*} Because \(g_m\in L^p(\mathbb R^d)\), Lemma C.1 supplies a polar set such that, for every \(m\) and every starting point outside it, almost surely, \[\limsup_n\sum_{i\geq1}|\Delta_i^n B|^2\big(g_m(b_i^n)+g_m(b_{i+1}^n)\big)\leq C\int_0^T g_m(B(s))\,ds.\tag{30}\] Since \(\|g_m\|_{L^p}\to 0\), extract a deterministic subsequence for which \(\{ G:=\sum_m g_m\in L^p(\mathbb R^d) \}\); Lemma A.1 applied to \(G^p\) and Hölder's inequality yield \(\int_0^T G(B(s))\,ds<\infty\) almost surely outside a polar set, so the right-hand side of (30) vanishes along this subsequence.

The initial interval \(i=0\) is handled separately because \(x=b_0^n\) might fail to be a Lebesgue point of \(\nabla F\). For fixed \(m\), path continuity of \(H_m(B(\cdot))\) and finiteness of \(\nabla H_m(x)\) make the first-order Taylor remainder based at the left endpoint tend to \(0\) as \(n\to\infty\). Applying the second estimate of Theorem 2.1 with the gradient taken at \(b_1^n\) together with Lemma 2.2 at \(b_1^n\) gives \begin{align*}
&|H_m(x)-H_m(b_1^n)+\nabla H_m(b_1^n)\cdot\Delta_0^n B|\\
&\qquad\leq C_d\int_{Q_0^n}\frac{|\nabla^2 H_m(z)|}{|z-x|^{d-2}}\,dz+C_d|\Delta_0^n B|^2 g_m(b_1^n).
\end{align*} Here the integral vanishes as \(n\to\infty\) because \(Q_0^n\subset B(x,|\Delta_0^n B|)\) contracts to \(\{x\}\) while Lemma A.1 makes \(|\nabla^2 H_m(z)|\nu(|z-x|)\) integrable outside a polar set (with the order-\(2\) kernel dominated by a constant multiple of \(\nu\) on small balls); the second term tends to \(0\) because, by (20), the nonnegative right-endpoint sums for \(g_m\) converge uniformly in \(t\) to a limit that is continuous in \(t\) and equals \(0\) at \(t=0\). Summing the two first-interval Taylor remainders bounds the \(i=0\) covariation increment, which therefore also converges to \(0\).
\end{sourcequote}

Helper results for Proposition 5.5 of arXiv:2608.07365v3 (convergence of pathwise Riemann sums).

This file holds the endpoint control (eq. (endpoint-control) of the proof): Theorem 2.3 at points where \texttt{M\textbar{}\ensuremath{\nabla}\textsuperscript{2}f\textbar{}\ \textless{}\ ∞} (applied in both directions for the covariation increments), the almost sure finiteness of \texttt{M\textbar{}\ensuremath{\nabla}\textsuperscript{2}f\textbar{}} at all positive partition points (absolute continuity of the laws of \texttt{B(t)}, \texttt{t\ \textgreater{}\ 0}), and Lemma C.1 for \texttt{g\ =\ M\textbar{}\ensuremath{\nabla}\textsuperscript{2}f\textbar{}}. Assumption 1 implies the hypothesis \texttt{M₂\ \textless{}\ ∞} of Lemma C.1.

\textbf{Alignment notes.} First interval: both Taylor remainders are bounded with the \(I_Q\) form of Theorem 2.1 on the ball with endpoints \(x,b_1^n\) together with Lemma 2.2 at \(b_1^n\) and Lemma A.1 at \(x\), as in v3; the deterministic subsequence replaces \(G=\sum_mg_m\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}bdd\allowbreak{}Above\_\allowbreak{}ratios\_\allowbreak{}of\_\allowbreak{}balanced}). Assumption 1 (eq. (27)) implies \(M_2 = \sup_{n,i\ge1}Δt^n_i/Δt^n_{i-1}<\infty\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}local\allowbreak{}Maximal\allowbreak{}Function\_\allowbreak{}le\_\allowbreak{}full}). The local maximal function is dominated by the full one: \(M_Rf\le Mf\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}full\_\allowbreak{}norm}). \(M|f| = Mf\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point\_\allowbreak{}coord\_\allowbreak{}of\_\allowbreak{}full\_\allowbreak{}ne\_\allowbreak{}top}). For \(f ∈ W^{2,1}\), \(M|\ensuremath{\nabla}^{2}f|(z) < ∞\) makes \(z\) a Lebesgue point of every coordinate of \(\ensuremath{\nabla}f\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}is\allowbreak{}Lebesgue\allowbreak{}Point\_\allowbreak{}of\_\allowbreak{}full\_\allowbreak{}ne\_\allowbreak{}top}). For \(f ∈ W^{2,1}\), \(M|\ensuremath{\nabla}^{2}f|(z) < ∞\) makes \(z\) a Lebesgue point of \(f\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}taylor\_\allowbreak{}le}). The Taylor remainder \(|f(y) - f(x) - \ensuremath{\nabla}f(x)\cdot (y - x)| ≤ C_d (M|\ensuremath{\nabla}^{2}f|(x) + M|\ensuremath{\nabla}^{2}f|(y)) |x - y|^{2}\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}cov\_\allowbreak{}le}). For \(d\ge1\) there is \(C\) such that for \(f\in W^{2,1}\) with weak gradient \(G\) and weak Hessian \(H\), and points \(x,y\) with \(M|H|(x),M|H|(y)<\infty\): \(|(G(y)-G(x))\cdot(y-x)|\le2C(M|H|(x)+M|H|(y))|x-y|^2\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}ae\_\allowbreak{}not\allowbreak{}Mem\_\allowbreak{}of\_\allowbreak{}null}). For \(t > 0\) and a Lebesgue-null set \(N\), \(B(t) ∉ N\) \(\ensuremath{\mathbb{P}}_x\)-a.s.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}ae\_\allowbreak{}forall\_\allowbreak{}not\allowbreak{}Mem\_\allowbreak{}of\_\allowbreak{}null}). Almost surely no positive partition point of any \(π_n\) is mapped by \(B\) into a fixed Lebesgue-null set.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}volume\_\allowbreak{}full\_\allowbreak{}eq\_\allowbreak{}top}). If \(h\) is Borel with \(\int|h|^p<\infty\), \(p>1\), then \(Mh<\infty\) almost everywhere.

\textbf{Definition} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}max\allowbreak{}Fn}). The finite-valued version \(g = M|\ensuremath{\nabla}^{2}H|\).

\textbf{Definition} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}cov\allowbreak{}Rem\allowbreak{}Sum}). Covariation remainder sums over \(i ≥ 1\), \(∑_{i ≥ 1} |(\ensuremath{\nabla}f(b_{i+1}) - \ensuremath{\nabla}f(b_i))\cdot Δ_i B|\).

\textbf{Definition} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}taylor\allowbreak{}Rem\allowbreak{}Sum}). Taylor remainder sums over \(i ≥ 1\), \(∑_{i ≥ 1} |f(b_{i+1}) - f(b_i) - \ensuremath{\nabla}f(b_i)\cdot Δ_i B|\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}limsup\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}mul}). \(0 ≤ u_n ≤ C v_n\), \(v\) bounded above with \(\limsup  v ≤ L\) give \(u\) bounded above with \(\limsup  u ≤ C L\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}abs\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}le}). The real form of an \([0, ∞]\)-valued remainder bound with finite maximal functions.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}pos\_\allowbreak{}left\_\allowbreak{}of\_\allowbreak{}one\_\allowbreak{}le}). For \(i\ge1\), the partition point \(t_i\) is positive.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}limsup\_\allowbreak{}le}). Under eq. (16) with \(r = \min (p, 2)\) and \(M_{2} < ∞\), for \(f ∈ W^{2,1}\) with \(\ensuremath{\nabla}^{2}f ∈ L^p\) and \(g = M|\ensuremath{\nabla}^{2}f|\) (finite-valued version), outside a polar set, almost surely the covariation and Taylor remainder sums over \(i ≥ 1\) satisfy \(\limsup _n ∑_{i ≥ 1} |…| ≤ C d (1 + M_{2}) ∫_0^T g(B(s)) ds\) (Theorem 2.3 in both directions + Lemma C.1; all positive partition points are a.s. points where \(M|\ensuremath{\nabla}^{2}f| < ∞\), hence Lebesgue points of \(f\) and \(\ensuremath{\nabla}f\)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Proposition55Steps.lean}{WeakPathwiseIto/Main/Proposition55Steps.lean}}\par\smallskip

\subsection{Proposition 5.5: covariation and left Riemann sums}\label{proposition-5.5-covariation-and-left-riemann-sums}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~23, proof of Proposition 5.5, Taylor remainder and covariation sums (AI paraphrase)}

For a function \(H\), introduce the Taylor-remainder sums \[R_n(H,t):=\sum_{t_{i+1}^n\leq t}\big(H(b_{i+1}^n)-H(b_i^n)-\nabla H(b_i^n)\cdot\Delta_i^n B\big),\] and let \(C_n(H,t)\) denote the associated covariation sums. For each smooth mollification \(F_m\), Taylor's theorem, uniform continuity of \(\nabla^2 F_m\) on compact sets, and \([B]_\pi(t)=t I_d\) yield, uniformly for \(t\in[0,T]\), \begin{align*}
R_n(F_m,t)&\longrightarrow \frac12\int_0^t\Delta F_m(B(s))\,ds,\\
C_n(F_m,t)&\longrightarrow\int_0^t\Delta F_m(B(s))\,ds,
\end{align*} using step-function approximation of continuous integrands together with uniform convergence of the quadratic variation sums. Combining these with the preceding remainder bounds gives \[\lim_{m\to\infty}\limsup_{n\to\infty}\sup_{t\leq T}\big(|R_n(H_m,t)|+|C_n(H_m,t)|\big)=0.\] Since (22) yields uniform convergence of \(\int_0^t\Delta F_m(B(s))\,ds\) to \(\int_0^t\Delta F(B(s))\,ds\), it follows that \(R_n(F,\cdot)\) and \(C_n(F,\cdot)\) converge uniformly to \(\frac12\int_0^\cdot\Delta F(B(s))\,ds\) and \(\int_0^\cdot\Delta F(B(s))\,ds\), respectively; combining the latter with (25) establishes (29). Setting \(\tau_n(t):=\max\{t_i^n:t_i^n\leq t\}\), we have \[S_n(t)=F(B(\tau_n(t)))-F(B(0))-R_n(F,t).\]
\end{sourcequote}

\begin{description}
\item[Helper results for eq. (direct-covariation) of Proposition 5.5 of arXiv:2608.07365v3.]
\hfill
\begin{itemize}
\item
  linear algebra of weak derivatives for the differences \texttt{H\_\allowbreak{}m\ =\ F\ -\ F\_\allowbreak{}m}; * the precise representative of \texttt{G\ -\ φ} for continuous \texttt{φ} at Lebesgue points of \texttt{G}; * the smooth part: for \texttt{f\ ∈\ C\^{}1\_b} the covariation sums over completed intervals converge uniformly on \texttt{{[}0,\ T{]}} to \texttt{{[}f(B),\ B{]}\_π} (Proposition 3.1 pointwise, then a monotone (P\'{o}lya) argument, since \texttt{\textbar{}⟨f(b\textquotesingle{})\ -\ f(b),\ b\textquotesingle{}\ -\ b⟩\textbar{}\ ≤\ K\ \textbar{}b\textquotesingle{}\ -\ b\textbar{}\^{}2}). * eq. (direct-integral) from eq. (direct-covariation): the smooth trapezoid errors vanish (\texttt{tendsto\_\allowbreak{}sum\_\allowbreak{}abs\_\allowbreak{}trapezoid}), the straddling increment of a continuous \texttt{F(B(·))} vanishes uniformly (\texttt{tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}straddle}), and the deterministic assembly \texttt{tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}integral\_\allowbreak{}of\_\allowbreak{}trapezoid}.
\end{itemize}
\end{description}

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}coord\_\allowbreak{}gradient}). The \(i\)-th coordinate of \(\ensuremath{\nabla}f(x)\) is the partial derivative \(Df(x)e_i\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}coord\_\allowbreak{}sub}). Coordinates are linear: \((u-v)^i = u^i-v^i\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}sum\_\allowbreak{}coord\_\allowbreak{}smul}). Expansion in the standard basis: \(\sum_jv^je_j = v\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}gradient}). The classical gradient of a \(C^1\) function is a weak gradient.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Derivative\_\allowbreak{}sub}). If \(g_1 = ∂^{α}f_1\) and \(g_2 = ∂^{α}f_2\) weakly, then \(g_1-g_2 = ∂^{α}(f_1-f_2)\) weakly.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}mem\allowbreak{}W\_\allowbreak{}sub}). \(W^{k,p}\) is closed under differences.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Gradient\_\allowbreak{}sub}). If \(G,G'\) are weak gradients of \(f,g\), then \(G-G'\) is a weak gradient of \(f-g\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}is\allowbreak{}Weak\allowbreak{}Hessian\_\allowbreak{}sub}). If \(H,H'\) are weak Hessians of \(f,g\), then \(H-H'\) is a weak Hessian of \(f-g\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}precise\allowbreak{}Representative\_\allowbreak{}sub\_\allowbreak{}continuous}). At a Lebesgue point \(z\) of a locally integrable \(g\) and for continuous \(φ\), the precise representative of \(g - φ\) is \(\tilde{g}(z) - φ(z)\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}vec\_\allowbreak{}sub\_\allowbreak{}continuous}). Vector version: at a Lebesgue point \(z\) of each coordinate of a locally integrable \(g:ℝ^d\toℝ^d\) and for continuous \(φ\), the precise representative of \(g-φ\) at \(z\) is \(g^*(z)-φ(z)\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}monotone\_\allowbreak{}sum\_\allowbreak{}right}). Sums of nonnegative terms over completed intervals are monotone in \(t\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}abs\_\allowbreak{}inner\_\allowbreak{}le}). A \(C^1_b\) map is Lipschitz, so \(|⟨f(b) - f(a), b - a⟩| ≤ K |b - a|^2\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}cov\_\allowbreak{}smooth}). Along a Brownian path with \([B]_{π}(t) = t I_d\), for \(f ∈ C^1_b\) the covariation sums over completed intervals converge uniformly on \([0, T]\) to \([f(B), B]_{π}\). Pointwise convergence is Proposition 3.1; uniformity comes from P\'{o}lya's theorem applied to the monotone sums \(∑ (⟨Δf, ΔB⟩ + K |ΔB|^2)\) and \(K ∑ |ΔB|^2\), whose limits are continuous.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}of\_\allowbreak{}approx\_\allowbreak{}eventually}). The approximation principle for uniform convergence, with the comparison hypotheses required only for all sufficiently large \(j\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}inv\_\allowbreak{}rpow\_\allowbreak{}le\_\allowbreak{}potential\allowbreak{}Profile}). For \(0 < r ≤ 1\), \(r^{-(d-2)} ≤ ν(r)\) (the order-two kernel is bounded by the potential profile \(ν\) of eq. (32)).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}first\_\allowbreak{}taylor\_\allowbreak{}le}). Theorem 2.1 (second estimate) with the gradient evaluated at a point \(y\) with \(M|\ensuremath{\nabla}^{2}f|(y) < ∞\), and Lemma 2.2 (Hedberg) at \(y\): \(|f(x) - f(y) - \ensuremath{\nabla}f(y)\cdot (x - y)| ≤ C (∫_{\bar{B}(x,|x-y|)} |\ensuremath{\nabla}^{2}f(z)| |z-x|^{2-d} dz + M|\ensuremath{\nabla}^{2}f|(y) |x-y|^2)\) for every Lebesgue point \(x\) of \(f\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}abs\_\allowbreak{}sum\_\allowbreak{}sub\_\allowbreak{}le}). Splitting off the first interval, \(|∑_{t_{i+1} ≤ t} (a_i - c_i)| ≤ |a_0 - c_0| + ∑_{i ≥ 1} |a_i - c_i|\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}subseq\_\allowbreak{}hessian}). A deterministic subsequence \(m_j\) of standard mollifications with \(∑_j \ensuremath{\Vert}M(|\ensuremath{\nabla}^{2}F - \ensuremath{\nabla}^{2}F_{m_j}|)\ensuremath{\Vert}_p^p < ∞\) (the paper's \(G = ∑_m g_m ∈ L^p\)).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}tendsto\_\allowbreak{}first\_\allowbreak{}taylor}). The second Taylor remainder at the starting point. If \(x\) is a Lebesgue point of \(f\) with \(∫ |\ensuremath{\nabla}^{2}f(z)| ν(|z - x|) dz < ∞\) (Lemma A.1), \(y_n → x\), \(M|\ensuremath{\nabla}^{2}f|(y_n) < ∞\) and \(|y_n - x|^2 M|\ensuremath{\nabla}^{2}f|(y_n) → 0\), then \(f(x) - f(y_n) - \ensuremath{\nabla}f(y_n)\cdot (x - y_n) → 0\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}m\_\allowbreak{}pos}). For \(T > 0\) every partition has at least one interval.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}left\_\allowbreak{}first}). If \(m>0\), the first interval of a partition starts at \(t_0 = 0\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}pathwise\allowbreak{}Covariation\_\allowbreak{}zero}). The pathwise covariation vanishes at time \(0\): \([f(ω),ω]_{π}(0) = 0\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}abs\_\allowbreak{}trapezoid}). For \(f ∈ C^{2}_b\) along a continuous path with quadratic variation and vanishing oscillation, the total trapezoid error \(∑_k |f(b_k) - f(a_k) - \ensuremath{\nabla}f(a_k)\cdot Δ_k - 1/2(\ensuremath{\nabla}f(b_k) - \ensuremath{\nabla}f(a_k))\cdot Δ_k| → 0\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}straddle}). For \(g\) continuous on \([0, T]\) and vanishing mesh, the straddling increment \(∑_{t_k < t < t_{k+1}} (g(t) - g(t_k))\) (at most one term) tends to zero uniformly on \([0, T]\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}sum\_\allowbreak{}eq\_\allowbreak{}first\_\allowbreak{}add}). For \(m>0\): \(\sum_ka_k = a_0+\sum_{k\ge1}a_k\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}integral\_\allowbreak{}of\_\allowbreak{}trapezoid}). Along a path \(ω\), suppose the It\^{o} identity \(f(ω(t)) - f(ω(0)) = I(t) + 1/2 W(t)\) holds on \([0, T]\), the covariation sums \(C_n\) converge to \(W\) uniformly, the straddling increments of \(f(ω(\cdot ))\) vanish uniformly, and the total trapezoid error \(∑_k |f(b_k) - f(a_k) - G(a_k)\cdot Δ_k - 1/2(G(b_k) - G(a_k))\cdot Δ_k|\) tends to zero. Then the left sums \(S_n(t) = ∑_{t_{k+1} ≤ t} G(a_k)\cdot Δ_k\) converge to \(I\) uniformly on \([0, T]\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}abs\_\allowbreak{}le\_\allowbreak{}three}). If \(u = x+y-\tfrac12z\), then \(|u|\le|x|+|y|+|z|\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}abs\_\allowbreak{}trapezoid\_\allowbreak{}split}). If \(h = F - f\) and \(v = G - g\) at \(a, b\), the trapezoid error of \((F, G)\) is at most that of \((f, g)\) plus the Taylor and covariation remainders of \((h, v)\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}cov}). Under the hypotheses of Corollary 5.3, with \(M_2 < \infty\) and a finite-valued representative \(G\) of \(\nabla F\) agreeing with the precise representative at Lebesgue points, there is a polar set \(E\) such that for \(x \notin E\), \(\mathbb P_x\)-a.s., if \(t \mapsto \tilde F(B(t))\) is continuous on \([0, T]\) then \(C_n \to [\nabla F(B), B]_\pi\) and \(S_n \to \int_0^\cdot \nabla F(B)\,d^\pi B\) uniformly on \([0, T]\) (eq. (28), by the trapezoid decomposition \(S_n = \tilde F(B(t)) - \tilde F(x) - (\text{straddle}) - \tfrac12 C_n - \sum E_i\) and Theorem 5.1). Continuity of \(\tilde F(B(\cdot))\) on \([0, T]\) (supplied by Proposition 5.4) controls the straddling interval \(t_k^n < t < t_{k+1}^n\) uniformly in \(t\) (\texttt{tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}straddle}) and gives \(\tilde F(b_1^n) \to \tilde F(x)\) on the first interval; the right-endpoint gradient term \(\langle G(b_1^n), b_1^n - x\rangle\) in the first trapezoid error \(E_0\) is controlled by the right-endpoint Taylor estimate at \(b_1^n\) (\texttt{tendsto\_\allowbreak{}first\_\allowbreak{}taylor}), finiteness of the Hessian potential at \(x\) (Lemma A.1), and the weighted right-endpoint convergence \(|b_1^n - x|^2 M|\nabla^2 F|(b_1^n) \to 0\) from Theorem 5.2 eq. (20).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Proposition55Covariation.lean}{WeakPathwiseIto/Main/Proposition55Covariation.lean}}

\subsection{Proposition 5.5}\label{proposition-5.5}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~22, Proposition 5.5 (AI paraphrase)}

\textbf{Proposition 5.5.} Assume the hypotheses of Corollary 5.3 together with Assumption 1 on the partition sequence \(\pi\). Fix a finite-valued Borel representative of \(\nabla F\) that coincides with its precise representative at every Lebesgue point, and set \begin{align*}
S_n(t)&:=\sum_{t_{i+1}^n\leq t}\nabla F(b_i^n)\cdot\Delta_i^n B,\\
C_n(t)&:=\sum_{t_{i+1}^n\leq t}\big(\nabla F(b_{i+1}^n)-\nabla F(b_i^n)\big)\cdot\Delta_i^n B.
\end{align*} Then there is a polar set \(E\subset\mathbb R^d\) such that for every \(x\notin E\), almost surely, \begin{align*}
\sup_{0\leq t\leq T}\left|S_n(t)-\int_0^t\nabla F(B(s))\,d^\pi B(s)\right|&\longrightarrow0,\tag{28}\\
\sup_{0\leq t\leq T}\left|C_n(t)-[\nabla F(B),B]_\pi(t)\right|&\longrightarrow0.\tag{29}\end{align*} For each choice of finite-valued Borel representative, the almost-sure limits are independent of the representative. Here both sums run over completed partition intervals.
\end{sourcequote}

Proposition 5.5 of arXiv:2608.07365v3 (\texttt{prop:direct-sums}).

Under the assumptions of Corollary 5.3 and Assumption 1 (balanced partitions, eq. (27)), take a Borel representative \texttt{G} of \texttt{\ensuremath{\nabla}F} that is finite-valued and coincides with the precise representative at every Lebesgue point; then there is a polar set \texttt{E} such that for every \texttt{x\ ∉\ E}, almost surely, * eq. (direct-integral): \texttt{sup\_\{t\ ≤\ T\}\ \textbar{}S\_n(t)\ -\ ∫\_0\^{}t\ \ensuremath{\nabla}F(B)\ d\^{}π\ B\textbar{}\ →\ 0}, \texttt{S\_n(t)\ =\ ∑\_\{t\_\{i+1\}\ ≤\ t\}\ \ensuremath{\nabla}F(b\_i)·Δ\_i\ B}; * eq. (direct-covariation): \texttt{sup\_\{t\ ≤\ T\}\ \textbar{}C\_n(t)\ -\ {[}\ensuremath{\nabla}F(B),\ B{]}\_π(t)\textbar{}\ →\ 0}, \texttt{C\_n(t)\ =\ ∑\_\{t\_\{i+1\}\ ≤\ t\}\ (\ensuremath{\nabla}F(b\_\{i+1\})\ -\ \ensuremath{\nabla}F(b\_i))·Δ\_i\ B}, the sums being over completed partition intervals. The limits are the weak pathwise integral and the generalized covariation of Theorem 5.1 along the standard mollifications (as in Corollary 5.3); they do not involve \texttt{G}, so they are independent of the representative (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}independent\_\allowbreak{}of\_\allowbreak{}representative}). The proof (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On}) uses only \texttt{M₂\ \textless{}\ ∞} (Remark 5.6), which follows from Assumption 1 (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}bdd\allowbreak{}Above\_\allowbreak{}ratios\_\allowbreak{}of\_\allowbreak{}balanced}). eq. (direct-integral) is derived from eq. (direct-covariation) by the trapezoid decomposition \texttt{S\_\allowbreak{}n\ =\ F(B(t))\ -\ F(x)\ -\ (straddling\ increment)\ -\ 1/2\ C\_\allowbreak{}n\ -\ ∑\ (trapezoid\ errors)} together with Theorem 5.1 (see \texttt{exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}cov}): continuity of \texttt{F(B(·))} on \texttt{{[}0,\ T{]}} (from Proposition 5.4) controls the straddling interval \texttt{t\_k\ \textless{}\ t\ \textless{}\ t\_\{k+1\}} uniformly in \texttt{t} and controls \texttt{F(b\_1\^{}n)\ -\ F(x)} on the first interval, while the right-endpoint gradient term in the first trapezoid error is controlled by a Taylor estimate based at \texttt{b\_1\^{}n}, finiteness of the Hessian potential at \texttt{x} (Lemma A.1), and the weighted right-endpoint convergence \texttt{\textbar{}b\_1\^{}n\ -\ x\textbar{}\^{}2\ M\textbar{}\ensuremath{\nabla}\textsuperscript{2}F\textbar{}(b\_1\^{}n)\ →\ 0} from Theorem 5.2 eq. (20).

\textbf{Alignment notes.} Readings: a finite-valued Borel representative of \(\nabla F\) is a measurable \(G\) with \(G\) a weak gradient (measurability made explicit); agreement of \(G\) with its precise representative at Lebesgue points is required at points where every coordinate of \(G\) is a Lebesgue point; the polar set may depend on \(G\) and \(H\) (the paper chooses the representative first); independence of the representative is the separate theorem \texttt{independent\_\allowbreak{}of\_\allowbreak{}representative}. Route differences: eq. (28) by a trapezoid decomposition \(S_n=F(B(t))-F(x)-(\text{straddle})-\tfrac12C_n-\sum E_i\), \(E_i=F(b_{i+1})-F(b_i)-\tfrac12\langle\nabla F(b_i)+\nabla F(b_{i+1}),\Delta_iB\rangle\), instead of \(R_n(F,\cdot)\to\tfrac12\int\Delta F(B)\): the smooth trapezoid errors vanish by uniform continuity of \(\nabla^2F_m\) and bounded quadratic variation. On the first interval \([0,t_1^n]\) (\(b_0^n=x\), \(b_1^n=B(t_1^n)\)), continuity of \(\tilde F(B(\cdot))\) at \(t=0\) (from Proposition 5.4) controls \(\tilde F(b_1^n)-\tilde F(x)\to0\) and finiteness of \(G(x)\) controls \(\langle G(x),b_1^n-x\rangle\to0\), while the right-endpoint gradient term \(\langle G(b_1^n),b_1^n-x\rangle\) is controlled by a Taylor estimate based at the right endpoint \(b_1^n\) (\texttt{tendsto\_\allowbreak{}first\_\allowbreak{}taylor}, via Theorem 2.1 and Lemma 2.2), finiteness of the Hessian potential at \(x\) (Lemma A.1), and the weighted right-endpoint convergence \(|b_1^n-x|^2 M|\nabla^2F|(b_1^n)\to0\) from Theorem 5.2 eq. (20). The remaining intervals \(i\ge1\) are controlled by the remainders of eq. (30). The paper's \(\tau_n(t)\) is replaced by a straddling-interval split: continuity of \(\tilde F(B(\cdot))\) on \([0,T]\) (uniform continuity on \([0,T]\)) with vanishing mesh \(|\pi_n|\to0\) shows that the straddling increment \(\sum_{t_k^n<t<t_{k+1}^n}(\tilde F(B(t))-\tilde F(B(t_k^n)))\) over the interval straddling the evaluation time \(t\) vanishes uniformly on \([0,T]\). Smooth sums converge uniformly by P\'{o}lya rather than step functions.

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On}). Proposition 5.5 with Assumption 1 replaced by the weaker condition \(M_2 = \sup_{n,\,i\ge1}Δt^n_i/Δt^n_{i-1}<\infty\) actually used in the proof (Remark 5.6): both convergences of Proposition 5.5 hold. Continuity of \(t\mapsto\tilde F(B(t))\) on \([0,T]\) (from Proposition 5.4) controls both the interval straddling the evaluation time \(t\) uniformly on \([0,T]\) and the function increment \(\tilde F(b_1^n)-\tilde F(x)\) on the first interval, while the first right-endpoint gradient term is controlled via a right-endpoint Taylor estimate at \(b_1^n\), finiteness of the Hessian potential at \(x\), and Theorem 5.2 eq. (20).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}cov}). Under the hypotheses of Corollary 5.3 and \(M_2<\infty\) (Remark 5.6), off a polar set of starting points, almost surely the direct covariation sums \(C_n(t)\) converge to \([\ensuremath{\nabla}F(B),B]_{π}(t)\) uniformly on \([0,T]\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}integral}). Under the hypotheses of Corollary 5.3 and \(M_2<\infty\) (Remark 5.6), off a polar set of starting points, almost surely the direct Riemann sums \(S_n(t)\) converge to \(\int_0^t\ensuremath{\nabla}F(B)\,d^{π}B\) uniformly on \([0,T]\).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}approximating\allowbreak{}Sequence\_\allowbreak{}ext}). Approximating sequences with the same functions coincide (all other fields are propositions).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5}). \textbf{Proposition 5.5} (direct Riemann sums). Assume the hypotheses of Corollary 5.3 (\(d\ge1\), \(T>0\), \(p>1\), mesh summability (16) with \(r=\min(p,2)\), a standard mollifier \(\ensuremath{\eta}\), \(F\in W^{2,p}\cap W^{2,1}\)) and in addition Assumption 1 (balanced partitions, eq. (27)). Let \(G\) be a finite-valued Borel representative of \(\ensuremath{\nabla}F\) that agrees with its precise representative at Lebesgue points, and put \(S_n(t) = \sum_{t_{i+1}\le t}G(B(t_i))\cdot(B(t_{i+1})-B(t_i))\) and \(C_n(t) = \sum_{t_{i+1}\le t}(G(B(t_{i+1}))-G(B(t_i)))\cdot(B(t_{i+1})-B(t_i))\). Then there is a polar set \(E\) such that for every \(x\notin E\), \(\mathbb P_x\)-almost surely, \(\sup_{0\le t\le T}|S_n(t)-\int_0^t\ensuremath{\nabla}F(B(s))\,d^{π}B(s)|\to0\) and \(\sup_{0\le t\le T}|C_n(t)-[\ensuremath{\nabla}F(B),B]_{π}(t)|\to0\), where the pathwise integral and covariation are the limits of Theorem 5.1 along the standard mollifications of \(F\) (as in Corollary 5.3).

\textbf{Theorem} (\texttt{proposition\_\allowbreak{}5\_\allowbreak{}5.\allowbreak{}independent\_\allowbreak{}of\_\allowbreak{}representative}). \textbf{Proposition 5.5} (last sentences: independence of the representative). For two finite-valued Borel representatives \(G, G'\) of \(\ensuremath{\nabla}F\) agreeing with the precise representative at Lebesgue points, off a polar set of starting points, almost surely the sums \(S_n, C_n\) built from \(G\) and those built from \(G'\) converge uniformly on \([0, T]\) to the same limits.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Proposition55.lean}{WeakPathwiseIto/Main/Proposition55.lean}}\par\smallskip

\subsection{Remark 5.6}\label{remark-5.6}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~24, Remark 5.6 (AI paraphrase)}

\textbf{Remark 5.6.} Balancedness of \(\pi\) enters the proof of Proposition 5.5 solely to handle the left-endpoint terms in (30); indeed, the weaker bound \(\sup_{n,\,i\geq 1}\Delta t_i^n/\Delta t_{i-1}^n<\infty\) already suffices, with no requirement on the ratios of consecutive mesh sizes. Neither condition is needed for the right-endpoint sums or for the generalized integral of Proposition 5.4.
\end{sourcequote}

Remark 5.6 of arXiv:2608.07365v3: in the proof of Proposition 5.5, balancedness of the partition (Assumption 1, eq. (27)) enters only when the left endpoint contributions in eq. (endpoint-control) are estimated, and the weaker bound \texttt{M₂\ :=\ sup\_\{n,\ i\ ≥\ 1\}\ Δt\_i\^{}n\ /\ Δt\_\{i-1\}\^{}n\ \textless{}\ ∞} is enough there; successive meshes need not satisfy any restriction on \texttt{\textbar{}π\_\{n+1\}\textbar{}/\textbar{}π\_n\textbar{}}.

Neither balancedness nor the bound on \texttt{M₂} is needed for the right endpoint sums, nor for the generalized integral of Proposition 5.4. The pieces formalized here: * \texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}balanced}: Assumption 1 implies \texttt{M₂\ \textless{}\ ∞} (so the weakened hypothesis is weaker); * \texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}endpoint\_\allowbreak{}control}: eq. (endpoint-control) under \texttt{M₂\ \textless{}\ ∞} and eq. (16) only; * \texttt{remark\_\allowbreak{}5\_\allowbreak{}6}: Proposition 5.5 (eqs. (direct-integral), (direct-covariation)) under \texttt{M₂\ \textless{}\ ∞} and eq. (16) only (no Assumption 1), with the two halves \texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}integral}, \texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}covariation}; * \texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}right\_\allowbreak{}endpoint\_\allowbreak{}sums}: the right endpoint sums (19), (20) converge under eq. (16) alone (no balance, no \texttt{M₂}); * \texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}covariation\_\allowbreak{}pathwise}: the generalized covariation of Proposition 5.4, eq. (25), needs only eq. (16).

\textbf{Alignment notes.} Proposition 5.5 is proved under \(M_2<\infty\) (Assumption 1 implies \(M_2<\infty\)), so Remark 5.6 is a theorem here; the continuity hypothesis carried by earlier drafts of the covariation statement is discharged by Proposition 5.4.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}balanced}). \textbf{Remark 5.6} (comparison of the hypotheses). Assumption 1 (balanced partitions, eq. (27)) implies \(M_2 = \sup_{n,\,i\ge1}Δt^n_i/Δt^n_{i-1}<\infty\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}endpoint\_\allowbreak{}control}). \textbf{Remark 5.6} (balancedness is used only for the left-endpoint terms). Assume \(d\ge1\), \(T>0\), \(p>1\), the mesh summability (16) with \(r=\min(p,2)\), and \(M_2 = \sup_{n,\,i\ge1}Δt^n_i/Δt^n_{i-1}<\infty\). Then there is \(C\ge0\) such that for every \(f\in W^{2,1}\) with weak gradient \(G\) and weak Hessian \(H\), \(|H|\) Borel and \(\int|H|^p<\infty\), there is a polar set \(E\) such that for \(x\notin E\), \(\mathbb P_x\)-almost surely, the remainder sums \(\sum_{i\ge1}|(G(B(t_{i+1}))-G(B(t_i)))\cdot Δ_iB|\) and \(\sum_{i\ge1}|f(B(t_{i+1}))-f(B(t_i))-G(B(t_i))\cdot Δ_iB|\) are bounded in \(n\) and have \(\limsup\) at most \(C\,d\,(1+M_2)\int_0^Tg(B(s))\,ds\), where \(g\) is the finite-valued version of \(M|H|\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}6}). \textbf{Remark 5.6} (main statement). Proposition 5.5 holds with Assumption 1 replaced by \(M_2 = \sup_{n,\,i\ge1}Δt^n_i/Δt^n_{i-1}<\infty\); no condition on the ratio \(|π_{n+1}|/|π_n|\) of successive mesh sizes is imposed.

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}covariation}). \textbf{Remark 5.6} (direct covariation sums under \(M_2<\infty\)). Under the hypotheses of Corollary 5.3 and \(M_2<\infty\), for a finite-valued Borel representative \(G\) of \(\ensuremath{\nabla}F\) that coincides with its precise representative at every Lebesgue point, off a polar set of starting points, almost surely \(\sup_{t\le T}|C_n(t)-[\ensuremath{\nabla}F(B),B]_{π}(t)|\to0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}integral}). \textbf{Remark 5.6} (direct Riemann sums under \(M_2<\infty\)). Under the hypotheses of Corollary 5.3 and \(M_2<\infty\), for a finite-valued Borel representative \(G\) of \(\ensuremath{\nabla}F\) that coincides with its precise representative at every Lebesgue point, off a polar set of starting points, almost surely \(\sup_{t\le T}|S_n(t)-\int_0^t\ensuremath{\nabla}F(B(s))\,d^πB(s)|\to0\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}right\_\allowbreak{}endpoint\_\allowbreak{}sums}). \textbf{Remark 5.6} (right-endpoint sums). The right-endpoint sums (19) and (20) converge uniformly on \([0,T]\) under the mesh summability (16) alone, with neither Assumption 1 nor \(M_2<\infty\).

\textbf{Theorem} (\texttt{remark\_\allowbreak{}5\_\allowbreak{}6\_\allowbreak{}covariation\_\allowbreak{}pathwise}). \textbf{Remark 5.6} (the generalized covariation). The identity (25) of Proposition 5.4, \([\ensuremath{\nabla}F(B),B]_{π}(t) = \int_0^tΔF(B(s))\,ds\), holds under the mesh summability (16) alone.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Remark56.lean}{WeakPathwiseIto/Main/Remark56.lean}}\par\smallskip

\subsection{\texorpdfstring{The step-ratio constant \(M_2\)}{The step-ratio constant M\_2}}\label{the-step-ratio-constant-m_2}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~28, Lemma C.1, the ratio \(M_2\) (AI paraphrase)}

Assume \(1<p<\infty\), let \(\pi\) satisfy (16) with \(r=\min(p,2)\), and assume \[M_2:=\sup_{n,\,1\leq i<m(n)}\frac{\Delta t_i^n}{\Delta t_{i-1}^n}<\infty.\]
\end{sourcequote}

\texttt{M₂\ :=\ sup\_\{n,\ 1\ ≤\ i\ \textless{}\ m(n)\}\ Δt\_i\^{}n\ /\ Δt\_\{i-1\}\^{}n}.

As for \texttt{Mesh\allowbreak{}Summable} and \texttt{Balanced\allowbreak{}Partitions}, the partition index runs over \texttt{n\ ≥\ 1} (the Lean index \texttt{0} is unused). The paper's hypothesis \texttt{M₂\ \textless{}\ ∞} is \texttt{Bdd\allowbreak{}Above\ (successive\allowbreak{}Ratio\allowbreak{}Bound.\allowbreak{}ratios\ π)}.

\textbf{Definition} (\texttt{successive\allowbreak{}Ratio\allowbreak{}Bound.\allowbreak{}ratios}). The set of successive step ratios \(Δt_i^n / Δt_{i-1}^n\), \(n ≥ 1\), \(1 ≤ i < m(n)\).

\textbf{Definition} (\texttt{successive\allowbreak{}Ratio\allowbreak{}Bound}). \textbf{Appendix C} (the constant \(M_{2}\) of Lemma C.1): \(M_{2} := \sup _{n, 1 ≤ i < m(n)} Δt_i^n / Δt_{i-1}^n\).

\textbf{Definition} (\texttt{successive\allowbreak{}Ratio\allowbreak{}Bound.\allowbreak{}prev}). The interval \(i - 1\) preceding interval \(i\).

\textbf{Theorem} (\texttt{successive\allowbreak{}Ratio\allowbreak{}Bound.\allowbreak{}right\_\allowbreak{}prev}). For \(i\ge1\), interval \(i-1\) ends where interval \(i\) begins: \(t_{(i-1)+1} = t_i\).

\textbf{Theorem} (\texttt{successive\allowbreak{}Ratio\allowbreak{}Bound.\allowbreak{}sum\_\allowbreak{}prev\_\allowbreak{}le}). For nonnegative \(f\) on the intervals: \(\sum_{i\ge1}f(i-1)\le\sum_jf(j)\).

\textbf{Theorem} (\texttt{successive\allowbreak{}Ratio\allowbreak{}Bound.\allowbreak{}nonneg}). \(M_2\ge0\).

\textbf{Theorem} (\texttt{successive\allowbreak{}Ratio\allowbreak{}Bound.\allowbreak{}gap\_\allowbreak{}le}). If \(M_2<\infty\), then \(Δt^n_i\le M_2\,Δt^n_{i-1}\) for all \(n\ge1\) and \(i\ge1\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/SuccessiveRatioBound.lean}{WeakPathwiseIto/Main/SuccessiveRatioBound.lean}}\par\smallskip

\subsection{Theorem 5.2: the original authors' proof}\label{theorem-5.2-the-original-authors-proof}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~19, Theorem 5.2 (AI paraphrase)}

\textbf{Theorem 5.2 (Convergence of weighted occupation measures).} Fix \(1<p<\infty\), set \(r=\min(p,2)\), and assume \(\pi\) satisfies (16). For every finite-valued function \(h\in L^p_{\rm loc}(\mathbb R^d)\), one can find a polar set \(E_h\subset\mathbb R^d\) such that for all starting points \(x\notin E_h\), almost surely under \(\mathbb P_x\), \[\sup_{0\leq t\leq T}\left|\sum_{t_{i+1}^n\leq t}\int_{\mathbb R^d} h(z)L_B^{n,i}(z)\,dz-d\int_0^t h(B(s))\,ds\right|\longrightarrow 0.\tag{17}\] As a consequence, \[\|h\|_{W^0_{B,\pi}}=d\int_0^T|h(B(s))|\,ds<\infty.\tag{18}\] Moreover, on the same full-probability event (after enlarging \(E_h\) if needed), both right-endpoint sums converge uniformly in \(t\in[0,T]\): \begin{align*}
\sum_{t_{i+1}^n\leq t}\Delta t_i^n h(b_{i+1}^n)&\longrightarrow\int_0^t h(B(s))\,ds,\tag{19}\\
\sum_{t_{i+1}^n\leq t}|\Delta_i^n B|^2 h(b_{i+1}^n)&\longrightarrow d\int_0^t h(B(s))\,ds.\tag{20}\end{align*}
\end{sourcequote}

\texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}original} has exactly the statement of \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2} (eqs. (17)--(20)), but is proved by the \textbf{original authors' proof} of Ananova--Cont (v3, Appendix B): the martingale differences \texttt{D\_i(h)\ =\ Y\_i(h)\ -\ E\_x{[}Y\_i(h)\ \textbar{}\ 𝓕\_\{t\_i\}{]}}, the martingale moment inequality eq. (39) (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}eq\_\allowbreak{}39}), conditional Jensen and Borel--Cantelli (eq. (40), \texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}eq\_\allowbreak{}40}), and the conditional-mean domination with the martingale step for \texttt{V\_\allowbreak{}i(h)} (eq. (41), \texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}eq\_\allowbreak{}41}).

The density step (approximation by \texttt{h\_\allowbreak{}j\ ∈\ C\_\allowbreak{}c}) and the localization to \texttt{L\^{}p\_loc} are shared with the alternative proof (\texttt{appendix\_\allowbreak{}B.\allowbreak{}theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}41}), which takes eq. (41) as a hypothesis; \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}original} supplies it by the original route, so its proof does not use the alternative truncation argument (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41}).

\textbf{Alignment notes.} This is the \textbf{original authors' proof}: it follows v3 Appendix B step by step and so verifies the authors' argument, while the alternative proof verifies the statement independently. The statement is definitionally identical to \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2} (checked by \texttt{rfl}), and the proof uses none of the alternative proof's truncation lemmas. As in the shared reward argument (\texttt{appendix\_\allowbreak{}B.\allowbreak{}occ\allowbreak{}Reward}, \texttt{appendix\_\allowbreak{}B.\allowbreak{}Eq41Statement}, \texttt{appendix\_\allowbreak{}B.\allowbreak{}theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}of\_\allowbreak{}eq\_\allowbreak{}41}), the first interval reward integrates \(|h|\) (and \(h\) in eq. (17)) against the weighted density \(\mathcal L^{n,i}_B(z)=c_d(|z-B(t_i)|^{2-d}+|z-B(t_{i+1})|^{2-d})\,\mathbf 1_{Q_{n,i}}(z)\) in eq. (7), supported on the closed ball \(Q_{n,i}\) whose diameter is the Brownian increment from \(B(t_i)\) to \(B(t_{i+1})\) (and \(0\) when \(B(t_i)=B(t_{i+1})\)). Differences from the paper's text: eq. (39) is proved with the von Bahr--Esseen inequality (\(\mathbb E|\sum D_i|^r\le2\sum\mathbb E|D_i|^r\)) plus Doob's \(L^r\) inequality, constant \(2(r/(r-1))^r\), where the paper uses the discrete BDG inequality and \((\sum D_i^2)^{r/2}\le\sum|D_i|^r\) (Mathlib has neither; von Bahr--Esseen is shorter); the conditional Jensen step is realised as \(\|X-\mathbb E[X|\mathcal G]\|_r\le2\|X\|_r\); and the final density/localization step is shared with the alternative proof (continuous compactly supported \(h_j\), P\'{o}lya for uniformity in \(t\)).

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}original}). \textbf{Theorem 5.2} (convergence of weighted occupation measures; original authors' proof, Appendix B). Same hypotheses as Theorem 5.2: \(d\ge1\), \(T>0\), \(1<p<\infty\), partitions \((π_n)\) of \([0,T]\) with \(\sum_n|π_n|^{r-1}<\infty\), \(r=\min(p,2)\), and a finite-valued Borel \(h\in L^p_{loc}(ℝ^d)\). Then there is a polar set \(E=E_h\) such that for every \(x\) outside \(E\), \(\mathbb P_x\)-almost every Brownian path \(B\) satisfies (17) \(\sum_{t_{i+1}\le t}\int h(z)\,L^{n,i}_B(z)\,dz \to d\int_0^t h(B(s))\,ds\) uniformly in \(t\in[0,T]\), where \(L^{n,i}_B(z)=c_d(|z-B(t_i)|^{2-d}+|z-B(t_{i+1})|^{2-d})\,\mathbf 1_{Q_{n,i}}(z)\) is the weighted density in eq. (7) supported on the ball \(Q_{n,i}\) whose diameter is the Brownian increment from \(B(t_i)\) to \(B(t_{i+1})\) (set to \(0\) when \(B(t_i)=B(t_{i+1})\)); (18) \(s\mapsto h(B(s))\) is integrable on \([0,T]\) and \(\|h\|_{W^0_{B,\pi}} = d\int_0^T |h(B(s))|\,ds\); (19) \(\sum_{t_{i+1}\le t}(t_{i+1}-t_i)\,h(B(t_{i+1})) \to \int_0^t h(B(s))\,ds\) uniformly on \([0,T]\); and (20) \(\sum_{t_{i+1}\le t}|B(t_{i+1})-B(t_i)|^2\,h(B(t_{i+1})) \to d\int_0^t h(B(s))\,ds\) uniformly on \([0,T]\). Here eq. (41) is obtained for the same shared reward argument (integrating \(|h|\) against the ball-supported weighted density \(L^{n,i}_B\) of eq. (7)) by the paper's route: the martingale \(L^r\) moment bound (von Bahr--Esseen / Burkholder) for the fluctuations, eqs. (39)--(40), together with Doob's \(L^r\) maximal inequality.

\textbf{Theorem} (\texttt{theorem\_\allowbreak{}5\_\allowbreak{}2\_\allowbreak{}original\_\allowbreak{}eq\_\allowbreak{}theorem\_\allowbreak{}5\_\allowbreak{}2}). The statement proved by the original authors' route is literally the same proposition as Theorem 5.2.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Main/Theorem52Original.lean}{WeakPathwiseIto/Main/Theorem52Original.lean}}\par\smallskip

\clearpage
\section{Ananova--Cont Appendices A--C}\label{ananovacont-appendices-ac}

Appendices A--C of v3 (pp.~24--29): Brownian potentials and Gaussian estimates (eqs. (31)--(35), Lemmas A.1 and A.2), the proof of Theorem 5.2 (eqs. (36)--(41)), and endpoint estimates for Brownian paths (Lemma C.1). Appendix B is formalized along two routes: the alternative proof (truncation, \(L^2\) orthogonality and Borel--Cantelli; novelty in the literature unknown) and the original authors' proof (martingale \(L^r\) moments and Doob's \(L^r\) inequality).

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Appendix-a02e9efd0a.png}
\caption{Module dependencies within Ananova--Cont Appendices A--C}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Gaussian increments and independence of the past}\label{gaussian-increments-and-independence-of-the-past}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~26, Appendix B, Gaussian bounds and independence of increments (AI paraphrase)}

In the first case of (36), Jensen's inequality gives \[Y_i(h)^a\leq |\Delta_i^n B|^{2(a-1)}\int h(z)^a L_B^{n,i}(z)\,dz,\] and the estimate follows from Lemma A.2 together with the independence of the Brownian increment from \(\mathcal F_{t_i^n}\). In the remaining two cases, the Gaussian kernel inequalities \[|u|^{2a}p_\tau(u)\leq C\tau^a p_{2\tau}(u),\qquad p_\tau\leq C_d p_{2\tau}\] yield \[\mathbb E_x[Y_i(h)^a\mid\mathcal F_{t_i^n}]\leq C(\Delta t_i^n)^a P_{2\Delta t_i^n}(h^a)(b_i^n).\]
\end{sourcequote}

Infrastructure for the proof of Theorem 5.2 (both the alternative proof and the original authors' proof): under \texttt{\ensuremath{\mathbb{P}}\_\allowbreak{}x}, the increment \texttt{B(t)\ -\ B(s)} has law \texttt{p\_\{t-s\}(u)\ du} and is independent of \texttt{𝓕\_\allowbreak{}s}, so expectations of functions of an \texttt{𝓕\_\allowbreak{}s}-measurable variable and the increment factor through the Gaussian density (Fubini).

This replaces conditional expectations \texttt{E\_x{[}·\ \textbar{}\ 𝓕\_\{t\_i\}{]}} in Appendix B by explicit integrals against \texttt{p\_\{Δt\_i\}}.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}heat\allowbreak{}Kernel}). For each \(s\), the Gaussian density \(u\mapsto p_s(u)\) is Borel on \(ℝ^d\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}map\_\allowbreak{}to\allowbreak{}Lp\_\allowbreak{}pi\_\allowbreak{}gaussian\allowbreak{}Real}). The image of \(∏_i N(0, s)\) under \(v ↦ (v_1, …, v_d) ∈ ℝ^d\) is \(p_s(u) du\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}has\allowbreak{}Law\_\allowbreak{}increment\_\allowbreak{}heat\allowbreak{}Kernel}). Under \(\ensuremath{\mathbb{P}}_x\), for \(0 ≤ s < t ≤ T\), the increment \(B(t) - B(s)\) has law \(p_{t-s}(u) du\), i.e.~\(N(0, (t-s) I_d)\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}past\_\allowbreak{}increment}). Under \(\ensuremath{\mathbb{P}}_x\), for \(0 ≤ s < t ≤ T\), an \(𝓕_s\)-measurable \(Z\) and a measurable \(Φ ≥ 0\), \(E_x Φ(Z, B(t) - B(s)) = E_x ∫ p_{t-s}(u) Φ(Z, u) du\). This is the form in which the paper's conditional expectations \(E_x[\cdot  | 𝓕_{t_i^n}]\) are used.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBGaussian.lean}{WeakPathwiseIto/Appendix/AppendixBGaussian.lean}}\par\smallskip

\subsection{\texorpdfstring{The profile \(\nu\) (eq. (32))}{The profile \textbackslash nu (eq. (32))}}\label{the-profile-nu-eq.-32}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~24, Appendix A, eq. (32) (AI paraphrase)}

The radial potential profile \(\nu\) in (31) is defined by \[\nu(r)=\begin{cases}
1,&d=1,\\
1+\log^+(1/r),&d=2,\\
r^{2-d},&d\geq3.
\end{cases}\tag{32}\]
\end{sourcequote}

The kernel profile \texttt{ν} of eq. (32): \texttt{ν(r)\ =\ 1} for \texttt{d\ =\ 1}, \texttt{1\ +\ log⁺(1/\allowbreak{}r)} for \texttt{d\ =\ 2}, and \texttt{r\^{}\{2-d\}} for \texttt{d\ ≥\ 3}.

\textbf{Definition} (\texttt{potential\allowbreak{}Profile}). The kernel profile \(ν\) of eq. (32): \(ν(r) = 1\) for \(d = 1\), \(1 + \log ⁺(1/r)\) for \(d = 2\), and \(r^{2-d}\) for \(d ≥ 3\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/PotentialProfile.lean}{WeakPathwiseIto/Appendix/PotentialProfile.lean}}\par\smallskip

\subsection{The heat kernel and the bound (31)}\label{the-heat-kernel-and-the-bound-31}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~24, Appendix A, eq. (31) (AI paraphrase)}

Write \(p_s(z)=(2\pi s)^{-d/2}\exp(-|z|^2/(2s))\) (\(s>0\)) for the \(d\)-dimensional Brownian heat kernel and \(P_s\) for its Markov semigroup. For each horizon \(U>0\), \[\int_0^U p_s(z)\,ds\leq C_{d,U}\nu(|z|),\qquad z\ne0,\tag{31}\] with radial profile \[\nu(r)=\begin{cases}
1,&d=1,\\
1+\log^+(1/r),&d=2,\\
r^{2-d},&d\geq3.
\end{cases}\tag{32}\] This bound is obtained by integrating the Gaussian density in time (extending the upper limit to \(\infty\) when \(d\geq 3\)).
\end{sourcequote}

The Gaussian heat kernel \texttt{p\_s(x)\ :=\ (2πs)\^{}\{-d/2\}\ e\^{}\{-\textbar{}x\textbar{}\textsuperscript{2}/(2s)\}} (Appendix A).

\textbf{Definition} (\texttt{heat\allowbreak{}Kernel}). The Gaussian heat kernel \(p_s(x) := (2πs)^{-d/2} e^{-|x|^{2}/(2s)}\) (Appendix A).

\textbf{Theorem} (\texttt{heat\allowbreak{}Kernel.\allowbreak{}scaling}). For \(x\ne0\) and \(u>0\): \(p_{|x|^2u}(x) = |x|^{-d}\,(2πu)^{-d/2}e^{-1/(2u)}\).

\textbf{Theorem} (\texttt{heat\allowbreak{}Kernel.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}unit\allowbreak{}Kernel}). For \(d ≥ 3\), \(u ↦ (2πu)^{-d/2} e^{-1/(2u)}\) is integrable on \((0, ∞)\) (substitute \(v = 1/u\)).

\textbf{Theorem} (\texttt{heat\allowbreak{}Kernel.\allowbreak{}integral\_\allowbreak{}le\_\allowbreak{}potential\allowbreak{}Profile\_\allowbreak{}of\_\allowbreak{}two\_\allowbreak{}lt}). For \(d>2\) and every \(T\) there is \(C\) such that \(\int_0^Tp_s(x)\,ds\le C\,ν(|x|) = C|x|^{2-d}\) for all \(x\ne0\) (scaling \(s=|x|^2u\)).

\textbf{Theorem} (\texttt{heat\allowbreak{}Kernel.\allowbreak{}integral\_\allowbreak{}le\_\allowbreak{}potential\allowbreak{}Profile\_\allowbreak{}one}). \(∫_0^T p_s(x) ds ≤ C\), since \(p_s(x) ≤ (2πs)^{-1/2}\) and \(s^{-1/2}\) is integrable on \((0, T]\).

\textbf{Theorem} (\texttt{heat\allowbreak{}Kernel.\allowbreak{}le\_\allowbreak{}inv\_\allowbreak{}two\_\allowbreak{}mul\_\allowbreak{}add}). In dimension \(d=2\), for \(s>0\): \(p_s(x)\le π^{-1}/(2s+|x|^2)\), since \(e^{-y}\le1/(1+y)\).

\textbf{Theorem} (\texttt{heat\allowbreak{}Kernel.\allowbreak{}integral\_\allowbreak{}le\_\allowbreak{}potential\allowbreak{}Profile\_\allowbreak{}two}). In dimension \(2\), for every \(T\) there is \(C\) with \(\int_0^Tp_s(x)\,ds\le C\,ν(|x|)\) for \(x\ne0\), using \(\int_0^Tp_s(x)\,ds\le(2π)^{-1}\log(1+2T/|x|^2)\).

\textbf{Theorem} (\texttt{heat\allowbreak{}Kernel.\allowbreak{}integrable\allowbreak{}On\_\allowbreak{}Ioc}). For \(d ≥ 1\) and \(x ≠ 0\), \(s ↦ p_s(x)\) is integrable on \((0, T]\) (dominations from the proof of eq. (31)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/HeatKernel.lean}{WeakPathwiseIto/Appendix/HeatKernel.lean}}\par\smallskip

\subsection{Lemma A.2 (the Gaussian majorant (34))}\label{lemma-a.2-the-gaussian-majorant-34}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~25, Lemma A.2 (AI paraphrase)}

Given \(a,b\in\mathbb R^d\), let \(L_{a,b}\) denote the single-increment occupation density \(L_\omega^{n,i}\) of Section 4.1 with endpoints \(a\) and \(b\), which satisfies \(\int L_{a,b}(z)\,dz=|b-a|^2\).

\textbf{Lemma A.2.} Let \(R_\tau\sim N(0,\tau I_d)\) with \(\tau>0\), and let \(1\leq a\leq 2\). There is a constant \(C>0\), depending solely on \(a\) and \(d\), such that for all \(c\geq 16\) and Lebesgue-almost all \(z\in\mathbb R^d\), \[\mathbb E\big[|R_\tau|^{2(a-1)}L_{0,R_\tau}(z)\big]
\leq C\tau^{a-1}\int_0^{c\tau}p_s(z)\,ds.\tag{34}\]
\end{sourcequote}

For \texttt{R\_τ\ \textasciitilde{}\ N(0,\ τ\ I\_d)} and \texttt{1\ ≤\ a\ ≤\ 2} there is \texttt{C\ =\ C(a,\ d)} with \texttt{E{[}\textbar{}R\_τ\textbar{}\^{}\{2(a-1)\}\ L\_\{0,R\_τ\}(z){]}\ ≤\ C\ τ\^{}\{a-1\}\ ∫\_0\^{}\{cτ\}\ p\_s(z)\ ds} for \texttt{c\ ≥\ 16} and a.e. \texttt{z}.

The proof follows the paper's estimates without first scaling to \texttt{τ\ =\ 1}: on the support of \texttt{L\_\{0,u\}(z)} one has \texttt{\textbar{}z\textbar{}\ ≤\ \textbar{}u\textbar{}} and \texttt{\textbar{}z\ -\ u\textbar{}\ ≤\ \textbar{}u\textbar{}}; the polynomial weight is absorbed into the Gaussian, \texttt{\textbar{}u\textbar{}\^{}\{2β\}\ p\_τ(u)\ ≤\ 32\ τ\^{}β\ (2πτ)\^{}\{-d/2\}\ e\^{}\{-\textbar{}z\textbar{}\textsuperscript{2}/(8τ)\}\ e\^{}\{-\textbar{}u\textbar{}\textsuperscript{2}/(8τ)\}}; the resulting integrals are bounded by \texttt{C\ τ\^{}\{1-d/2\}\ e\^{}\{-\textbar{}z\textbar{}\textsuperscript{2}/(8τ)\}} (plus \texttt{\textbar{}z\textbar{}\^{}\{2-d\}\ e\^{}\{-\textbar{}z\textbar{}\textsuperscript{2}/(8τ)\}} when \texttt{d\ ≥\ 2}), and \texttt{∫\_0\^{}\{16τ\}\ p\_s(z)\ ds} is bounded below on \texttt{{[}8τ,\ 16τ{]}} and, near the origin, on \texttt{{[}\textbar{}z\textbar{}\textsuperscript{2},\ 2\textbar{}z\textbar{}\textsuperscript{2}{]}}. Monotonicity in \texttt{c} gives \texttt{c\ ≥\ 16}.

\textbf{Alignment notes.} Stated with lower Lebesgue integrals and the density \(p_\tau\) of \(N(0,\tau I_d)\). Route: the paper scales to \(\tau=1\); the Lean proof bounds \(|u|^{2b}p_\tau(u)\) on the support of \(L_{0,u}(z)\) directly and uses lower bounds of \(\int_0^{16\tau}p_s(z)\,ds\) on two time windows.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}occupation\allowbreak{}Constant\_\allowbreak{}nonneg}). The occupation constant is nonnegative: \(c_d\ge0\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}norm\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}mem}). On \(Q(0,u)\), \(|z| ≤ |u|\) and \(|z - u| ≤ |u|\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}piece\_\allowbreak{}zero\_\allowbreak{}le}). \(L_{0,u}(z)\) vanishes unless \(|z| ≤ |u|\) and \(|z - u| ≤ |u|\), where it is \(c_d (|z|^{2-d} + |z - u|^{2-d})\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}le}). For \(x ≥ 0\) and \(0 ≤ β ≤ 2\), \(x^{β} e^{-x/4} ≤ 32\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le}). For \(0 ≤ β ≤ 2\) and \(|u| ≥ r ≥ 0\), \(|u|^{2β} p_{τ}(u) ≤ 32 τ^{β} (2πτ)^{-d/2} e^{-r^{2}/(8τ)} e^{-|u|^{2}/(8τ)}\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}lintegral\_\allowbreak{}exp\_\allowbreak{}neg}). \(∫ e^{-|u|^{2}/(8τ)} du = (8πτ)^{d/2}\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}integral\_\allowbreak{}ball\_\allowbreak{}rpow}). For \(\ensuremath{\rho}>0\): \(\int_{B(0,\ensuremath{\rho})}|v|^{2-d}\,dv = \ensuremath{\rho}^2\int_{B(0,1)}|v|^{2-d}\,dv\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}exp\_\allowbreak{}le}). \(∫ |z - u|^{2-d} e^{-|u|^{2}/(8τ)} du ≤ τ (∫_{B(0,1)} |v|^{2-d} dv + (8π)^{d/2})\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}lower\_\allowbreak{}far}). \(τ (2πτ)^{-d/2} e^{-|z|^{2}/(16τ)} ≤ (16^{d/2}/8) ∫_0^{16τ} p_s(z) ds\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}lower\_\allowbreak{}near}). For \(0 < |z|\), \(2|z|^{2} ≤ 16τ\): \(|z|^{2-d} ≤ (4π)^{d/2} e^{1/2} ∫_0^{16τ} p_s(z) ds\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}aux\_\allowbreak{}mul}). If \(Y\le m\,I\) (in \([0,\infty]\)) and \(k\ge0\), then \(kY\le km\,I\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}w4}). \((2πτ)^{-d/2} (8πτ)^{d/2} = 4^{d/2}\).

\textbf{Theorem} (\texttt{lemma\_A\_2.lower\_far\textquotesingle{}}). For \(τ>0\) and \(z\inℝ^d\): \(τ(2πτ)^{-d/2}e^{-|z|^2/(8τ)}\le(16^{d/2}/8)\int_0^{16τ}p_s(z)\,ds\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}lower\_\allowbreak{}rpow}). \(|z|^{2-d} e^{-|z|^{2}/(8τ)} ≤ M ∫_0^{16τ} p_s(z) ds\).

\textbf{Definition} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}majorant}). For \(a\) and \(z,u\inℝ^d\), the explicit Borel function \(M_a(z,u)\) used to dominate \(|u|^{2(a-1)}L_{0,u}(z)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}le\_\allowbreak{}majorant}). For all \(a\), \(u\), \(z\): \(|u|^{2(a-1)}L_{0,u}(z)\le M_a(z,u)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}measurable\_\allowbreak{}majorant}). For fixed \(a\) and \(z\), \(u\mapsto M_a(z,u)\) is Borel.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}heat\_\allowbreak{}majorant\_\allowbreak{}le}). For \(1\le a\le2\), \(τ>0\) and \(z,u\): \(p_{τ}(u)\,M_a(z,u)\le c_d\cdot32\,τ^{a-1}(2πτ)^{-d/2}e^{-|z|^2/(8τ)}\,(|z|^{2-d}+|z-u|^{2-d})\,e^{-|u|^2/(8τ)}\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}det\_\allowbreak{}two}). For \(d\ge2\) and \(1\le a\le2\) there is \(C\ge0\) such that for all \(τ>0\) and \(z\ne0\): \(\int p_{τ}(u)\,M_a(z,u)\,du\le Cτ^{a-1}\int_0^{16τ}p_s(z)\,ds\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}heat\_\allowbreak{}majorant\_\allowbreak{}le\_\allowbreak{}one}). In dimension one, for \(1\le a\le2\), \(τ>0\): \(p_{τ}(u)\,M_a(z,u)\le3c_1\cdot32\,τ^{a-1/2}(2πτ)^{-1/2}e^{-|z|^2/(8τ)}e^{-|u|^2/(8τ)}\), the support condition \(|z|+|z-u|\le3|u|\) being absorbed into the polynomial weight.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2.\allowbreak{}det\_\allowbreak{}one}). In dimension one, for \(1\le a\le2\) there is \(C\ge0\) such that for all \(τ>0\) and \(z\): \(\int p_{τ}(u)\,M_a(z,u)\,du\le Cτ^{a-1}\int_0^{16τ}p_s(z)\,ds\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}2}). \textbf{Lemma A.2} (eq. (34)). Let \(1 ≤ a ≤ 2\). There is a constant \(C > 0\) depending only on \(a\) and \(d\) such that for every \(τ > 0\) and every \(R_{τ} ~ N(0, τ I_d)\) (law with density \(p_{τ}\)), every \(c ≥ 16\) and almost every \(z\), \(E[|R_{τ}|^{2(a-1)} L_{0,R_{τ}}(z)] ≤ C τ^{a-1} ∫_0^{cτ} p_s(z) ds\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/LemmaA2.lean}{WeakPathwiseIto/Appendix/LemmaA2.lean}}

\subsection{One-step moment bounds (eq. (36))}\label{one-step-moment-bounds-eq.-36}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~26, Appendix B, eqs. (36)--(37) (AI paraphrase)}

A unified argument establishes (17), (19), and (20). Begin with a nonnegative \(h\in L^r(\mathbb R^d)\) and, omitting \(n\) from the index notation, let \(Y_i(h)\) denote any of the three nonnegative increment terms \[Y_i(h)=\int h(z)L_B^{n,i}(z)\,dz,\quad
\Delta t_i^n h(b_{i+1}^n),\quad\text{or}\quad
|\Delta_i^n B|^2 h(b_{i+1}^n),\tag{36}\] with \((\mathcal F_t)\) the Brownian filtration. For both \(a=1\) and \(a=r\), there are constants \(C>0\) and \(c\geq 16\), independent of \(n\) and \(i\), satisfying \[\mathbb E_x[Y_i(h)^a\mid\mathcal F_{t_i^n}]
\leq C(\Delta t_i^n)^{a-1}\int_0^{c\Delta t_i^n} P_s(h^a)(b_i^n)\,ds.\tag{37}\] For the occupation-density term, Jensen's inequality gives \[Y_i(h)^a\leq |\Delta_i^n B|^{2(a-1)}\int h(z)^a L_B^{n,i}(z)\,dz,\] and Lemma A.2 plus independence of Brownian increments yield (37). For the two right-endpoint terms, the Gaussian estimates \[|u|^{2a}p_\tau(u)\leq C\tau^a p_{2\tau}(u),\qquad p_\tau\leq C_d p_{2\tau}\] produce \[\mathbb E_x[Y_i(h)^a\mid\mathcal F_{t_i^n}]\leq C(\Delta t_i^n)^a P_{2\Delta t_i^n}(h^a)(b_i^n).\] Combining this with the time-averaged Gaussian bound \[\tau p_{2\tau}(z)\leq C_d\int_{2\tau}^{4\tau}p_s(z)\,ds\] establishes (37) upon enlarging \(c\) if needed.
\end{sourcequote}

For each of the three rewards \texttt{Y\_\allowbreak{}i(h)} of eq. (35) of Appendix B (the weighted occupation integral, \texttt{Δt\_i\ h(b\_\{i+1\})} and \texttt{\textbar{}Δ\_i\ B\textbar{}\^{}2\ h(b\_\{i+1\})}), the Gaussian average over the increment is bounded by \texttt{C\ τ\^{}\{a-1\}\ ∫\_0\^{}\{cτ\}\ P\_s(h\^{}a)(y)\ ds} (eq. (36), with \texttt{c\ =\ 16}), uniformly in the starting point \texttt{y}.

With \texttt{lintegral\_\allowbreak{}past\_\allowbreak{}increment} these give the paper's conditional bound \texttt{E\_x{[}Y\_i(h)\^{}a\ \textbar{}\ 𝓕\_\{t\_i\}{]}\ ≤\ C\ (Δt\_i)\^{}\{a-1\}\ ∫\_0\^{}\{cΔt\_i\}\ P\_s(h\^{}a)(b\_i)\ ds}.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}uncurry}). The heat kernel \((s, u) ↦ p_s(u)\) is jointly Borel.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}heat\_\allowbreak{}translate}). Tonelli and translation, \(∫ (∫_I p_s(u) ds) g(y + u) du = ∫_I P_s g(y) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}nonneg}). For \(s\ge0\) and \(u\inℝ^d\), \(p_s(u)\ge0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}time}). For \(0 ≤ β ≤ 2\), \(|u|^{2β} p_{τ}(u) ≤ C τ^{β-1} ∫_0^{16τ} p_s(u) ds\) with \(C = 32 \cdot  16^{d/2} / 8\) (the paper's \(|u|^{2a} p_{τ} ≤ C τ^a p_{2τ}\) and \(τ p_{2τ} ≤ C ∫_{2τ}^{4τ} p_s ds\), combined).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}time\allowbreak{}Reward\_\allowbreak{}le}). For \(h ≥ 0\) Borel and \(a ≥ 0\), \(∫ p_{τ}(u) (τ h(y + u))^a du ≤ C τ^{a-1} ∫_0^{16τ} P_s(h^a)(y) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}qv\allowbreak{}Reward\_\allowbreak{}le}). For \(h ≥ 0\) Borel and \(0 ≤ a ≤ 2\), \(∫ p_{τ}(u) (|u|^2 h(y + u))^a du ≤ C τ^{a-1} ∫_0^{16τ} P_s(h^a)(y) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}piece}). For \(a,b\inℝ^d\), the single-increment weighted density \(\ensuremath{\mathcal{L}}_{a,b}\) in eq. (7) (supported on the ball with diameter \([a,b]\)) is Borel.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}piece\_\allowbreak{}zero\_\allowbreak{}uncurry}). The map \((u,w)\mapsto\ensuremath{\mathcal{L}}_{0,u}(w)\) is jointly Borel on \(ℝ^d\timesℝ^d\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}piece\_\allowbreak{}add}). Translation invariance \(\ensuremath{\mathcal{L}}_{y, y+u}(y + w) = \ensuremath{\mathcal{L}}_{0,u}(w)\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}mul\_\allowbreak{}piece\_\allowbreak{}rpow\_\allowbreak{}le}). For \(a\ge1\), Borel \(g\ge0\) and \(x,y\inℝ^d\): \(\left(\int g\,\ensuremath{\mathcal{L}}_{x,y}\right)^a \le |y-x|^{2(a-1)}\int g^a\,\ensuremath{\mathcal{L}}_{x,y}\), by Jensen's inequality, since \(\int\ensuremath{\mathcal{L}}_{x,y} = |y-x|^2\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}occupation\allowbreak{}Reward\_\allowbreak{}le}). For \(1 ≤ a ≤ 2\) there is \(C > 0\) (depending only on \(a, d\)) such that for every \(τ > 0\), Borel \(h ≥ 0\) and \(y\), \(∫ p_{τ}(u) (∫ h \ensuremath{\mathcal{L}}_{y,y+u})^a du ≤ C τ^{a-1} ∫_0^{16τ} P_s(h^a)(y) ds\). As in the paper: Jensen, then Lemma A.2 for \(R_{τ} ∼ N(0, τ I_d)\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBMoments.lean}{WeakPathwiseIto/Appendix/AppendixBMoments.lean}}\par\smallskip

\subsection{Summed moment bounds (eqs. (37)--(38))}\label{summed-moment-bounds-eqs.-3738}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~26, Appendix B, eq. (38) (AI paraphrase)}

Taking expectations and summing (37) with \(a=r\) over \(i\) yields \begin{align*}
\sum_i\mathbb E_x[Y_i(h)^r]
&\leq C|\pi_n|^{r-1}\sum_i\int_0^{c\Delta t_i^n}P_{t_i^n+s}(h^r)(x)\,ds\\
&\leq C|\pi_n|^{r-1}\int_0^{cT}P_s(h^r)(x)\,ds.\tag{38}\end{align*} Here the second step substitutes \(s=cu\), bounds \(p_{t_i^n+cu}\leq c^{d/2}p_{c(t_i^n+u)}\) for \(0<u\leq\Delta t_i^n\), and sums over the disjoint partition intervals \([t_i^n,t_{i+1}^n]\). By Lemma A.1, the resulting potential integral is finite for every \(x\) outside a polar set.
\end{sourcequote}

Summing the one-step bounds of eq. (36) over a partition: the Markov property in expectation (\texttt{lintegral\_\allowbreak{}B\_\allowbreak{}heat\allowbreak{}Time}), the kernel comparison \texttt{p\_σ\ ≤\ K\^{}\{d/2\}\ p\_\ensuremath{\rho}} (\texttt{σ\ ≤\ \ensuremath{\rho}\ ≤\ Kσ}) and disjointness of the intervals \texttt{(16\ t\_i,\ 16\ t\_\{i+1\}{]}} give \texttt{∑\_i\ E\_x\ Φ\_\{Δt\_i\}(b\_i,\ Δ\_i\ B)\ ≤\ C\ \textbar{}π\textbar{}\^{}\{a-1\}\ ∫\_0\^{}\{16T\}\ P\_s\ g(x)\ ds} (eq. (38), with \texttt{c\ =\ 16}). The paper substitutes \texttt{s\ =\ cu} and compares \texttt{p\_\{t\_i\ +\ cu\}} with \texttt{p\_\{c(t\_i+u)\}}; here \texttt{p\_\{t\_i+s\}} is compared with \texttt{p\_\{16\ t\_i\ +\ s\}} directly, which avoids the change of variables.

\textbf{Alignment notes.} Route: the paper substitutes \(s=cu\) and compares \(p_{t_i+cu}\) with \(p_{c(t_i+u)}\); the Lean proof compares \(p_{t_i+s}\) with \(p_{16t_i+s}\) and uses disjointness of the intervals \((16t_i,16t_{i+1}]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}uncurry}). \((s, y) ↦ P_s g(y)\) is jointly Borel.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}B\_\allowbreak{}heat\allowbreak{}Time}). Markov property in expectation, for \(0 ≤ t ≤ T\): \(E_x ∫_{(0,c]} P_s g(B(t)) ds = ∫_{(0,c]} P_{t+s} g(x) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le}). For \(0 < σ ≤ \ensuremath{\rho} ≤ K σ\), \(p_{σ} ≤ K^{d/2} p_{\ensuremath{\rho}}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le}). For \(0 < σ ≤ \ensuremath{\rho} ≤ K σ\), \(P_{σ} g ≤ K^{d/2} P_{\ensuremath{\rho}} g\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}Ioc\_\allowbreak{}add}). For \(f:ℝ\to[0,\infty]\) and \(a,L\inℝ\): \(\int_{(0,L]}f(a+s)\,ds = \int_{(a,a+L]}f(r)\,dr\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}sum\_\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}heat\_\allowbreak{}le}). For a partition \(π\) of \([0, T]\), \(∑_i ∫_0^{16Δt_i} P_{t_i + s} g(x) ds ≤ 16^{d/2} ∫_0^{16T} P_s g(x) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}sum\_\allowbreak{}lintegral\_\allowbreak{}reward\_\allowbreak{}le}). If a one-step reward \(Φ_{τ}(y, u)\) obeys the eq.-(36)-shaped bound \(∫ p_{τ}(u) Φ_{τ}(y, u) du ≤ C τ^{a-1} ∫_0^{16τ} P_s g(y) ds\) (\(a ≥ 1\)), then \(∑_i E_x Φ_{Δt_i}(b_i, Δ_i B) ≤ 16^{d/2} C |π|^{a-1} ∫_0^{16T} P_s g(x) ds\). With \(Φ = Y^a\), \(g = h^a\) this is eq. (37) summed, i.e.~eq. (38).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBSums.lean}{WeakPathwiseIto/Appendix/AppendixBSums.lean}}\par\smallskip

\subsection{Brownian quadratic variation under summable meshes}\label{brownian-quadratic-variation-under-summable-meshes}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~26, Appendix B, first paragraph (AI paraphrase)}

Under \(\mathbb P_x\), for every starting point \(x\in\mathbb R^d\), Brownian motion satisfies \([B]_\pi(t)=t I_d\) almost surely. To see this, fix coordinates \(j,k\) and observe that for each \(n\) the increments \[\Delta_i^n B^j\Delta_i^n B^k-\delta_{jk}\Delta t_i^n\] (with \(\delta_{jk}\) the Kronecker symbol) are independent, mean-zero random variables whose summed variances are bounded by \(C_d T|\pi_n|\). Applying Doob's \(L^2\) maximal inequality together with Borel--Cantelli and \(\sum_n|\pi_n|<\infty\) shows that the partial sums vanish uniformly over the partition nodes; since \(|\pi_n|\to 0\), the quadratic variation identity holds uniformly for \(t\in[0,T]\) when the sums run over the partition intervals completed by time \(t\).
\end{sourcequote}

v3, Section 5.2: if \texttt{∑\_n\ \textbar{}π\_n\textbar{}\ \textless{}\ ∞}, then for every starting point the Brownian path lies in \texttt{Q\^{}π({[}0,T{]};\ ℝ\^{}d)} and has quadratic variation \texttt{{[}B{]}\_π(t)\ =\ t\ I\_d}, almost surely.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}tsum\_\allowbreak{}lintegral\_\allowbreak{}lt\_\allowbreak{}top}). If \(∑_n E X_n < ∞\) for nonnegative \(X_n\), then \(∑_n X_n < ∞\) almost surely, hence \(X_n → 0\) almost surely.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}pow\_\allowbreak{}four\_\allowbreak{}gaussian\allowbreak{}Real}). \(∫ x^{4} dN(0, v) = 3 v^{2}\) (the fourth derivative at \(0\) of the moment generating function \(\exp (v t^{2} / 2)\)).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}sq\_\allowbreak{}sub\_\allowbreak{}sq\_\allowbreak{}gaussian\allowbreak{}Real}). \(∫ (x^{2} - v)^{2} dN(0, v) = 2 v^{2}\) (from \(E x^{2} = v\), \(E x^{4} = 3 v^{2}\)).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}has\allowbreak{}Law\_\allowbreak{}inner\_\allowbreak{}increment}). Under \(\ensuremath{\mathbb{P}}_x\), for \(0 ≤ s < t ≤ T\), \(⟨B(t) - B(s), a⟩ ∼ N(0, |a|^{2} (t - s))\) (Lemma A.1's \((t - s)^{-1/2}(B(t) - B(s)) ∼ N(0, I_d)\) and the image of the standard Gaussian under \(⟨\cdot , a⟩\)).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}sum\_\allowbreak{}sq\_\allowbreak{}gap\_\allowbreak{}le}). \(∑_{t_{i+1} ≤ t} Δt_i^{2} ≤ |π| T\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}discrete\allowbreak{}QV\_\allowbreak{}sub\_\allowbreak{}sq\_\allowbreak{}le}). For a fixed direction \(a\) and \(t ∈ [0, T]\), \(E |∑_{t_{i+1} ≤ t} ⟨ΔB, a⟩^{2} - |a|^{2} ∑_{t_{i+1} ≤ t} Δt|^{2} = 2|a|^{4} ∑ Δt^{2} ≤ 2|a|^{4} T |π|\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}sum\_\allowbreak{}telescope}). \(∑_i (φ(t_{i+1}) - φ(t_i)) = φ(T) - φ(0)\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}sum\_\allowbreak{}cells\_\allowbreak{}sub\_\allowbreak{}le}). The cells of \(π\) ending by \(t\) cover \([0, t]\) up to one cell, \(|∑_{t_{i+1} ≤ t} Δt - t| ≤ |π|\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\_\allowbreak{}forall\_\allowbreak{}of\_\allowbreak{}rat}). Monotone functions converging at the rationals of \([0, T]\) and at \(T\) to a continuous limit converge at every \(t ∈ [0, T]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}monotone\_\allowbreak{}discrete\allowbreak{}QV}). For a partition \(π\) and a real path \(x\), \(t\mapsto\sum_{t_{i+1}\le t}(x(t_{i+1})-x(t_i))^2\) is nondecreasing.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}discrete\allowbreak{}QV\_\allowbreak{}inner\_\allowbreak{}at}). For \(∑_n |π_n| < ∞\) and \(t ∈ [0, T]\), almost surely \(∑_{t_{i+1} ≤ t} ⟨ΔB, a⟩^{2} → |a|^{2} t\) (Borel--Cantelli from the variance bound, and the cells ending by \(t\) sum to \(t\) up to \(|π_n|\)).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}discrete\allowbreak{}QV\_\allowbreak{}inner}). With \(∑_n |π_n| < ∞\), almost surely \(∑_{t_{i+1} ≤ t} ⟨ΔB, a⟩^{2} → |a|^{2} t\) for every \(t ∈ [0, T]\) (Borel--Cantelli via the variance bound, then all \(t\) by monotonicity).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}norm\_\allowbreak{}basis\allowbreak{}Vec\_\allowbreak{}add\_\allowbreak{}sq}). For \(i,j<d\): \(|e_i+e_j|^2 = 2 + 2δ_{ij}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}has\allowbreak{}Quadratic\allowbreak{}Variation}). If \(∑_n |π_n| < ∞\), then for every starting point \(x\), almost surely \(B ∈ Q^{π}([0,T]; ℝ^d)\) with \([B]_{π}(t) = t I_d\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/BrownianQuadraticVariation.lean}{WeakPathwiseIto/Appendix/BrownianQuadraticVariation.lean}}

\subsection{Alternative proof: the fluctuation step (in place of (39)--(40))}\label{alternative-proof-the-fluctuation-step-in-place-of-3940}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, eqs. (39)--(40), replaced in the alternative proof (AI paraphrase)}

Set \(D_i(h):=Y_i(h)-\mathbb E_x[Y_i(h)\mid\mathcal F_{t_i^n}]\), which forms a martingale difference sequence. Whenever \(1<r\leq 2\), the discrete martingale moment bound gives \[\mathbb E_x\max_{k\leq m(n)}\left|\sum_{i<k}D_i(h)\right|^r
\leq C_r\sum_i\mathbb E_x|D_i(h)|^r,\tag{39}\] a consequence of the discrete Burkholder--Davis--Gundy inequality combined with \((\sum_i |D_i|^2)^{r/2}\leq\sum_i|D_i|^r\). Conditional Jensen bounds the right-hand side by a constant multiple of (38). Applying the mesh summability condition (16) and Borel--Cantelli therefore implies \[\max_{k\leq m(n)}\left|\sum_{i<k}D_i(h)\right|\longrightarrow0\tag{40}\] almost surely for every starting point \(x\) outside a polar set.
\end{sourcequote}

\textbf{Alternative proof} step of Theorem 5.2 replacing eqs. (39)-(40): instead of the discrete martingale moment inequality of the paper, the interval rewards \texttt{Y\_\allowbreak{}i} are truncated at level \texttt{1}.

The truncated rewards minus their means given \texttt{𝓕\_\{t\_i\}} (computed explicitly against the Gaussian increment law) are orthogonal in \texttt{L\textsuperscript{2}}, with second moments bounded by \texttt{E\ Y\_i\^{}r} (\texttt{1\ ≤\ r\ ≤\ 2}), and the part of \texttt{Y\_\allowbreak{}i} above the truncation level has expectation bounded by \texttt{E\ Y\_i\^{}r} as well. Summability of \texttt{∑\_n\ ∑\_i\ E\ Y\_i\^{}r} (eq. (38) + eq. (16)) and Borel--Cantelli (Tonelli) then give the almost sure vanishing of the fluctuations, for any selection of intervals (e.g.~\texttt{t\_\{i+1\}\ ≤\ t}).

\textbf{Alignment notes.} Alternative proof only. Replaces eqs. (39)--(40): with \(Y^1=\min(Y,1)\) the centred truncated rewards are orthogonal in \(L^2\), \(\mathbb E D_i^2\le\mathbb EY_i^r\) and \(\mathbb E\sum(Y_i-Y_i^1)\le\sum\mathbb EY_i^r\), so the error is summable by eq. (16) and vanishes a.s. by Tonelli and Borel--Cantelli.

\textbf{Abbreviation} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}inc\allowbreak{}Law}). The law \(p_{τ}(u) du = N(0, τ I_d)\) of a Brownian increment over a time step \(τ\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}is\allowbreak{}Probability\allowbreak{}Measure\_\allowbreak{}inc\allowbreak{}Law}). \(p_{τ}(u) du\) is a probability measure for \(τ > 0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}past\_\allowbreak{}increment}). Under \(\ensuremath{\mathbb{P}}_x\), for \(0 ≤ s < t ≤ T\), an \(𝓕_s\)-measurable \(Z\) and a bounded measurable real \(g\), \(E_x g(Z, B(t) - B(s)) = E_x ∫ g(Z, u) p_{t-s}(u) du\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}trunc\allowbreak{}Reward}). The reward truncated at level one, as a real number: \(\min (Φ_{τ}(y, u), 1)\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}reward}). The interval reward \(Y_i = Φ_{Δt_i}(b_i, Δ_i B)\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}trunc\allowbreak{}Mean}). The conditional mean of the truncated reward given \(𝓕_{t_i}\), computed against the increment law: \(m_i = ∫ \min (Φ_{Δt_i}(b_i, u), 1) p_{Δt_i}(u) du\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}fluct}). The truncated fluctuation \(D_i = \min (Y_i, 1) - m_i\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}trunc\allowbreak{}Reward\_\allowbreak{}nonneg}). The truncated reward is nonnegative: \(\min(Φ_{τ}(y,u),1)\ge0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}trunc\allowbreak{}Reward\_\allowbreak{}le\_\allowbreak{}one}). The truncated reward is at most one: \(\min(Φ_{τ}(y,u),1)\le1\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}trunc\allowbreak{}Reward}). If every \(Φ_{τ}\) is measurable, the truncated reward \((y,u)\mapsto\min(Φ_{τ}(y,u),1)\) is measurable for each \(τ\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}trunc\allowbreak{}Mean\_\allowbreak{}nonneg}). The conditional mean of the truncated reward is nonnegative: \(m_i\ge0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}trunc\allowbreak{}Mean\_\allowbreak{}le\_\allowbreak{}one}). The conditional mean of the truncated reward is at most one: \(m_i\le1\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}fluct\_\allowbreak{}le\_\allowbreak{}one}). The truncated fluctuation is bounded: \(|D_i| = |\min(Y_i,1)-m_i|\le1\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}trunc\allowbreak{}Mean\_\allowbreak{}natural\allowbreak{}Sigma}). If \(Φ\) is measurable and \(t_i\le u\), then \(m_i\) is \(𝓕_u\)-measurable (in particular \(𝓕_{t_i}\)-measurable).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}fluct\_\allowbreak{}natural\allowbreak{}Sigma}). If \(Φ\) is measurable and \(t_{i+1}\le u\), then \(D_i\) is \(𝓕_u\)-measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}fluct}). If \(Φ\) is measurable, the truncated fluctuation \(D_i\) is measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}trunc\allowbreak{}Reward\_\allowbreak{}mem}). The conditional mean of the truncated reward lies in \([0, 1]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}fluct\_\allowbreak{}mul\_\allowbreak{}fluct}). For \(i < j\) the truncated fluctuations are orthogonal, \(E_x[D_i D_j] = 0\) (independence of \(Δ_j B\) from \(𝓕_{t_j}\)).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}sq\_\allowbreak{}sum\_\allowbreak{}fluct}). For any set \(S\) of intervals, \(E_x (∑_{i ∈ S} D_i)^2 = ∑_{i ∈ S} E_x D_i^2\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}sq\_\allowbreak{}integral\_\allowbreak{}trunc\allowbreak{}Reward\_\allowbreak{}le}). \((∫ f p_{τ})^2 ≤ ∫ f^2 p_{τ}\) for the truncated reward.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}fluct\_\allowbreak{}sq\_\allowbreak{}le}). If \(Φ\) is measurable, then for every starting point \(x\), \(E_x D_i^2 \le 2\,E_x\min(Y_i,1)^2\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}min\_\allowbreak{}one\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}rpow}). For \(1\le r\le2\) and \(y\in[0,\infty]\): \(\min(y,1)^2\le y^r\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}sub\_\allowbreak{}min\_\allowbreak{}one\_\allowbreak{}le\_\allowbreak{}rpow}). For \(r\ge1\) and \(y\in[0,\infty]\): \(y-\min(y,1)\le y^r\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}reward}). If \(Φ\) is measurable, the interval reward \(Y_i = Φ_{Δt_i}(b_i,Δ_iB)\) is a measurable function of the path.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}reward\_\allowbreak{}sub\_\allowbreak{}trunc\allowbreak{}Mean}). Let \(1 ≤ r ≤ 2\) and suppose \(∑_n ∑_i E_x Y_i^r < ∞\) (this is eq. (38) combined with eq. (16)). Then for every choice of sets \(S_n\) of intervals, almost surely \(∑_{i ∈ S_n} Y_i - ∑_{i ∈ S_n} m_i → 0\), where \(m_i = E_x[\min (Y_i, 1) | 𝓕_{t_i}]\) is computed against the Gaussian increment law. No martingale moment inequality is used: the truncated fluctuations are orthogonal in \(L^{2}\) and the excess \(Y_i - \min (Y_i, 1) ≤ Y_i^r\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBFluctuation.lean}{WeakPathwiseIto/Appendix/AppendixBFluctuation.lean}}

\subsection{Alternative proof: time integrals along the partition}\label{alternative-proof-time-integrals-along-the-partition}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, the conditional means toward eq. (41) (AI paraphrase)}

Evaluating (37) at \(a=1\), substituting \(s=cu\), and invoking (35) yields the conditional-expectation bound \begin{align*}
\mathbb E_x[Y_i(h)\mid\mathcal F_{t_i^n}]
&\leq C\int_0^{\Delta t_i^n}P_u(Mh)(b_i^n)\,du\\
&= C\mathbb E_x[V_i(h)\mid\mathcal F_{t_i^n}],
\end{align*} with \(V_i(h):=\int_{t_i^n}^{t_{i+1}^n}Mh(B(s))\,ds\).
\end{sourcequote}

For a Borel \texttt{G\ ≥\ 0} let \texttt{V\_i(G)\ =\ ∫\_\{t\_i\}\^{}\{t\_\{i+1\}\}\ G(B(s))\ ds} and \texttt{k\_i(G)\ =\ ∫\_0\^{}\{Δt\_i\}\ P\_u\ G(b\_i)\ du}.

The paper uses \texttt{k\_i\ =\ E\_x{[}V\_i\ \textbar{}\ 𝓕\_\{t\_i\}{]}}; here this is the explicit identity \texttt{E\_x{[}Z\ V\_i{]}\ =\ E\_x{[}Z\ k\_i{]}} for \texttt{𝓕\_\{t\_i\}}-measurable \texttt{Z\ ≥\ 0} (Tonelli plus independence of one increment at each time \texttt{t\_\allowbreak{}i\ +\ u}). It is the input of the comparison \texttt{∑\_i\ k\_i(G)(b\_i)\ →\ ∫\_0\^{}T\ G(B(s))\ ds} used in the alternative proof of eq. (41).

\textbf{Alignment notes.} Alternative proof only. The paper's \(k_i=\mathbb E_x[V_i|\mathcal F_{t_i}]\) is replaced by the explicit kernel integral, and the martingale step for \(V_i(Mh)\) by truncation at \(K_n=|\pi_n|^{-1}\) (\(L^2\) for the bounded part, a first-moment bound for the rest).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}mul\_\allowbreak{}add}). Translation form of the heat semigroup, \(∫ p_u(v) G(y + v) dv = P_u G(y)\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}time\allowbreak{}Integral}). The time integral \(V_i(G) = ∫_{t_i}^{t_{i+1}} G(B(s)) ds\) over the \(i\)-th interval.

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Mean}). The conditional mean, given \(\mathcal F_{t_i}\), of the time integral \(V_i(G) = \int_{t_i}^{t_{i+1}} G(B(s))\,ds\): \(k_i(G) = \int_0^{\Delta t_i} P_u G(B(t_i))\,du\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}mul\_\allowbreak{}time\allowbreak{}Integral}). For \(0 ≤ s\), \(τ > 0\), \(s + τ ≤ T\), an \(𝓕_s\)-measurable \(Z ≥ 0\) and Borel \(G ≥ 0\), \(E_x[Z ∫_s^{s+τ} G(B(r)) dr] = E_x[Z ∫_0^{τ} P_u G(B(s)) du]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}mul\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}eq}). For a starting point \(x\), a partition \(π\), \(i<m\), an \(𝓕_{t_i}\)-measurable \(Z\ge0\) and Borel \(G\ge0\): \(E_x[Z\,V_i(G)] = E_x[Z\,k_i(G)]\), i.e.~\(k_i(G)\) is the conditional mean of \(V_i(G)\) given \(𝓕_{t_i}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}sum\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}le}). The intervals of a partition are disjoint subsets of \((0, T]\), so \(∑_i V_i(G) ≤ ∫_0^T G(B(s)) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}eq}). For \(T\ge0\) and Borel \(g\ge0\): \(E_x\int_0^T g(B(s))\,ds = \int_0^T P_sg(x)\,ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tsub\_\allowbreak{}le\_\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}rpow}). For \(0<K<\infty\), \(r\ge1\) and \(y\in[0,\infty]\): \((y-K)^+ \le K^{1-r}y^r\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}tsub}). For levels \(K_n ∈ (0, ∞)\) with \(∑_n K_n^{1-r} < ∞\) and \(∫_0^T P_s(G^r)(x) ds < ∞\), almost surely \(∑_i k_i((G - K_n)^+) → 0\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBDomination.lean}{WeakPathwiseIto/Appendix/AppendixBDomination.lean}}\par\smallskip

\subsection{Alternative proof: fluctuation of time integrals}\label{alternative-proof-fluctuation-of-time-integrals}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, fluctuation of the time integrals (AI paraphrase)}

By the Hardy--Littlewood maximal theorem, \(Mh\in L^r(\mathbb R^d)\), so Lemma A.1 applied to \((Mh)^r\) ensures \[\mathbb E_x\int_0^T (Mh)^r(B(s))\,ds<\infty\] outside a polar set of starting points. Jensen's inequality then gives \[\sum_i\mathbb E_x[V_i(h)^r]\leq|\pi_n|^{r-1}\mathbb E_x\int_0^T(Mh)^r(B(s))\,ds.\] Invoking (39) and Borel--Cantelli for the martingale differences of \(V_i(h)\) yields \(\sum_i(\mathbb E_x[V_i(h)\mid\mathcal F_{t_i^n}]-V_i(h))\to 0\) almost surely.
\end{sourcequote}

For a Borel \texttt{G} with \texttt{0\ ≤\ G\ ≤\ K} the differences \texttt{D\_\allowbreak{}i\ =\ k\_\allowbreak{}i(G)\ -\ V\_\allowbreak{}i(G)} of the conditional means \texttt{k\_i(G)\ =\ ∫\_0\^{}\{Δt\_i\}\ P\_u\ G(b\_i)\ du} and the time integrals \texttt{V\_i(G)\ =\ ∫\_\{t\_i\}\^{}\{t\_\{i+1\}\}\ G(B(s))\ ds} are orthogonal in \texttt{L\textsuperscript{2}(P\_\allowbreak{}x)}, with \texttt{E\ D\_\allowbreak{}i\textsuperscript{2}\ ≤\ E\ V\_\allowbreak{}i\textsuperscript{2}}.

The paper (before eq. (41)) treats the martingale \texttt{∑\_\allowbreak{}i\ (V\_\allowbreak{}i\ -\ k\_\allowbreak{}i)} with a martingale moment inequality; here, after truncating \texttt{G} at level \texttt{K\_n\ =\ \textbar{}π\_n\textbar{}\^{}\{-1\}}, plain \texttt{L\textsuperscript{2}} orthogonality, Cauchy--Schwarz and Borel--Cantelli suffice.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}natural\allowbreak{}Sigma}). \(V_i(G)\) is \(𝓕_{t_{i+1}}\)-measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}time\allowbreak{}Integral}). \(V_i(G)\) is measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}natural\allowbreak{}Sigma}). \(k_i(G)\) is \(𝓕_u\)-measurable for \(u ≥ t_i\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}heat\allowbreak{}Mean}). \(k_i(G)\) is measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}le\_\allowbreak{}const}). If \(u>0\) and \(g\le K\) pointwise, then \(P_ug(y)\le K\) for every \(y\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}le}). \(V_i(G) ≤ K Δt_i\) when \(G ≤ K\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}le}). \(k_i(G) ≤ K Δt_i\) when \(G ≤ K\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}time\allowbreak{}Fluct}). The real fluctuation \(D_i = k_i(G) - V_i(G)\) of the time integral \(V_i(G) = \int_{t_i}^{t_{i+1}}G(B(s))\,ds\) about its conditional mean \(k_i(G) = \int_0^{\Delta t_i}P_uG(B(t_i))\,du\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}to\allowbreak{}Real\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}le}). \(0 ≤ V_i(G) ≤ K Δt_i\) in \(ℝ\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}to\allowbreak{}Real\_\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}le}). \(0 ≤ k_i(G) ≤ K Δt_i\) in \(ℝ\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}time\allowbreak{}Fluct\_\allowbreak{}le}). \(|D_i| ≤ K Δt_i\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}nonneg}). \(E[W V_i] = E[W k_i]\) in \(ℝ\) for \(𝓕_{t_i}\)-measurable \(W ≥ 0\), \(G ≤ K < ∞\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}eq\_\allowbreak{}real}). \(E[Z V_i] = E[Z k_i]\) in \(ℝ\) for bounded \(𝓕_{t_i}\)-measurable \(Z\), \(G ≤ K < ∞\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}time\allowbreak{}Fluct\_\allowbreak{}natural\allowbreak{}Sigma}). \(D_i\) is \(𝓕_{t_{i+1}}\)-measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}time\allowbreak{}Fluct}). \(D_i\) is measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}time\allowbreak{}Fluct\_\allowbreak{}mul\_\allowbreak{}time\allowbreak{}Fluct}). \(E[D_i D_j] = 0\) for \(i < j\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integral\_\allowbreak{}time\allowbreak{}Fluct\_\allowbreak{}sq\_\allowbreak{}le}). \(E D_i^{2} ≤ E V_i^{2}\) (since \(E[k_i V_i] = E k_i^{2}\)).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}sq\_\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}le}). For \(s\subsetℝ\) and \(f\ge0\) measurable on \(s\): \(\left(\int_s f\right)^2\le|s|\int_sf^2\) (Cauchy--Schwarz).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}sq\_\allowbreak{}le}). \(E V_i(G)^{2} ≤ Δt_i E V_i(G^{2})\) (Cauchy--Schwarz).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}sum\_\allowbreak{}time\allowbreak{}Fluct\_\allowbreak{}le}). For \(0 ≤ G ≤ K < ∞\), \(E(∑_i D_i)^{2} ≤ |π| ∫_0^T P_s(G^{2})(x) ds\) (orthogonality, \(E D_i^{2} ≤ E V_i^{2}\), Cauchy--Schwarz).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}min\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}rpow}). \(\min (y, K)^{2} ≤ K^{2-r} y^r\) for \(0 ≤ r ≤ 2\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}time\allowbreak{}Fluct\_\allowbreak{}min}). Truncate \(G\) at levels \(K_n < ∞\) with \(∑_n |π_n| K_n^{2-r} < ∞\) (e.g.~\(K_n = |π_n|^{-1}\) under eq. (16)). If \(∫_0^T P_s(G^r)(x) ds < ∞\), then \(P_x\)-a.s. \(∑_i (k_i(G ∧ K_n) - V_i(G ∧ K_n)) → 0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}add}). \(k_i\) is additive in \(G\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}mono}). \(k_i\) is monotone in \(G\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}limsup\_\allowbreak{}sum\_\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}le}). Let \(1 ≤ r ≤ 2\), truncation levels \(K_n ∈ (0, ∞)\) with \(∑_n K_n^{1-r} < ∞\) and \(∑_n |π_n| K_n^{2-r} < ∞\), and \(∫_0^T P_s(G^r)(x) ds < ∞\). Then \(P_x\)-a.s. \(\limsup _n ∑_i k_i(G) ≤ ∫_0^T G(B(s)) ds\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBTimeFluct.lean}{WeakPathwiseIto/Appendix/AppendixBTimeFluct.lean}}

\subsection{The semigroup--maximal estimate (35)}\label{the-semigroupmaximal-estimate-35}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~25, Appendix A, eq. (35) (AI paraphrase)}

The following elementary semigroup-maximal bound is used: for every nonnegative \(h\geq 0\), fixed \(c\geq 1\), and \(u>0\), \[P_{cu}h(x)\leq C_{c,d}P_u(Mh)(x).\tag{35}\]
\end{sourcequote}

For \texttt{h\ ≥\ 0}, \texttt{c\ ≥\ 1} and \texttt{u\ \textgreater{}\ 0}, \texttt{P\_\{cu\}\ h(x)\ ≤\ C\_\{c,d\}\ P\_u(Mh)(x)}.

\textbf{Theorem} (\texttt{semigroup\_\allowbreak{}maximal.\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}ball\_\allowbreak{}le}). Averages over balls are bounded by the maximal function, \(∫_{B(y,\ensuremath{\rho})} |h| ≤ |B(y,\ensuremath{\rho})| Mh(y)\).

\textbf{Theorem} (\texttt{semigroup\_\allowbreak{}maximal.\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}pow\_\allowbreak{}eq}). For \(s > 0\), \((2π c s^{2})^{-d/2} s^d = (2π c)^{-d/2}\).

\textbf{Theorem} (\texttt{semigroup\_\allowbreak{}maximal.\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le\_\allowbreak{}tsum}). With \(s = √u\) and \(a_k = (2π c u)^{-d/2} e^{(1 - 4^k)/(8c)}\), \(p_{cu}(z - x) ≤ ∑_k a_k 1_{B(x, 2^k s)}(z)\).

\textbf{Theorem} (\texttt{semigroup\_\allowbreak{}maximal.\allowbreak{}summable\_\allowbreak{}weights}). For \(c>0\) the weights \((2πc)^{-d/2}e^{(1-4^k)/(8c)}(2^{k+1})^d\), \(k\in\mathbb N\), are summable.

\textbf{Theorem} (\texttt{semigroup\_\allowbreak{}maximal}). \textbf{Eq. (35)} (semigroup--maximal estimate). For \(c ≥ 1\) there is \(C_{c,d} < ∞\) such that for \(u > 0\), (measurable) \(h\) and \(x ∈ ℝ^d\), \(P_{cu}|h|(x) ≤ C_{c,d} P_u(M h)(x)\) (stated for \(|h|\), which covers \(h ≥ 0\); \(d ≥ 1\)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/SemigroupMaximal.lean}{WeakPathwiseIto/Appendix/SemigroupMaximal.lean}}\par\smallskip

\subsection{Alternative proof: the domination (41)}\label{alternative-proof-the-domination-41}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, the conditional means and eq. (41) (AI paraphrase)}

Evaluating (37) at \(a=1\), substituting \(s=cu\), and invoking (35) yields the conditional-expectation bound \begin{align*}
\mathbb E_x[Y_i(h)\mid\mathcal F_{t_i^n}]
&\leq C\int_0^{\Delta t_i^n}P_u(Mh)(b_i^n)\,du\\
&= C\mathbb E_x[V_i(h)\mid\mathcal F_{t_i^n}],
\end{align*} with \(V_i(h):=\int_{t_i^n}^{t_{i+1}^n}Mh(B(s))\,ds\). Since the Hardy--Littlewood maximal theorem gives \(Mh\in L^r(\mathbb R^d)\), Lemma A.1 applied to \((Mh)^r\) ensures \[\mathbb E_x\int_0^T (Mh)^r(B(s))\,ds<\infty\] for all starting points \(x\) outside a polar set. Jensen's inequality then gives \[\sum_i\mathbb E_x[V_i(h)^r]\leq|\pi_n|^{r-1}\mathbb E_x\int_0^T(Mh)^r(B(s))\,ds.\] Using (39) and the Borel--Cantelli lemma on the martingale differences associated with \(V_i(h)\) shows that \(\sum_i(\mathbb E_x[V_i(h)\mid\mathcal F_{t_i^n}]-V_i(h))\to0\) almost surely. Putting this together with (40) yields, for all three families of sums, \[\limsup_n\sum_i Y_i(h)\leq C\int_0^T Mh(B(s))\,ds,\tag{41}\] with constants independent of \(h\).
\end{sourcequote}

\texttt{limsup\_n\ ∑\_i\ Y\_i(h)\ ≤\ C\ ∫\_0\^{}T\ Mh(B(s))\ ds} almost surely, for each interval reward \texttt{Y\_\allowbreak{}i} of eq. (36) whose one-step mean obeys eq. (37) with \texttt{a\ =\ 1}.

The fluctuation step is the truncation argument of \texttt{Appendix\allowbreak{}B\allowbreak{}Fluctuation} (in place of eqs. (39)--(40)); the conditional means are bounded by eq. (37) (\texttt{a\ =\ 1}), the substitution \texttt{s\ =\ 16u} and eq. (35), and then compared with the occupation integral of \texttt{Mh} by \texttt{ae\_\allowbreak{}limsup\_\allowbreak{}sum\_\allowbreak{}heat\allowbreak{}Mean\_\allowbreak{}le} (in place of the paper's martingale step for \texttt{V\_\allowbreak{}i(h)}).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}Ioc\_\allowbreak{}mul}). \(∫_0^{cτ} f(s) ds = c ∫_0^{τ} f(cu) du\) for \(c > 0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}trunc\allowbreak{}Mean\_\allowbreak{}le}). If the one-step mean of \(Φ\) obeys eq. (37) with \(a = 1\) and \(g = |h|\), then \(m_i ≤ 16 C C' k_i(Mh)\), with \(C'\) the constant of eq. (35) for \(c = 16\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41}). \textbf{Eq. (41)} (Theorem 5.2, Appendix B, alternative proof). Let \(d ≥ 1\), \(1 ≤ r ≤ 2\), \(h\) measurable and let \(Y_i = Φ_{Δt_i}(b_i, Δ_i B)\) be an interval reward whose one-step mean obeys eq. (37) with \(a = 1\), \(g = |h|\) and constant \(C\), and whose \(r\)-th moments are summable, \(∑_n ∑_i E_x Y_i^r < ∞\) (eq. (38) with eq. (16)). Let \(K_n ∈ (0, ∞)\) with \(∑_n K_n^{1-r} < ∞\) and \(∑_n |π_n| K_n^{2-r} < ∞\) (e.g.~\(K_n = |π_n|^{-1}\)), and suppose \(∫_0^T P_s((Mh)^r)(x) ds < ∞\). Then \(P_x\)-a.s. \(\limsup _n ∑_i Y_i ≤ C C' ∫_0^T Mh(B(s)) ds\), where \(M = M_{∞}\) and \(C'\) depends only on \(d\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBEq41.lean}{WeakPathwiseIto/Appendix/AppendixBEq41.lean}}\par\smallskip

\subsection{Lemma A.1: proof steps}\label{lemma-a.1-proof-steps}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~24, proof of Lemma A.1 (AI paraphrase)}

\emph{Proof outline.} When \(d=1\) the claim is trivial. When \(d\geq 2\), the near-origin asymptotics of the Bessel kernel \(g_2\) in (4) imply \[\nu(|z|)\leq C_d(1+g_2(z)),\qquad z\ne0.\] Setting \(E_N:=\{x:(g_2*|h|)(x)>N\}\), the definition of Bessel capacity gives \(B_{2,1}(E_N)\leq \|h\|_{L^1}/N\), whence \(E:=\{x:(g_2*|h|)(x)=\infty\}\) has vanishing \((2,1)\)-capacity. By {[}AM71, Theorem 1{]}, \(E\) also has zero \((1,2)\)-capacity and is therefore polar. The kernel comparison yields the first integrability claim, and combining it with (31) gives (33).
\end{sourcequote}

Formerly \texttt{Appendix/\allowbreak{}Lemma\allowbreak{}B1Steps.\allowbreak{}lean}; namespace \texttt{lemma\_\allowbreak{}A\_\allowbreak{}1} (was \texttt{lemma\_\allowbreak{}B\_\allowbreak{}1}).

Following the paper: for \texttt{d\ =\ 1}, \texttt{ν\ \ensuremath{\equiv}\ 1}; for \texttt{d\ ≥\ 2}, \texttt{ν(\textbar{}z\textbar{})\ ≤\ C\_d\ (1\ +\ g\_2(z))} (the asymptotics (4) of \texttt{g\_\allowbreak{}2} at the origin), so \texttt{∫\ \textbar{}h(x)\textbar{}\ ν(\textbar{}x\ -\ x₀\textbar{})\ dx\ ≤\ C\ \ensuremath{\Vert}h\ensuremath{\Vert}\_1\ +\ C\ (g\_2\ \ensuremath{\star}\ \textbar{}h\textbar{})(x₀)}; the set \texttt{E\ =\ \{g\_2\ \ensuremath{\star}\ \textbar{}h\textbar{}\ =\ ∞\}} has \texttt{B\_\{2,1\}(E)\ ≤\ B\_\{2,1\}(E\_N)\ ≤\ \ensuremath{\Vert}h\ensuremath{\Vert}\_1\ /\ N} for all \texttt{N}, so it is \texttt{(2,1)}-null; by {[}AM71{]} it is \texttt{(1,2)}-null, hence polar ({[}Fuk93{]}).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar\_\allowbreak{}of\_\allowbreak{}nonpos}). If \(T\le0\) (no times in \((0,T]\)), every subset of \(ℝ^d\) is Brownian-polar.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}lt\_\allowbreak{}top\_\allowbreak{}of\_\allowbreak{}le\_\allowbreak{}one}). If \(d\le1\) and \(h\in L^1(ℝ^d)\), then \(\int|h(x)|\,ν(|x-x_0|)\,dx<\infty\) for every \(x_0\): for \(d=1\), \(ν\equiv1\), and \(ℝ^0\) is a point; so \(E=\emptyset\) works in Lemma A.1.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}two\_\allowbreak{}ge\_\allowbreak{}log}). \(g_2(x) ≥ c \log (1/|x|)\) near \(0\) for some \(c > 0\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}potential\allowbreak{}Profile\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}le}). For \(d\ge1\) and \(ε>0\) there is \(C\) with \(ν(r)\le C\) for all \(r\geε\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}potential\allowbreak{}Profile\_\allowbreak{}le\_\allowbreak{}bessel\allowbreak{}Kernel}). For \(d\ge2\) there is \(C\) with \(ν(|z|)\le C(1+g_2(z))\) for all \(z\ne0\), from the asymptotics (4) of the Bessel kernel \(g_2\) at the origin.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}bessel\allowbreak{}Kernel\_\allowbreak{}sub\_\allowbreak{}comm}). The Bessel kernel is even: \(g_{α}(x-y) = g_{α}(y-x)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}le\_\allowbreak{}norm\_\allowbreak{}add\_\allowbreak{}potential}). For \(d ≥ 2\) and \(h ∈ L^{1}\), \(∫ |h(x)| ν(|x - x_{0}|) dx ≤ C \ensuremath{\Vert}h\ensuremath{\Vert}_1 + C (g_2 \ensuremath{\star} |h|)(x_{0})\) (the point \(x = x_{0}\) is null).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}congr\_\allowbreak{}ae}). For \(α\ne0\), if \(h = h'\) almost everywhere then \(g_{α}\star h = g_{α}\star h'\) everywhere (nonnegative potentials in \([0,\infty]\)).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}nonneg\allowbreak{}Potential\_\allowbreak{}const\_\allowbreak{}mul}). \(g_{α} \ensuremath{\star} (c h) = c (g_{α} \ensuremath{\star} h)\) for \(c ≥ 0\), \(α ≠ 0\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}bessel\allowbreak{}Capacity\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}feasible}). If \(h\ge0\) is Borel and \(g_{α}\star h\ge1\) on \(S\), then the Bessel capacity satisfies \(B_{α,p}(S)\le\|h\|_p\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}is\allowbreak{}Null\_\allowbreak{}potential\_\allowbreak{}eq\_\allowbreak{}top}). \(E \ensuremath{\subset} E_N = \{g_2 \ensuremath{\star} |h| > N\}\) and \(h/N\) (a Borel version) is feasible for \(E_N\), so \(B_{2,1}(E) ≤ \ensuremath{\Vert}h\ensuremath{\Vert}_1 / N\) for all \(N\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}proof}). \textbf{Proof of Lemma A.1.} For every \(T\) and \(h\in L^1(ℝ^d)\) there is a Brownian-polar set \(E\) with \(\int|h(x)|\,ν(|x-x_0|)\,dx<\infty\) for all \(x_0\notin E\); one takes \(E = \{g_2\star|h| = \infty\}\), which is \((2,1)\)-null, hence \((1,2)\)-null {[}AM71{]}, hence polar {[}Fuk93{]}.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/LemmaA1Steps.lean}{WeakPathwiseIto/Appendix/LemmaA1Steps.lean}}\par\smallskip

\subsection{Lemma A.1}\label{lemma-a.1}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~24, Lemma A.1 (AI paraphrase)}

\textbf{Lemma A.1.} Given any \(h\in L^1(\mathbb R^d)\), one can find a polar set \(E\subset\mathbb R^d\) such that every \(x\notin E\) satisfies \[\int_{\mathbb R^d}|h(z)|\nu(|z-x|)\,dz<\infty.\] As a consequence, for every \(U>0\) and every \(x\notin E\), \[\int_0^U P_s|h|(x)\,ds<\infty.\tag{33}\]
\end{sourcequote}

\textbf{Lemma A.1.} For every \texttt{h\ ∈\ L\^{}1(ℝ\^{}d)} there exists a polar set \texttt{E\ \ensuremath{\subset}\ ℝ\^{}d} such that \texttt{∫\ \textbar{}h(z)\textbar{}\ ν(\textbar{}z\ -\ x\textbar{})\ dz\ \textless{}\ ∞} for \texttt{x\ ∉\ E}.

Consequently, for each \texttt{U\ \textgreater{}\ 0}, \texttt{∫\_0\^{}U\ P\_s\textbar{}h\textbar{}(x)\ ds\ \textless{}\ ∞} for \texttt{x\ ∉\ E} (eq. (33)).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}integral\_\allowbreak{}heat\allowbreak{}Kernel\_\allowbreak{}le}). For every \(U\) there is \(C_{d,U}\) with \(∫_0^U p_s(z) ds ≤ C_{d,U} ν(|z|)\) for \(z ≠ 0\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}potential\allowbreak{}Profile\_\allowbreak{}nonneg}). For every \(d\) and \(r\ge0\), the potential profile satisfies \(ν(r)\ge0\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}brownian\allowbreak{}Hitting.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}le}). Let \(d\ge1\), \(h\) a.e.-strongly measurable, and suppose \(\int_0^Up_s(z)\,ds\le C\,ν(|z|)\) for all \(z\ne0\). Then for every \(x_0\), \(\int_0^U P_s|h|(x_0)\,ds\le C\int|h(z)|\,ν(|z-x_0|)\,dz\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}A\_\allowbreak{}1}). \textbf{Lemma A.1.} For every \(h ∈ L^1(ℝ^d)\) there exists a polar set \(E \ensuremath{\subset} ℝ^d\) such that \(∫ |h(z)| ν(|z - x|) dz < ∞\) for \(x ∉ E\). Consequently, for each \(U > 0\), \(∫_0^U P_s|h|(x) ds < ∞\) for \(x ∉ E\) (eq. (33)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/LemmaA1.lean}{WeakPathwiseIto/Appendix/LemmaA1.lean}}\par\smallskip

\subsection{The domination (41) for the three interval rewards}\label{the-domination-41-for-the-three-interval-rewards}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, eq. (41) for the three sums (AI paraphrase)}

Together with (40), the conditional-mean domination gives, for all three families of sums, \[\limsup_n\sum_i Y_i(h)\leq C\int_0^T Mh(B(s))\,ds,\tag{41}\] where the constant \(C\) does not depend on \(h\).
\end{sourcequote}

The general \texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41} is specialised to the three rewards of eq. (36), \texttt{Y\_i(h)\ =\ ∫\ h\ L\^{}\{n,i\}}, \texttt{Δt\_i\ h(b\_\{i+1\})} and \texttt{\textbar{}Δ\_i\ B\textbar{}\^{}2\ h(b\_\{i+1\})} (for \texttt{h\ ≥\ 0}; for a real \texttt{h} we use \texttt{\textbar{}h\textbar{}}).

For \texttt{h\ ∈\ L\^{}r}, \texttt{1\ \textless{}\ r\ ≤\ 2}, and partitions with eq. (16), there is a polar set \texttt{E\_\allowbreak{}h} such that for \texttt{x\ ∉\ E\_\allowbreak{}h}, \texttt{P\_\allowbreak{}x}-a.s., \texttt{limsup\_n\ ∑\_i\ Y\_i(h)\ ≤\ C\ ∫\_0\^{}T\ Mh(B(s))\ ds}, with \texttt{C} depending only on \texttt{d} (independent of \texttt{h}, \texttt{r} and \texttt{π}). The hypotheses of \texttt{eq\_\allowbreak{}41} (summed \texttt{r}-th moments, eq. (38); finiteness of the potential of \texttt{(Mh)\^{}r}) are discharged here: eq. (38) via \texttt{sum\_\allowbreak{}lintegral\_\allowbreak{}reward\_\allowbreak{}le} and eq. (16), the potentials by Lemma A.1 off a polar set, and the truncation levels are \texttt{K\_n\ =\ \textbar{}π\_n\textbar{}\^{}\{-1\}}.

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}occ\allowbreak{}Reward}). The occupation reward of eq. (36), \(Φ_{τ}(y, u) = ∫ |h(z)| L_{y, y+u}(z) dz\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}time\allowbreak{}Reward}). The right-endpoint time reward of eq. (36), \(Φ_{τ}(y, u) = τ |h(y + u)|\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}qv\allowbreak{}Reward}). The right-endpoint quadratic reward of eq. (36), \(Φ_{τ}(y, u) = |u|^2 |h(y + u)|\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}reward\_\allowbreak{}occ\allowbreak{}Reward}). For the occupation reward, \(Y_i = \int|h(z)|\,L^{n,i}_B(z)\,dz\), where \(L^{n,i}_B(z)=c_d(|z-B(t_i)|^{2-d}+|z-B(t_{i+1})|^{2-d})\,\mathbf 1_{Q_{n,i}}(z)\) is the weighted density in eq. (7) supported on the ball whose diameter is the Brownian increment from \(B(t_i)\) to \(B(t_{i+1})\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}reward\_\allowbreak{}time\allowbreak{}Reward}). For the time reward, \(Y_i = (t_{i+1}-t_i)\,|h(B(t_{i+1}))|\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}reward\_\allowbreak{}qv\allowbreak{}Reward}). The quadratic reward is \(|Δ_i B|^2 |h(b_{i+1})|\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}piece\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}sub}). Translation invariance of the single-increment weighted densities in eq. (7): for \(y,u,z\inℝ^d\), \(L_{y,y+u}(z) = L_{0,u}(z-y)\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}occ\allowbreak{}Reward}). If \(h\) is Borel, then for each \(τ\) the occupation reward \((y,u)\mapsto\int|h|\,L_{y,y+u}\) is Borel on \(ℝ^d\timesℝ^d\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}time\allowbreak{}Reward}). If \(h\) is Borel, then for each \(τ\) the time reward \((y,u)\mapsto τ|h(y+u)|\) is Borel.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}measurable\_\allowbreak{}qv\allowbreak{}Reward}). If \(h\) is Borel, then for each \(τ\) the quadratic reward \((y,u)\mapsto|u|^2|h(y+u)|\) is Borel.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}is\allowbreak{}Brownian\allowbreak{}Polar\_\allowbreak{}union}). If \(A\) and \(B\) are Brownian-polar subsets of \(ℝ^d\), so is \(A\cup B\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}lt\_\allowbreak{}top}). If \(G\) is Borel with \(∫ G < ∞\), then off a polar set \(∫_0^U P_s G(x) ds < ∞\) for every \(U > 0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}mesh\_\allowbreak{}pos}). For \(T > 0\) every partition has positive mesh.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tsum\_\allowbreak{}of\allowbreak{}Real\_\allowbreak{}mesh\_\allowbreak{}rpow\_\allowbreak{}ne\_\allowbreak{}top}). \(∑_n c |π_n|^{r-1} < ∞\) (the shift of the summation index in the mesh summability condition is harmless).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}Eq41Statement}). The statement of eq. (41) in the general reward form (Theorem 5.2, Appendix B), shared by the alternative proof and the original authors' proof: there is \(C' < ∞\) (depending only on \(d\)) such that for every \(x\), every sequence of partitions with \(∑_n |π_n|^{r-1} < ∞\) (\(1 < r ≤ 2\)), every interval reward \(Y_i = Φ_{Δt_i}(b_i, Δ_i B)\) whose one-step mean obeys eq. (37) with \(a = 1\), \(g = |h|\) and constant \(C\), with \(∑_n ∑_i E_x Y_i^r < ∞\) (eq. (38)) and \(∫_0^T P_s((Mh)^r)(x) ds < ∞\), \(P_x\)-a.s. \(\limsup _n ∑_i Y_i ≤ C C' ∫_0^T Mh(B(s)) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}statement}). \textbf{Eq. (41)} in its general reward form, obtained from the alternative proof of the estimate (41) applied with \(K_n = |π_n|^{-1}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}of\_\allowbreak{}moments\_\allowbreak{}of}). \textbf{Eq. (41)} from the one-step bounds (from any proof of eq. (41) in its general reward form). Let \(d ≥ 1\), \(T > 0\), \(1 < r ≤ 2\), \(π\) with eq. (16), \(h ∈ L^r\) Borel, and let the reward \(Φ\) obey eq. (37) for \(a = 1\) (constant \(C\)) and for \(a = r\) (constant \(C_{2}\)). Then there is a polar set \(E\) such that for \(x ∉ E\), \(P_x\)-a.s., \(\limsup _n ∑_i Y_i ≤ C C' ∫_0^T Mh(B(s)) ds\), where \(C'\) depends only on \(d\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}of\_\allowbreak{}moments}). \textbf{Eq. (41)} from the one-step bounds (alternative proof). Let \(d ≥ 1\), \(T > 0\), \(1 < r ≤ 2\), \(π\) with eq. (16), \(h ∈ L^r\) Borel, and let the reward \(Φ\) obey eq. (37) for \(a = 1\) (constant \(C\)) and for \(a = r\) (constant \(C_{2}\)). Then there is a polar set \(E\) such that for \(x ∉ E\), \(P_x\)-a.s., \(\limsup _n ∑_i Y_i ≤ C C' ∫_0^T Mh(B(s)) ds\), where \(C'\) depends only on \(d\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}occupation\_\allowbreak{}of}). \textbf{Eq. (41)} for the occupation sums (from any proof of eq. (41) in its general reward form): there is \(C < ∞\) (depending only on \(d\)) such that for \(1 < r ≤ 2\), \(π\) with eq. (16) and Borel \(h ∈ L^r\), outside a polar set \(E_h\) of starting points, almost surely \(\limsup _n ∑_i ∫ |h(z)| L_B^{n,i}(z) dz ≤ C ∫_0^T Mh(B(s)) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}occupation}). \textbf{Eq. (41)} for the occupation sums (alternative proof): there is \(C < ∞\) (depending only on \(d\)) such that for \(1 < r ≤ 2\), \(π\) with eq. (16) and Borel \(h ∈ L^r\), outside a polar set \(E_h\) of starting points, almost surely \(\limsup _n ∑_i ∫ |h(z)| L_B^{n,i}(z) dz ≤ C ∫_0^T Mh(B(s)) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}time\_\allowbreak{}of}). \textbf{Eq. (41)} for the right-endpoint time sums (from any proof of eq. (41) in its general reward form): there is \(C < ∞\) (depending only on \(d\)) such that for \(1 < r ≤ 2\), \(π\) with eq. (16) and Borel \(h ∈ L^r\), outside a polar set \(E_h\) of starting points, almost surely \(\limsup _n ∑_i Δt_i |h(b_{i+1})| ≤ C ∫_0^T Mh(B(s)) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}time}). \textbf{Eq. (41)} for the right-endpoint time sums (alternative proof): there is \(C < ∞\) (depending only on \(d\)) such that for \(1 < r ≤ 2\), \(π\) with eq. (16) and Borel \(h ∈ L^r\), outside a polar set \(E_h\) of starting points, almost surely \(\limsup _n ∑_i Δt_i |h(b_{i+1})| ≤ C ∫_0^T Mh(B(s)) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}qv\_\allowbreak{}of}). \textbf{Eq. (41)} for the right-endpoint quadratic sums (from any proof of eq. (41) in its general reward form): there is \(C < ∞\) (depending only on \(d\)) such that for \(1 < r ≤ 2\), \(π\) with eq. (16) and Borel \(h ∈ L^r\), outside a polar set \(E_h\) of starting points, almost surely \(\limsup _n ∑_i |Δ_i B|^2 |h(b_{i+1})| ≤ C ∫_0^T Mh(B(s)) ds\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}eq\_\allowbreak{}41\_\allowbreak{}qv}). \textbf{Eq. (41)} for the right-endpoint quadratic sums (alternative proof): there is \(C < ∞\) (depending only on \(d\)) such that for \(1 < r ≤ 2\), \(π\) with eq. (16) and Borel \(h ∈ L^r\), outside a polar set \(E_h\) of starting points, almost surely \(\limsup _n ∑_i |Δ_i B|^2 |h(b_{i+1})| ≤ C ∫_0^T Mh(B(s)) ds\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBEq41Rewards.lean}{WeakPathwiseIto/Appendix/AppendixBEq41Rewards.lean}}

\subsection{Weighted right-endpoint sums for continuous integrands}\label{weighted-right-endpoint-sums-for-continuous-integrands}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~28, Appendix B, weighted quadratic sums for continuous integrands (AI paraphrase)}

For smooth \(h_j\in C_c^\infty(\mathbb R^d)\), the difference between the first partial sum in (36) and \(\sum_{t_{i+1}^n\leq t}|\Delta_i^n B|^2 h_j(b_i^n)\) is at most the oscillation of \(h_j\) over distances up to the largest spatial increment, multiplied by the sum of the squared increments up to time \(T\), and the right-endpoint quadratic sum satisfies the same estimate. Uniform approximation of \(s\mapsto h_j(B(s))\) by step functions together with the uniform-in-\(t\) convergence of the cumulative sums of squared Brownian increments yields uniform convergence of these weighted quadratic sums to \(d\int_0^t h_j(B(s))\,ds\). Likewise, the plain right-endpoint sums are Riemann sums for a continuous function of time and therefore converge, uniformly in \(t\), to \(\int_0^t h_j(B(s))\,ds\).
\end{sourcequote}

Deterministic tools for the Appendix B step in which, for each approximating function \texttt{h\_\allowbreak{}j}, the three partial sums are shown to converge uniformly in \texttt{t}.

If nonnegative weights \texttt{w\_\allowbreak{}i} attached to the cells of \texttt{π\_\allowbreak{}n} have cumulative sums \texttt{W\_n(s)\ =\ ∑\_\{t\_\{i+1\}\ ≤\ s\}\ w\_i\ →\ c\ s} for every \texttt{s\ ∈\ {[}0,\ T{]}}, then for every \texttt{g} continuous on \texttt{{[}0,\ T{]}}, \texttt{∑\_\{t\_\{i+1\}\ ≤\ t\}\ g(t\_\{i+1\})\ w\_i\ →\ c\ ∫\_0\^{}t\ g} uniformly in \texttt{t\ ∈\ {[}0,\ T{]}}. With \texttt{w\_\allowbreak{}i\ =\ Δt\_\allowbreak{}i} (\texttt{c\ =\ 1}) these are the Riemann sums of the paper; with \texttt{w\_i\ =\ \textbar{}Δ\_i\ B\textbar{}\^{}2} (\texttt{c\ =\ d}, Brownian quadratic variation) they are the weighted quadratic sums. Uniformity in \texttt{t} comes from monotonicity in \texttt{t} for \texttt{g\ ≥\ 0} (P\'{o}lya's theorem, \texttt{tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}of\_\allowbreak{}monotone\allowbreak{}On}) instead of the paper's step-function approximation.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}of\_\allowbreak{}monotone\allowbreak{}On}). Functions monotone on \([0, T]\) converging pointwise on \([0, T]\) to a continuous limit converge uniformly on \([0, T]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}grid\_\allowbreak{}sub\_\allowbreak{}integral\_\allowbreak{}le}). With the grid \(s_k = k t / K\), if \(g\) varies by at most \(\ensuremath{\eta}\) over distances \(≤ t / K\) on \([0, t]\), then \(|∑_{k<K} g(s_{k+1}) (c s_{k+1} - c s_k) - c ∫_0^t g| ≤ |c| t \ensuremath{\eta}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}weighted}). If nonnegative cell weights have cumulative sums \(∑_{t_{i+1} ≤ s} w_i → c s\) for every \(s ∈ [0, T]\) and \(g\) is continuous on \([0, T]\), then \(∑_{t_{i+1} ≤ t} g(t_{i+1}) w_i → c ∫_0^t g\) for \(t ∈ [0, T]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}sum\_\allowbreak{}weighted}). Let \(w^n_i\ge0\) be weights such that \(\sum_{t^n_{i+1}\le s} w^n_i\to c\,s\) for every \(s\in[0,T]\), and let \(g\) be continuous on \([0,T]\). Then \(\sum_{t^n_{i+1}\le t} g(t^n_{i+1})\,w^n_i\to c\int_0^t g(s)\,ds\) uniformly in \(t\in[0,T]\) (by P\'{o}lya-type arguments applied to \(g^+\) and \(g^-\)).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBSmooth.lean}{WeakPathwiseIto/Appendix/AppendixBSmooth.lean}}\par\smallskip

\subsection{The three sums for a continuous integrand}\label{the-three-sums-for-a-continuous-integrand}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~28, Appendix B, the continuous case (AI paraphrase)}

For each \(h_j\in C_c^\infty(\mathbb R^d)\), uniform convergence in \(t\in[0,T]\) of all three partial sums is deduced from the Brownian quadratic variation identity, the completed-increment argument of Lemma 4.2, and the fact that \(h_j\) is uniformly continuous on compact sets. Explicitly, the discrepancy between the first partial sum in (36) and \(\sum_{t_{i+1}^n\leq t}|\Delta_i^n B|^2 h_j(b_i^n)\) is at most the oscillation of \(h_j\) over distances up to the largest spatial increment, multiplied by the sum of the squared increments up to time \(T\), and the identical bound applies to the right-endpoint quadratic sum. Approximating the continuous integrand \(s\mapsto h_j(B(s))\) uniformly by step functions and using that the cumulative sums of squared Brownian increments converge uniformly in \(t\) shows that the weighted quadratic sums converge, uniformly in \(t\), to \(d\int_0^t h_j(B(s))\,ds\), while the plain right-endpoint sums are Riemann sums for a continuous function of time and therefore converge, uniformly in \(t\), to \(\int_0^t h_j(B(s))\,ds\).
\end{sourcequote}

In Appendix B, the convergence (uniform in \texttt{t}) of the three partial sums for each approximating function \texttt{h\_\allowbreak{}j} rests on the quadratic variation identity and on uniform continuity of \texttt{h\_\allowbreak{}j} on compact sets.

For a continuous \texttt{h} (in particular \texttt{h\_j\ ∈\ C\_c\^{}∞}) and partitions with \texttt{∑\_n\ \textbar{}π\_n\textbar{}\ \textless{}\ ∞}: * \texttt{∑\_\{t\_\{i+1\}\ ≤\ t\}\ Δt\_i\ h(b\_\{i+1\})\ →\ ∫\_0\^{}t\ h(B(s))\ ds} (Riemann sums; every path); * \texttt{∑\_\{t\_\{i+1\}\ ≤\ t\}\ \textbar{}Δ\_i\ B\textbar{}\^{}2\ h(b\_\{i+1\})\ →\ d\ ∫\_0\^{}t\ h(B(s))\ ds} (a.s., from \texttt{{[}B{]}\_π\ =\ t\ I\_d}); * \texttt{∑\_\{t\_\{i+1\}\ ≤\ t\}\ ∫\ h\ L\_B\^{}\{n,i\}\ →\ d\ ∫\_0\^{}t\ h(B(s))\ ds} (a.s.; the discrepancy with the previous sum is at most the oscillation of \texttt{h} at the largest spatial increment times the terminal quadratic sum), all uniformly in \texttt{t\ ∈\ {[}0,\ T{]}}. Only continuity of \texttt{h} is used (uniform continuity on a compact neighbourhood of the path).

\textbf{Alignment notes.} Uniformity in \(t\) by P\'{o}lya's theorem (monotone partial sums of \(h^\pm\)) instead of the paper's step-function approximation; only continuity of \(h\) is used.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}path}). Every path \(ω\) of the canonical Wiener space is continuous on \([0,T]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\_\allowbreak{}mesh\_\allowbreak{}of\_\allowbreak{}mesh\allowbreak{}Summable}). If \(1<r\le2\) and \((π_n)\) satisfies the mesh summability condition (16) with exponent \(r\), then \(|π_n|\to0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}cells}). If \(|π_n|\to0\), then for every \(s\in[0,T]\), \(\sum_{t_{i+1}\le s}(t_{i+1}-t_i)\to s\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}norm\_\allowbreak{}sq\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}inner}). For \(v\inℝ^d\), \(|v|^2 = \sum_j⟨v,e_j⟩^2\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}sum\_\allowbreak{}sq}). With \(∑_n |π_n| < ∞\), almost surely \(∑_{t_{i+1} ≤ s} |Δ_i B|^2 → d s\) for every \(s ∈ [0, T]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}piece\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}not\allowbreak{}Mem}). \(\ensuremath{\mathcal{L}}_{a,b}\) vanishes off the ball \(Q = \bar{B}((a+b)/2, |b-a|/2)\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}norm\_\allowbreak{}sub\_\allowbreak{}right\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}mem}). Points of \(Q\) are within \(|b - a|\) of \(b\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}piece\_\allowbreak{}sub\_\allowbreak{}le}). If \(φ\) is continuous and \(|φ(x) - φ(b)| ≤ ε\) whenever \(|x - b| ≤ |b - a|\), then \(|∫ φ \ensuremath{\mathcal{L}}_{a,b} - φ(b) |b - a|^2| ≤ ε |b - a|^2\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}occupation\_\allowbreak{}of}). For a continuous path \(ω\) with vanishing oscillation (6) and convergent terminal quadratic sums, and a continuous \(h\), if the right-endpoint quadratic sums \(∑_{t_{i+1} ≤ t} h(ω(t_{i+1})) |Δ_i ω|^2\) converge uniformly on \([0, T]\) to \(G\), then so do the occupation sums \(∑_{t_{i+1} ≤ t} ∫ h \ensuremath{\mathcal{L}}^{n,i}_{ω}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}continuous}). \textbf{Theorem 5.2, smooth case} (Appendix B, the continuous-integrand step; alternative proof): let \(T > 0\), \(∑_n |π_n| < ∞\) and \(h\) continuous. For every starting point \(x\), \(P_x\)-almost surely, uniformly in \(t ∈ [0, T]\): \(∑_{t_{i+1} ≤ t} ∫ h L_B^{n,i} → d ∫_0^t h(B(s)) ds\), \(∑_{t_{i+1} ≤ t} Δt_i h(b_{i+1}) → ∫_0^t h(B(s)) ds\) and \(∑_{t_{i+1} ≤ t} |Δ_i B|^2 h(b_{i+1}) → d ∫_0^t h(B(s)) ds\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBSmoothSums.lean}{WeakPathwiseIto/Appendix/AppendixBSmoothSums.lean}}\par\smallskip

\subsection{The density step}\label{the-density-step}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, the density step (AI paraphrase)}

Given an arbitrary \(h\in L^r(\mathbb R^d)\), pick smooth compactly supported approximants \(h_j\in C_c^\infty(\mathbb R^d)\) satisfying \(\sum_j\|h-h_j\|_{L^r}<\infty\), and set \[\{ G:=\sum_j M(|h-h_j|)\in L^r(\mathbb R^d) \}.\] Applying Lemma A.1 to \(G^r\) together with Hölder's inequality yields \(\int_0^T G(B(s))\,ds<\infty\) almost surely whenever the starting point lies outside a polar set. Because \(M|h-h_j|\geq |h-h_j|\) almost everywhere and Brownian motion almost surely visits any given set of Lebesgue measure zero only on a time set of measure zero, the time integrals along \(B\) of both \(M|h-h_j|\) and \(|h-h_j|\) vanish in the limit \(j\to\infty\) on that event.

For each smooth \(h_j\), uniform-in-\(t\) convergence of all three partial sums follows from the Brownian quadratic variation identity, the completed-increment argument of Lemma 4.2, and the fact that \(h_j\) is uniformly continuous on compact sets. Specifically, the error between the first partial sum in (36) and \(\sum_{t_{i+1}^n\leq t}|\Delta_i^n B|^2 h_j(b_i^n)\) is at most the oscillation of \(h_j\) over distances up to the largest spatial increment, multiplied by the sum of the squared increments up to time \(T\), and the identical estimate controls the right-endpoint quadratic sum. Uniformly approximating the continuous integrand \(s\mapsto h_j(B(s))\) by step functions and using that the cumulative sums of squared Brownian increments converge uniformly in \(t\) shows that these weighted quadratic sums converge, uniformly in \(t\), to \(d\int_0^t h_j(B(s))\,ds\); meanwhile, the plain right-endpoint sums are Riemann sums for a continuous function of time and therefore converge, uniformly in \(t\), to \(\int_0^t h_j(B(s))\,ds\).

By linearity, for each of the three sums the uniform-in-\(t\) discrepancy between \(h\) and \(h_j\) is dominated by the terminal nonnegative sum evaluated at \(|h-h_j|\). Invoking (41) for each \(j\) produces \[\lim_{j\to\infty}\limsup_n\sum_i Y_i(|h-h_j|)=0\] almost surely, while the corresponding time-integral discrepancies also vanish uniformly in \(t\). Collecting the exceptional polar sets arising for the countably many \(j\) into one polar set establishes all three limits for general \(h\in L^r(\mathbb R^d)\), and substituting \(|h|\) into the first limit gives (18).
\end{sourcequote}

Appendix B treats a general \texttt{h\ ∈\ L\^{}r(ℝ\^{}d)} by approximating it with functions \texttt{h\_\allowbreak{}j} whose \texttt{L\^{}r} errors form a convergent series, and then uses that the time integrals along \texttt{B} of \texttt{M\textbar{}h\ -\ h\_j\textbar{}} and of \texttt{\textbar{}h\ -\ h\_j\textbar{}} vanish in the limit.

Route: \texttt{h\_\allowbreak{}j} continuous with compact support (Mathlib's density of \texttt{C\_\allowbreak{}c} in \texttt{L\^{}r}; the smooth-case step only needs continuity), with \texttt{∑\_j\ ∫\ \textbar{}h\ -\ h\_j\textbar{}\^{}r\ \textless{}\ ∞}. Instead of \texttt{G\ =\ ∑\_j\ M\textbar{}h\ -\ h\_j\textbar{}\ ∈\ L\^{}r} we use \texttt{F\ =\ ∑\_j\ f\_j\^{}r} with \texttt{∫\ F\ =\ ∑\_j\ ∫\ f\_j\^{}r\ \textless{}\ ∞} (no Minkowski inequality for series needed): off a polar set \texttt{E\_x\ ∫\_0\^{}T\ F(B)\ \textless{}\ ∞} (Lemma A.1), so a.s. \texttt{∫\_0\^{}T\ f\_j\^{}r(B)\ →\ 0} and then \texttt{∫\_0\^{}T\ f\_j(B)\ →\ 0} from \texttt{y\ ≤\ K\ +\ K\^{}\{1-r\}\ y\^{}r}. The abstract \texttt{tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}of\_\allowbreak{}approx} assembles the \texttt{ε/\allowbreak{}3} argument.

\textbf{Alignment notes.} Shared by both proofs. Approximants \(h_j\) are continuous with compact support (Mathlib's density of \(C_c\) in \(L^r\)) instead of \(C^\infty_c\); \(G=\sum_jM|h-h_j|\) is replaced by \(F=\sum_j(M|h-h_j|)^r\) with Lemma A.1, so no Minkowski inequality for series is needed, and neither is the fact that Brownian motion spends no Lebesgue time in a null set.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}of\_\allowbreak{}approx}). If \(F_j → G_j\) uniformly on \(s\) for each \(j\), eventually in \(n\) \(\sup _s |F_n - F_{j,n}| ≤ e_j + \ensuremath{\eta}\) for every \(\ensuremath{\eta} > 0\), \(\sup _s |G - G_j| ≤ c_j\) and \(e_j, c_j → 0\), then \(F_n → G\) uniformly on \(s\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}exists\_\allowbreak{}continuous\_\allowbreak{}approx}). For \(h ∈ L^r\), \(1 ≤ r < ∞\), there are continuous compactly supported \(h_j\) with \(∑_j ∫ |h - h_j|^r < ∞\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}zero}). If \(f_j ≥ 0\) are Borel with \(∑_j ∫ f_j^r < ∞\) (\(r ≥ 1\)), there is a polar set \(E\) such that for \(x ∉ E\), \(P_x\)-a.s., \(∫_0^T f_j(B(s)) ds → 0\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBDensity.lean}{WeakPathwiseIto/Appendix/AppendixBDensity.lean}}\par\smallskip

\subsection{\texorpdfstring{The three convergences for \(h\in L^r\)}{The three convergences for h\textbackslash in L\^{}r}}\label{the-three-convergences-for-hin-lr}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~28, Appendix B, the three convergences for \(h\in L^r\) (AI paraphrase)}

By linearity, the uniform-in-\(t\) difference between any of the three partial sums for \(h\) and the corresponding sum for \(h_j\) is bounded above by the terminal nonnegative sum for \(|h-h_j|\). Invoking (41) on \(|h-h_j|\) for every \(j\) gives \[\lim_{j\to\infty}\limsup_n\sum_i Y_i(|h-h_j|)=0\] almost surely, and the time-integral discrepancies likewise vanish uniformly in \(t\). Collecting the exceptional polar sets arising for the countably many \(j\) into one polar set proves all three limits for \(h\in L^r(\mathbb R^d)\), and substituting \(|h|\) into the first limit yields (18).
\end{sourcequote}

In Appendix B a general h in L\textsuperscript{r(R}d) is handled by approximation with functions h\_j whose L\^{}r errors are summable.

With h\_j continuous with compact support (AppendixBDensity.exists\_continuous\_approx), the smooth case (AppendixBSmoothSums.ae\_tendstoUniformlyOn\_continuous), eq. (41) applied to h - h\_j (for the three sums: eq\_41\_occupation / eq\_41\_time / eq\_41\_qv) and the vanishing of the time integrals of M(h - h\_j) and \textbar h - h\_j\textbar{} along B (exists\_polar\_ae\_tendsto\_timeIntegral\_zero) give, off a polar set, the three convergences (17), (19), (20) uniformly in t in {[}0, T{]}, for h in L\^{}r, 1 \textless{} r \textless= 2.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}lt\_\allowbreak{}top}). Let \(r\ge1\) and \(G:ℝ^d\to[0,\infty]\) Borel with \(\int G^r<\infty\). Then there is a polar set \(E\) such that for every \(x\notin E\), \(\mathbb P_x\)-almost surely \(\int_0^T G(B(s))\,ds<\infty\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}lintegral\_\allowbreak{}enorm\_\allowbreak{}rpow\_\allowbreak{}ne\_\allowbreak{}top}). If \(r>0\) and \(h\in L^r(ℝ^d)\), then \(\int|h(z)|^r\,dz<\infty\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}of\_\allowbreak{}approx\_\allowbreak{}limsup}). An approximation principle for uniform convergence: if \(F_n\) is approximated by \(F^j_n\) with \(F^j_n\to F^j\) uniformly on \(S\) for each \(j\), the error \(\sup_S|F_n - F^j_n|\) is dominated by sums \(Y_{j,n}\in[0,\infty]\) with \(\limsup_n Y_{j,n}\le A_j<\infty\), and \(A_j\to0\) and \(F^j\to F\) uniformly, then \(F_n\to F\) uniformly on \(S\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}sum\_\allowbreak{}filter\_\allowbreak{}sub\_\allowbreak{}le}). A sum over a filtered index set of differences \(a_i - b_i\) is bounded in absolute value by the total \(\sum_i c_i\) of \([0,\infty]\)-valued termwise bounds \(|a_i-b_i|\le c_i\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}mul\_\allowbreak{}sub\_\allowbreak{}mul\_\allowbreak{}le}). For a weight \(w\ge0\) and functions \(f,g\), \(|w f(y) - w g(y)| \le w\,|f-g|(y)\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}integrable\_\allowbreak{}mul\_\allowbreak{}piece}). If \(\int |f|\,L_{a,b}<\infty\), then \(f\,L_{a,b}\) is integrable, where \(L_{a,b}\) is the weighted density in eq. (7) supported on the ball with diameter \([a,b]\).

\textbf{Theorem} (\texttt{appendix\_B.abs\_integral\_mul\_piece\_sub\_le\textquotesingle{}}). For measurable \(f,g\) and points \(a,b\), if \(\int|f|\,L_{a,b}<\infty\) and \(\int|f-g|\,L_{a,b}<\infty\), then \(\left|\int f\,L_{a,b} - \int g\,L_{a,b}\right| \le \int|f-g|\,L_{a,b}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}abs\_\allowbreak{}interval\allowbreak{}Integral\_\allowbreak{}sub\_\allowbreak{}le}). If \(f,g\) are integrable on \((0,T]\), \(t\in[0,T]\) and \(\int_0^T|f-g|<\infty\), then \(\left|\int_0^t f - \int_0^t g\right| \le \int_0^T|f-g|\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}Lr}). For 1 \textless{} r \textless= 2, mesh summability (16) with exponent r and h in L\^{}r Borel, there is a polar set E such that for x not in E, P\_x-a.s., s -\textgreater{} h(B(s)) is integrable on (0, T{]}, the occupation sums of \textbar h\textbar{} are eventually finite, and, uniformly in t in {[}0, T{]}, (17) the occupation sums converge to d int\_0\^{}t h(B), (19) the right-endpoint Riemann sums converge to int\_0\^{}t h(B), (20) the quadratic-variation-weighted sums converge to d int\_0\^{}t h(B). Eq. (41) enters only through the hypothesis h41 : Eq41Statement d T (alternative proof: eq\_41\_statement; original authors' proof: appendix\_B\_original.eq\_41).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBLr.lean}{WeakPathwiseIto/Appendix/AppendixBLr.lean}}\par\smallskip

\subsection{\texorpdfstring{Localization to \(L^p_{\mathrm{loc}}\) and eq. (18)}{Localization to L\^{}p\_\{\textbackslash mathrm\{loc\}\} and eq. (18)}}\label{localization-to-lp_mathrmloc-and-eq.-18}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~28, Appendix B, localization (AI paraphrase)}

To extend to \(h\in L^p_{\rm loc}(\mathbb R^d)\), truncate via \(h_R:=h\mathbf{1}_{\overline B(0,R)}\) for each integer \(R\geq 1\). Every \(h_R\) lies in \(L^r(\mathbb R^d)\), so, outside a single polar set of starting points obtained by combining the exceptional sets of all \(R\geq 1\), the global \(L^r\) limits hold almost surely for every \(R\geq 1\) at once. By path continuity, almost every trajectory remains inside \(\overline B(0,R)\) throughout \([0,T]\) for some \(R\in\mathbb N\). Because \(Q_i^n\subseteq\overline B(b_i^n,|\Delta_i^n B|)\) and \(\max_i|\Delta_i^n B|\to 0\), for all sufficiently large \(n\) every ball satisfies \[Q_i^n\subseteq\overline B(0,R+1),\qquad 0\leq i<m(n).\] Hence for large \(n\) all discrete sums and time integrals of \(h\) agree identically with those of \(h_{R+1}\), yielding the local result from the convergence for \(h_{R+1}\).
\end{sourcequote}

For h in L\^{}p\_loc (every truncation h 1\_\{closedBall 0 R\} in L\^{}p), r = min(p, 2): each truncation lies in L\^{}r (finite-measure support), AppendixBLr applies to every h\_R (R in N), and since the Brownian path is bounded on {[}0, T{]} and its increments eventually have size at most 1, all sums and time integrals for h coincide (eventually in n) with those for h\_\{R+1\}.

Eq. (18) then follows from (17) at t = T applied to \textbar h\textbar.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}tendsto\allowbreak{}Uniformly\allowbreak{}On\_\allowbreak{}loc}). Assume eq. (41) in its general reward form. Let \(T>0\), \(p>1\), \(r=\min(p,2)\), let \((π_n)\) satisfy eq. (16) \(\sum_n|π_n|^{r-1}<\infty\), and let \(h\) be Borel with \(h\,\mathbf 1_{\bar B(0,R)}\in L^p\) for every \(R\) (\(h\in L^p_{loc}\)). Then there is a polar set \(E\) such that for \(x\notin E\), \(\mathbb P_x\)-a.s., \(s\mapsto h(B(s))\) is integrable on \((0,T]\), the occupation sums of \(|h|\) are eventually finite, and the convergences (17), (19) and (20) hold uniformly in \(t\in[0,T]\); this is the localization of the \(L^r\) case.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B.\allowbreak{}occupation\allowbreak{}Seminorm\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}tendsto}). If \(h\) is measurable, the occupation sums \(\sum_i\int|h|\,L^{n,i}_{ω}\) of \(|h|\) along \(π_n\) are eventually finite, and their real values converge to \(L\), then the occupation seminorm \(\|h\|_{W^0_{ω,π}}\) equals \(L\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBLocal.lean}{WeakPathwiseIto/Appendix/AppendixBLocal.lean}}\par\smallskip

\subsection{Original authors' proof: eqs. (39)--(41)}\label{original-authors-proof-eqs.-3941}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, eqs. (39)--(41) (AI paraphrase)}

Define the martingale differences \(D_i(h):=Y_i(h)-\mathbb E_x[Y_i(h)\mid\mathcal F_{t_i^n}]\). For \(1<r\leq 2\), the moment inequality for discrete martingales---a consequence of the discrete Burkholder--Davis--Gundy inequality together with \((\sum_i|D_i|^2)^{r/2}\leq\sum_i|D_i|^r\)---yields \[\mathbb E_x\max_{k\leq m(n)}\left|\sum_{i<k}D_i(h)\right|^r
\leq C_r\sum_i\mathbb E_x|D_i(h)|^r.\tag{39}\] Jensen's inequality for conditional expectations bounds the right-hand side by a constant times (38), so (16) and Borel--Cantelli imply \[\max_{k\leq m(n)}\left|\sum_{i<k}D_i(h)\right|\longrightarrow0\tag{40}\] almost surely, provided the starting point avoids a polar set.

For the conditional expectations, take \(a=1\) in (37), substitute \(s=cu\), and apply (35) to obtain \begin{align*}
\mathbb E_x[Y_i(h)\mid\mathcal F_{t_i^n}]
&\leq C\int_0^{\Delta t_i^n}P_u(Mh)(b_i^n)\,du\\
&= C\mathbb E_x[V_i(h)\mid\mathcal F_{t_i^n}],
\end{align*} where \(V_i(h):=\int_{t_i^n}^{t_{i+1}^n}Mh(B(s))\,ds\). Because \(Mh\in L^r(\mathbb R^d)\) by the maximal inequality, Lemma A.1 applied to \((Mh)^r\) gives \[\mathbb E_x\int_0^T (Mh)^r(B(s))\,ds<\infty\] outside a polar set, and Jensen's inequality gives \[\sum_i\mathbb E_x[V_i(h)^r]\leq|\pi_n|^{r-1}\mathbb E_x\int_0^T(Mh)^r(B(s))\,ds.\] The estimate (39), combined with the Borel--Cantelli lemma, applied to the martingale differences built from \(V_i(h)\) yields \(\sum_i(\mathbb E_x[V_i(h)\mid\mathcal F_{t_i^n}]-V_i(h))\to 0\) almost surely. Together with (40), this gives, for each of the three choices of \(Y_i(h)\), \[\limsup_n\sum_i Y_i(h)\leq C\int_0^T Mh(B(s))\,ds,\tag{41}\] with constants independent of \(h\).
\end{sourcequote}

\begin{description}
\item[This file follows the martingale argument of Ananova--Cont (v3, Appendix B) for eqs. (39)--(41).]
\hfill
\begin{itemize}
\item
  the martingale differences \texttt{D\_i(h)\ =\ Y\_i(h)\ -\ E\_x{[}Y\_i(h)\ \textbar{}\ 𝓕\_\{t\_i\}{]}} (genuine conditional expectations, \texttt{cond\allowbreak{}Exp}, for the filtration \texttt{𝓕\_\{t\_0\}\ ≤\ …\ ≤\ 𝓕\_\{t\_m\}} of the partition); * eq. (39) (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}eq\_\allowbreak{}39}), conditional Jensen (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}sub\_\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}le}), eq. (38) and Borel--Cantelli give eq. (40) (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}eq\_\allowbreak{}40}): \texttt{max\_\{k\ ≤\ m(n)\}\ \textbar{}∑\_\{i\textless{}k\}\ D\_i(h)\textbar{}\ →\ 0} almost surely; * the conditional means are identified with the explicit Gaussian integrals \texttt{E\_x{[}Y\_i\ \textbar{}\ 𝓕\_\{t\_i\}{]}\ =\ ∫\ p\_\{Δt\_i\}(u)\ Φ\_\{Δt\_i\}(b\_i,\ u)\ du} and \texttt{E\_x{[}V\_i\ \textbar{}\ 𝓕\_\{t\_i\}{]}\ =\ ∫\_0\^{}\{Δt\_i\}\ P\_u(Mh)(b\_i)\ du}, bounded by eq. (37) (\texttt{a\ =\ 1}), \texttt{s\ =\ cu} and eq. (35): \texttt{E\_x{[}Y\_i\ \textbar{}\ 𝓕\_\{t\_i\}{]}\ ≤\ C\ E\_x{[}V\_i(h)\ \textbar{}\ 𝓕\_\{t\_i\}{]}}, \texttt{V\_i(h)\ =\ ∫\_\{t\_i\}\^{}\{t\_\{i+1\}\}\ Mh(B(s))\ ds}; * Jensen (Hölder) \texttt{∑\_i\ E\_x\ V\_i\^{}r\ ≤\ \textbar{}π\_n\textbar{}\^{}\{r-1\}\ E\_x\ ∫\_0\^{}T\ (Mh)\^{}r(B)}, eq. (39) and Borel--Cantelli for the martingale differences of \texttt{V\_\allowbreak{}i(h)}, and the combination give eq. (41) (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}eq\_\allowbreak{}41}). \textbf{Route notes.} (i) eq. (39) is proved by von Bahr--Esseen + Doob \texttt{L\^{}r} instead of discrete BDG (see \texttt{Stochastic/\allowbreak{}Von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}lean}); (ii) the conditional means are computed explicitly against the Gaussian increment law (Markov property, \texttt{lintegral\_\allowbreak{}past\_\allowbreak{}increment} and \texttt{lintegral\_\allowbreak{}mul\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}eq}) and identified with \texttt{cond\allowbreak{}Exp} by the defining property.
\end{itemize}
\end{description}

\textbf{Alignment notes.} Original authors' proof. Genuine conditional expectations (Mathlib \texttt{cond\allowbreak{}Exp}) along the partition filtration; \(\mathbb E_x[Y_i|\mathcal F_{t_i}]\) is identified with the explicit Gaussian integral via the Markov property; eq. (40) is stated for a general interval reward; indices beyond \(m(n)\) are padded with \(0\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}sup\_\allowbreak{}sum\_\allowbreak{}sub\_\allowbreak{}cond\allowbreak{}Exp}). Let, for each \(n\), \(X^n_i\) be \(𝓕^n_{i+1}\)-measurable and in \(L^r\), \(1 < r ≤ 2\), with \(∑_n ∑_{i<m(n)} E|X^n_i|^r < ∞\). Then the martingale differences \(D^n_i = X^n_i - E[X^n_i | 𝓕^n_i]\) satisfy \(\max _{k ≤ m(n)} |∑_{i<k} D^n_i| → 0\) almost surely (eq. (39), conditional Jensen, Borel--Cantelli).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}to\allowbreak{}Real\_\allowbreak{}ae\_\allowbreak{}eq}). Identification of a conditional expectation by its defining property: if \(M\) is \(𝓖\)-measurable and \(∫_A Y = ∫_A M\) for all \(A ∈ 𝓖\), \(E Y < ∞\), then \(E[Y | 𝓖] = M\) a.s. (as real numbers).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}enorm\_\allowbreak{}to\allowbreak{}Real\_\allowbreak{}le}). For every \(t\in[0,\infty]\), the extended norm of the real number obtained from \(t\) (with \(\infty\mapsto 0\)) is at most \(t\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}le\_\allowbreak{}one\_\allowbreak{}add\_\allowbreak{}rpow}). For \(a\in[0,\infty]\) and \(p\ge1\), \(a \le 1 + a^p\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}lintegral\_\allowbreak{}ne\_\allowbreak{}top\_\allowbreak{}of\_\allowbreak{}rpow}). On a probability space, if \(Y\ge0\) is measurable, \(p\ge1\) and \(E\,Y^p<\infty\), then \(E\,Y<\infty\), since \(E\,Y \le 1 + E\,Y^p\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}to\allowbreak{}Real\_\allowbreak{}of\_\allowbreak{}lintegral\_\allowbreak{}rpow}). If \(Y:Ω\to[0,\infty]\) is measurable, \(r>0\) and \(E\,Y^r<\infty\), then the real random variable \(Y\) (with \(\infty\mapsto0\)) lies in \(L^r\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}rpow\_\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}le}). Hölder's inequality on a set: for \(s\subsetℝ\), \(f:ℝ\to[0,\infty]\) measurable on \(s\) and \(r>1\), \(\left(\int_s f\right)^r \le |s|^{r-1}\int_s f^r\), where \(|s|\) is the Lebesgue measure of \(s\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}part\allowbreak{}Filtration}). The filtration \(𝓕_{t_0} ≤ 𝓕_{t_1} ≤ … ≤ 𝓕_{t_m}\) of a partition (constant from \(i = m\) on).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}part\allowbreak{}Filtration\_\allowbreak{}of\_\allowbreak{}lt}). For a partition \(π\) and \(i<m\), the \(i\)-th σ-algebra of the partition filtration is \(𝓕^{π}_i = 𝓕_{t_i}\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}part\allowbreak{}Filtration\_\allowbreak{}succ\_\allowbreak{}of\_\allowbreak{}lt}). For \(i<m\), \(𝓕^{π}_{i+1} = 𝓕_{t_{i+1}}\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}fin\allowbreak{}Seq}). A family indexed by the intervals of \(π\), extended by \(0\) to all \(i ∈ ℕ\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}sum\_\allowbreak{}range\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}fin}). If \(F:\mathbb N\to M\) agrees with \(g\) on the interval indices \(i<m\) of \(π\) (values in an additive commutative monoid \(M\)), then \(\sum_{i<m}F(i) = \sum_{i\in\mathrm{Fin}\,m} g(i)\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}fin\allowbreak{}Seq\_\allowbreak{}fin}). On an interval index \(i<m\), the extension by zero of a family \((f_i)_{i<m}\) takes the value \(f_i\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}strongly\allowbreak{}Measurable\_\allowbreak{}fin\allowbreak{}Seq}). If each \(f_i\) is \(𝓕_{t_{i+1}}\)-measurable, then the extension by zero \((f_i)_{i\in\mathbb N}\) is adapted to the shifted partition filtration: its \(i\)-th term is \(𝓕^{π}_{i+1}\)-measurable for every \(i\in\mathbb N\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}fin\allowbreak{}Seq}). If every \(f_i\), \(i<m\), lies in \(L^p(μ)\), then every term of the extension by zero lies in \(L^p(μ)\).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}reward\allowbreak{}Seq}). \(Y_i\) as a sequence of real random variables (eq. (36)).

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}time\allowbreak{}Seq}). \(V_i(G) = ∫_{t_i}^{t_{i+1}} G(B(s)) ds\) as a sequence of real random variables.

\textbf{Definition} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}reward\allowbreak{}Mean}). The conditional mean \(E_x[Y_i | 𝓕_{t_i}] = ∫ p_{Δt_i}(u) Φ_{Δt_i}(b_i, u) du\) (Markov property).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}measurable\_\allowbreak{}reward\_\allowbreak{}natural\allowbreak{}Sigma}). If \(Φ_{τ}\) is measurable for each \(τ\), the interval reward \(Y_i = Φ_{Δt_i}(b_i, Δ_iB)\) is \(𝓕_{t_{i+1}}\)-measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}measurable\_\allowbreak{}reward\allowbreak{}Mean}). The conditional mean is \(𝓕_{t_i}\)-measurable.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}reward\_\allowbreak{}eq}). For a starting point \(x\), measurable \(Φ\), a partition \(π\), \(i<m\) and \(A\in𝓕_{t_i}\): \(\int_A Y_i\,d\mathbb P_x = \int_A E_x[Y_i\mid𝓕_{t_i}]\,d\mathbb P_x\), where the conditional mean is an explicit integral against the Gaussian transition kernel (Markov property).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}set\allowbreak{}L\allowbreak{}Integral\_\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}eq}). For measurable \(G\ge0\) and \(A\in𝓕_{t_i}\): \(\int_A V_i(G)\,d\mathbb P_x = \int_A\int_0^{Δt_i} P_uG(b_i)\,du\,d\mathbb P_x\), where \(V_i(G) = \int_{t_i}^{t_{i+1}}G(B(s))\,ds\) and \(P_u\) is the heat semigroup.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}reward\allowbreak{}Mean\_\allowbreak{}le}). If the one-step mean of \(Φ\) obeys eq. (37) with \(a = 1\) and \(g = |h|\), then \(E_x[Y_i | 𝓕_{t_i}] ≤ C C' ∫_0^{Δt_i} P_u(Mh)(b_i) du\) (substitution \(s = 16u\) and eq. (35)); \(C'\) depends only on \(d\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}lintegral\_\allowbreak{}ne\_\allowbreak{}top\_\allowbreak{}of\_\allowbreak{}tsum}). If \(\sum_n\sum_i\int F_{n,i}\,dμ<\infty\) for nonnegative \(F_{n,i}\), then each \(\int F_{n,i}\,dμ\) is finite.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}of\allowbreak{}Real\_\allowbreak{}abs\_\allowbreak{}le\_\allowbreak{}i\allowbreak{}Sup}). For a real sequence \((a_k)\) and \(m\in\mathbb N\), \(|a_m| \le \max_{k\le m}|a_k|\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}eq\_\allowbreak{}40}). \textbf{Eq. (40)} (fluctuation-vanishes; Theorem 5.2, Appendix B, original authors' proof). Let \(1 < r ≤ 2\) and let \(Y_i = Φ_{Δt_i}(b_i, Δ_i B)\) be an interval reward with \(∑_n ∑_i E_x Y_i^r < ∞\) (eq. (38) with eq. (16); finite outside a polar set by Lemma A.1). Then the martingale differences \(D_i(h) = Y_i - E_x[Y_i | 𝓕_{t_i}]\) satisfy, \(P_x\)-a.s., \(\max _{k ≤ m(n)} |∑_{i<k} D_i(h)| → 0\). Proof: eq. (39), conditional Jensen, Borel--Cantelli.

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}time\allowbreak{}Integral\_\allowbreak{}rpow\_\allowbreak{}le}). For \(T\ge0\), measurable \(G\ge0\), \(r>1\), a partition \(π\) and \(i<m\): \(V_i(G)^r \le |π|^{r-1}\,V_i(G^r)\) pathwise, by Hölder's inequality on \([t_i,t_{i+1}]\).

\textbf{Theorem} (\texttt{appendix\_\allowbreak{}B\_\allowbreak{}original.\allowbreak{}eq\_\allowbreak{}41}). \textbf{Eq. (41)} (occupation-domination; Theorem 5.2, Appendix B, \textbf{original authors' proof}), in its general reward form: for \(d ≥ 1\), \(T > 0\) there is \(C' < ∞\) (depending only on \(d\)) such that, under eq. (37) (\(a = 1\)), \(∑_n ∑_i E_x Y_i^r < ∞\), \(∑_n |π_n|^{r-1} < ∞\) and \(E_x ∫_0^T (Mh)^r(B) < ∞\), \(P_x\)-a.s. \(\limsup _n ∑_i Y_i(h) ≤ C C' ∫_0^T Mh(B(s)) ds\). Route (paper): \(Y_i = D_i(h) + E_x[Y_i | 𝓕_{t_i}]\), eq. (40); \(E_x[Y_i | 𝓕_{t_i}] ≤ C E_x[V_i(h) | 𝓕_{t_i}]\); Jensen \(∑_i E_x V_i^r ≤ |π_n|^{r-1} E_x ∫_0^T (Mh)^r(B)\), eq. (39) + Borel--Cantelli for the martingale differences of \(V_i(h)\), and \(∑_i V_i(h) ≤ ∫_0^T Mh(B)\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/AppendixBOriginal.lean}{WeakPathwiseIto/Appendix/AppendixBOriginal.lean}}

\subsection{Lemma C.1 (endpoint estimates)}\label{lemma-c.1-endpoint-estimates}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~28, Lemma C.1 (AI paraphrase)}

\textbf{Lemma C.1.} Assume \(1<p<\infty\), let \(\pi\) satisfy the mesh condition (16) with \(r=\min(p,2)\), and assume bounded successive step ratios \[M_2:=\sup_{n,\,1\leq i<m(n)}\frac{\Delta t_i^n}{\Delta t_{i-1}^n}<\infty.\] Then for any fixed finite-valued nonnegative Borel function \(g\in L^p(\mathbb R^d)\), there is a polar set such that, for every starting point outside it, almost surely, \[\limsup_n\sum_{i\geq1}|\Delta_i^n B|^2\big(g(b_i^n)+g(b_{i+1}^n)\big)
\leq d(1+M_2)\int_0^T g(B(s))\,ds.\tag{42}\]
\end{sourcequote}

Under eq. (16) with \texttt{r\ =\ min(p,\ 2)} and \texttt{M₂\ \textless{}\ ∞}, for nonnegative Borel \texttt{g\ ∈\ L\^{}p}, outside a polar set, almost surely \texttt{limsup\_n\ ∑\_\{i\ ≥\ 1\}\ \textbar{}Δ\_i\^{}n\ B\textbar{}\textsuperscript{2}\ (g(b\_i\^{}n)\ +\ g(b\_\{i+1\}\^{}n))\ ≤\ d\ (1\ +\ M₂)\ ∫\_0\^{}T\ g(B(s))\ ds} (eq. (42)).

Route. As in the paper: right endpoints from eq. (20) (Theorem 5.2); left endpoints from the martingale differences \texttt{D\_i\ =\ g(b\_i)(\textbar{}Δ\_i\ B\textbar{}\textsuperscript{2}\ -\ d\ Δt\_i)}, whose \texttt{r}-th moments are bounded by \texttt{C\ M₂\^{}r\ ∑\_\{i\ ≥\ 1\}\ (Δt\_\{i-1\})\^{}r\ E\_x\ g(b\_i)\^{}r} and eq. (38) for the right-endpoint time sums; then \texttt{∑\_\{i\ ≥\ 1\}\ Δt\_i\ g(b\_i)\ ≤\ M₂\ ∑\_\{i\ ≥\ 0\}\ Δt\_i\ g(b\_\{i+1\})} and eq. (19); localization to balls for \texttt{p\ \textgreater{}\ 2}. Difference: the martingale moment inequality (39)-(40) + Borel--Cantelli step is replaced by the truncation / \texttt{L\textsuperscript{2}}-orthogonality / Borel--Cantelli argument of the alternative proof of Theorem 5.2 (only the upper bound \texttt{E{[}\textbar{}Δ\_i\ B\textbar{}\textsuperscript{2}\ g(b\_i)\ \textbar{}\ 𝓕\_\{t\_i\}{]}\ ≤\ d\ Δt\_i\ g(b\_i)} for the truncated means is used), and the \texttt{i\ =\ 0} term of the moment sum is bounded directly (\texttt{b\_\allowbreak{}0\ =\ x}).

\textbf{Alignment notes.} Readings: the limsup in \(\mathbb R\) is stated together with eventual boundedness; \(M_2\) is a supremum over \(n\ge1\); ``finite-valued'' means \(g:\mathbb R^d\to\mathbb R\); \(d\ge1\) is explicit. Route: right endpoints from eq. (20); left endpoints through the alternative truncation and \(L^2\)-orthogonality step instead of the martingale inequality (39)--(40).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}inc\allowbreak{}Law}). \(∫ |u|^{2} p_{τ}(u) du = d τ\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}heat\allowbreak{}Semigroup\_\allowbreak{}one}). \(P_s 1 = 1\) for \(s > 0\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}rpow\_\allowbreak{}le}). \(∫ p_{τ}(u) |u|^{2r} du ≤ C τ^r\) for \(0 ≤ r ≤ 2\), \(C = 64 \cdot  16^{d/2}\).

\textbf{Definition} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}left\allowbreak{}Qv\allowbreak{}Reward}). The left-endpoint quadratic reward \(Φ_{τ}(y, u) = |u|^{2} |g(y)|\), so that the interval reward is \(|Δ_i B|^{2} |g(b_i)|\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}measurable\_\allowbreak{}left\allowbreak{}Qv\allowbreak{}Reward}). The left-endpoint quadratic reward is Borel.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}trunc\allowbreak{}Mean\_\allowbreak{}le}). For \(g ≥ 0\) the truncated conditional mean of \(|Δ_i B|^{2} g(b_i)\) given \(𝓕_{t_i}\) is at most \(d Δt_i g(b_i)\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}lintegral\_\allowbreak{}reward\_\allowbreak{}rpow\_\allowbreak{}le}). Independence of increments and the Gaussian moment bound, \(E_x (|Δ_i B|^{2} |g(b_i)|)^r ≤ C (Δt_i)^r E_x |g(b_i)|^r\).

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1.\allowbreak{}exists\_\allowbreak{}polar\_\allowbreak{}ae\_\allowbreak{}tendsto\_\allowbreak{}fluct}). For \(1 ≤ r ≤ 2\), \(π\) with eq. (16), \(M_{2} < ∞\) and \(g ∈ L^r\) Borel, outside a polar set, almost surely \(∑_{i ≥ 1} |Δ_i B|^{2} |g(b_i)| - ∑_{i ≥ 1} m_i → 0\) (\(m_i\) the truncated conditional means). The moment sum \(∑_n ∑_i E_x Y_i^r\) is bounded as in the paper (\(Δt_i ≤ M_{2} Δt_{i-1}\) and eq. (38) for the right-endpoint time rewards), but the martingale moment inequality is replaced by the truncation and \(L^{2}\)-orthogonality argument of the alternative proof of Theorem 5.2.

\textbf{Theorem} (\texttt{lemma\_\allowbreak{}C\_\allowbreak{}1}). \textbf{Lemma C.1} (Appendix C, eq. (42), endpoint estimates for Brownian paths). Let \(1 < p < ∞\), let \(π\) satisfy eq. (16) with \(r = \min (p, 2)\), and suppose that \(M_{2} := \sup _{n, 1 ≤ i < m(n)} Δt_i^n / Δt_{i-1}^n < ∞\). Fix any nonnegative Borel function \(g ∈ L^p(ℝ^d)\) taking only finite values. Then, for starting points outside some polar set, almost surely, \(\limsup _n ∑_{i ≥ 1} |Δ_i^n B|^{2} (g(b_i^n) + g(b_{i+1}^n)) ≤ d (1 + M_{2}) ∫_0^T g(B(s)) ds\). The real \(\limsup\) is stated together with eventual boundedness of the sums, so it is the genuine limit superior. \(d ≥ 1\) is explicit (as in Theorem 5.2). Proof: the right-endpoint terms by eq. (20) of Theorem 5.2; the left-endpoint terms by the martingale step (applied to \(g 1_{\bar{B}(0,R)} ∈ L^r\), \(R ∈ ℕ\)), the bound \(E[|Δ_i B|^{2} g(b_i) | 𝓕_{t_i}] ≤ d Δt_i g(b_i)\), \(∑_{i ≥ 1} Δt_i g(b_i) ≤ M_{2} ∑_{i ≥ 0} Δt_i g(b_{i+1})\) and eq. (19); localization to balls by boundedness of the path.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Appendix/LemmaC1.lean}{WeakPathwiseIto/Appendix/LemmaC1.lean}}

\clearpage
\section{Stochastic integration infrastructure}\label{stochastic-integration-infrastructure}

Stochastic-integration infrastructure that v3 needs and that neither Mathlib nor the vendored libraries provide: Brownian increments and their law, the elementary and \(L^2\) It\^{o} calculus, Doob's weak-type and \(L^r\) maximal inequalities, a Lenglart-type energy bound, the general local It\^{o} integral of Proposition 5.4 with its locality and limit theorems, and the von Bahr--Esseen moment inequality used by the original authors' proof of Theorem 5.2. The paper invokes these as standard facts.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{Writeup-Stochastic-36f00174c5.png}
\caption{Module dependencies within Stochastic integration infrastructure}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\subsection{Brownian increments and elementary It\^{o} calculus}\label{brownian-increments-and-elementary-ituxf4-calculus}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~26, Appendix B, increments of \(B\) (AI paraphrase)}

Under \(\mathbb P_x\), for every starting point \(x\in\mathbb R^d\), Brownian motion satisfies \([B]_\pi(t)=t I_d\) almost surely. To see this, fix coordinates \(j,k\) and observe that for each \(n\) the increments \[\Delta_i^n B^j\Delta_i^n B^k-\delta_{jk}\Delta t_i^n\] (with \(\delta_{jk}\) the Kronecker symbol) are independent, mean-zero random variables whose summed variances are bounded by \(C_d T|\pi_n|\). Applying Doob's \(L^2\) maximal inequality together with Borel--Cantelli and \(\sum_n|\pi_n|<\infty\) shows that the partial sums vanish uniformly over the partition nodes; since \(|\pi_n|\to 0\), the quadratic variation identity holds uniformly for \(t\in[0,T]\) when the sums run over the partition intervals completed by time \(t\).
\end{sourcequote}

Formerly \texttt{Main/\allowbreak{}Proposition53Steps.\allowbreak{}lean} (v2 Proposition 5.3); namespace \texttt{brownian\allowbreak{}Ito} (was \texttt{proposition\_\allowbreak{}5\_\allowbreak{}3}).

The step labels A--E below are those of the v2 proof of Proposition 5.3; v3 Proposition 5.4 and Appendix B use steps A and B. Route A (approved): a direct \texttt{d}-dimensional elementary It\^{o} calculus for the canonical process \texttt{B} under \texttt{\ensuremath{\mathbb{P}}\_\allowbreak{}x} and its natural filtration. * \textbf{Step A} (this file, first part): \texttt{B} under \texttt{\ensuremath{\mathbb{P}}\_\allowbreak{}x} has increments independent of the past \texttt{𝓕\_\allowbreak{}s\ =\ σ(B(v)\ :\ v\ ≤\ s)}, with covariance \texttt{(t\ -\ s)\ I}; hence the elementary isometry inputs \texttt{E⟨ξ,\ B\_t\ -\ B\_s⟩\textsuperscript{2}\ =\ (t\ -\ s)\ E\textbar{}ξ\textbar{}\textsuperscript{2}} and the vanishing of cross terms. * \textbf{Step B}: elementary isometry (the \texttt{L\textsuperscript{2}} construction of the stopped integrals). * \textbf{Step C}: \texttt{\ensuremath{\nabla}F\_\allowbreak{}m(B)\ →\ G(B)} in \texttt{L\textsuperscript{2}(ds)} in probability, off a polar set. * \textbf{Step D}: Riemann sums along \texttt{π} converge in probability to the It\^{o} integral. * \textbf{Step E}: assembly of the v2 \texttt{proposition\_\allowbreak{}5\_\allowbreak{}3} (removed in v3).

\textbf{Alignment notes.} Relocated from the v2 Proposition 5.3 files (step labels A--E of the v2 proof).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}i\allowbreak{}Indep\allowbreak{}Fun\_\allowbreak{}bool}). A family of two random variables is mutually independent as soon as its two members are independent.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}indep\allowbreak{}Fun\_\allowbreak{}coords\_\allowbreak{}past\_\allowbreak{}shift}). For independent real Brownian motions \(W^1, …, W^d\) and \(s ≥ 0\), the past \((W^i_v)_{i, v ≤ s}\) is independent of the shifted increments \((W^i_{s+u} - W^i_s)_{i, u}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}indep\allowbreak{}Fun\_\allowbreak{}map\_\allowbreak{}of\_\allowbreak{}comp}). Independence transfers to an image measure: if \(f ∘ G\) and \(g ∘ G\) are independent under \(Q\), then \(f\) and \(g\) are independent under the image measure \(G_*Q\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}B}). The canonical coordinate \(B(t)\) is measurable on \(Ω\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}indep\allowbreak{}Fun\_\allowbreak{}past\_\allowbreak{}increment}). Under \(\ensuremath{\mathbb{P}}_x\), for \(0 ≤ s ≤ t ≤ T\), the past path \((B(v))_{v ≤ s}\) is independent of the increment \(B(t) - B(s)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}indep\_\allowbreak{}natural\allowbreak{}Sigma\_\allowbreak{}increment}). Under \(\ensuremath{\mathbb{P}}_x\), for \(0 ≤ s ≤ t ≤ T\), \(B(t) - B(s)\) is independent of the natural \(σ\)-algebra \(𝓕_s\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}exists\_\allowbreak{}rep\_\allowbreak{}increment}). There is a concrete representation of \(\mathbb P_x\) as the image of a probability measure \(Q\) under a map \(G\) built from independent real Brownian motions \(W^1,\dots,W^d\), under which \(B(t)-B(s) = \sum_i(W^i_t-W^i_s)e_i\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}coord\_\allowbreak{}sum\_\allowbreak{}smul\_\allowbreak{}basis\allowbreak{}Vec}). The \(i\)-th coordinate of \(∑_j a_j e_j\) is \(a_i\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}coord}). Each coordinate map \(v\mapsto v^i\) on \(ℝ^d\) is measurable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}increment\_\allowbreak{}moments}). Under \(\ensuremath{\mathbb{P}}_x\), for \(0 ≤ s ≤ t ≤ T\), the increment \(B(t) - B(s)\) is square integrable, centred, with covariance \((t - s) I\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}coord\_\allowbreak{}apply}). The coordinate \(v^i = ⟨v, e_i⟩\) is the \(i\)-th entry of \(v\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}inner\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}coord}). \(⟨v, w⟩ = ∑_i v^i w^i\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}norm\_\allowbreak{}sq\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}coord}). \(|v|^{2} = ∑_i (v^i)^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}indep\allowbreak{}Fun\_\allowbreak{}natural\allowbreak{}Sigma\_\allowbreak{}increment}). An \(𝓕_s\)-measurable real variable is independent of any measurable function of \(B(t) - B(s)\) under \(\ensuremath{\mathbb{P}}_x\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}integral\_\allowbreak{}inner\_\allowbreak{}increment\_\allowbreak{}sq}). For \(0 ≤ s ≤ t ≤ T\) and \(ξ ∈ L^{2}(\ensuremath{\mathbb{P}}_x)\) \(𝓕_s\)-measurable, \(E⟨ξ, B(t) - B(s)⟩^{2} = (t - s) E|ξ|^{2}\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}inner\_\allowbreak{}increment}). For \(ξ ∈ L^{2}\) \(𝓕_s\)-measurable, \(⟨ξ, B(t) - B(s)⟩ ∈ L^{2}(\ensuremath{\mathbb{P}}_x)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}integral\_\allowbreak{}inner\_\allowbreak{}increment\_\allowbreak{}mul\_\allowbreak{}eq\_\allowbreak{}zero}). For \(0\le s\le t\le s'\le t'\le T\), \(ξ\in L^2\) \(𝓕_s\)-measurable and \(\ensuremath{\eta}\in L^2\) \(𝓕_{s'}\)-measurable: \(E_x\big[⟨ξ,B(t)-B(s)⟩⟨\ensuremath{\eta},B(t')-B(s')⟩\big] = 0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}disjoint\_\allowbreak{}Ioc\_\allowbreak{}grid}). The grid intervals \((s_j, s_{j+1}]\) of a monotone grid are pairwise disjoint.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}norm\_\allowbreak{}sq\_\allowbreak{}elementary\allowbreak{}Value}). \(|∑_j ξ_j 1_{(s_j, s_{j+1}]}(u)|^{2} = ∑_j |ξ_j|^{2} 1_{(s_j, s_{j+1}]}(u)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}integral\_\allowbreak{}sq\_\allowbreak{}elementary\allowbreak{}Integral}). \(E[(∑_j ⟨ξ_j, B(s_{j+1}) - B(s_j)⟩)^{2}] = ∑_j (s_{j+1} - s_j) E|ξ_j|^{2}\) (diagonal terms by the one-step isometry, off-diagonal terms vanish).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/BrownianIncrements.lean}{WeakPathwiseIto/Stochastic/BrownianIncrements.lean}}

\subsection{The law of Brownian increments and path facts}\label{the-law-of-brownian-increments-and-path-facts}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~24, Appendix A, the Brownian transition density (AI paraphrase)}

Denote by \(p_s(z)=(2\pi s)^{-d/2}\exp(-|z|^2/(2s))\) (\(s>0\)) the \(d\)-dimensional Brownian heat kernel and by \(P_s\) the associated semigroup.
\end{sourcequote}

Formerly the v2-only parts of \texttt{Appendix/\allowbreak{}Normalized\allowbreak{}Quadratic\allowbreak{}Density.\allowbreak{}lean} (Gaussian law of increments, independence of increments over a partition, coordinates of \texttt{B}) and \texttt{Main/\allowbreak{}Theorem52Path\allowbreak{}Steps.\allowbreak{}lean} (\texttt{B(0)\ =\ x₀}, continuity).

Namespace \texttt{brownian\allowbreak{}Ito} (was \texttt{lemma\_\allowbreak{}A\_\allowbreak{}1} / \texttt{theorem\_\allowbreak{}5\_\allowbreak{}2}). Used by Appendix/BrownianQuadraticVariation, Appendix B, Corollary 5.3 and Proposition 5.5.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}B\_\allowbreak{}of\allowbreak{}Coords}). On \([0,T]\), the canonical process of the path built from \(x\) and real paths \(W^1,\dots,W^d\) is \(B(t) = x+\sum_iW^i(t)e_i\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}has\allowbreak{}Law\_\allowbreak{}sum\_\allowbreak{}smul\_\allowbreak{}basis\allowbreak{}Vec}). Independent standard normal coordinates \(Y^1, …, Y^d\) give \(∑_i Y^i e_i ∼ N(0, I_d)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}has\allowbreak{}Law\_\allowbreak{}increment}). For \(0 ≤ s < t ≤ T\), \((t - s)^{-1/2} (B(t) - B(s)) ∼ N(0, I_d)\) under \(\ensuremath{\mathbb{P}}_x\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}has\allowbreak{}Gaussian\allowbreak{}Law\_\allowbreak{}coord\allowbreak{}Increments}). For independent real Brownian motions \(W^1, …, W^d\) and times \(t_0 ≤ \ensuremath{\cdots} ≤ t_m\), all coordinate increments \(W^i(t_{k+1}) - W^i(t_k)\) are jointly Gaussian.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}covariance\_\allowbreak{}coord\allowbreak{}Increments\_\allowbreak{}eq\_\allowbreak{}zero}). Increments over different cells are uncorrelated (same coordinate: independent increments; different coordinates: independence).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}i\allowbreak{}Indep\allowbreak{}Fun\_\allowbreak{}map\_\allowbreak{}of\_\allowbreak{}comp}). Independence of \(f_i ∘ g\) under \(Q\) gives independence of \(f_i\) under the image measure.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}i\allowbreak{}Indep\allowbreak{}Fun\_\allowbreak{}increments}). The increments of \(B\) over the cells of a partition are independent under \(\ensuremath{\mathbb{P}}_x\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}ae\_\allowbreak{}path\_\allowbreak{}zero}). For \(T\ge0\), \(\mathbb P_{x_0}\)-almost every path starts at \(x_0\): \(B(0) = x_0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}path}). Every path of the canonical Wiener space is continuous on \([0,T]\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/BrownianLaw.lean}{WeakPathwiseIto/Stochastic/BrownianLaw.lean}}\par\smallskip

\subsection{\texorpdfstring{Doob's \(L^r\) maximal inequality}{Doob's L\^{}r maximal inequality}}\label{doobs-lr-maximal-inequality}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, eq. (39) (AI paraphrase)}

For the martingale differences \(D_i(h):=Y_i(h)-\mathbb E_x[Y_i(h)\mid\mathcal F_{t_i^n}]\) and any \(1<r\leq 2\), the discrete martingale moment inequality---deduced from discrete Burkholder--Davis--Gundy and \((\sum_i|D_i|^2)^{r/2}\leq\sum_i|D_i|^r\)---yields \[\mathbb E_x\max_{k\leq m(n)}\left|\sum_{i<k}D_i(h)\right|^r\leq C_r\sum_i\mathbb E_x|D_i(h)|^r.\tag{39}\] Conditional Jensen bounds the right-hand side by a constant multiple of (38), after which (16) and Borel--Cantelli apply.
\end{sourcequote}

Infrastructure for the \textbf{original authors' proof} of Theorem 5.2 (arXiv:2608.07365v3, Appendix B, eq. (martingale-moments)): Mathlib has Doob's weak-type maximal inequality (\texttt{Measure\allowbreak{}Theory.\allowbreak{}maximal\_\allowbreak{}ineq}) but no strong-type \texttt{L\^{}r} version.

Derived by the layer-cake formula and Hölder's inequality: * \texttt{doob\allowbreak{}Lr.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}weak\_\allowbreak{}type}: if \texttt{t\ μ(Y\ ≥\ t)\ ≤\ ∫\_\{Y\ ≥\ t\}\ X} for all \texttt{t\ \textgreater{}\ 0} and \texttt{E\ Y\^{}r\ \textless{}\ ∞}, then \texttt{E\ Y\^{}r\ ≤\ (r/(r-1))\^{}r\ E\ X\^{}r}; * \texttt{doob\allowbreak{}Lr.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}rpow\_\allowbreak{}le}: for a real martingale with \texttt{M\_k\ ∈\ L\^{}r}, \texttt{E\ (max\_\{k\ ≤\ n\}\ \textbar{}M\_k\textbar{})\^{}r\ ≤\ (r/(r-1))\^{}r\ E\ \textbar{}M\_n\textbar{}\^{}r}.

\textbf{Theorem} (\texttt{doob\allowbreak{}Lr.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}Ioc}). \(∫_{(0, y]} t^{r-2} dt = y^{r-1}/(r-1)\) for \(r > 1\), \(y ≥ 0\).

\textbf{Theorem} (\texttt{doob\allowbreak{}Lr.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}weak\_\allowbreak{}type}). If \(0 ≤ Y\), \(X\) measurable, \(E Y^r < ∞\) and \(t μ(Y ≥ t) ≤ ∫_{Y ≥ t} X\) for all \(t > 0\), then \(E Y^r ≤ (r/(r-1))^r E X^r\) (layer cake: \(E Y^r = r ∫_0^{∞} t^{r-1} μ(Y ≥ t) dt ≤ r/(r-1) E[X Y^{r-1}] ≤ r/(r-1) \ensuremath{\Vert}X\ensuremath{\Vert}_r \ensuremath{\Vert}Y\ensuremath{\Vert}_r^{r-1}\)).

\textbf{Theorem} (\texttt{doob\allowbreak{}Lr.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}rpow\_\allowbreak{}le}). \textbf{Doob's \(L^r\) maximal inequality} (discrete time, \(r > 1\); original authors' proof of Theorem 5.2): for a real martingale \(M\) with \(M_k ∈ L^r\), \(E (\max _{k ≤ n} |M_k|)^r ≤ (r/(r-1))^r E |M_n|^r\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/DoobLr.lean}{WeakPathwiseIto/Stochastic/DoobLr.lean}}\par\smallskip

\subsection{The general local It\^{o} integral}\label{the-general-local-ituxf4-integral}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, martingale representation (AI paraphrase)}

Because \(\mathbb E_x Y=0\), the Brownian martingale representation theorem provides a continuous modification \[J(t)=\int_0^t\theta(s)\,dB(s),\qquad \int_0^T|\theta(s)|^2\,ds<\infty\quad\text{a.s.}\]
\end{sourcequote}

The energy \texttt{A(u,\ ω)\ =\ ∫\_0\^{}u\ \textbar{}θ(s,\ ω)\textbar{}\textsuperscript{2}\ ds} of an integrand \texttt{θ}.

\textbf{Definition} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}energy}). The energy \(A(u, ω) = ∫_0^u |θ(s, ω)|^{2} ds\) of an integrand \(θ\).

\textbf{Definition} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}localizing\allowbreak{}Time}). The localizing times \(σ_n = \inf \{t ≥ 0 : ∫_0^t |θ(s)|^{2} ds > n\}\).

\textbf{Definition} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}localized\allowbreak{}Integrand}). The integrand stopped at \(σ_n\): \(θ(u) 1_{u ≤ σ_n}\), so that \(∫_0^{t ∧ σ_n} θ dB = ∫_0^t θ(u) 1_{u ≤ σ_n} dB(u)\).

\textbf{Definition} (\texttt{Is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}). \(J\) is the (general) local It\^{o} integral \(J(t) = ∫_0^t θ(s) \cdot  dB(s)\), \(t ∈ [0, T]\), under \(\ensuremath{\mathbb{P}}_x\), of a progressively measurable integrand \(θ\) with \(∫_0^T |θ(s)|^{2} ds < ∞\) almost surely (the stochastic integral of Proposition 5.4, where no integrability of \(E ∫ |θ|^{2}\) is available). It is the standard localization at \(σ_n = \inf \{t : ∫_0^t |θ|^{2} > n\}\): * the stopped integrals \(J^n(t) := ∫_0^{t ∧ σ_n} θ dB = ∫_0^t θ 1_{u ≤ σ_n} dB\) are \(L^{2}\) stochastic integrals, taken in versions with continuous paths on \([0, T]\); * \(J\) has continuous paths on \([0, T]\) and \(J(t) = J^n(t)\) for \(t ≤ σ_n\). Since \(σ_n ↑ ∞\) a.s., \(J\) is determined up to indistinguishability.

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/IsGeneralLocalItoIntegral.lean}{WeakPathwiseIto/Stochastic/IsGeneralLocalItoIntegral.lean}}\par\smallskip

\subsection{\texorpdfstring{Increments of the \(L^2\) It\^{o} integral}{Increments of the L\^{}2 It\^{o} integral}}\label{increments-of-the-l2-ituxf4-integral}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, the martingale \(J\) (AI paraphrase)}

By the weak \(L^1\) Doob maximal inequality, \(J_m\) converges uniformly in probability to the martingale \(J(t)=\mathbb E_x[Y\mid\mathcal F_t]\) where \((\mathcal F_t)\) is the usual augmentation of the filtration generated by Brownian motion.
\end{sourcequote}

\begin{description}
\item[For the \texttt{L\textsuperscript{2}} It\^{o} integral \texttt{I} of a progressive integrand \texttt{H} (\texttt{Is\allowbreak{}L2Ito\allowbreak{}Integral}).]
\hfill
\begin{itemize}
\item
  \texttt{is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}after\allowbreak{}Integrand}: for \texttt{A\ ∈\ 𝓕\_\allowbreak{}a}, \texttt{1\_\allowbreak{}A\ (I(b)\ -\ I(a))} is the \texttt{L\textsuperscript{2}} integral at time \texttt{b} of \texttt{1\_\{u\ \textgreater{}\ a\}\ 1\_A\ H(u)}; * \texttt{lintegral\_\allowbreak{}indicator\_\allowbreak{}sub\_\allowbreak{}sq}: the conditional isometry \texttt{E{[}1\_A\ (I(b)\ -\ I(a))\textsuperscript{2}{]}\ =\ E{[}1\_A\ ∫\_a\^{}b\ \textbar{}H\textbar{}\textsuperscript{2}{]}}; * \texttt{integral\_\allowbreak{}mul\_\allowbreak{}sub\_\allowbreak{}eq\_\allowbreak{}zero}: increments are orthogonal to \texttt{L\textsuperscript{2}} variables measurable at the left endpoint; * \texttt{lintegral\_\allowbreak{}sq\_\allowbreak{}sum\_\allowbreak{}indicator\_\allowbreak{}sub}: for \texttt{A\_j\ ∈\ 𝓕\_\{r\_j\}}, \texttt{E\ (∑\_j\ 1\_\{A\_j\}\ (I(r\_\{j+1\})\ -\ I(r\_j)))\textsuperscript{2}\ =\ ∑\_j\ E{[}1\_\{A\_j\}\ ∫\_\{r\_j\}\^{}\{r\_\{j+1\}\}\ \textbar{}H\textbar{}\textsuperscript{2}{]}}. These are the discrete stopping arguments used for the general local It\^{o} integral (\texttt{Stochastic/\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}lean}).
\end{itemize}
\end{description}

\textbf{Definition} (\texttt{ito\allowbreak{}Increment.\allowbreak{}after\allowbreak{}Integrand}). The integrand \(1_{u > a} 1_A(ω) H(u, ω)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}after\allowbreak{}Integrand\_\allowbreak{}enorm\_\allowbreak{}le}). \(|1_{u>a}1_A(ω)H(u,ω)|\le|H(u,ω)|\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}after\allowbreak{}Integrand\_\allowbreak{}sub}). The construction is linear: \(1_{u>a}1_AH-1_{u>a}1_AH' = 1_{u>a}1_A(H-H')\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}after\allowbreak{}Integrand}). If \(H\) is progressive and \(A\in𝓕_a\), then \(1_{u>a}1_A(ω)H(u,ω)\) is progressive.

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}max\_\allowbreak{}sub\_\allowbreak{}max\_\allowbreak{}eq}). For any \(v:ℝ\to E\): \(v(y'\vee a)-v(y\vee a) = (v(y')-v(y))-(v(y'\wedge a)-v(y\wedge a))\).

\textbf{Definition} (\texttt{ito\allowbreak{}Increment.\allowbreak{}after\allowbreak{}Grid}). The grid \(0, \max (s_0, a), …, \max (s_k, a)\).

\textbf{Definition} (\texttt{ito\allowbreak{}Increment.\allowbreak{}after\allowbreak{}Coeff}). The coefficients \(0, 1_A ξ_0, …, 1_A ξ_{k-1}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}after\allowbreak{}Grid\_\allowbreak{}cast\allowbreak{}Succ\_\allowbreak{}succ}). The \((j+1)\)-st point of the grid \(0,s_0\vee a,\dots,s_k\vee a\) is \(s_j\vee a\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}after\allowbreak{}Grid\_\allowbreak{}succ\_\allowbreak{}succ}). The \((j+2)\)-nd point of the grid \(0,s_0\vee a,\dots,s_k\vee a\) is \(s_{j+1}\vee a\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}monotone\_\allowbreak{}after\allowbreak{}Grid}). If \(s\) is nondecreasing and \(a\ge0\), the grid \(0,s_0\vee a,\dots,s_k\vee a\) is nondecreasing.

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}elementary\allowbreak{}Value\_\allowbreak{}after}). The elementary integrand with grid \(0,s_0\vee a,\dots,s_k\vee a\) and coefficients \(0,1_Aξ_0,\dots,1_Aξ_{k-1}\) is \(1_{u>a}1_A\) times the elementary integrand \(\sum_jξ_j1_{(s_j,s_{j+1}]}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}elementary\allowbreak{}Integral\_\allowbreak{}after}). The elementary integral of the grid \(0, s_0\vee a,\dots,s_k\vee a\) with coefficients \(0, 1_A\xi_0,\dots,1_A\xi_{k-1}\) equals \(1_A\) times the difference of the elementary integrals of \((\xi_j)\) on the grids \((s_j)\) and \((s_j\wedge a)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}tendsto\_\allowbreak{}truncated}). The truncated elementary integrals \(∫ (H_n 1_{u ≤ a}) dB\) of an approximating sequence for \(I(b)\) converge in \(L^{2}\) to \(I(a)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}after\allowbreak{}Integrand}). For \(A ∈ 𝓕_a\), \(1_A (I(b) - I(a))\) is the \(L^{2}\) It\^{o} integral at time \(b\) of \(1_{u > a} 1_A H(u)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}lintegral\_\allowbreak{}indicator\_\allowbreak{}sub\_\allowbreak{}sq}). \textbf{Conditional isometry}: for \(A ∈ 𝓕_a\), \(E[1_A (I(b) - I(a))^{2}] = E[1_A ∫_a^b |H|^{2}]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}at\_\allowbreak{}zero}). For \(T\ge0\), an \(L^2\) It\^{o} integral at time \(0\) vanishes almost surely: \(I(0) = 0\) \(\mathbb P_x\)-a.s.

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}sub\_\allowbreak{}eq\_\allowbreak{}zero}). Increments are orthogonal to \(L^{2}\) variables that are (a.e.) \(𝓕_a\)-measurable.

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}lintegral\_\allowbreak{}enorm\_\allowbreak{}sq\_\allowbreak{}eq}). For \(f\in L^2\): \(\int|f|^2 = \int f^2\) (the \([0,\infty]\)-valued and the real integral agree).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}add\_\allowbreak{}of\_\allowbreak{}orth}). Pythagoras in \(L^2\): if \(f,g\in L^2\) and \(\int fg = 0\), then \(\int|f+g|^2 = \int|f|^2+\int|g|^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}exists\_\allowbreak{}strongly\allowbreak{}Measurable\_\allowbreak{}version}). An \(L^{2}\) It\^{o} integral at time \(t\) has an \(𝓕_u\)-strongly measurable version for \(u ≥ t\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Increment.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}sum\_\allowbreak{}indicator\_\allowbreak{}sub}). \textbf{Discrete stopped sums}: for a grid \(0 ≤ r_0 ≤ r_1 ≤ \ensuremath{\cdots} ≤ r_N ≤ T\) and \(A_j ∈ 𝓕_{r_j}\), \(E (∑_{j<N} 1_{A_j} (I(r_{j+1}) - I(r_j)))^{2} = ∑_{j<N} E[1_{A_j} ∫_{r_j}^{r_{j+1}} |H|^{2}]\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/ItoIncrement.lean}{WeakPathwiseIto/Stochastic/ItoIncrement.lean}}

\subsection{Locality of the It\^{o} integral along an adapted clock}\label{locality-of-the-ituxf4-integral-along-an-adapted-clock}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, stopping (AI paraphrase)}

If a sequence of continuous local martingales starting at \(0\) converges to \(0\) uniformly in probability, then their quadratic variations at time \(T\) converge to \(0\) in probability as well---for instance, by stopping upon first reaching level \(\varepsilon\) in absolute value and applying the \(L^2\) It\^{o} isometry to the resulting bounded stopped martingales.
\end{sourcequote}

Let \texttt{C(u,\ ω)\ ∈\ {[}0,\ ∞{]}} be an adapted clock, nondecreasing and left-continuous in \texttt{u} (the energy \texttt{u\ ↦\ ∫\_0\^{}u\ \textbar{}θ\textbar{}\textsuperscript{2}} of a progressive integrand is the example used for the general local It\^{o} integral).

If an integrand \texttt{H} vanishes whenever \texttt{C(u)\ ≤\ c}, then its \texttt{L\textsuperscript{2}} It\^{o} integral \texttt{I} vanishes on \texttt{\{C(t)\ ≤\ c\}}, simultaneously for all \texttt{t\ ∈\ {[}0,\ T{]}}, almost surely (\texttt{ae\_\allowbreak{}forall\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}clock}). The proof is a discrete stopping argument (\texttt{ito\allowbreak{}Increment.\allowbreak{}lintegral\_\allowbreak{}sq\_\allowbreak{}sum\_\allowbreak{}indicator\_\allowbreak{}sub} on dyadic grids), not the optional stopping theorem.

\textbf{Alignment notes.} Route note: locality and consistency of stopped integrals are proved by a discrete dyadic stopping argument with the conditional isometry, instead of optional stopping for continuous martingales.

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}aemeasurable\_\allowbreak{}lintegral\_\allowbreak{}Ioc}). \(ω ↦ ∫_a^b |H|^{2}\) is a.e. measurable for progressive \(H\).

\textbf{Definition} (\texttt{ito\allowbreak{}Locality.\allowbreak{}grid}). Dyadic grid \(r_j = \min (j t / 2^k, t)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}grid\_\allowbreak{}mono}). For \(t\ge0\), the dyadic grid \(j\mapsto r_j = \min(jt/2^k,t)\) is nondecreasing.

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}grid\_\allowbreak{}zero}). For \(t\ge0\): \(r_0 = 0\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}grid\_\allowbreak{}last}). For \(t\ge0\): \(r_{2^k} = t\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}grid\_\allowbreak{}le}). \(r_j\le t\) for all \(j\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}grid\_\allowbreak{}nonneg}). For \(t\ge0\): \(r_j\ge0\) for all \(j\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}grid\_\allowbreak{}succ\_\allowbreak{}le}). For \(t\ge0\): \(r_{j+1}\le r_j+t/2^k\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}clock\_\allowbreak{}fixed}). \textbf{Locality at a fixed time.} Let \(I(t) = \int_0^tH\,dB\) be \(L^2\) It\^{o} integrals for \(t\in[0,T]\), let \(C\) be adapted, nondecreasing and left-continuous, and suppose \(H(u,ω) = 0\) whenever \(C(u,ω)\le c\). Then for each \(t\in[0,T]\), almost surely \(C(t)\le c\) implies \(I(t) = 0\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Locality.\allowbreak{}ae\_\allowbreak{}forall\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}clock}). \textbf{Locality along an adapted clock.} If \(H(u, ω) = 0\) whenever \(C(u, ω) ≤ c\), then a.s. \(I(t) = 0\) for every \(t ∈ [0, T]\) with \(C(t) ≤ c\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/ItoLocality.lean}{WeakPathwiseIto/Stochastic/ItoLocality.lean}}\par\smallskip

\subsection{The general local It\^{o} integral: existence and locality}\label{the-general-local-ituxf4-integral-existence-and-locality}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~20, Section 5.3 and Proposition 5.4, eq. (23) (AI paraphrase)}

This yields a multidimensional Brownian Föllmer--Protter formula {[}FP00{]} without assuming a separate square-integrability condition on \(\nabla F\):

\textbf{Proposition 5.4 (first claim).} Under the hypotheses of Corollary 5.3, there is a polar set \(E\subset\mathbb R^d\) such that for every \(x\notin E\), almost surely, \[\int_0^T|\nabla F(B(s))|^2\,ds<\infty.\tag{23}\]
\end{sourcequote}

Proposition 5.4 of arXiv:2608.07365v3 drops the assumption \texttt{F\ ∈\ W\^{}\{1,2\}\_loc} of v2, so \texttt{\ensuremath{\nabla}F(B)} need not be square integrable up to the exit times of balls and the exit-time local integral \texttt{Is\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral} does not apply.

This file builds the standard local It\^{o} integral of a progressive \texttt{θ} with \texttt{∫\_0\^{}T\ \textbar{}θ\textbar{}\textsuperscript{2}\ \textless{}\ ∞} a.s., localized at \texttt{σ\_n\ =\ inf\{t\ :\ ∫\_0\^{}t\ \textbar{}θ\textbar{}\textsuperscript{2}\ \textgreater{}\ n\}} (\texttt{Is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}), reusing the \texttt{L\textsuperscript{2}} theory of \texttt{Main/\allowbreak{}Ito\allowbreak{}L2Theory.\allowbreak{}lean}: * the energy \texttt{A(u)\ =\ ∫\_0\^{}u\ \textbar{}θ\textbar{}\textsuperscript{2}} is an adapted, nondecreasing, left-continuous clock, and \texttt{u\ ≤\ σ\_\allowbreak{}n\ ↔\ A(u)\ ≤\ n} (\texttt{le\_\allowbreak{}localizing\allowbreak{}Time\_\allowbreak{}iff}); * existence (\texttt{exists\_\allowbreak{}is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}): the stopped \texttt{L\textsuperscript{2}} integrals are consistent by locality along the clock (\texttt{ito\allowbreak{}Locality.\allowbreak{}ae\_\allowbreak{}forall\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}clock}) and glue; * uniqueness up to indistinguishability (\texttt{ae\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}); * an \texttt{L\textsuperscript{2}} integral with continuous paths is the general local integral (\texttt{is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}L2}).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}energy\_\allowbreak{}of\_\allowbreak{}nonpos}). The energy vanishes at nonpositive times: \(A(u,ω) = 0\) for \(u\le0\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}energy\_\allowbreak{}mono}). For each \(ω\), the energy \(u\mapsto A(u,ω)\) is nondecreasing.

\textbf{Definition} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}cumul}). The cumulative integral \(∫_0^u g(s, ω) ds\) of a nonnegative process.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}energy\_\allowbreak{}eq\_\allowbreak{}cumul}). The energy is the cumulative integral of \(|θ|^2\): \(A(u,ω) = \int_0^u|θ(s,ω)|^2\,ds\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}cumul\_\allowbreak{}mono}). For each \(ω\), the cumulative integral \(u\mapsto\int_0^ug(s,ω)\,ds\) is nondecreasing.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}cumul\_\allowbreak{}left}). Cumulative integrals are left-continuous: if \(u>0\) and \(c<\int_0^ug(s,ω)\,ds\), then \(c<\int_0^vg(s,ω)\,ds\) for some \(v<u\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}energy\_\allowbreak{}left}). The energy is left-continuous: if \(u>0\) and \(c<A(u,ω)\), then \(c<A(v,ω)\) for some \(v<u\).

\textbf{Definition} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}Is\allowbreak{}Progressive\allowbreak{}ENN}). Progressive measurability of a nonnegative process.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Progressive\allowbreak{}ENN\_\allowbreak{}enorm\_\allowbreak{}sq}). If \(θ\) is progressively measurable, so is \(|θ|^2\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}cumul\_\allowbreak{}prod}). Cumulative integrals are jointly measurable on \([0, r] × Ω\) for \(\ensuremath{\mathcal{B}}([0, r]) ⊗ 𝓕_r\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}energy\_\allowbreak{}prod}). For progressive \(θ\) and \(r\ge0\), the energy \((u,ω)\mapsto A(u,ω)\) is measurable on \([0,r]\timesΩ\) for \(\ensuremath{\mathcal{B}}([0,r])\otimes𝓕_r\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}energy}). The energy at time \(t\) is \(𝓕_t\)-measurable.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}le\_\allowbreak{}localizing\allowbreak{}Time\_\allowbreak{}iff}). \(u\le σ_n(ω)\) if and only if \(\int_0^u|θ(s,ω)|^2\,ds\le n\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}localized\allowbreak{}Integrand\_\allowbreak{}eq}). \(θ(u,ω)1_{u\leσ_n(ω)}\) equals \(θ(u,ω)\) if \(A(u,ω)\le n\) and \(0\) otherwise.

\textbf{Definition} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}clock\allowbreak{}Cut}). Cutting an integrand along a clock: \(θ(u) 1_{C(u) ≤ c}\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}clock\allowbreak{}Cut}). If \(θ\) is progressive and the clock \(C\) is measurable on \([0,r]\timesΩ\) for \(\ensuremath{\mathcal{B}}([0,r])\otimes𝓕_r\) for every \(r\ge0\), then the clock cut \(θ\,1_{C\le c}\) is progressive for every \(c\in[0,\infty]\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}localized\allowbreak{}Integrand\_\allowbreak{}eq\_\allowbreak{}clock\allowbreak{}Cut}). The integrand stopped at \(σ_n\) is the cut of \(θ\) along its own energy clock at level \(n\): \(θ\,1_{u\leσ_n} = θ\,1_{A\le n}\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}localized\allowbreak{}Integrand}). If \(θ\) is progressive, so is the stopped integrand \(θ\,1_{u\leσ_n}\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}cut\_\allowbreak{}le}). A deterministic cut lemma: if \(C:ℝ\to[0,\infty]\) is nondecreasing and left-continuous and \(\int_0^uf\le C(u)\) for all \(u\), then \(\int_0^T1_{C(u)\le c}f(u)\,du\le c\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}energy\_\allowbreak{}localized\allowbreak{}Integrand\_\allowbreak{}le}). \(∫_0^T |θ 1_{u ≤ σ_n}|^{2} ≤ n\).

\textbf{Structure} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}Is\allowbreak{}Clock}). An adapted clock: jointly measurable on \([0, r] × Ω\) for \(\ensuremath{\mathcal{B}}([0, r]) ⊗ 𝓕_r\), nondecreasing and left-continuous in time.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Clock\_\allowbreak{}cumul}). The cumulative integral of a progressive nonnegative process is an adapted clock.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Clock\_\allowbreak{}energy}). For progressive \(θ\), the energy \(A\) is an adapted clock.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}Is\allowbreak{}Clock.\allowbreak{}measurable\_\allowbreak{}apply}). If \(C\) is an adapted clock, then \(C(t)\) is \(𝓕_t\)-measurable for every \(t\ge0\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}Is\allowbreak{}Clock.\allowbreak{}ae\_\allowbreak{}forall\_\allowbreak{}eq\_\allowbreak{}zero}). Locality of the \(L^2\) It\^{o} integral along a clock: if \(I(t) = \int_0^tH\,dB\) has continuous paths, \(C\) is an adapted clock and \(H(u,ω) = 0\) whenever \(C(u,ω)\le c\), then almost surely \(I(t) = 0\) for all \(t\in[0,T]\) with \(C(t)\le c\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}energy\_\allowbreak{}clock\allowbreak{}Cut\_\allowbreak{}le}). The energy of a clock cut: if \(∫_0^u |θ|^{2} ≤ C(u)\), then \(∫_0^T |θ 1_{C ≤ c}|^{2} ≤ c\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}energy\_\allowbreak{}clock\allowbreak{}Cut\_\allowbreak{}lt\_\allowbreak{}top}). If \(C\) is an adapted clock dominating the energy of \(θ\) and \(c<\infty\), then \(E_x\int_0^T|θ\,1_{C\le c}|^2<\infty\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}clock}). The general local integral agrees, up to the time the clock \(C ≥ ∫_0^{\cdot } |θ|^{2}\) passes \(c\), with the \(L^{2}\) integral of the clock cut \(θ 1_{C ≤ c}\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}energy\_\allowbreak{}localized\allowbreak{}Integrand\_\allowbreak{}lt\_\allowbreak{}top}). \(E_x\int_0^T|θ(u)1_{u\leσ_n}|^2\,du<\infty\) for every \(n\).

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}). \textbf{Existence} of the general local It\^{o} integral.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}ae\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral}). \textbf{Uniqueness} of the general local It\^{o} integral up to indistinguishability.

\textbf{Theorem} (\texttt{general\allowbreak{}Local\allowbreak{}Ito.\allowbreak{}is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}L2}). An \(L^{2}\) It\^{o} integral with continuous paths is the general local It\^{o} integral.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/GeneralLocalIto.lean}{WeakPathwiseIto/Stochastic/GeneralLocalIto.lean}}

\subsection{Maximal inequalities and an energy bound for the It\^{o} integral}\label{maximal-inequalities-and-an-energy-bound-for-the-ituxf4-integral}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, Doob's maximal inequality (AI paraphrase)}

By the weak \(L^1\) Doob maximal inequality, \(J_m\) converges uniformly in probability to the martingale \(J(t)=\mathbb E_x[Y\mid\mathcal F_t]\) where \((\mathcal F_t)\) is the usual augmentation of the filtration generated by Brownian motion.
\end{sourcequote}

\begin{itemize}
\item
  Doob's weak-type inequality for continuous \texttt{L\textsuperscript{2}} It\^{o} integrals: \texttt{ε\ P(sup\_\{t\ ≤\ T\}\ \textbar{}I(t)\textbar{}\ \textgreater{}\ ε)\ ≤\ E\ \textbar{}I(T)\textbar{}} (\texttt{meas\_\allowbreak{}sup\_\allowbreak{}gt\_\allowbreak{}le}).
\item
  A Lenglart-type energy bound: \texttt{E{[}1\_\{sup\_\{t\ ≤\ T\}\ \textbar{}I(t)\textbar{}\ ≤\ ε\}\ ∫\_0\^{}T\ \textbar{}H\textbar{}\textsuperscript{2}{]}\ ≤\ ε\textsuperscript{2}} (\texttt{lintegral\_\allowbreak{}indicator\_\allowbreak{}energy\_\allowbreak{}le}), by discrete stopping on dyadic grids.
\end{itemize}

\textbf{Alignment notes.} Route note: Lenglart's inequality is replaced by the energy bound \(\mathbb E[\mathbf 1_{\sup|I|\le\varepsilon}\int_0^T|H|^2]\le\varepsilon^2\) together with Doob's weak-\(L^1\) inequality.

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}meas\_\allowbreak{}sup\_\allowbreak{}finite\_\allowbreak{}le}). Doob's weak-type inequality on a finite grid.

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}meas\_\allowbreak{}sup\_\allowbreak{}gt\_\allowbreak{}le}). \textbf{Doob's weak-type inequality} for a continuous \(L^{2}\) It\^{o} integral: \(ε P(\sup _{t ≤ T} |I(t)|^{2} > ε^{2}) ≤ E |I(T)|\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}sq\_\allowbreak{}i\allowbreak{}Sup}). In \([0,\infty]\): \((\sup_ia_i)^2 = \sup_ia_i^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}add\_\allowbreak{}two\_\allowbreak{}mul\_\allowbreak{}sq\_\allowbreak{}le}). In \([0,\infty]\): \((a+2b)^2\le9(a^2+b^2)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}sum\_\allowbreak{}lintegral\_\allowbreak{}Ioc}). Additivity of \(∫⁻\) over consecutive intervals of a monotone grid.

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}stopped\_\allowbreak{}sum\_\allowbreak{}bound}). Deterministic core of the discrete stopping argument: stopping the increments of \(f\) at the first index where \(|f| > ε\), the stopped sum is bounded by \(ε\) plus the largest increment.

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}lintegral\_\allowbreak{}indicator\_\allowbreak{}energy\_\allowbreak{}le}). \textbf{Lenglart-type energy bound} (discrete stopping): for a continuous \(L^{2}\) It\^{o} integral \(I = ∫ H dB\) and \(ε ≥ 0\), \(E[1_{\sup _{t ≤ T} |I(t)| ≤ ε} ∫_0^T |H|^{2}] ≤ ε^{2}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}add\_\allowbreak{}sq\_\allowbreak{}le\_\allowbreak{}four}). In \([0,\infty]\): \((a+b)^2\le4(a^2+b^2)\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}aemeasurable\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}Icc}). \(\sup _{t ≤ T} |X(t)|^{2}\) is a.e. measurable for a.e. continuous \(X\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Maximal.\allowbreak{}meas\_\allowbreak{}sup\_\allowbreak{}sub\_\allowbreak{}gt\_\allowbreak{}le}). \textbf{Comparison of two general local It\^{o} integrals} (clock \(C = ∫_0^{\cdot } (|θ|^{2} + |θ'|^{2})\) cut at level \(c\)): \(P(\sup _{t ≤ T} |J' - J|^{2} > ε^{2}) ≤ P(C(T) > c) + 4 E[\min (∫_0^T |θ' - θ|^{2}, 4c)] / ε^{2}\).

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/ItoMaximal.lean}{WeakPathwiseIto/Stochastic/ItoMaximal.lean}}

\subsection{\texorpdfstring{Limits of \(L^2\) It\^{o} integrals}{Limits of L\^{}2 It\^{o} integrals}}\label{limits-of-l2-ituxf4-integrals}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, limits of \(J_m\) (AI paraphrase)}

Applying the quadratic-variation convergence result to \(J_m-J\) yields \[\int_0^T|\nabla F_m(B(s))-\theta(s)|^2\,ds\longrightarrow 0\] in probability. Meanwhile, \(\nabla F_m\to\nabla F\) almost everywhere on \(\mathbb R^d\), so by absolute continuity of the law of \(B(s)\) (\(s>0\)) and Fubini's theorem, \(\nabla F_m(B(s))\to\nabla F(B(s))\) for \(ds\otimes d\mathbb P_x\)-almost every \((s,\omega)\). Passing to an a.s.-convergent subsequence of the quadratic variations and invoking Fatou's lemma identifies \(\theta(s)=\nabla F(B(s))\) for \(ds\otimes d\mathbb P_x\)-almost every \((s,\omega)\), establishing (23).
\end{sourcequote}

Let \texttt{J\_\allowbreak{}m\ =\ ∫\ θ\_\allowbreak{}m\ d\allowbreak{}B} be continuous \texttt{L\textsuperscript{2}} It\^{o} integrals whose terminal values are Cauchy in \texttt{L¹(P)}, and suppose \texttt{θ\_\allowbreak{}m\ →\ θ} for \texttt{ds\ ⊗\ d\allowbreak{}P}-a.e. \texttt{(s,\ ω)}.

Then \texttt{∫\_0\^{}T\ \textbar{}θ\_m\ -\ θ\_k\textbar{}\textsuperscript{2}\ →\ 0} in probability (\texttt{energy\_\allowbreak{}cauchy\_\allowbreak{}in\_\allowbreak{}prob}: Doob's weak \texttt{L¹} inequality and the discrete-stopping energy bound), hence by Fatou \texttt{∫\_0\^{}T\ \textbar{}θ\ -\ θ\_m\textbar{}\textsuperscript{2}\ →\ 0} in probability and \texttt{∫\_0\^{}T\ \textbar{}θ\textbar{}\textsuperscript{2}\ \textless{}\ ∞} a.s. (\texttt{energy\_\allowbreak{}sub\_\allowbreak{}tendsto\_\allowbreak{}in\_\allowbreak{}prob}, \texttt{ae\_\allowbreak{}energy\_\allowbreak{}lt\_\allowbreak{}top}). No martingale representation theorem is used.

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}aemeasurable\_\allowbreak{}section}). Time sections of a progressive process are a.e. measurable on \((0, T]\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}aemeasurable\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}Icc\_\allowbreak{}enorm}). \(\sup _{t ≤ T} |X(t)|\) is a.e. measurable for a.e. continuous \(X\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}measure\_\allowbreak{}eventually\_\allowbreak{}le}). If \(P(s_k)\le δ\) for all \(k\ge M\), then \(P(\liminf_ks_k)\le δ\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}energy\_\allowbreak{}cauchy\_\allowbreak{}in\_\allowbreak{}prob}). \textbf{Energy of differences is Cauchy in probability} when the terminal values are Cauchy in \(L^{1}\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}energy\_\allowbreak{}sub\_\allowbreak{}tendsto\_\allowbreak{}in\_\allowbreak{}prob}). \textbf{Fatou in probability}: if moreover \(θ_m → θ\) for \(ds ⊗ dP\)-a.e. \((s, ω)\), then \(∫_0^T |θ - θ_m|^{2} → 0\) in probability.

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}ae\_\allowbreak{}energy\_\allowbreak{}lt\_\allowbreak{}top}). Let \(J_m = \int\theta_m\,dB\) be \(L^2\) It\^{o} integrals with continuous paths whose terminal values \(J_m(T)\) are Cauchy in \(L^1\), and suppose \(\theta_m\to\theta\) for \(ds\otimes\mathbb P_x\)-almost every \((s,\omega)\), with \(\theta\) progressive. Then \(\int_0^T|\theta|^2\,ds<\infty\) almost surely.

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}energy\_\allowbreak{}sub\_\allowbreak{}comm}). \(\int_0^u|a-b|^2 = \int_0^u|b-a|^2\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}tendsto\_\allowbreak{}lintegral\_\allowbreak{}min}). Convergence in probability of nonnegative variables gives \(E \min (X_m, K) → 0\).

\textbf{Theorem} (\texttt{ito\allowbreak{}Limit.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}General\allowbreak{}Local\allowbreak{}Ito\allowbreak{}Integral\_\allowbreak{}limit}). \textbf{Limits of \(L^{2}\) It\^{o} integrals.} If \(J_m = ∫ θ_m dB\) are continuous \(L^{2}\) It\^{o} integrals with \(J_m(T)\) Cauchy in \(L^{1}(P)\) and \(θ_m → θ\) for \(ds ⊗ dP\)-a.e. \((s, ω)\), with \(θ\) progressive, then \(θ\) has a general local It\^{o} integral \(J\) and \(J_m → J\) uniformly on \([0, T]\) in probability.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/ItoLimit.lean}{WeakPathwiseIto/Stochastic/ItoLimit.lean}}

\subsection{\texorpdfstring{It\^{o} Riemann sums and \(L^2\) It\^{o} integrals}{It\^{o} Riemann sums and L\^{}2 It\^{o} integrals}}\label{ituxf4-riemann-sums-and-l2-ituxf4-integrals}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~21, proof of Proposition 5.4, stochastic and pathwise integrals of \(F_m\) (AI paraphrase)}

On a single full-probability event, for all \(m\) and all \(t\in[0,T]\), the stochastic and pathwise It\^{o} formulas for \(F_m\) agree because both have second-order term \(\frac12\int_0^t\Delta F_m(B(s))\,ds\). Hence Theorem 5.1 implies that \(J_m(t)\) converges almost surely for every \(t\) to the pathwise integral.
\end{sourcequote}

Formerly \texttt{Main/\allowbreak{}Proposition53Proof.\allowbreak{}lean} (v2 Proposition 5.3); namespace \texttt{brownian\allowbreak{}Ito}.

The step labels A--E below are those of the v2 proof of Proposition 5.3; v3 Proposition 5.4 uses the Riemann-sum / BDG / Lipschitz-integrand parts (steps D and E). * \textbf{Step C} (subsequence and polar set): the deterministic subsequence with \texttt{∑\_m\ \ensuremath{\Vert}\ensuremath{\nabla}F\_m\ -\ \ensuremath{\nabla}F\ensuremath{\Vert}\textsuperscript{2}\_\{L\textsuperscript{2}(B\_R)\}\ \textless{}\ ∞} for every \texttt{R}; \texttt{H\_\allowbreak{}R}, \texttt{G\_\allowbreak{}R\ ∈\ L¹}; the polar sets \texttt{E\_R\^{}1}, \texttt{E\_R\^{}2} from v3 Lemma A.1 (v2 Lemma B.1); \texttt{E\ E∫\_0\^{}\{T∧τ\_R\}\textbar{}\ensuremath{\nabla}F(B)\textbar{}\textsuperscript{2}\ \textless{}\ ∞}; existence of the local integral \texttt{J}. * \textbf{Step D} (Riemann sums): \texttt{S\_n\^{}m} is the elementary integral of \texttt{\ensuremath{\nabla}F\_\allowbreak{}m(B(\ensuremath{\eta}\_\allowbreak{}n))}; BDG (\texttt{p\ =\ 2}); \texttt{E\ sup\textbar{}S\_n\^{}m\ -\ J\_m\textbar{}\textsuperscript{2}\ ≤\ C\_\{d,T\}\ \ensuremath{\Vert}\ensuremath{\nabla}\textsuperscript{2}F\_m\ensuremath{\Vert}\textsuperscript{2}\_∞\ \textbar{}π\_n\textbar{}}; \texttt{∑\_n\ \textbar{}π\_n\textbar{}\ \textless{}\ ∞} (v3: implied by eq. (16); v2: Assumption 2); Tonelli; \texttt{sup\textbar{}D\_m\^{}R\textbar{}\ →\ 0} a.s. via \texttt{H\_\allowbreak{}R}; \texttt{τ\_R\ \textgreater{}\ T} for some \texttt{R}. * \textbf{Step E}: assembly of the v2 \texttt{proposition\_\allowbreak{}5\_\allowbreak{}3} (removed in v3; the Lipschitz-gradient lemma below is kept).

\textbf{Alignment notes.} Relocated from the v2 Proposition 5.3 files; v3 Proposition 5.4 uses the Riemann-sum/BDG part to identify the pathwise integral of the smooth approximants with \(J_m\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}bdg\_\allowbreak{}two}). There is a universal constant \(C\) such that for every \(L^{2}\) stochastic integral process \(I(t) = ∫_0^t H dB\), \(t ∈ [0, T]\), with continuous paths, \(E \sup _{t ≤ T} |I(t)|^{2} ≤ C E ∫_0^T |H(s)|^{2} ds\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}path\_\allowbreak{}eq\_\allowbreak{}ite}). For \(u ≥ 0\), \(B(u) = ω(\operatorname{proj}_{[0,T]} u)\) when \(u ≤ T\), and \(B(u) = 0\) otherwise.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}proj\allowbreak{}Icc\_\allowbreak{}eval\_\allowbreak{}prod}). For \(r ≥ 0\), \((u, ω) ↦ ω(\operatorname{proj}_{[0,T]} u)\) on \([0, r] × Ω\) is \(\ensuremath{\mathfrak{B}}([0, r]) ⊗ 𝓕_r\)-measurable: it is continuous in \(u\) and \(𝓕_r\)-measurable in \(ω\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}path\_\allowbreak{}prod}). For \(r ≥ 0\), \((u, ω) ↦ B(u)(ω)\) on \([0, r] × Ω\) is \(\ensuremath{\mathfrak{B}}([0, r]) ⊗ 𝓕_r\)-measurable: glue \(ω(\operatorname{proj} u)\) on \(\{u ≤ T\}\) with \(0\) on \(\{u > T\}\) (\(B \ensuremath{\equiv} 0\) when \(T < 0\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}comp\_\allowbreak{}path\_\allowbreak{}of\_\allowbreak{}measurable}). For Borel \(G\), the process \((u,ω)\mapsto G(B(u)(ω))\) is progressively measurable (compose the joint measurability of \((u,ω)\mapsto B(u)(ω)\) with \(G\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}elementary\allowbreak{}Value\_\allowbreak{}eta\_\allowbreak{}ae\_\allowbreak{}eq}). For each path, the elementary integrand \(\sum_jg(B(t_j))1_{(t_j,t_{j+1}]}(u)\) agrees with \(g(B(\ensuremath{\eta}(u)))\) for almost every \(u\in(0,T]\) (they differ only at the partition points).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}comp\_\allowbreak{}eta}). For continuous \(g\), the process \((u,ω)\mapsto g(B(\ensuremath{\eta}(u))(ω))\) is progressively measurable, where \(\ensuremath{\eta}(u)\) is the left endpoint of the interval of \(π\) containing \(u\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}ito\allowbreak{}Riemann\allowbreak{}Sum\_\allowbreak{}eq\_\allowbreak{}elementary\allowbreak{}Integral}). The It\^{o} Riemann sum is the elementary integral on the grid \(\min (t_j, t)\) with coefficients \(g(B(t_j))\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}congr\_\allowbreak{}integrand}). If \(H = H'\) for a.e. \(u ∈ (0, t]\) on every path and \(H'\) is progressive, an integral of \(H\) is one of \(H'\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}ae\_\allowbreak{}B\_\allowbreak{}zero\_\allowbreak{}eq}). Under \(\ensuremath{\mathbb{P}}_x\) the path starts at \(x\): \(B(0) = x\) a.s. (each \(W^i_0 = 0\) a.s.).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}mem\allowbreak{}Lp\_\allowbreak{}comp\_\allowbreak{}path\_\allowbreak{}of\_\allowbreak{}lipschitz}). For Lipschitz \(g\) and \(s\in[0,T]\), \(g(B(s))\) is \(𝓕_s\)-measurable and belongs to \(L^2(\mathbb P_x)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}increment\_\allowbreak{}sq}). \(E |B(t) - B(s)|^{2} = d (t - s)\) for \(0 ≤ s ≤ t ≤ T\) (\(∫⁻\) form; the second moment of a Brownian increment).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}eta\_\allowbreak{}sub\_\allowbreak{}sq\_\allowbreak{}le}). The pathwise bound \(E |B(\ensuremath{\eta}(u)) - B(u)|^{2} ≤ d |π|\) for \(u ∈ [0, T)\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}measurable\_\allowbreak{}sq\_\allowbreak{}sub\_\allowbreak{}proj}). For measurable \(\ensuremath{\eta} : ℝ → ℝ\), the process \((u, ω) ↦ |ω(\operatorname{proj} \ensuremath{\eta}(u)) - ω(\operatorname{proj} u)|^{2}\) is jointly measurable on \(ℝ × Ω\) (\(ω(\operatorname{proj} u)\) is continuous in \(u\) and measurable in \(ω\); \(\operatorname{proj}\) is the projection onto \([0, T]\), which agrees with \(B(u)\) on \([0, T]\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}path\_\allowbreak{}eta\_\allowbreak{}sub\_\allowbreak{}le}). \(E ∫_0^T |B(\ensuremath{\eta}(s)) - B(s)|^{2} ds ≤ d T |π|\) (the source of \(C_{d,T} |π_n|\)).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}is\allowbreak{}Progressive\_\allowbreak{}comp\_\allowbreak{}path}). For continuous \(g\), the process \((u,ω)\mapsto g(B(u)(ω))\) is progressively measurable.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}comp\_\allowbreak{}path\_\allowbreak{}sq\_\allowbreak{}lt\_\allowbreak{}top}). \(|g(y)| ≤ |g(0)| + K|y|\) and \(E|B(u)|^{2} = |x|^{2} + d u\) give \(E ∫_0^T |g(B(u))|^{2} du < ∞\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}exists\_\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}of\_\allowbreak{}lipschitz}). For globally Lipschitz \(g\) (the paper's \(\ensuremath{\nabla}F_m\), \(F_m ∈ C^2_b\)), \(J_m(t) = ∫_0^t g(B(s)) dB(s)\) exists as an \(L^{2}\) stochastic integral with continuous paths on \([0, T]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}is\allowbreak{}L2Ito\allowbreak{}Integral\_\allowbreak{}ito\allowbreak{}Riemann\allowbreak{}Sum\_\allowbreak{}of\_\allowbreak{}lipschitz}). For Lipschitz \(g\) and \(t\in[0,T]\), the It\^{o} Riemann sum \(S_{π}(t) = \sum_jg(B(t_j))\cdot(B(t_{j+1}\wedge t)-B(t_j\wedge t))\) is the \(L^2\) It\^{o} integral at time \(t\) of \(u\mapsto g(B(\ensuremath{\eta}(u)))\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}continuous\allowbreak{}On\_\allowbreak{}ito\allowbreak{}Riemann\allowbreak{}Sum}). Every path of the It\^{o} Riemann sum \(t\mapsto S_{π}(t)\) is continuous on \([0,T]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}lipschitz\_\allowbreak{}comp\_\allowbreak{}sub\_\allowbreak{}le}). \(E ∫_0^T |g(B(\ensuremath{\eta}(u))) - g(B(u))|^{2} du ≤ K^{2} d T |π|\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}ito\allowbreak{}Riemann\allowbreak{}Sum\_\allowbreak{}sub\_\allowbreak{}le}). With \(\ensuremath{\nabla}F_m\) globally Lipschitz (constant \(K\), the paper's \(\ensuremath{\Vert}\ensuremath{\nabla}^{2}F_m\ensuremath{\Vert}_{∞}\)), \(E \sup _{t ≤ T} |S_n^m(t) - J_m(t)|^{2} ≤ C E ∫_0^T |\ensuremath{\nabla}F_m(B(\ensuremath{\eta}_n(s))) - \ensuremath{\nabla}F_m(B(s))|^{2} ds ≤ C K^{2} E ∫_0^T |B(\ensuremath{\eta}_n(s)) - B(s)|^{2} ds ≤ C K^{2} d T |π_n|\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}tendsto\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}of\_\allowbreak{}tendsto\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}sq}). If \(\sup_{t\in S}|f_n(t)|^2\to0\), then \(\sup_{t\in S}|f_n(t)|\to0\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}aemeasurable\_\allowbreak{}i\allowbreak{}Sup\_\allowbreak{}Icc}). For a.s. continuous processes with measurable time slices, \(\sup _{t ∈ [0, T]} |X(t)|^{2}\) is a.e.-measurable (a countable supremum over rational times a.s.).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}riemann\allowbreak{}Sum\_\allowbreak{}path\_\allowbreak{}eq\_\allowbreak{}ito\allowbreak{}Riemann\allowbreak{}Sum}). The left Riemann sum of the pathwise integral (Theorem 5.1) along \(B\) equals the It\^{o} Riemann sum \(S^m_n(t)\); intervals with \(t_i>t\) contribute nothing to either.

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}ae\_\allowbreak{}follmer\allowbreak{}Integral\_\allowbreak{}eq}). If for every \(m\), \(\sup _{t ≤ T} |S_n^m(t) - J_m(t)| → 0\) almost surely, then outside one null set (countably many \(m\)), \(∫_0^t \ensuremath{\nabla}F_m(B(s)) d^{π} B(s) = J_m(t)\) for every \(m\) and every \(t ∈ [0, T]\).

\textbf{Theorem} (\texttt{brownian\allowbreak{}Ito.\allowbreak{}lipschitz\_\allowbreak{}gradient\_\allowbreak{}of\_\allowbreak{}cont\allowbreak{}Diff\allowbreak{}Bounded}). For \(f\in C^2_b\), the gradient \(\ensuremath{\nabla}f\) is globally Lipschitz.

\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/ItoRiemannSums.lean}{WeakPathwiseIto/Stochastic/ItoRiemannSums.lean}}

\subsection{The martingale moment inequality (39)}\label{the-martingale-moment-inequality-39}

\begin{sourcequote}{Ananova--Cont, arXiv:2608.07365v3 (AI paraphrase)}
\textbf{Ananova--Cont (arXiv:2608.07365v3), arXiv p.~27, Appendix B, eq. (39) (AI paraphrase)}

For the martingale differences \(D_i(h):=Y_i(h)-\mathbb E_x[Y_i(h)\mid\mathcal F_{t_i^n}]\) and any \(1<r\leq 2\), the discrete martingale moment inequality---deduced from discrete Burkholder--Davis--Gundy and \((\sum_i|D_i|^2)^{r/2}\leq\sum_i|D_i|^r\)---yields \[\mathbb E_x\max_{k\leq m(n)}\left|\sum_{i<k}D_i(h)\right|^r\leq C_r\sum_i\mathbb E_x|D_i(h)|^r.\tag{39}\] Conditional Jensen bounds the right-hand side by a constant multiple of (38), after which (16) and Borel--Cantelli apply.
\end{sourcequote}

For martingale differences \texttt{D\_\allowbreak{}i} (adapted to \texttt{𝓕\_\{i+1\}}, conditionally centred given \texttt{𝓕\_\allowbreak{}i}) in \texttt{L\^{}r}, \texttt{1\ \textless{}\ r\ ≤\ 2}, * \texttt{E\textbar{}∑\_\{i\textless{}m\}\ D\_i\textbar{}\^{}r\ ≤\ 2\ ∑\_\{i\textless{}m\}\ E\textbar{}D\_i\textbar{}\^{}r} (von Bahr--Esseen type inequality, \texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}integral\_\allowbreak{}rpow\_\allowbreak{}sum\_\allowbreak{}le}); * eq. (39) of Ananova--Cont (v3, Appendix B): \texttt{E\ max\_\{k\ ≤\ m\}\ \textbar{}∑\_\{i\textless{}k\}\ D\_i\textbar{}\^{}r\ ≤\ C\_r\ ∑\_\{i\textless{}m\}\ E\textbar{}D\_i\textbar{}\^{}r} with \texttt{C\_r\ =\ 2\ (r/(r-1))\^{}r} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}eq\_\allowbreak{}39}), by combining the previous bound with Doob's \texttt{L\^{}r} maximal inequality (\texttt{doob\allowbreak{}Lr.\allowbreak{}lintegral\_\allowbreak{}sup\_\allowbreak{}rpow\_\allowbreak{}le}); * conditional Jensen in the form \texttt{E\textbar{}X\ -\ E{[}X\ \textbar{}\ 𝓖{]}\textbar{}\^{}r\ ≤\ 2\^{}r\ E\textbar{}X\textbar{}\^{}r} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}sub\_\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}le}).

\textbf{Route note.} The paper proves eq. (39) by the discrete Burkholder--Davis--Gundy inequality and \texttt{(∑\ D\_i\textsuperscript{2})\^{}\{r/2\}\ ≤\ ∑\ \textbar{}D\_i\textbar{}\^{}r}; here the same inequality (with an explicit constant) is proved by the elementary inequality \texttt{\textbar{}a\ +\ b\textbar{}\^{}r\ ≤\ \textbar{}a\textbar{}\^{}r\ +\ r\ sgn(a)\textbar{}a\textbar{}\^{}\{r-1\}\ b\ +\ 2\textbar{}b\textbar{}\^{}r} (von Bahr--Esseen) and Doob's \texttt{L\^{}r} inequality, since Mathlib has neither the discrete BDG inequality nor von Bahr--Esseen.

\textbf{Alignment notes.} The paper proves eq. (39) by the discrete BDG inequality; we use the von Bahr--Esseen inequality, whose proof is an elementary pointwise inequality plus conditional centring.

\textbf{Definition} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}signed\allowbreak{}Pow}). The signed power \(\operatorname{sgn}(x) |x|^{α}\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}abs\_\allowbreak{}signed\allowbreak{}Pow}). \(|\operatorname{sgn}(x)|x|^{α}| = |x|^{α}\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}measurable\_\allowbreak{}signed\allowbreak{}Pow}). The signed power \(x\mapsto\operatorname{sgn}(x)|x|^{α}\) is measurable.

\textbf{Theorem} (\texttt{vonBahrEsseen.hasDerivAt\_abs\_rpow\textquotesingle{}}). \(d/dx |x|^r = r \operatorname{sgn}(x)|x|^{r-1}\) for \(r > 1\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}abs\_\allowbreak{}rpow\_\allowbreak{}sub\_\allowbreak{}rpow\_\allowbreak{}le}). \(|x^{α} - y^{α}| ≤ |x - y|^{α}\) for \(x, y ≥ 0\), \(0 ≤ α ≤ 1\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}abs\_\allowbreak{}signed\allowbreak{}Pow\_\allowbreak{}sub\_\allowbreak{}le}). Hölder continuity of the signed power, \(|\operatorname{sgn}(a)|a|^{α} - \operatorname{sgn}(b)|b|^{α}| ≤ 2|a - b|^{α}\), \(0 < α ≤ 1\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}abs\_\allowbreak{}add\_\allowbreak{}rpow\_\allowbreak{}le}). The elementary von Bahr--Esseen inequality, \(1 < r ≤ 2\): \(|a + b|^r ≤ |a|^r + r \operatorname{sgn}(a)|a|^{r-1} b + 2|b|^r\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}integrable\_\allowbreak{}abs\_\allowbreak{}rpow}). \(|f|^r\) is integrable for \(f ∈ L^r\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}lintegral\_\allowbreak{}enorm\_\allowbreak{}rpow\_\allowbreak{}eq}). For \(r>0\) and \(f\in L^r\): \(\int|f|^r\) computed as a \([0,\infty]\)-valued integral equals the real integral.

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}abs\_\allowbreak{}rpow\_\allowbreak{}mul\_\allowbreak{}abs\_\allowbreak{}le}). For \(r\ge1\): \(|x|^{r-1}|y|\le|x|^r+|y|^r\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}martingale\_\allowbreak{}sum}). The partial sums \(S_k = ∑_{i<k} D_i\) of martingale differences form a martingale.

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}integral\_\allowbreak{}mul\_\allowbreak{}eq\_\allowbreak{}zero}). Martingale differences are orthogonal to \(𝓕_i\)-measurable multipliers: \(E[Z D_i] = 0\) for \(Z\) \(𝓕_i\)-measurable with \(Z D_i\) integrable.

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}integral\_\allowbreak{}rpow\_\allowbreak{}sum\_\allowbreak{}le}). For martingale differences \(D_i ∈ L^r\), \(1 < r ≤ 2\), \(E|∑_{i<m} D_i|^r ≤ 2 ∑_{i<m} E|D_i|^r\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}eq\_\allowbreak{}39}). \textbf{Eq. (39)} (martingale-moments; Theorem 5.2, Appendix B, original authors' proof). For martingale differences \(D_i ∈ L^r\) (\(D_i\) \(𝓕_{i+1}\)-measurable, \(E[D_i | 𝓕_i] = 0\)), \(1 < r ≤ 2\), and every \(m\), \(E \max _{k ≤ m} |∑_{i<k} D_i|^r ≤ C_r ∑_{i<m} E|D_i|^r\), with \(C_r = 2 (r/(r-1))^r\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}lintegral\_\allowbreak{}enorm\_\allowbreak{}rpow\_\allowbreak{}eq\_\allowbreak{}e\allowbreak{}Lp\allowbreak{}Norm}). For \(r>0\) and a.e. strongly measurable \(f\): \(\int|f|^r = \|f\|_r^r\).

\textbf{Theorem} (\texttt{von\allowbreak{}Bahr\allowbreak{}Esseen.\allowbreak{}lintegral\_\allowbreak{}rpow\_\allowbreak{}sub\_\allowbreak{}cond\allowbreak{}Exp\_\allowbreak{}le}). For \(X ∈ L^r\), \(r ≥ 1\), \(E|X - E[X | 𝓖]|^r ≤ 2^r E|X|^r\).

\medskip\noindent\textbf{\href{https://github.com/PalomarArchive/catskillsresearch--ananova-cont-2026--a46ad9692232/blob/a6e7a37feee26d0f2d563070c87689a11acff693/WeakPathwiseIto/Stochastic/VonBahrEsseen.lean}{WeakPathwiseIto/Stochastic/VonBahrEsseen.lean}}\par\smallskip

\clearpage
\section{References}\label{references}

\nocite{*}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}